\documentclass[11pt,a4paper]{article}
\usepackage[top=25mm,bottom=26mm,left=27mm,right=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,xcolor}
\usepackage[colorlinks,allcolors=teal,pdfauthor={Zhongpai Gao},
bookmarksdepth=2,
pdftitle={Arithmetic Tensor Geometry and Arithmetic Intersections},
pdfsubject={How prime sums detect zeros of Hecke--Maass L-functions}]{hyperref}
\newtheorem{mainthm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{thm}[lem]{Theorem}
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathrm N}
\newcommand{\pp}{\mathfrak p}
\newcommand{\qq}{\mathfrak q}
\newcommand{\aaI}{\mathfrak a}
\newcommand{\J}{\mathcal J}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\artanh}{artanh}
\newcommand{\readpart}[1]{\par\addvspace{.55em}\noindent\textsc{#1}\par\nobreak}
\title{\bfseries Arithmetic Tensor Geometry\\and Arithmetic Intersections\\[6pt]
\large How prime sums detect zeros of Hecke--Maass \(L\)-functions}
\author{Zhongpai Gao}
\date{28 December 2026\\[3pt]
\small\href{https://gaozhongpai.github.io/ATG}{\texttt{gaozhongpai.github.io/ATG}}}
\begin{document}
\maketitle

\begin{abstract}
For a level-one Hecke--Maass form and a dihedral form from
$\Q(\sqrt2)$ we compare two weights for a prime dividing a
determinant. Equal weights give a square-root bound regardless
of the zeros. With the squared cofactor, one sign detects the
rightmost zero exponent. A rank-three classification accounts
for both weights on odd determinants.

Using odd Hecke data through $\sqrt X$, we recover prime averages
for all lengths and translations. For lengths $H\ge\lfloor X^{3/4}\rfloor$,
dimension $X^{1/3+o(1)}$ suffices for window error
$\|W_H(a-b)\|_2\ll X^{5/12+o(1)}$. At level one an additional
table of binary norm sums brings the total absolute error in the
prime weights below $\sqrt X$. On a common cover we bound degrees
and count expanding directions. The required signed energy bound
remains open.
\end{abstract}

\addtocontents{toc}{\protect\readpart{I. Prime sums on a block of scales}}
\section{Which prime sums retain the zeros?}\label{opening}

The columns $(11,1)^t$ and $(2,11)^t$ have determinant $119=7\cdot17$.
They point in the same direction modulo 17. The same is true of
$(1,0)^t$ and $(1,17)^t$, whose determinant is 17. As sections of the projective line, both pairs
have intersection length one at 17. The first pair
carries a cofactor of 7 and the second a cofactor of 1. Should an average over intersections give
these pairs the same weight?

For both types of $L$-function below the answer matters. With equal
weights the average has a square-root bound, even if a zero lies
to the right of the critical line. With weights $49$ and $1$ in
this example, and the square of the cofactor in general, the same
bound would force every nontrivial zero onto the line. How much
of this information survives if we keep just one sign, restrict
the angles or change the weights at the primes? In the last case
we will return to these very same pairs of columns.
\subsection{Two forms and one prime sum}

Let $f$ be a fixed weight-zero Hecke--Maass cusp form for
$\mathrm{SL}_2(\Z)$, a simultaneous eigenform of either parity. We also allow one specific
dihedral form of level 8. It comes from the character
\[
 K=\Q(\sqrt2),\qquad \xi((\alpha))=|\alpha/\alpha'|^{i\tau},
 \qquad \tau=\pi/\log(1+\sqrt2).
\]
Here $\alpha'$ is the conjugate of $\alpha$. The field has class
number one. Multiplication by the fundamental unit $1+\sqrt2$
adds $2\log(1+\sqrt2)$ to $\log|\alpha/\alpha'|$, so $\xi$ is
well defined.

The character has infinite order. Otherwise a positive power of
$(3+\sqrt2)/(3-\sqrt2)$ would be a unit, contrary to its valuations
above seven.
\clearpage
The real quadratic theta
construction \cite[\S5.3.2, Proposition 39, $m=2$]{MP} gives a
weight-zero cusp form with character $\chi_8=(8/\cdot)$ and
$L(s,f)=L_K(s,\xi)$.

Write $F(s)=L(s,f)$ with unitary normalization, coefficients
$\lambda(n)=\lambda_f(n)$ and $\lambda(1)=1$. Its central character
$\omega$ is respectively $1$ or $\chi_8$. In both cases $F$ is entire.
We use the nonvanishing of the standard cuspidal $L$-function
on $\Re s=1$ \cite{JS}. For the dihedral form at odd $p$,
\[
 \lambda(p)=
 \begin{cases}
    \xi(\pp)+\xi(\bar\pp)=2\cos t_p,&p\OO_K=\pp\bar\pp,\\
    0,&p\text{ inert},
 \end{cases}
 \qquad \xi(\pp)=e^{it_p}.
\]
At $2$ we have $\lambda(2)=\xi((\sqrt2))=1$. A square of a sum includes
the interaction of the two primes above $p$. Put
\[
 \beta_f=\sup\{\Re\rho:F(\rho)=0,\ 0<\Re\rho<1\},
 \qquad \beta_\xi=\beta_f\ \text{in the dihedral case}.
\]
The supremum includes zeros at every height.

Fix $1<r<2$. We use real scales $M>1$ and the grid $M=r^h$, $h\in\Z$. Use a smooth partition
$w$ supported inside $(1/2,1)$ and a positive even density $v$
as specified in Section~\ref{weightssec}. Write
\[
 w_u(t)=w(t)t^{-iu},\quad
 \|G\|_v^2=\int_\R |G(u)|^2v(u)\dd u,\quad
 S(M,u)=\sum_p\lambda(p)\log p\,w_u(p/M).
\]
The variable $u$ keeps the height information. We compare $S$ with
two sums in which the prime need only divide an integer in the same
interval. For fixed $\delta>0$ set
\[
 Y_0=(\log M)^{25/12+\delta},\qquad
 \mathcal P=\{p\text{ prime}:M/Y_0<p\le M\}.
\]
For $j=0,2$ let
\begin{equation}\label{cofactor}
 B_j(M,u)=\sum_{p\in\mathcal P}\lambda(p)\log p
     \sum_{\substack{m<Y_0\\m\ {\rm odd}}}m^j\lambda(m) w_u(mp/M).
\end{equation}
For large $M$ the term $m=1$ gives $S$ in both sums. Since $p>\sqrt M$, all the coefficients in \eqref{cofactor} come from
the same Hecke action at $n=mp$. Restricting $m$ to odd integers keeps the correspondences
away from the level at 2.

\begin{mainthm}[What the cofactor retains]\label{mainprime}
For either form and all sufficiently large $M$,
$\|B_0(M,\cdot)\|_v\ll_f\sqrt M$. The parameters $r,\delta,w,v$
are fixed throughout.
For the blocks $\B_N=\{r^h:N\le r^h\le N(\log N)^2\}$,
both $G=S$ and $G=B_2$ satisfy
\begin{equation}\label{rankthreegrowth}
 \lim_{N\to\infty}
 \frac{\log\big(1+\max_{M\in\B_N}\|G(M,\cdot)\|_v^2/M\big)}{\log N}
 =2\beta_f-1 .
\end{equation}
\end{mainthm}

Thus for either $S$ or $B_2$, a bound
$\|G(M,\cdot)\|_v\le M^{\theta+o(1)}$ on whole blocks along some
sequence $N\to\infty$ is equivalent to $\beta_f\le\theta$, for
$1/2\le\theta<1$. The same test with $B_0$ would accept every
form in the theorem. To see why, write $L_o$ for $F$ with the Euler
factor at 2 removed. Up to the higher prime powers and the short
cutoff, the Mellin multipliers in the two sums are
\[
          -\frac{F'}{F}(s)L_o(s),\qquad
          -\frac{F'}{F}(s)L_o(s-2).
\]
The first loses the poles at zeros of $F$. The second retains them.
Other shifts can retain poles too. What singles out the square?
Proposition~\ref{rankclass} classifies the two normalized kernels
of rank at most three on a full direction class.

\clearpage
\subsection{How much can one sign tell us?}\label{onesignintro}

The norm in Theorem~\ref{mainprime} averages over a frequency $u$.
There is a second way to detect the same zeros. Set $u=0$ and
let the observation scale move continuously. We will keep just
one sign of the result. To specify the sign, write $\epsilon_f$
for the root number in \eqref{completed}. Put $\sigma_f=\epsilon_f$
in level one and $\sigma_f=-\epsilon_f$ in level eight. The extra
sign accounts for the Euler factor removed at $2$.

Set $X=e^T$. In the next theorem the scale $e^t$ runs from
$X/\log X$ to $X\log X$. For a fixed $T$ choose a width
$0<h=h(T)\le1$ with $\log(1/h)=o(T)$. Define
\[
 \begin{split}
  A_1(t)&=e^{-t/2} S(e^t,0),\qquad
  A_2(t)=\sigma_f e^{-t/2}B_2(e^t,0),\\
  Q_h(t)&=\frac1h\sum_{|\log p-t|\le h/2}
                     \frac{\lambda(p)\log p}{\sqrt p}.
 \end{split}
\]
Thus $Q_h$ uses an ordinary interval of primes. Its width can
shrink, for example as $h=\exp(-\sqrt T)$. The width $h$ stays
fixed as the centre $t$ moves. Write $x_-=\max(-x,0)$ and
$x_+=\max(x,0)$.

\begin{mainthm}[One sign on a moving interval]\label{mainnegative}
For either form and each $A=A_1,A_2,Q_h$,
\begin{equation}\label{signedlimit}
 \lim_{T\to\infty}\frac1T\log\left(1+
    \int_{T-\log T}^{T+\log T} A(t)_-\dd t\right)
                =\beta_f-\tfrac12.
\end{equation}
If there is no real zero in $(1/2,1)$, the same formula holds
with $A(t)_+$ in place of $A(t)_-$. This includes the real
quadratic character $\xi$ by \cite[Proposition 2.1]{Three}.
\end{mainthm}

In particular the critical line is equivalent to the integral
in \eqref{signedlimit} being at most $e^{o(T)}$ on some sequence
$T\to\infty$. We take the negative part \emph{after} adding the
primes in each interval. For $A_2$ we likewise add all the marked
intersections first. Selecting the primes according to their own
signs gives a different problem, as Section~\ref{directions} illustrates.

The proof uses two functions of the logarithm of the scale. The
first isolates a single zero, including a multiple zero. The second
is positive, dominates the absolute value of the first up to a
constant and has vanishing moments at all nonreal zeros. Both
come from the same completed $L$-function. The measured sums
require no prior knowledge of the zeros.

For the two smoothed sums even the integral can be avoided.
Corollary~\ref{signsamples} shows that it suffices to check the
sign and size at $2\lfloor T^{25/24}\log T\rfloor+1$ prescribed
scales. Each scale still requires its full prime sum.

\subsection{What can we recover at one prescribed scale?}

For $\xi$ we can ask for more locality. Can an intersection of
two narrow angular windows at $X$ itself give the same information?
Theorem~\ref{mainscale} compares it with a one-sided triangular sum
and with adjacent samples of an explicit formula. The samples have
their own critical-line criterion. Our comparison through the
angular windows resolves exponents above $33/100$ on the linear
scale. This is where we lose the ability to distinguish all zeros
to the right of the critical line.

\paragraph{Recovery on the same primes.}
Theorem~\ref{smallrecovery} uses smaller indices to recover all
short averages. Theorem~\ref{jointdegree} and
Corollary~\ref{longfit} relate the dimension to the shortest window.
For level one, Corollary~\ref{cmrecovery} uses two CM points to
recover the weights themselves at a different arithmetic cost.
\clearpage
\noindent\textbf{How to read the paper.}
Follow \eqref{cofactor} to \eqref{projrank} in Parts I and IV for
both forms. Parts II and III concern one scale for the dihedral
form. The four main theorems are independent of the appendices.
\par\smallskip
\begingroup\small\noindent
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}p{.30\linewidth}p{.66\linewidth}@{}}
\hline
Result & Inputs used here\\ \hline
Theorems \ref{mainprime} and \ref{mainnegative} &
Functional equation, Euler factors and prime-power estimates.
The extra positive sign for $\xi$ uses \cite[Proposition 2.1]{Three}.\\
Theorem \ref{mainscale} & Adjacent samples and real zeros from
\cite{Three}, height counts from \cite{KOPSZ}.\\
Theorem \ref{smallrecovery} & Rankin--Selberg and the fixed-form
Weyl bound \cite{Aggarwal}.\\
Corollary \ref{cmrecovery} & The CM calculation and stable recovery
in \cite[Theorems A and B]{CM}.\\
Periodic removal & Dirichlet ERH \cite{FiniteERH}. The sharper angular
bound also assumes (H) of Section~\ref{near} \cite{Liu}.\\
Proposition \ref{twistcontrol} & The nonzero inverse phase estimate
of \cite{Pouly}.\\ \hline
\end{tabular}\par
\endgroup
\begingroup
\setcounter{tocdepth}{1}
\setlength{\parskip}{0pt}
\small
\makeatletter
\renewcommand*\l@section{\addvspace{.26em}\@dottedtocline{1}{0em}{1.8em}}
\makeatother
\tableofcontents
\endgroup
\clearpage
\section{Intersections on the projective line}\label{projsec}

An intersection of two rational directions records a divisibility
condition at every prime. We compare their total finite
intersection with a positive real energy. Then we retain the
individual prime and ask what additional information three real
coordinates can supply. We use the same set of columns at all
places, in the spirit of the common restrictions in
\cite[Theorem 10.2]{EC}. The elementary comparison below does
not require the transposition theorem there.

\subsection{A comparison on the selected directions}

Take a finite set $\mathcal X$ of primitive integer columns $x=(a,b)^t$
of lengths $r_x\le R$, $R\ge2$, one per direction modulo sign.
These give sections of $\mathbb P^1_{\Z}$. On the \emph{same}
lattice $\Z^{\mathcal X}$ use all the maps
\[
 F_d e_x=e_{[x\bmod d]}\in\Z^{\mathbb P^1(\Z/d)},\qquad d=p^j,\quad j\ge1.
\]
Their transposes pull back functions on residue classes. Write
$s=\sum_x v_x$ for complex coefficients $v_x$ and set
\[
 C_Z(v)=\sum_{p^j\le Z}\log p\,(\|F_{p^j}v\|_2^2-\|v\|_2^2).
\]
The subtraction removes the diagonal at every depth.

Put $z_x=(a+ib)^2/r_x^2$. Take uniform probability measures $\nu_x$
on the circles of centres $z_x$ and radii $1/(Rr_x)$, and $\nu_*$
on the circle of centre zero and radius 2. Put
\[
 \sigma_v=\sum_x v_x\nu_x-s\nu_*,\quad
 U_v(z)=-\int\log|z-z'|\dd\sigma_v(z'),\quad
 D_\infty(v)=\frac1{2\pi}\int_{\mathbb C}|\nabla U_v|^2\dd A .
\]
For related uses of projective energies and regularization see
\cite{FRL,FPP}. Here the radius depends on the individual column.

\begin{prop}[The exact diagonal]\label{projdiag}
For $Z\ge R^2$,
\begin{equation}\label{projcomp}
 C_Z(v)+D_\infty(v)
 =\sum_x\log(2R/r_x)|v_x|^2+2\Re\left(\bar s\sum_xv_x\log r_x\right).
\end{equation}
In particular, on $s=0$ and $R/B\le r_x\le R$ the upper bound for
$C_Z(v)$ is $\log(2B)\|v\|_2^2$, independently of the number of places.
\end{prop}

\begin{proof}
In a local affine chart the length of intersection of two distinct
sections is $\ord_p\det(x,y)$. Indeed a primitive column has a unit
coordinate, and equality modulo $p^j$ means $p^j\mid\det(x,y)$.
Consequently the off-diagonal entries of $C_Z$ are
$\log|\det(x,y)|$ by factorization. The small circles have disjoint
interiors since
\[
 |z_x-z_y|=\frac{2|\det(x,y)|}{r_xr_y}
   \ge\frac{1}{Rr_x}+\frac{1}{Rr_y}.
\]
The potential of a circle of radius $h$ and centre $w$ is
$-\log\max(h,|z-w|)$ by harmonic averaging.
Integration by parts gives $D_\infty=\int U_v\dd\bar\sigma_v$.
Indeed $-\Delta U_v=2\pi\sigma_v$, the potentials are continuous
across the circles and zero total mass gives $U_v=O(1/|z|)$,
$\nabla U_v=O(1/|z|^2)$ at infinity.
Each small self-energy is $\log(Rr_x)$, each mutual energy is
$-\log|z_x-z_y|$, and every interaction with $\nu_*$ is $-\log2$.
Thus the matrix of $D_\infty$ has diagonal $\log(2Rr_x)$ and
off-diagonal $\log(r_xr_y)-\log|\det(x,y)|$. Addition proves
\eqref{projcomp}.
\end{proof}

\subsection{Which entries carry the Hecke signs?}

Fix $z$ in the upper half-plane with $f(z)\ne0$. We use
$\Gamma_1(8)$ for both forms, pulling back the level-one form.
The marking records a point of order 8 up to isomorphism.
Passing to its cyclic subgroup would forget the choice of generator.

For each odd $n$, take the sublattices of $\Z^2$ of index $n$.
In the Hermite basis $A=\left(\begin{smallmatrix}a&b\\0&d\end{smallmatrix}\right)$,
$ad=n$, $0\le b<a$, put
\begin{equation}\label{projhecke}
 g_A=\omega(d)f((dz+b)/a),\qquad
 \frac1{\sqrt n}\sum_{\det A=n}g_A=\lambda_f(n) f(z).
\end{equation}
This is the normalized Hecke action. In the quotient of the marked
lattice $\langle1,z\rangle$ the new lattice is
$\langle a,b+dz\rangle/n$. The inherited point $1/8$ has coordinates
$(d,0)^t/8$, explaining the character in \eqref{projhecke}.

Set $c_A=\gcd(a,b,d)$, the content of the lattice. Each lattice admits an oriented basis
$c_A x_A,c_A y_A$ with \emph{both} columns $x_A,y_A$ primitive.
Indeed take any oriented basis and divide by $c_A$, giving $x,y$.
For each $p\mid n/c_A^2$ the two columns have rank one modulo $p$.
If $y$ is nonzero modulo $p$, at most two residues of $k$ make either $x+ky$ or $x+(k+1)y$
zero modulo $p$. If $y$ vanishes, then $x$ does not and every $k$
works. Since $n$ is odd, the Chinese remainder theorem gives a simultaneous choice.
At all other primes the columns are independent. This change of
basis has determinant one, hence
\[
                 \det(x_A,y_A)=n/c_A^2 .
\]
Under this change keep the inherited mark. For a basis matrix
$B$ of determinant $n$ its coordinates in the quotient basis $B/n$ are
$\operatorname{adj}(B)e_1/8$ modulo $\Z^2$. Hence $g_A$ is
unchanged. Each lattice is counted once, even when it has several
shortest vectors.

\paragraph{A height estimate.}
The columns can be kept short. With $j$ distinct prime divisors
of $n/c_A^2$, inclusion-exclusion leaves at least $H3^{-j}-3^j$
choices in $1\le k\le H$. Thus $k\le 2\cdot9^j=n^{o(1)}$ suffices.
Here is the height estimate. Start with a shortest vector of
length $l$ in the original index-$n$ lattice \emph{before} division
by $c_A$. Complete it to an oriented basis and reduce the second
vector along the first. The lengths are $l\ll\sqrt n$ and $O(n/l)$.
If $n\asymp M$ and $l<\sqrt n\,M^{-\eta}$, the normalized quotient
lattice has cusp height $\gg_z M^{2\eta}$ by using the short vector
first. Cusp decay at the finitely many markings makes the total of
these terms smaller than every power of $M^{-1}$ for fixed $\eta>0$.
There are only $O(M^{2+o(1)})$ lattices. For the remaining terms one
can use $R=M^{1/2+\eta+o(1)}$. The exact formulas below retain every
lattice, allowing a larger $R$ if needed.

\subsection{The square uses three real coordinates}\label{rankthree}

On a single residue class $L$ of $\mathbb P^1(\F_p)$, let $a>0$
and consider the real symmetric matrix
\[
 K_{p,a}(x,y)=\left|\frac{\det(x,y)}p\right|^a,\qquad x,y\in L.
\]
Here $x,y$ range over the chosen primitive representatives in
$\mathcal X$ reducing to $L$. Extend the matrix by zero between
classes. Within a class the entries are powers of integers. These
integers can be read from the ordinary Euclidean angles of the columns.
In the dihedral case the Hecke angle $t_p$ enters separately
through the sum of the marked values $g_A$.

\begin{prop}[Signature on a residue class]\label{sigproj}
On any class with $h\ge2$ distinct directions the matrix $K_{p,2}$ has one
positive eigenvalue, $\min(h-1,2)$ negative eigenvalues and all
others zero. For $0<a<2$ it has one positive and $h-1$ negative
eigenvalues. Thus among $0<a\le2$ only the square has bounded rank
as $h$ increases.
\end{prop}
\begin{proof}
For $x=(x_1,x_2)^t$ the three real coordinates are
\[
 q_0(x)=x_1^2+x_2^2,\qquad q_1(x)=x_1^2-x_2^2,\qquad q_2(x)=2x_1x_2.
\]
The determinant identity gives the exact signed comparison
\begin{equation}\label{threecoords}
 2p^2\langle K_{p,2}v,v\rangle
   =\|F_p(q_0v)\|^2-\|F_p(q_1v)\|^2-\|F_p(q_2v)\|^2 .
\end{equation}
It holds before choosing $v$ and has no diagonal remainder.
Three distinct points $z_x=(q_1(x)+iq_2(x))/q_0(x)$ on the unit
circle are affinely independent. Thus for $h\ge3$ the three
columns on the right have rank three on this class and the
signature follows. For $h=2$ the diagonal vanishes and the
off-diagonal is positive.

For $0<a<2$ divide row and column $x$ by $r_x^a$.
Up to a positive scalar the entries become $|z_x-z_y|^a$.
For $t\in\R^2$ use the Euclidean negative type identity
\[
 |t|^a=c_a\int_{\R^2}
      \frac{1-\cos(\langle t,\eta\rangle)}{|\eta|^{2+a}}\dd\eta ,
       \qquad c_a>0 .
\]
It follows by rotation and scaling, since the integral converges at
zero and infinity. Compare \cite{Schoenberg}. On real vectors of
sum zero the quadratic form is minus a positive constant times the
integral of $|\sum_x v_x e^{i\langle z_x,\eta\rangle}|^2$ against
$|\eta|^{-2-a}\dd\eta$. This is strictly negative for a nonzero
vector by independence of the exponentials on a generic line.
The all-ones vector has positive value, proving the assertion.
\end{proof}

\subsection{Which other weights fit in three coordinates?}

Fix a prime $p\ge5$ and one projective residue class. Here we
allow \emph{all} primitive columns in it, including pairs with
even determinant. This extension matters.

\begin{prop}[Classification at rank three]\label{rankclass}
Let $u\colon\Z_{\ge0}\to\R$ have $u(0)=0$, $u(1)=1$. The matrix
$[u(|\det(x,y)|/p)]_{x,y}$ has rank at most three on every finite
subset of the class if and only if
\[
 u(n)=n^2\quad\text{for all }n,\qquad\text{or}\qquad
 u(n)={\bf1}_{n\ {\rm odd}}\quad\text{for all }n.
\]
\end{prop}
\begin{proof}
An integral change of basis of determinant one brings the class
to $[1:0]$ (lift a representative with first or second entry one).
Write its members as $(a,pb)^t$. The pairs $(a,b)$ have three
possible nonzero reductions modulo two. The parity kernel is one
precisely between different reductions, so factors through the
three classes. The square works by \eqref{threecoords}.

Write $X_j$ for the image of $(1,pj)^t$ and $Y$ for that of
$(2,p)^t$. To define the images, use $X_0,X_1,Y$ as basis of a
bilinear space with Gram matrix $J_3-I_3$, where $J_d$ denotes
the all-ones matrix. Each further column has a unique image with
its prescribed three pairings. All mutual and self-pairings then
agree by the vanishing Schur complement on every enlargement.
The shear $(a,pb)\mapsto(a,p(b+ka))$ preserves all determinants.
It induces an isometry, since the images of the three basis
columns still form a basis. In particular relations between the
$X_j$ can be translated by any integer $k$.

Set $z=Y-X_0-X_1$ and $a=u(2)$. Then $z$ is orthogonal to
$X_0,X_1$ and has square $-2$. The pairings with $X_0,X_1$ give
\[
 X_2=X_0+aX_1+t z,\qquad X_{-1}=aX_0+X_1+t' z .
\]
Both pair to $u(3)$ with $Y$, so $t=t'$. Their zero squares give
$a=t^2$. Pairing them with each other and then with $Y$ gives
$u(3)=(1-a)^2=1+a-2t$. Hence $t\in\{0,1,-2\}$.

For $t=0$, $X_2=X_0$ and translation gives period two.
For $t=1$, $u(2)=1$, $u(3)=0$. Now $X_0,X_1,X_2$ have Gram
matrix $J_3-I_3$. Their pairings determine $X_3=X_0$, so
$u(5)=1$ by periodicity. But $(3,p)^t$ pairs with the triple at
arguments $1,2,5$, producing $J_4-I_4$ of rank four.
For $t=-2$, $u(2)=4$ and $u(3)=9$. The same triple has Gram
determinant eight. Pairing against it gives
$X_3=3X_2-3X_1+X_0$. Translate and pair with $X_0$ to see that
$u(n)$ has zero third differences for $n\ge0$. Its first three
values give the square.
\end{proof}

On the odd determinants used below, parity gives equal weights.
The constant off-diagonal kernel on the full class has unbounded
rank. Indeed, pairwise odd determinants alone allow at most three
columns by reduction modulo two. Both extensions have signature $(1,2)$ when all three colors occur.
The content factor and the Hecke marks still have to be supplied.
The two Mellin multipliers explain the difference in zero detection.

\subsection{Recovering the two readings}\label{readproj}

For a set $I$ of prime powers put
\begin{equation}\label{projtest}
 A_I(u)=\sum_{n\ {\rm odd}}\frac{w_u(n/M)}{\sqrt n}
   \sum_{\det A=n}g_A
   \sum_{\substack{p^k\in I\\p^k\mid\det(x_A,y_A)}}\log p.
\end{equation}
This is a linear combination of matrix entries, with each lattice
counted once. For the set $\mathcal D$ of all prime powers up to
$M$, the entry is $\log n-2\log c_A$. By \eqref{projcomp} it is also
$\log(r_{x_A}r_{y_A})-D_\infty(e_{x_A},e_{y_A})$ by polarization.
The latter two terms can depend on the basis. Their difference
does not. For the primes $M/2<p\le M$ only $n=p$ occurs, so
$A_I(u)=f(z)S(M,u)$ for this choice of $I$.

Now take all $p\in\mathcal P$. For these primes $p^2>M$, hence
$p\nmid c_A$. At an intersection, $m=n/p$ and
$c_A^4 K_{p,2}(x_A,y_A)=m^2$. We obtain
\begin{align}
  A_{\mathcal P}(u)&= f(z)B_0(M,u), \label{projcofactor}\\
  \sum_{n\ {\rm odd}}\frac{w_u(n/M)}{\sqrt n}
    \sum_{\det A=n} c_A^4 g_A
       \sum_{p\in\mathcal P}\log p\,K_{p,2}(x_A,y_A)
         &= f(z)B_2(M,u).                                                \label{projrank}
\end{align}
Indeed the weight of each lattice in the inner sum, apart from
$g_A$, now depends only on $n$. Apply \eqref{projhecke} and
$\lambda(pm)=\lambda(p)\lambda(m)$. The kernel alone is already independent of the primitive basis.
Its value $(n/(c_A^2p))^2$ still depends on the lattice through
its content. The factor $c_A^4$ removes that dependence. The three
coordinate sums in \eqref{threecoords} can each depend on the basis.

The comparison \eqref{threecoords} has an immediate consequence
for every positive combination of the $K_{p,2}$ on the same
columns. Its quadratic form is nonpositive on the simultaneous
kernel of $v\mapsto F_p(q_0v)$. The coefficients in
\eqref{projrank}, however, define a signed functional on matrix
entries. They need not come from a vector in this kernel, or even
from a positive matrix. Estimating this functional is the remaining
arithmetic problem. We next prove precisely what such an estimate
would imply.

\section{Why the equal weights give a small sum}\label{weightssec}

For equal weights the prime squares give a term on the square-root
scale. We compute its coefficient, which may vanish. This calculation uses the Hecke
action and the analytic properties of $F$. It makes no inference
about the sign of the contraction in \eqref{projrank}.

\subsection{The weight and the height variable}\label{wchoice}

We want a partition of unity in the scale, fast decay in height
and a reciprocal density that grows more slowly than an exponential.
The following choice meets all three conditions.

Let \(\alpha=24/25\), \(\ell_j=c j^{-1/\alpha}\) with \(c>0\) so small that \(\sum_{j\ge1}\ell_j<\min(\log r,\log 2-\log r)\). Write \(h_0\) for the density of \(\sum_{j\ge1}\ell_j X_j\), where the independent \(X_j\) have density \(e^x/(e-1)\) on \([0,1]\). For positive constants \(C,c_0\),
\begin{equation}\label{tilt}
 e^{-C(1+|t|)^\alpha}\le|\widehat h_0(t)|\le C e^{-c_0|t|^\alpha}.
\end{equation}
Indeed, the \(j\)-th factor has modulus at least \((1+\ell_j^2 t^2)^{-1/2}\) by direct integration. Splitting the sum of logarithms at \(j\asymp |t|^\alpha\), the initial segment costs \(O((1+|t|)^\alpha)\) by the factorial bound, and the tail costs at most \(\sum_{j>|t|^\alpha}\ell_j^2t^2\). For the upper bound use the \(\gg |t|^\alpha\) factors with \(\ell_j|t|\) in a fixed sufficiently large interval \([B,2B]\). Each has modulus at most \(1/2\). This proves smoothness by Fourier inversion. The upper bound persists under a bounded imaginary shift, with constants depending on the shift range. The other factors then cost at most \(\exp(O(\sum_j\ell_j))\).

Take \(w(e^x)\) to be a translate of \(h_0*\mathbf1_{[0,\log r]}\) supported inside \((-\log2,0)\). The translates by integer multiples of \(\log r\) sum to one. The Mellin transform of \(w\) decays as \(O(\exp(-c_1|\Im s|^\alpha))\) on \(-1/2\le\Re s\le2\).
In particular $w$ has a nonempty interval on which it is one.
In Theorem~\ref{mainprime} use any even density satisfying
\[
 v(u)\asymp (1+|u|)^{-25}|\widehat h_0(u)|^2 .
\]
Write $o_v$ and $O_v$ for estimates in the norm $\|\cdot\|_v$,
and $\widehat w(s)=\int_0^\infty w(t)t^s\dd t/t$. Theorem~\ref{mainnegative}
uses one more property of this partition.
\begin{equation}\label{wzero}
                     \widehat w(s)\ne0\qquad(\Re s>0).
\end{equation}
Indeed the interval factor has zeros only on the imaginary axis.
The factor $\E e^{s\ell_j X_j}$ has zeros only on $\Re s=-1/\ell_j$.
On each compact set it differs from one by $O(\ell_j)$, so their
product has no further zeros.

\subsection{Why a power of the logarithm suffices}

Write $\lambda=\lambda_f$ and
$W=W_0$, where for $j=0,2$ we have exactly
\[
 W_j(Y,u)=\sum_{m\ {\rm odd}}m^j\lambda(m)w_u(m/Y),\qquad
 B_j(M,u)=\sum_{p>M/Y_0}\lambda(p)\log p\, W_j(M/p,u).
\]
The support of $w$ forces $p<M$ and $m<M/p<Y_0$ in each
nonzero term. For $\alpha=24/25$ we have
\begin{equation}\label{projdecay}
       |W(Y,0)|+\|W(Y,\cdot)\|_v\ll_f \exp(-cY^{\alpha/2}) .
\end{equation}
The same estimate holds with $w(t)\log t$ or $t^2 w(t)$.
Here are details of the dependence on the line of integration.
The product in \eqref{tilt} gives, for $A\ge1$,
$|\widehat w(-A+it)|\le C^{A+1}e^{-c|t|^\alpha}$.
The translate and the interval in the construction of $w$ cost
$C^{A+1}$. The remaining factors have modulus at most one.
For $\ell_j|t|\in[B,2B]$ their moduli are at most
$(e+1)/((e-1)B)$ by integrating
$e^{(1-A\ell_j+it\ell_j)x}/(e-1)$ over $[0,1]$.
Take $B$ fixed and large. Differentiating costs only a constant
since $\sum\ell_j<\infty$ and loses at most one of these factors.

For integers $A\ge2$ the functional equation gives
\[
 |L_o(-A+it)|\le C_f^{A+1}(1+A+|t|)^{2A+1}.
\]
The dual series is uniformly bounded. Stirling's formula gives
the stated power on the two fixed lines $A=2,3$. Increasing $A$
by two adds four linear factors by the gamma recurrence, one
from each numerator and each reciprocal denominator. Each is
$O_f(1+A+|t|)$, so the power increases by four.
Removal of the factor at 2 costs at most an exponential in $A$.
The Mellin integrand is $L_o(s)\widehat w(s-iu)Y^s$. Move the
line to $-A$ without residues. By \eqref{tilt} and
$|t|^\alpha\le |u|^\alpha+|t-u|^\alpha$,
$\|\exp(-c|t-u|^\alpha)\|_v\ll e^{-c'|t|^\alpha}$.
At $u=0$ the exponential decay in $t$ follows directly from the
weight. Minkowski's inequality and the resulting gamma integral give
\[
 |W(Y,0)|+\|W(Y,\cdot)\|_v
     \le C_1^{A+1}Y^{-A}(1+A)^{(2A+2)/\alpha}.
\]
Take $A$ near a small positive multiple of $Y^{\alpha/2}$.
This proves \eqref{projdecay}. In particular $Y\ge Y_0$ saves every
fixed power of $M$. Mellin integration in $Y$ now gives, for all $s$,
\begin{equation}\label{projtransform}
 \int_1^\infty W(Y,u)Y^{-s}\frac{\dd Y}{Y}
      =L_o(s)\widehat w(s-iu).
\end{equation}
Indeed the equality holds by absolute convergence for $\Re s>1$,
then by entire continuation in the indicated Hilbert space.

\subsection{What the prime squares contribute}

Put $b_f=1$ in level one and $b_f=0$ for the dihedral form.

\begin{thm}[All intersections and a cut with short cofactors]\label{projthm}
For the full intersection in \eqref{projtest} and the equal
cofactor weights in \eqref{cofactor}, respectively,
\begin{align}
 \frac{A_{\mathcal D}(u)}{f(z)}
   &=-b_f L_o(0)\widehat w(-iu)+o_v(1),\label{projall}\\
 \frac{B_0(M,u)}{\sqrt M}
   &=\left(b_f-\tfrac12\right)L_o(1/2)\widehat w(1/2-iu)
      +o_v(1).\label{projcut}
\end{align}
The scalar $b_f-1/2$ changes sign between the two cases.
For odd forms of level one the functional equation forces the central value to vanish.
\end{thm}
\begin{proof}
For the full set the inner reading of \eqref{projtest} is
$\log n-2\log c_A$. The $\log n$ part is negligible by
\eqref{projhecke} and \eqref{projdecay}. For $d\mid c_A$ the matrix
$A/d$ runs through all Hermite bases of index $n/d^2$, and
$g_A=\omega(d)g_{A/d}$. Expanding $\log c_A$ into its valuation
layers gives
\[
 \frac{A_{\mathcal D}(u)}{f(z)}
 =-2\sum_{d\ {\rm odd}}\frac{\Lambda(d)\omega(d)}{d}W(M/d^2,u)
       +o_v(1).
\]
The prime number theorem modulo 8 gives mean $b_f$ for
$\Lambda(d)\omega(d)$ on the positive integers with even terms
set to zero. On compact subintervals of $0<d/\sqrt M\le1$, approximate
the continuous Hilbert-space-valued weight by step functions.
At zero use \eqref{projdecay} and $\sum_{d\le x}\Lambda(d)\ll x$
on dyadic intervals. With $Y=M/d^2$ the limit is
$-b_f\int_1^\infty W(Y,u)\dd Y/Y$, proving \eqref{projall}.

In the prime sum $B_0$ the cofactor has weight $\lambda(m)$, so the
function multiplying $\lambda(p)\log p$ is exactly $W(M/p,u)$.
Use the coefficients of $L_o(-L_o'/L_o)=-L_o'$ to expand
$\sum_{n\ {\rm odd}}\lambda(n)\log n\,w_u(n/M)$, already seen to
be negligible. The first powers with $p\le M/Y_0$ are negligible
by \eqref{projdecay}. For $p>2$ write the two roots as $\alpha_p,\beta_p$.
The coefficient from $p^k$ is $(\alpha_p^k+\beta_p^k)\log p$
times $W(M/p^k,u)$. For $k=3,4$ their total norm is
$O(M^{1/3+o(1)})$ by the fourth moment of $\lambda$.
For $k\ge5$ the Kim--Sarnak bound $p^{7/64}$ for the moduli
of the roots \cite[Proposition 2]{KS} gives exponent
at most $1/5+7/64<1/3$ before summing $O(\log M)$ powers.
See \cite[(19)--(21)]{FG} for level one. For $\xi$ the roots have
modulus one. The square term therefore gives
\[
 B_0(M,u)
  =\sum_{p>2}(2\omega(p)-\lambda(p)^2)\log p\,W(M/p^2,u)
       +O_v(M^{1/3+o(1)}).
\]
By the Rankin--Selberg prime number theorem \cite[Corollary 4.2]{LY},
$\sum_{2<p\le x}\lambda(p)^2\log p\sim x$.
The self-duality required there follows from the trivial central
character in level one. In level eight, conjugation carries $\xi$
to $\xi^{-1}$, so its induction is self-dual too. Higher powers
cost $O(x^{1/2+14/64+o(1)})$. The preceding step-function argument
now gives, after division by $\sqrt M$, the limit
$(b_f-1/2)\int_1^\infty W(Y,u)Y^{-1/2}\dd Y/Y$.
Equation \eqref{projtransform} proves \eqref{projcut}.
\end{proof}

\paragraph{Where the zero went.}
One can see the loss directly on a single frequency. Replace
$\sum_{p\in\mathcal P}\lambda(p)\log p\,\delta_p$ by the model
measure $t^{\rho-1}\dd t$ on $(M/Y_0,M]$. The mixed reading at
weight one becomes, for any fixed $A>0$,
\[
 M^\rho\int_1^{Y_0}W(Y,u)Y^{-\rho}\frac{\dd Y}{Y}
 =M^\rho L_o(\rho)\widehat w(\rho-iu)+O_v(M^{-A}).
\]
At a nontrivial zero of $F$ this is negligible, although the term
$m=1$ has norm $M^{\Re\rho}\|\widehat w(\rho-i\cdot)\|_v$ with
positive second factor. This calculation tests a frequency, with
no assumption that a zero off the line exists. We now return to
the actual prime coefficients and all the zeros at once.

\section{How the completed function detects a zero}\label{sec:analytic}

A sum over the zeros may be small because the terms cancel.
We first construct a test function that leaves just one term.
To recover growth from one sign, we construct a second, positive
test function that removes every nonreal zero. The functional
equation supplies the decay that confines both tests to the
observed scales. For other ways to isolate the contribution of
a zero see the residual method of \cite[Theorem 5.2]{Lee} and
the short-factor test of \cite{I}.

\paragraph{Why the size of the window matters.}
Landau's oscillation theorem gives infinitely many sign changes
when the Mellin transform is regular at its real convergence
boundary under the hypotheses in \cite[\S1]{KP}. Kaczorowski
and Pintz quantify the frequency and size of oscillations.
Theorem~\ref{mainnegative} asks for the mass of one prescribed
sign on \emph{every} sufficiently late window. A general
meromorphic Laplace transform may miss prescribed windows of
sublinear logarithmic length \cite[Theorem 1]{BL}. Here the
length in the logarithmic variable is only $2\log T$ around $T$.
We use the specific gamma factors and reflection law.
Barritz \cite[\S2]{BM} divides the completed zeta transform
by a conjugate pair to obtain a positive kernel for the Mertens
function. We separate the two roles of the kernel. Division at
one zero gives a possibly complex test, while positivity is proved
once for each form and works for all chosen zeros.
\subsection{The multiplier at a zero}

We treat the prime sum and the squared cofactor in one argument.
Take $H(s)=1$ for $G=S$ and $H(s)=L_o(s-2)$ for $G=B_2$.
We first check
\begin{equation}\label{nonblind}
 H(\rho)\ne0\qquad
 (F(\rho)=0,\quad 1/2\le\Re\rho<1).
\end{equation}
Both archimedean spectral parameters are real. For the dihedral
form this is explicit. For level one, let $\mathfrak F$ be the
standard fundamental region and let $\mathfrak S$ be the strip
$|x|\le1/2$, $y\ge\sqrt3/2$. Inversion $z\mapsto-1/z$ takes
$\mathfrak S\setminus\mathfrak F$ into $\mathfrak F$, since
$2|x|\le x^2+y^2$ there. The constant Fourier term vanishes.
The periodic Poincar\'e inequality and conformal invariance give
\[
 \int_{\mathfrak F}|f|^2\frac{\dd x\dd y}{y^2}
 \le \frac{1}{3\pi^2}\int_{\mathfrak S}|f_x|^2\dd x\dd y
 \le \frac{2}{3\pi^2}\int_{\mathfrak F}|\nabla f|^2\dd x\dd y .
\]
The eigenvalue is thus at least $3\pi^2/2$. In both cases the
possible trivial zeros of $F$ have integral real part. The point
$\rho-2$ has real part in $[-3/2,-1)$, where the functional
equation and the absolutely convergent dual Euler product give
nonvanishing. The removed factor at 2 has no zero there either,
by the local root bounds. In level one each root $\alpha$ at $2$
satisfies $2^{-7/64}\le|\alpha|\le2^{7/64}$. In level eight
the removed polynomial is $1-2^{-s}$ at the argument $s$ of
$L_o$. This proves \eqref{nonblind}.

\subsection{One smoothed Dirichlet polynomial}

For $\Re s\ge4$ define $b_H(n)$ by the absolutely convergent series
\[
 -\frac{F'}F(s)H(s)=\sum_{n\ge1}b_H(n)n^{-s},\qquad
 D_M(s)=\sum_{n\ge1}b_H(n) w(n/M)n^{-s}.
\]
The finite sum $D_M$ is entire. Write $\beta=\beta_f$.
Constants below may depend on the fixed form
and the test functions. We include the prime at 2 in $-F'/F$.

\begin{lem}\label{explicit}
For $0\le\sigma\le2$ and all sufficiently large real $M$ we have
\begin{align}
 |D_M(\sigma+it)|&\ll M^{\beta-\sigma}(1+|t|)^A,           \label{logs}\\
 |D_M(0)-G(M,0)|+\|M^{iu}D_M(iu)-G(M,u)\|_v&\ll\sqrt M .   \label{split}
\end{align}
The constant $A$ is fixed. When $H=1$, one can use
$\log(3+|t|)$ in \eqref{logs} in place of $(1+|t|)^A$ and the
second estimate holds pointwise in $u$.
\end{lem}
\begin{proof}
In the integral for $M^\sigma D_M(\sigma+it)$ move the line in
\[
 \frac{1}{2\pi i}\int_{(4)}
 -\frac{F'}F(z+it)H(z+it)\widehat w(z-\sigma)M^z\dd z
\]
to $-1/2$. On this fixed strip $H$ has at most polynomial growth.
Each fixed number $J$ of integrations by parts bounds the weight by
$C_J\|w\|_{C^J}(1+|\Im z|)^{-J}$. The local partial fraction
bound for a fixed degree-two function \cite[Ch.~5]{IK} gives
$O(\log(3+|T|))$ zeros per unit interval at height $T$. Take the
horizontal edges a distance $\gg1/\log(3+|T|)$ from zero ordinates,
where the logarithmic derivative is $O(\log^2(3+|T|))$. On the
new line the functional equation gives $O(\log(3+|T|))$. Summing
the residues gives \eqref{logs}. Indeed, if $|H(z)|\ll
(1+|\Im z|)^b$ on the strip, the ordinates with
$n\le|\Im\rho-t|<n+1$ contribute after division by $M^\beta$
at most $\ll \|w\|_{C^J}(1+n)^{b-J}(1+|t|)^b
\log(3+n+|t|)$. Take $J>b+2$. The finitely many trivial zeros crossed
have real part zero. For any smooth weight supported in $(1/2,1)$
the implied constant in \eqref{logs} is bounded by a fixed
multiple of $\|w\|_{C^J}$, also for $1\le M\le O_f(1)$.

For $H=1$ the difference from the prime sum consists of higher
prime powers. The squares cost $O(\sqrt M)$ by
$\sum_{p\le x}|\lambda(p)|^2\log p\ll x$ and the higher powers
are bounded as in the proof of \eqref{projcut}. For $H=L_o(s-2)$
each prime power $p^k$ is multiplied by
\[
 W_2(M/p^k,u),\qquad W_2(Y,u)=
 \sum_{m\ {\rm odd}}m^2\lambda(m)w_u(m/Y).
\]
By \eqref{projdecay} applied to $t^2 w(t)$,
$|W_2(Y,0)|+\|W_2(Y,\cdot)\|_v\ll Y^2 e^{-cY^{12/25}}$ for $Y\ge1$.
This is uniformly bounded. At $Y=Y_0$ it beats every power of
$M^{-1}$, so even after multiplication by $\lambda(p)\log p$
the jump at the moving prime cutoff is negligible. By Minkowski's
inequality the cost of $k\ge2$ in either estimate is at most a
constant times
$\sum_{p^k\le M,\,k\ge2}|\alpha_p^k+\beta_p^k|\log p\ll\sqrt M$
at the odd primes. In the square term we used
$|\alpha_p^2+\beta_p^2|\le\lambda(p)^2+2$ \emph{after}
summing the cofactor. Bounding each cofactor separately would
introduce an unwanted power of $\log M$. For $Y\ge Y_0$ both
estimates save every power of
$M$, so the lower first powers can be omitted. The powers of 2
cost $O(M^{7/64}\log M)$ at most. This proves \eqref{split}.
\end{proof}

In particular $|G(M,0)|+\|G(M,\cdot)\|_v\ll M^\beta$. We need a lower
bound when $\beta>1/2$, without assuming that a zero attains $\beta$.

\subsection{A function that isolates one zero}\label{sec:blocks}

Use the bilateral Laplace transform
$\mathcal L k(z)=\int_\R k(x)e^{zx}\dd x$ and put $s=1/2+z$.
Write $q$ for the conductor, $a\in\{0,1\}$ for the parity and
$r_f$ for the real spectral parameter. Thus $q=1$ or $8$, and
$a=0$, $r_f=\tau$ in the dihedral case. With
$\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$ the completion is
\begin{equation}\label{completed}
 \mathcal C(z)=q^{s/2}\Gamma_\R(s+a+ir_f)
           \Gamma_\R(s+a-ir_f)F(s),\qquad
 \mathcal C(-z)=\epsilon_f\mathcal C(z).
\end{equation}
It is entire and real on the real axis. Its zeros are the offsets
$\eta=\rho-1/2$ of the nontrivial zeros. We reserve
$\lambda(n)$ for the Hecke coefficients.

\begin{lem}[Division at prescribed zeros]\label{kerneldivision}
There is a real smooth function $k$ with $\mathcal L k=\mathcal C$.
For each monic polynomial $P$ dividing $\mathcal C$ as an entire
function, there is a smooth $k_P$ with
\[
 \mathcal L k_P=\mathcal C/P,\qquad
 |k_P^{(j)}(x)|\ll_{P,j} \exp(-c e^{|x|})\quad(j\ge0).
\]
Here $c>0$ depends only on the form. If $P$ removes all real zeros
with multiplicity and no others, $k_P$ is real, even, and for some
$C>0$ satisfies $k_P(x)\ge\exp(-C e^{|x|})$ for all large $|x|$.
\end{lem}
\begin{proof}
Start with the inverse transform
\begin{equation}\label{besselexact}
 k(x)=4q^{-a/2} e^{(1/2+a)x}\sum_{n\ge1}\lambda(n)n^a
       K_{ir_f}(2\pi n e^x/\sqrt q).
\end{equation}
The Mellin integral of the modified Bessel function
\cite[(10.43.19)]{DLMF} gives \eqref{completed} term by term for
$\Re s>1$. Indeed the integral of the $n$th Bessel factor against
$e^{(s+a)x}\dd x$ is
\[
 \tfrac14(\sqrt q/(\pi n))^{s+a}
 \Gamma((s+a+ir_f)/2)\Gamma((s+a-ir_f)/2).
\]
Mellin inversion and a shift to $\Re z=0$ are justified by
Stirling's formula and polynomial vertical growth. The functional
equation gives $k(-x)=\epsilon_f k(x)$. As $x\to+\infty$ the
first term dominates and is positive by the large-argument
expansion \cite[(10.40.2)]{DLMF}. The differentiated estimates
follow from the Bessel recurrence. For every fixed $j$ the
same $c=\pi/\sqrt q$ works, since powers of $e^x$ are
absorbed by the exponential. The first term gives the claimed
lower bound on the right before division.

If $\mathcal L k_1(\eta)=0$, replace $k_1$ by
\[
 k_2(x)=e^{-\eta x}\int_x^\infty e^{\eta y}k_1(y)\dd y
       =-e^{-\eta x}\int_{-\infty}^x e^{\eta y}k_1(y)\dd y .
\]
Use the first integral on the right tail and the second on the
left. The estimate
$e^{|x|+u}\ge e^{|x|}(1+u)$ for $u\ge0$ keeps the same $c$.
Indeed, after removing $\exp(-ce^{|x|})$ the remaining integral
is bounded by $\int_0^\infty e^{-(ce^{|x|}-|\Re\eta|)u}\dd u$
for large $|x|$, up to a fixed factor.
The relation $k_2'+\eta k_2=-k_1$ proves the derivative
bounds and $\mathcal L k_2(z)=\mathcal L k_1(z)/(z-\eta)$.
Iteration handles all multiplicities.

There are only finitely many real zeros by compactness and
discreteness. For real divisions, eventual positivity on the
right persists. If $k_1(y)\ge\exp(-Ce^y)$ for large $y$, then
on $[x,x+e^{-x}]$ we have $e^y\le e^x+2$. The first integral gives
$k_2(x)\ge e^{-x-|\eta|-2C}\exp(-Ce^x)\ge\exp(-(C+1)e^x)$
for sufficiently large $x$. Only the lower-bound constant changes.
Removing all real factors gives an even transform, since the
nonzero real zeros occur in opposite pairs and the central
multiplicity accounts for the sign in \eqref{completed}. This
also proves the lower bound on the left.
\end{proof}

For a fixed offset $\eta$ of multiplicity $m_\eta$, let
$k_\eta$ denote the function in Lemma~\ref{kerneldivision}
for $P(z)=(z-\eta)^{m_\eta}$. Then
\begin{equation}\label{pickone}
 \mathcal L k_\eta(\eta)\ne0,\qquad
 \mathcal L k_\eta(\eta')=0
       \quad\text{for every other distinct offset }\eta'.
\end{equation}
No lower bound on the spacing of zeros is needed. Constants may
depend on the chosen zero, including its height and multiplicity.

\subsection{The same formula for two weights}\label{pairtransform}

For a smooth $g$ satisfying the upper bounds of
Lemma~\ref{kerneldivision} put
\[
 \mathcal U_H(g,T)=\sum_n \frac{b_H(n)}{\sqrt n}g(\log n-T).
\]
As $T\to\infty$ we have
\begin{equation}\label{pairzero}
 \mathcal U_H(g,T)=
  -\sum_\eta m_\eta H(1/2+\eta)
               \mathcal L g(\eta)e^{\eta T}+O_g(e^{-T/2}).
\end{equation}
Indeed invert on $\Re s=4$ with integrand
$-(F'/F)(s)H(s)\mathcal L g(s-1/2)e^{(s-1/2)T}$.
Move to $\Re s=-1/2$ as in Lemma~\ref{explicit}.
The transform decays faster than every power in fixed vertical
strips, by integration by parts. The trivial zeros crossed have
real part zero in the $s$ coordinate. This accounts for the error.
The sum runs over distinct offsets, including zero if present.

\paragraph{Returning to the grid.}
We first use \eqref{pairzero} to prove Theorem~\ref{mainprime}.
The test $g$ must have finite norm against the reciprocal of $v$
on the line $s=it$. For the density in Section~\ref{wchoice},
$k_\eta$ itself works. The following slight adjustment also
covers the more general densities of Section~\ref{framework}.
Take $\Re\eta>0$ and set
\[
 \mathcal L g(z)=\mathcal L k_\eta(z)
     \big((s+a)^2+r_f^2\big)\left(\frac{e^s-1}{s}\right)^2,
                         \qquad s=1/2+z .
\]
The last quotient has its continuous value at zero. The added
factors preserve \eqref{pickone} since they are nonzero at
$s=1/2+\eta$. They correspond to differentiation and convolution
twice with $e^{x/2}\mathbf1_{[0,1]}(x)$. The same tail bounds
hold with a smaller $c$ still independent of $\eta$.
The completion is already entire. The polynomial makes the
gamma quotient $\mathcal L g(s-1/2)/F(s)$ regular on $\Re s=0$,
including the trivial zeros there. The two interval factors
supply decay at large height.
Stirling's formula gives
\begin{equation}\label{gammabudget}
 |\mathcal L g(-1/2+it)|\ll_\eta
        \min(1,|t|)|\Gamma(it)F(it)|.
\end{equation}
At $t=0$ take the limiting value on the right.
At infinity the ratio of the archimedean factors to $|\Gamma(it)|$
costs $O((1+|t|)^{a-1/2})$, absorbed by the division at $\eta$.
On compact intervals cancel the gamma poles before comparing.
This accounts for the zeros of $F(it)$ as well.

\begin{proof}[Proof of Theorem~\ref{mainprime}]
The assertion for $B_0$ is \eqref{projcut}. The upper bound in
\eqref{rankthreegrowth} follows from Lemma~\ref{explicit}, so only
$\beta>1/2$ needs attention. Write
\[
            Y=N\log N,\qquad T=\log Y .
\]
For the test just constructed, \eqref{pairzero} has a single
main term of absolute value $\gg_\eta Y^{\Re\eta}$
by \eqref{nonblind}. Insert the partition $\sum_M w(n/M)=1$
in $\mathcal U_H$. Each scale contributes
\[
  \frac{Y^{-1/2}}{2\pi}\int_\R
      \mathcal L g(-1/2+it)Y^{it} D_M(it)\dd t .
\]
By \eqref{gammabudget}, \eqref{split} and Cauchy--Schwarz
this is
\begin{equation}\label{onescaleprice}
  \ll_\eta Y^{-1/2}\big(\sqrt M+\|G(M,\cdot)\|_v\big).
\end{equation}
Indeed $\min(1,t^2)|\Gamma(it)F(it)|^2/v(t)$ is integrable
by \eqref{tilt} and Stirling's formula. For this $v$ we need
only $\int|\mathcal L g(-1/2+it)|^2/v(t)\dd t<\infty$.
At infinity the exponential $e^{-\pi|t|}$ absorbs
$e^{O(|t|^{24/25})}$ and all polynomial factors.

For scales outside $\B_N$, use instead the weight
$w(x)g(\log x+\log(M/Y))$ on $1/2<x<1$. Each fixed number of
derivatives is bounded by $O_\eta(\exp(-c_1\max(M/Y,Y/M)))$,
with $c_1>0$ independent of the chosen zero. Apply the contour
proof of \eqref{logs} with this weight and with $\sigma=1/2$.
The contribution is
\[
 \ll_\eta M^{\beta-1/2}
          \exp(-c_1\max(M/Y,Y/M)).
\]
There are no terms for $M\le1$. Outside the block the maximum
in this estimate is at least $\log N$. Summing on the geometric
grid gives $O_\eta(Y^{\beta-1/2}N^{-c_2})$ for some $c_2>0$
independent of $\eta$. Thus any fixed zero with
$\Re\eta>\beta-1/2-c_2/2$ and $\Re\eta>0$ gives
\[
 Y^{\Re\eta}\ll_\eta (\log N)^{1/2}
    \left(1+\max_{M\in\B_N}\|G(M,\cdot)\|_v^2/M\right)^{1/2}.
\]
Here we summed \eqref{onescaleprice} using
$\sum_{M\in\B_N}\sqrt M\ll_r\sqrt N\log N$. Take the lower
limit for this fixed zero and then the supremum over such
zeros. This proves \eqref{rankthreegrowth}.
\end{proof}

\subsection{A positive average over the same zeros}\label{possec}

The isolating function $k_\eta$ may be complex. To detect just
one sign of a real sum we need a second function. It should be
positive, dominate $|k_\eta|$ up to a constant and eliminate all
the oscillatory terms of \eqref{pairzero} at once. For $\xi$ the
inverse transform of the completion is already positive by the
theta argument in \cite[Proposition 2.1]{Three}. The other forms
need not have this property. For instance the inverse transform
is odd when $\epsilon_f=-1$.

\begin{lem}[Positive average]\label{positivemean}
There is a smooth even probability density $\mathcal K>0$ such that
\[
 \begin{split}
  |\mathcal K^{(j)}(x)|&\ll_j \exp(-c_3 e^{|x|})\quad (j\ge0),\\
  \mathcal L\mathcal K(\eta)&=0\quad(\Im\eta\ne0),\qquad
  |k_\eta(x)|\ll_\eta\mathcal K(x)
                  \quad\text{for every offset }\eta .
 \end{split}
\]
The vanishing assertion concerns offsets of zeros of $\mathcal C$.
The constant $c_3>0$ and the density depend only on the form.
\end{lem}
\begin{proof}
Remove all the real zeros as in Lemma~\ref{kerneldivision} and
call the resulting function $j$. Its transform is strictly positive
on $\R$. It has no real zero, and is positive far to the right by
\eqref{completed} and the monic normalization of the divisor.

We make $j$ positive by convolution. This step is related to
continuous versions of the Fekete--P\'olya theorem \cite{KV}.
We give the argument since both the tail and the domination matter.
For $R\ge1$ convolve $j$ with
\[
       \psi_R(u)=e^{-u^2/(2R)}\mathbf1_{[-R^2,R^2]}(u).
\]
For $x\ge0$, division by $e^{-x^2/(2R)}$ gives the integral
\begin{equation}\label{postilt}
  \int_{|x-y|\le R^2}j(y)e^{vy-y^2/(2R)}\dd y,\qquad v=x/R .
\end{equation}
For $0\le v\le A$ with $A$ fixed it tends uniformly to
$\mathcal L j(v)$ as $R\to\infty$, by domination by
$|j(y)|e^{A|y|}$. This limit has a strictly positive minimum.

Choose $D>0$ with $j(y)>0$ for $|y|\ge D$. The negative
contribution to \eqref{postilt} has magnitude at most
$e^{Dv}\|j\|_1$. For $0\le x\le R^2+D$ and $R$ sufficiently
large the interval includes $[D+1,D+2]$. This interval alone
contributes at least $c_D e^{(D+1)v}$ with $c_D>0$ independent
of $R$. For $x>R^2+D$ the integrand is positive throughout.
First choose $A$ large enough for the positive contribution to
dominate for $v>A$, then choose $R$ large enough for the compact
range. Evenness deals with negative $x$.

For $x>R^2+D$ sufficiently large, the part of the convolution
with $R^2-1\le u\le R^2$ gives a lower bound
$\gg_R\exp(-C e^{x-R^2+1})$ by Lemma~\ref{kerneldivision}.
Choose $R$ so large that $Ce^{1-R^2}<c$ in that lemma.
Write $g=j*\psi_R$. On either tail, $|k_\eta|/g$ is bounded
by a constant depending on $\eta$ times
$\exp(-(c-Ce^{1-R^2})e^{|x|})$. On the remaining $[-B,B]$ use
$\max_{[-B,B]}|k_\eta|/\min_{[-B,B]}g<\infty$.
Thus $R$ is fixed before choosing the offset. Differentiating
on $j$ gives $c_3=c e^{-R^2}$. Normalize $g$ to have integral one. Its transform still vanishes at
every nonreal offset.
\end{proof}

The construction is for a proof of growth as $T\to\infty$.
We use no numerical bound on $R$ or on the multiplicities of
real zeros. In particular, one need not know these zeros to form
any of the sums in Theorem~\ref{mainnegative}.

\subsection{Sharp endpoints and a triangular sum}\label{sharpsec}

An interval of primes has discontinuous endpoints. We control
them by integrating twice before using the explicit formula. Put
\[
 d_f(n)=b_1(n),\qquad
 P_f(t)=\sum_{n\ge2}\frac{d_f(n)}{\sqrt n}(t-\log n)_+ ,
\]
where the subscript $1$ means $H=1$.
For $t\ge1$ one has
\begin{equation}\label{fulltriangle}
 P_f(t)=-\sum_{\eta\ne0} m_\eta
          \frac{e^{\eta t}}{\eta^2}
          +p_f(t)+O_f(e^{-t/2}),
 \qquad
 |P_f'(t\pm)|\ll_f (1+t)^2 e^{(\beta-1/2)t}.
\end{equation}
Here $p_f$ is a polynomial of degree at most two, with quadratic
coefficient $-m_0/2$ if the central multiplicity is $m_0$.

Indeed, invert $-(F'/F)(1/2+z)e^{zt}/z^2$ on $\Re z=1$.
The inverse of $1/z^2$ is $t_+$, including its value at zero.
Move to $\Re z=-1$ using the heights of Lemma~\ref{explicit}.
The residue at zero gives $p_f$. The trivial zeros crossed give
$O_f(e^{-t/2})$ and the new integral is $O_f(e^{-t})$.
The sum converges absolutely by the unit-height count.

For either one-sided derivative take the corresponding difference
quotient with step $\Delta=e^{-2t}$. It crosses at most one
further $\log n$, whose coefficient is $O_f(1+t)$ by the
local root bounds. The noncentral terms cost at most
\[
  \ll_f e^{(\beta-1/2)t}\sum_{\eta\ne0}m_\eta
       \min\{|\eta|^{-1},\Delta^{-1}|\eta|^{-2}\}
  \ll_f (1+t)^2 e^{(\beta-1/2)t}.
\]
The last estimate follows by splitting at $\Delta^{-1}$.
Apply the difference quotient to the contour before bounding
the remainder. The integral of the same minimum on $\Re z=-1$,
with the logarithmic derivative $O_f(\log(3+|\Im z|))$, costs
$O_f(e^{-t}(1+t)^2)$. The finitely many trivial terms cost
$O_f(e^{-t/2})$. This proves \eqref{fulltriangle}.

For a closed box use the right derivative at its upper endpoint
and the left derivative at its lower endpoint. Their difference
divided by $h$ gives $Q_h$ with all powers included. Removing
the higher powers costs $O_f(1/h)$, since the proof of
\eqref{split} gives
\begin{equation}\label{powerdyad}
 \sum_{\substack{x\le p^k\le 2x\\k\ge2}}
             |d_f(p^k)|\,p^{-k/2}\ll_f 1\qquad(x\ge1).
\end{equation}
In particular $|Q_h(t)|\ll_f h^{-1}(1+t)^2 e^{(\beta-1/2)t}$
for $t\ge2$.

\subsection{Recovering the growth from one sign}\label{onerecovery}

\begin{proof}[Proof of Theorem~\ref{mainnegative}]
Take either $g=\mathcal K$ or $g=k_\eta$ for a fixed offset
with $\Re\eta>0$. Extend the observations by zero below a
fixed sufficiently large $t_0$. This leaves \eqref{signedlimit}
unchanged for large $T$. For each observation $A$ we claim
\begin{equation}\label{signpair}
 \int_\R g(u) A(T+u)\dd u
     =-\sum_{\nu}m_\nu e^{\nu T}\mathcal M_A(\nu)\mathcal L g(\nu)+O_g(1),
\end{equation}
where the sum runs over the distinct offsets, $s_\nu=1/2+\nu$
and the three multipliers are
\[
 \mathcal M_{A_1}(\nu)=\widehat w(s_\nu),\qquad
 \mathcal M_{A_2}(\nu)=\sigma_f L_o(s_\nu-2)\widehat w(s_\nu),\qquad
 \mathcal M_{Q_h}(\nu)=\frac{\sinh(h\nu/2)}{h\nu/2}.
\]
The last quotient is one at zero. The error is uniform for
$0<h\le1$.

For $A_1$ and $A_2$ replace the prime sums by
$e^{-t/2}D_{e^t}(0)$ with the appropriate sign. Equation
\eqref{split} at $u=0$ bounds the change pointwise by a constant.
Below $t_0$ the replacement is bounded since the Dirichlet
polynomial is empty for $t\le0$. By the substitution
$y=\log n-T-u$ the pairing before multiplication by the sign is
\[
   \int_\R e^{y/2} w(e^y)\mathcal U_H(g,T+y)\dd y .
\]
Now use \eqref{pairzero}. For the box including all powers the
same formula has $H=1$ and weight
$h^{-1}\mathbf1_{[-h/2,h/2]}(y)$ in place of $e^{y/2}w(e^y)$.
The higher powers cost $O_g(1)$ after integration. In fact
their contribution in absolute value is bounded by
\[
 \sum_{p^k,\, k\ge2}\frac{|d_f(p^k)|}{p^{k/2}}
       \sup_{|v|\le1/2}|g(\log(p^k)-T+v)| ,
\]
which is bounded by \eqref{powerdyad} and the tails of $g$.
The finitely many terms below the extension threshold also
cost $O_g(1)$ after averaging. This proves \eqref{signpair}.

Two facts about these multipliers account for the choice of sign.
First, at any fixed offset with positive real part their absolute
values are bounded away from zero, uniformly in $h$. This follows
from \eqref{nonblind}, \eqref{wzero} and continuity of the box
multiplier on $0\le h\le1$. Second, at a \emph{real} offset
$\nu>0$ all three multipliers are positive. For $A_1$ and $Q_h$
this follows from the positive weights. For $A_2$ the functional
equation reflects $s_\nu-2$ to $3-s_\nu>2$. The gamma factors
come in conjugate pairs and the dual Euler product is positive,
so $F(s_\nu-2)$ has sign $\epsilon_f$. In level one the polynomial
removed at $2$ is positive. Its roots give conjugate factors or
two real factors of the same sign, since their parameters have
product one and moduli at least $2^{-7/64}$. Indeed, for real
parameters both factors are negative if the parameters are positive,
since $2^{2-s_\nu}2^{-7/64}>1$, and both are positive otherwise.
In level eight
the polynomial is $1-2^{2-s_\nu}<0$. In both cases $L_o(s_\nu-2)$
has sign $\sigma_f$, as required. This sign check uses no
zero-free interval on the real axis.
It follows from \eqref{pickone} and \eqref{signpair} that for
each fixed $\eta$ with $\Re\eta>0$ and all large $T$,
\[
 e^{(\Re\eta)T}
   \ll_\eta\left|\int k_\eta(u)A(T+u)\dd u\right|
   \ll_\eta\int\mathcal K(u)|A(T+u)|\dd u .
\]
The signed integral $\int\mathcal K(u)A(T+u)\dd u$ is bounded above.
All nonreal offsets disappear, positive real offsets contribute
negatively, and the remaining real offsets cost $O(1)$.
Using $|a|=2a_-+a$ gives
\begin{equation}\label{onegrowth}
 e^{(\Re\eta)T}\ll_\eta
       1+\int\mathcal K(u) A(T+u)_-\dd u .
\end{equation}
If there is no positive real offset the signed integral is bounded
in absolute value, so we may also use $|a|=2a_+-a$.

Finally put $b=\beta-1/2$. By Lemma~\ref{explicit} and
\eqref{fulltriangle}, all three observations are bounded by
$O_f(h^{-1}(1+t)^2e^{bt})$ for $t\ge t_0$. This gives the upper
limit in \eqref{signedlimit}. In \eqref{onegrowth} the part
$|u|>\log T$ costs $O_f(\exp((b-c_4)T+o(T)))$ for a fixed
$c_4>0$, by the double exponential tail of $\mathcal K$ and
$\log(1/h)=o(T)$. For instance $c_4=c_3/2$ works by reserving
half of the decay of $\mathcal K$ for integration. With this
constant fixed, if $b>0$ take a fixed $\eta$ with
$\Re\eta>\max(0,b-c_4/2)$. The tail is then negligible.
Bound $\mathcal K$ on the remaining interval by its supremum,
take the lower limit and then the supremum over these fixed
offsets. If $b=0$ the upper estimate suffices.
\end{proof}

\begin{cor}[A triangular weight]\label{trianglesigned}
The same conclusions hold in \eqref{signedlimit} for $A=P_f$.
\end{cor}
\begin{proof}
Integrate \eqref{fulltriangle} against $g$ as above.
Equation \eqref{signpair} now holds with $\nu=0$ omitted,
$\mathcal M_A(\nu)=1/\nu^2$ and error $O_g((1+T)^2)$. Extending the zero
sum through $T+u<1$ in this integral costs $o(1)$ by absolute
convergence and the tails of $g$. The multiplier is positive
at positive real offsets. The polynomial error is negligible in
\eqref{onegrowth} for each fixed $\Re\eta>0$.
\end{proof}

\subsection{How many scales must we inspect?}\label{samplessec}

The observations $A_1$ and $A_2$ use a smooth weight. We can
replace their integrals by sums over a prescribed grid. This is
useful for $A_2$, since the set of marked intersections changes
with the scale and the lower cutoff for $p$ jumps.

\begin{cor}[Sampling one sign]\label{signsamples}
For $A=A_1$ or $A_2$ set $\Delta=T^{-25/24}$. Then
\begin{equation}\label{samplelimit}
 \lim_{T\to\infty}\frac1T\log\left(1+\Delta
       \sum_{|j|\Delta\le\log T} A(T+j\Delta)_-\right)
       =\beta_f-\tfrac12 .
\end{equation}
If there is no real zero in $(1/2,1)$ one can again use the
positive part. The number of observations is
$2\lfloor T^{25/24}\log T\rfloor+1$.
\end{cor}
\begin{proof}
We sample the signed expansion first. With $\alpha=24/25$,
the contour in Lemma~\ref{explicit} at height zero gives
\[
  A(t)=-\sum_\nu m_\nu \mathcal M_A(\nu)e^{\nu t}+O_f(1),\qquad
  |\mathcal M_A(\nu)|\ll_f e^{-a_0|\Im\nu|^\alpha},
\]
for all sufficiently large $t$ and some $a_0>0$. Indeed \eqref{split}
absorbs the cutoff pointwise, and the Mellin decay in
Section~\ref{wchoice} absorbs the polynomial growth of $H$.

Multiply by $\Delta g(j\Delta)$ at $t=T+j\Delta$ and sum over
the indicated $j$, for $g=\mathcal K$ or $k_\eta$.
The bounded remainder costs $O_g(1)$. In the zero sum only,
extend $j$ to all integers. The tails cost
$O_g(e^{(b-c_5)T})$ for $b=\beta_f-1/2$ and some fixed
$c_5>0$, since $|e^{\nu(T+u)}|\le e^{bT+|u|/2}$ and
$|g(u)|\ll_g\mathcal K(u)$. Poisson summation gives
\[
 \Delta\sum_{j\in\Z}g(j\Delta)e^{\nu j\Delta}
    =\sum_{l\in\Z}\mathcal L g(\nu+2\pi i l/\Delta).
\]
On $|\Re z|\le1/2$ we have $|\mathcal L g(z)|\ll_g e^{-a_1|\Im z|}$
by \eqref{completed} and Stirling's formula. The polynomial
divisions have removable singularities, and the transform of
$\psi_R$ is bounded on this strip. One $a_1>0$ works for every
chosen zero.

For $l\ne0$, at least one of $|\Im\nu|$ and
$|\Im\nu+2\pi l/\Delta|$ is at least $\pi|l|/\Delta$.
Retain half the decay of $\mathcal M_A$ for summation over the zeros
and use the larger argument for the remaining decay. The total
error from $l\ne0$ is
\[
 \ll_g e^{bT}\sum_{l\ne0} e^{-a_2(|l|/\Delta)^\alpha}
        \ll_g e^{(b-c_6)T}
\]
with fixed $a_2,c_6>0$, since $\Delta^{-\alpha}=T$.

Thus the sampled pairing has the main term of \eqref{signpair}
with error $O_g(1+e^{(b-c_7)T})$ for $c_7=\min(c_5,c_6)$.
When $b>0$ fix an offset $\eta$ with
$\Re\eta>\max(0,b-c_7/2)$.
The error is smaller than the contribution isolated by $k_\eta$.
The signed pairing with $\mathcal K$ is at most
$C(1+e^{(b-c_7)T})$ since its growing terms are nonpositive.
Now $|a|=2a_-+a$ gives the sampled version of \eqref{onegrowth}.
Taking the supremum over the fixed offsets proves the lower
bound, with the same argument for the other sign when allowed.
The pointwise upper bound gives the reverse inequality and
covers $b=0$. The identity $\Delta^{-\alpha}=T$ is useful here.
It makes the loss in the exponent independent of the chosen
zero, even if none has real part $\beta_f$.
\end{proof}

\addtocontents{toc}{\protect\readpart{II. One scale in a real quadratic field}}
\section{Three observations at a single scale}\label{onescale}

For $\xi$, either sign of the triangular sum detects arbitrarily
small positive offsets on $|t-T|\le\log T$. We now keep the range
of $t-T$ bounded and also restrict the angles of the primes.

The same prime sum has two interpretations. In Section~\ref{projsec} the prime divides a
determinant. We now use the prime to label a row of a matrix and
let other primes measure intersections. The quantity common to
both constructions is
\[
  \frac{\|S(X,\cdot)\|_v^2}{X}
  =\int_\R\left|\sum_{p\ {\rm split}}
   \frac{2\log p}{\sqrt X} w(p/X)\cos(t_p)(p/X)^{it}\right|^2v(t)\dd t .
\]
The equality uses evenness of $v$. We will take $v=v_\circ$ as
in Section~\ref{angular}. Theorems~\ref{mainprime} and~\ref{mainnegative}
allow the observation scale to move by powers of $\log X$. What
can the matrix tell us at one prescribed scale?

Fix \(1<r<2\), put \(X=r^l\) with \(l\) a positive integer and let
\(T=\log X\). Write \(v_+=\max(v,0)\).
We describe the observations in the order in which the estimates
pass from one to the next.

\paragraph{A linear prime sum.}
Specialize \eqref{fulltriangle} to the dihedral form. Grouping
the coefficients of the negative logarithmic derivative by norm gives
\[
 b_n=\sum_{\N\aaI=n}\Lambda_K(\aaI)\xi(\aaI),\qquad
 P_\xi(t)=\sum_{n\ge2}\frac{b_n}{\sqrt n}(t-\log n)_+ .
\]
Here \(\Lambda_K(\pp^j)=\log\N\pp\) for \(j\ge1\) and vanishes
otherwise. Each coefficient is real. We measure only the positive
part over a fixed interval,
\[
              L_+(T)=\int_{-C_\xi}^{C_\xi}(P_\xi(T+s))_+\dd s .
\]
The interval now has fixed length, compared with $2\log T$ in
Corollary~\ref{trianglesigned}. Each observation still uses all
prime powers up to its cutoff. Section~\ref{triangle} gives a suitable
\(C_\xi\) and a variant requiring no information on the zeros.

\paragraph{An arithmetic intersection.}
At scale \(X\), give split primes \(p\in(X/2,X]\) a weight proportional
to \(X^{-1/2}(\log p)w(p/X)\). Take a smooth angular filter \(\Phi_X\)
supported within \((\log X)^{-1/10}\) of zero on the circle, and
form two vectors \(z,z'\) by centring this filter at zero and at
\(\pi\). Their pairing is
\[
        B_{X,X}=\sum_{p,q} A_{pq} z_p z'_q,\qquad
        A_X=(-B_{X,X})_+ .
\]
Each entry averages a difference of sums of logarithms of large
prime divisors of quartic norms (Section~\ref{model}). Use
\(A=X^{117/100}\), \(V=CX^{217/25}\), \(U=2\sqrt V\) and the
exclusions of Definition~\ref{mask}. Section~\ref{angular}
uses the density \(\varphi*h_0\) in \eqref{law}, with Fourier
weight \(v_\circ\), and constructs the filter \eqref{filter}
with cutoff \(P=\lceil T^{23/20}\rceil\).
We choose the fixed \(w\) to equal one on an interval and select the
filter from higher harmonics at \(X\) alone. This selection uses all
split primes at that scale. Only the final pairing is restricted to
the two windows. The subscripts in \(B_{X,X}\) record the scale of selection
and the scale of measurement, respectively.

\paragraph{Adjacent samples.}
Let \(\rho=1/2+\lambda\) run over the distinct
nontrivial zeros of \(L_K(s,\xi)\), of orders \(m_\lambda\). Following
\cite[Theorem B]{Three}, set
\begin{align*}
 W(s)&=\frac{1-(3/2)^{-s}}s(1-2^{-s})(1-2^{1-s}),\\
 D_0(z)&=W(1/2+z)W(1/2-z)\exp(1-\cos z),\\
 U_0(t)&=\sum_\lambda m_\lambda D_0(\lambda)e^{\lambda t}.
\end{align*}
Here \(U_0\) is real and even. At the removable singularity use the continuous value of \(W\). The multiplier has no zeros in the open
critical strip in the shifted coordinate. Its decay is double exponential
in height on every closed strip \(|\Re z|\le a<\pi/2\). The explicit
formula in \cite[Proposition 3.1]{Three} uses all prime ideal powers,
the conductor and both real Gamma factors. In particular, these samples
can be defined without a zero table.

Write \(H=\log(16(T+2))\), \(h=1/H\), \(J=\lceil H(\log(2H))^3\rceil\),
\(u_j=U_0(T+jh)\) and
\[
 \mathcal T(X)=\max_{|j|\le J}(u_j^2-u_{j-1}u_{j+1})_+.
\]
For one oscillation \(u(t)=e^{bt}\cos(\gamma t+\phi)\) the expression
before the positive part equals \(e^{2bt}\sin^2(\gamma h)\).
For a sum of oscillations, cross terms survive. Theorem B of \cite{Three}
proves that \(\log(1+\mathcal T(X))/\log X\to 2\beta_\xi-1\).

\subsection{A comparison at the same scale}
The angular statistic is quadratic in the prime labels, as is the
determinant in the sampled values. Taking their square roots puts all
three observations on the scale of a linear prime sum.

\begin{mainthm}[One-scale comparison]\label{mainscale}
For the fixed weight and local filter specified above, put
\(d_0=33/100\). At each sufficiently large \(X=r^l\) one has
\begin{align}
  \sqrt{A_X}&\ll L_+(T)+X^{d_0+o(1)},\label{firstarrow}\\
  \sqrt{\mathcal T(X)}&\le X^{o(1)}\big(\sqrt{A_X}+X^{d_0}\big).
          \label{triplecomp}
\end{align}
For each \(V(X)\) in
\(\{L_+(T),\sqrt{A_X},\sqrt{\mathcal T(X)}\}\),
\begin{equation}\label{tworates}
       \lim_{l\to\infty}\frac{\log(X^{d_0}+V(X))}{\log X}
                      =\max(d_0,\beta_\xi-1/2).
\end{equation}
\end{mainthm}

The inequalities concern the actual observations at the same \(X\).
The common limit alone would not give the first inequality, where
the coefficient of \(L_+\) is bounded independently of \(X\).
Conversely, no reverse constant-factor bound on \(L_+\) in terms of the angular
pairing is asserted.

For \(83/100\le\theta<1\), each row below is equivalent to
\(\beta_\xi\le\theta\). The estimate need only hold on some
unbounded sequence of \(X=r^l\), which may depend on the row.
\begin{center}
\begin{tabular}{@{}ll@{}}
\hline
Observation & Required estimate\\ \hline
Positive mass & \(L_+(T)\le X^{\theta-1/2+o(1)}\)\\
Opposite windows & \(B_{X,X}\ge-X^{2\theta-1+o(1)}\)\\
Adjacent samples & \(\mathcal T(X)\le X^{2\theta-1+o(1)}\)\\
\hline
\end{tabular}
\end{center}
The two angular windows give the lower bound in the middle row.
The threshold \(83/100\) comes from the comparison through that
row. The last row on its own works for every \(1/2\le\theta<1\)
by \cite[Theorem B]{Three}. In particular the adjacent samples
alone already give a critical-line criterion.
The positive-mass row uses the absence of real zeros proved in
\cite[Proposition 2.1]{Three}. The angular row can also be
proved directly by isolating a fixed zero (Section~\ref{growthdirect}).
\paragraph{How close can the two primes be?}
Proposition~\ref{hinge} localizes the positive mass to split primes
with bounded \(\log(p/X)\). Theorems~\ref{shortgrowth} and~\ref{reldel}
reduce the data further. In the ordered sum \eqref{boxpairs} we need
only \(p,q=X(1+O(T^{-13/100}))\) with
\[
       X^{-a}<|\log(p/q)|<\exp(-\sqrt T),\qquad 0<a\le 2/5
\]
for any fixed \(a\). The required upper bound for this signed sum
is \(X^{2\theta-1+o(1)}\). Corollary~\ref{return} proves the equivalence
with the lower bound on the original intersection. The two sums
have different weights.

\paragraph{A sparse observation.}
After fixing the single-scale filter, choose a uniform prime
$\ell$ between $X^{33/25}$ and $2X^{33/25}$ and a uniform unit $a$
modulo $\ell$. Retain $p\equiv aq\bmod\ell$ and multiply the sum by
$\ell-1$. Almost surely this uses at most $X^{17/25+o(1)}$ pairs
and preserves the common limit (Corollary~\ref{thincor}).
Theorems~\ref{secthm} and~\ref{thin} construct the additional contact
and bound its sampling error for fixed labels of controlled size.

\subsection{The common quadratic form}
The height variable in the integral opening this section plays two
roles. It allows the real places of a quartic norm to supply a
positive form. It also lets us test the prime sum against functions
supported on a smaller interval. These arguments use opposite
inequalities on the same Fourier density.
We first develop the form for general labels, then specialize twice.
For a class of Hecke characters we recover the full zero boundary
from a growing block of scales. For \(\xi\) we can localize further.
Estimates for higher angular harmonics separate the first harmonic
inside two disjoint windows. A positive average then controls the
whole mean square from \(L_+\). Finally a short family of translates
interpolates the relevant zeros and controls the adjacent samples.
This step distinguishes the frequencies of nearby
zeros. It works without a spacing assumption.

\subsection{Relation to earlier comparisons}
\paragraph{The arithmetic input.}
Tensor comparison \cite{Euclidean,Adelic,ATG} asks how the same
integral object behaves at different places. We use the product
formula for a pair of multiplication maps. Section~\ref{sec:contact}
relates their local lengths to the one-value case of
\cite[Theorems A and B]{G}. The distinction between one projection
and a uniform bound over projections in \cite[Theorem E9]{E}
has a concrete analogue here. Section~\ref{perturb} shows that a
small change in the prime weights can change the signed sum by a
power of the scale.

\paragraph{From a block to one scale.}
The convolution in \cite[Theorem A]{I} detects zeros by its negative
part. Here we use a quadratic form. The earlier quartic norms of
\cite{J} use \(K(i)\). Replacing it by a real extension introduces
a logarithmic singularity, treated in Lemma~\ref{arch}.
Theorem~\ref{B} proves detection on every block for the real
extension. For \(K(i)\) this block law is already
\cite[Theorem E]{J}. Corollary~\ref{Jblock} recovers it from the
same comparison principle. For the classical problem of localizing
oscillations see \cite{SP}. Diaconu \cite[Theorems 3.26, 3.30--3.31]{Diaconu}
studies negative eigenvalues of finite arithmetic matrices and
pairings on short intervals. We use the adjacent determinant from
\cite[Theorems A and B]{Three}. Our additional step is the
inequality \eqref{valuecomp} from the actual prime labels at
the same scale.

\paragraph{Angles and short intervals.}
For prime angles see \cite[Section 4]{HLR}. The estimates of
\cite[Theorems A and B]{L} can leave the first power exceptional
at every scale. We keep this power and remove selected higher
ones using \cite[Theorem 2.6]{KOPSZ}. The separation of the
Frobenius classes uses the coprimality argument of
\cite[Lemmas 3.1--3.2]{Ueda}. For short intervals and pair
correlation under RH see \cite{Chan}. In Section~\ref{sec:short}
we bound one part of a signed square relative to the whole,
without a pair correlation hypothesis.

Theorems~\ref{mainprime}--\ref{mainscale} use no numerical
zero-free half-plane. We state the separate input for the finer
restrictions in Section~\ref{near}.
Constants may depend on the fixed character and partition unless
uniformity is specified.
\section{The arithmetic model and the comparison principle}\label{model}
We now construct the entries of the angular pairing. The primes
\(p,q\) index a measurement. An auxiliary prime \(\ell\) measures the
divisibility of an integer built from those indices. Distinguishing
these roles is essential when attaching the angle to the first pair.
\subsection*{One pair of integers}
Put \(K=\Q(\sqrt2)\), \(D=K(\sqrt3)\) and \(u=2+\sqrt3\). For \(x=3+\sqrt2\) consider the two algebraic integers \(x+u\) and \(x-u\). Since \(u\) and its conjugate over \(K\) have product one and sum four,
\[
 \N_{D/K}(x\pm u)=x^2\pm4x+1.
\]
The two values are \(24+10\sqrt2\) and \(2\sqrt2\). Taking absolute norms to \(\Q\) gives
\[
          N_+=376=2^3\cdot47,\qquad N_-=8=2^3.
\]
At the prime 2 the two exponents cancel. At the prime 47 a single factor remains. If we retain only primes greater than 20, the signed sum of their logarithms still equals \(\log(N_+/N_-)=\log47\). At 47 the square roots of 2 and 3 already lie in the prime field, while Frobenius exchanges the two square roots of \(-1\). This is one of the two actions that will occur below.

This example illustrates the local calculation. In the family we study, the small prime factors need not cancel for each pair. We choose a distribution of inputs and estimate the error after averaging. The challenge is to keep this error small even after multiplying the averages by signed Hecke traces and summing over pairs of primes.

\subsection{The matrix of signed divisibilities}
Write \(E=K(i)\), \(u=2+\sqrt3\), \(a=\log u\). Let \(\mathcal P_M\) be the rational primes in \((M/2,M]\) split in \(K\). Given \(m,n\in\mathcal P_M\), set \(p=m/(m,n)\), \(q=n/(m,n)\). For real weights \(y_m\) let \(Q=\sum_m y_m^2\). For \(j=1,2\) sample two totally positive integers \(b,c\) of \(K\) according to the law in Section~\ref{sec:local}. Put
\begin{equation}\label{norms}
 N_{j,\pm}=|\N_{D/\Q}(pb\pm u^j qc)|,\quad
 M\le A\le M^2,\quad V=C(AM)^4,\quad \sqrt V<U<V .
\end{equation}
The constant \(C\) is fixed sufficiently large for all the norms to be at most \(V\). For \(s=1,23\) let
\[
 L_s(n)=\sum_{\substack{\ell\mid n,\ \ell>U\\\ell\ {\rm prime},\ \ell\equiv s\bmod24}}\log\ell,\qquad
 S_s(y)=\sum_{m\ne n}y_my_n\sum_{j=1}^2\E_j[L_s(N_{j,+})-L_s(N_{j,-})].
\]
The pairs are ordered. The sign of \(S_s\) is not prescribed. Denote by \(\J_1\) the form from \cite{J} with kernel
\[
 K_1(t)=\sum_{\sigma=\pm1}2\artanh\left(
 \frac{17^2-(1+\sigma\sqrt2)^2}{17^2+(1+\sigma\sqrt2)^2}\sech t\right)
\]
evaluated at \(t=\log(m/n)\), including the diagonal.

\begin{thm}[Comparison]\label{A}
There is a continuous even kernel \(K_*\), independent of \(A,U,M\), with strictly positive Fourier density comparable to \((1+|x|)^{-25}\). Set
\[
 \J_*(y)=\sum_{m,n}y_my_nK_*(\log(m/n)),\qquad k_*=K_*(0).
\]
Uniformly for the data in \eqref{norms},
\begin{align}
 \left|S_1+S_{23}+k_*Q-\J_*\right|&\ll \D Q,\label{transfer}\\
 \D&=M\log^3(2M)\left(\frac{U}{A^4}+\frac1{\sqrt U}
                  +\frac{M^2}{A^2}+\frac1A\right).\nonumber
\end{align}
In particular \(\J_1\ll\J_*\). The transfer and the domination of \(\J_1\) hold also with \(j=1\) alone, using the corresponding kernel and diagonal constant. In the single-unit case the density may vanish.
\end{thm}
At $A\asymp M$ the error allowed by \eqref{transfer} exceeds the
trivial bound. We use choices for which $A/M$ grows as a fixed
positive power of $M$.

\subsection{What the form detects on geometric blocks}
Let \(\chi\) be any fixed infinite-order unitary Hecke character of \(K\),
unramified at finite places and trivial on positive rational principal
ideals. This includes the character \(\xi\) of the introduction.
Write \(F(s)=L_K(s,\chi)\) and
\[
                 \beta=\sup\{\Re\rho:F(\rho)=0,\ 0<\Re\rho<1\}.
\]
Fix \(1<r<2\) and a real \(w\in C_c^\infty((1/2,1))\) with \(\sum_{h\in\Z}w(v/r^h)=1\) for \(v>0\). Such a weight is obtained by normalizing a nonnegative bump whose interval of positivity has endpoint ratio greater than \(r\). Use the weights
\begin{equation}\label{weights}
 y_p=M^{-1/2}(\log p)w(p/M)
       (\chi(\pp)+\chi(\bar\pp)),\qquad p\OO_K=\pp\bar\pp .
\end{equation}
They are real by the hypothesis on rational ideals. Write \(t_+=\max(t,0)\).

\begin{thm}[Detection on every block]\label{B}
For \(A=M^2,\ U=M^{25/4}\) and \(\B_N=\{r^h:N\le r^h\le N(\log N)^2\}\),
\begin{equation}\label{block}
 \lim_{N\to\infty}\frac{\log(1+\max_{M\in\B_N}(S_1(y)+S_{23}(y))_+)}
                           {\log N}=2\beta-1 .
\end{equation}
All nontrivial zeros of \(F\) lie on the critical line if and only if the sum is nonpositive throughout each block along some sequence \(N\to\infty\).
\end{thm}

The next statement uses the short relations defined in Section~\ref{sec:sieve}. These involve two fixed algebraic numbers at the auxiliary prime, independently of the Hecke character.
\begin{thm}[A family of strip criteria]\label{C}
For \(1/2\le\theta<1\) take \(A=M^{2-\theta}\), \(U=2\sqrt V\) and define \(P_\theta(M)\) by removing the exceptional primes of Definition~\ref{mask} from \(S_1+S_{23}\). Then
\[
 \J_*(y)=P_\theta(M)+k_*Q+O(M^{2\theta-1}\log^3(2M)Q).
\]
For \eqref{weights}, \(\beta\le\theta\) is equivalent to the existence of a sequence \(N\to\infty\) along which
\begin{equation}\label{target}
               P_\theta(M)\le M^{2\theta-1+o(1)}\qquad (M\in\B_N)
\end{equation}
uniformly on each block. The upper endpoint for the norms is \(CM^{12-4\theta}\).
\end{thm}

\subsection{A common comparison principle}\label{framework}
We separate two questions. Which signed arithmetic measurements approximate a positive form on the same labels? Which positive forms detect the rightmost zeros? The first question concerns arbitrary real labels \(z=(z_p)\). The second uses the particular labels \(y\) of \eqref{weights}.

For a fixed even density \(v>0\) almost everywhere, put
\[
 Q(z)=\sum_p z_p^2,\qquad
 \J_v(z)=\int_\R\left|\sum_p z_p(p/M)^{it}\right|^2 v(t)\dd t .
\]
We require the two integrability conditions
\begin{equation}\label{admissible}
 \int_\R \log^2(3+|t|)v(t)\dd t<\infty,\qquad
 \int_\R \frac{\min(1,t^2)|\Gamma(it)F(it)|^2}{v(t)}\dd t<\infty.
\end{equation}
The first controls the explicit formula. The second allows recovery of a Mellin moment from a single scale. They place opposite restrictions on the decay of \(v\).

\begin{prop}[Prime energy on a block]\label{blockJ}
For the real quadratic characters in \eqref{weights} and every
fixed $v$ satisfying \eqref{admissible}, write $J(M)=\J_v(y)$.
Then
\begin{equation}\label{qu}
 Q(y)\sim \log M\int_0^\infty w(t)^2\dd t,\qquad
 J(M)\ll M^{2\beta-1},\qquad
 1+\max_{M\in\B_N}J(M)=N^{2\beta-1+o(1)} .
\end{equation}
\end{prop}
\begin{proof}
For a split prime the squared trace is
$2+\chi^2(\pp)+\chi^2(\bar\pp)$. The prime ideal theorem
\cite{Hecke,IK} and partial summation give the first assertion,
since neither $\chi$ nor $\chi^2$ is a norm power. Indeed a norm
power trivial on the positive rationals is trivial by evaluating
it at 2 and 3.

Apply the proof of Theorem~\ref{mainprime} with $H=1$ and
$F=L_K(s,\chi)$. For clarity, its completion has the form
\eqref{completed}. Triviality on positive rational ideals forces
opposite real spectral parameters, and the unit $-1$ forces
the same parity at the two places. Thus the real factors are
$\Gamma_\R(s+a+ir_\chi)\Gamma_\R(s+a-ir_\chi)$, with
$a\in\{0,1\}$ and $r_\chi\ne0$ since a finite sign type alone
would give finite order. The conductor is $8$.
Conjugation of ideals takes $\chi$ to $\chi^{-1}$ since
$\aaI\bar\aaI$ is rational. Thus $F$ is self-dual. The coefficient
of the negative logarithmic derivative at
$n$ is $\sum_{\N\aaI=n}\Lambda_K(\aaI)\chi(\aaI)$.
The inert primes and higher powers contribute $O(\sqrt M)$
pointwise by the prime bound up to $\sqrt M$ and
$O(M^{1/3}\log^2 M)$ for higher exponents. The same proof works
for the present arbitrary smooth partition. Only a fixed number
of integrations by parts enters \eqref{logs}, and the archimedean
parameters of a fixed unitary Hecke character give the same
degree-two estimates. No shifted factor $H$ needs to be estimated.
The two parts of \eqref{admissible} suffice for the upper bound
and \eqref{onescaleprice}, respectively. Finally
$J(M)=\|S(M,\cdot)\|_v^2/M$ for the split-prime sum, by evenness.
\end{proof}

\begin{prop}[Transfer and detection]\label{principle}
Suppose \eqref{admissible} holds. Let \(R_M\) be a real quadratic form on the prime labels. Suppose that, for every \(z\) and all large \(M\),
\begin{equation}\label{generaltransfer}
 |R_M(z)+kQ(z)-\J_v(z)|\le \eta_M\J_v(z)+H_M Q(z),
 \qquad k>0,\quad 0\le\eta_M\le\eta<1,\quad H_M\ge0 .
\end{equation}
If \(H_M\le M^{2\theta-1+o(1)}\), \(1/2\le\theta<1\), then \(\beta\le\theta\) is equivalent to \(R_M(y)\le M^{2\theta-1+o(1)}\) uniformly on the blocks \(\B_N\) along some sequence \(N\to\infty\). If \(H_M=o(1)\), then \(R_M(y)\) also satisfies both conclusions of Theorem~\ref{B}.
\end{prop}
\begin{proof}
Proposition~\ref{blockJ} gives, independently of \(R_M\),
\[
 Q(y)\asymp\log M,\qquad \J_v(y)\ll M^{2\beta-1},\qquad
 1+\max_{M\in\B_N}\J_v(y)=N^{2\beta-1+o(1)} .
\]
Use \eqref{generaltransfer} first to bound \(R_M(y)\) from above, then in reverse to bound \((1-\eta)\J_v(y)\) by \(R_M(y)+(k+H_M)Q(y)\). On the block, \(\log M/\log N\to1\) uniformly. These bounds prove the equivalence. If \(H_M=o(1)\) and \(\beta=1/2\), the negative diagonal dominates the bounded energy. If \(\beta>1/2\), the largest energy grows faster than the diagonal on every block, giving the same positive-part exponent.
\end{proof}

\paragraph{Three uses of the comparison.}
In \eqref{generaltransfer}, \(kQ\) restores the omitted diagonal. The relative error \(\eta_M\) can be absorbed because it stays below one. The additive error \(H_M Q\) sets the smallest energy that the comparison can resolve. For the Hecke labels, \(Q\) costs only a logarithm. This explains why the exponent in \(H_M\) matters.

\medskip
\noindent\begin{tabular}{@{}p{.24\linewidth}p{.32\linewidth}p{.35\linewidth}@{}}
\hline
Arithmetic input & Fourier density & What the comparison gives\\ \hline
Real unit in \(K(\sqrt3)\) & Polynomial decay after two shifts & Both Frobenius classes together detect zeros (Theorems~\ref{A}--\ref{C}).\\[3pt]
Earlier norms in \(K(i)\) & Exponential decay with an integrable inverse after Mellin weighting & The proof of Corollary~\ref{Jblock} also gives the known block law in \cite[Theorem E]{J}.\\[3pt]
Real unit with extra smoothing & Subexponential decay to control large heights for many powers & A signed pairing of opposite windows recovers the first harmonic (Theorem~\ref{D}).\\ \hline
\end{tabular}
\medskip

Why shift the inputs in the first row? With both inputs concentrated at the same point, the two real conjugates give a kernel proportional to \(g(t-a)+g(t+a)\), where \(g(t)=\log|\coth(t/2)|\). Since \(g''(t)=\cosh(t)/\sinh^2(t)>0\) away from zero, this kernel exceeds its value at zero for \(0<|t|<a\). The vector \((1,-1)\) then gives a negative value on two labels. Moving one input by the logarithm of the unit supplies a central term. Section~\ref{sec:real} explains why the resulting Fourier density is nonnegative and why a second shift removes its zeros.

\section{Local intersections and their errors}\label{sec:local}
To prove Theorem~\ref{A}, we compare each difference of retained
divisibilities with the logarithm of a norm ratio. The product formula
performs this comparison exactly when every layer is present. Our task
here is to bound the cost of the missing layers. The two signs have
equal main terms at small primes, which is why we average the
difference before estimating it.

Let \(h(z)=e^z\mathbf1_{[0,1/12]}(z)/(e^{1/12}-1)\) and \(\varphi=h^{*12}\), where the convolution is additive. Thus \(\varphi\in C^{10}_c(\R)\) is a probability density supported in \([0,1]\). Sample \(b\in2+4\OO_K\) and \(c\in1+4\OO_K\) independently on the totally positive cone, with respective masses proportional to
\begin{equation}\label{law}
 \prod_{\sigma:K\hookrightarrow\R}\frac{\varphi(\log(\sigma b/A)-ja)}{\sigma b/A},
 \qquad
 \prod_{\sigma:K\hookrightarrow\R}\frac{\varphi(\log(\sigma c/A))}{\sigma c/A}.
\end{equation}
The continuous counterparts have log coordinates \(ja+Z\) and \(Z'\) after division by \(A\), where \(Z,Z'\) are independent of density \(\varphi\). Each atom has mass \(O(A^{-2})\) by a Riemann sum. The shift is by the real number \(ja\) at both embeddings.

\subsection{Tensor products and local length}
Let \(T\) be an injective endomorphism of a free integral lattice of rank \(n>0\). At a rational prime \(\ell\) put
\[
 \lambda_\ell(T)=\frac1n\operatorname{length}_{\Z_\ell}
    \operatorname{coker}(T\otimes\Z_\ell),\qquad
 \lambda_\infty(T)=\frac1n\log|\det T|.
\]
For two endomorphisms of the same rank write \(\Delta_v(T_+,T_-)=\lambda_v(T_+)-\lambda_v(T_-)\). We use this difference because the unsigned length loses the sign under comparison of two divisors.

\begin{lem}\label{tensor}
The normalized lengths satisfy
\[
 \lambda_v(T\otimes T')=\lambda_v(T)+\lambda_v(T'),\qquad
 \Delta_\infty=\sum_\ell\Delta_\ell\log\ell .
\]
Tensoring both maps in a pair with a common injective endomorphism preserves each difference.
\end{lem}
\begin{proof}
Smith normal form identifies the local length before division by \(n\) with \(\ord_\ell(\det T)\). Now apply
\(\det(T\otimes T')=(\det T)^{n'}(\det T')^n\), where \(n'\) is the rank of the second lattice. The second identity follows by factoring the two determinants in \(\Z\).
\end{proof}

\subsection{Length and Frobenius}
For \(z=pb\pm u^j qc\) consider multiplication by \(z\) on \(\OO_D\).
It is injective since \(u^j\notin K\). The order of its cokernel is the absolute norm in \eqref{norms}. At a rational prime \(\ell\), the length over \(\Z_\ell\) is the sum of the local valuations times the corresponding residue degrees. Denote the two maps by \(T_\pm\). Lemma~\ref{tensor} gives the identity
\[
 \log(N_{j,+}/N_{j,-})=4\Delta_\infty(T_+,T_-)
              =4\sum_\ell\Delta_\ell(T_+,T_-)\log\ell .
\]
Thus the portion above \(U\) can be studied by subtracting the finite layers up to \(U\) from a real integral. The threshold is applied to the original rank-four maps. A common tensor factor preserves normalized differences but can introduce new prime divisors into each determinant separately.

For \(\ell>U\) the length is at most one. A nonzero length implies complete splitting in the biquadratic extension \(D/\Q\) since \(\ell\) is unramified and has a place of degree one. This gives precisely the allowed splitting classes \(1,23\bmod24\), by the quadratic characters of 2 and 3. Frobenius on \(E\) acts respectively as the identity and as complex conjugation.

\paragraph{Contact of two sections.}\label{sec:contact}
Fix a prime \(\mathfrak P\) of \(D\) above \(\ell\), put \(R=\OO_{D,\mathfrak P}\), and choose a uniformizer \(\pi\). The sections \(X=0\) and \(X=z\) of the affine line over \(R\) have intersection length at precision \(d\) given by
\[
 \operatorname{length}_R R[X]/(X,X-z,\pi^d)
 =\operatorname{length}_R R/(z,\pi^d)
 =\min(d,\ord_{\mathfrak P}z)
 =\sum_{h=1}^d\mathbf1_{\{z\in\mathfrak P^h\}} .
\]
The first equality is evaluation at zero. Thus summing the layers of a single valuation is exactly the two-section calculation with one value at each center in \cite[Theorem B]{G}. The full local contribution follows by taking \(d\) large and weighting by residue degrees. For comparison, replacing \(X,X-z\) by \(X^r,(X-z)^s\), \(1\le r\le s\), gives length
\[
 \sum_{i=1}^r\min\{d,c_0(s-r+2i-1)\}+E_d,\qquad
 0\le E_d\le \ord_{\mathfrak P}(\ell)(r+s-1)
\]
when \(c_0=\ord_{\mathfrak P}z>0\), with \(E_d=0\) if \(\ell>r+s-1\), by the same theorem. We use only the elementary one-value identity. The sections are defined by the actual norm inputs, whereas the formal sections of \cite[Theorem A]{G} are indexed by ideals.

\begin{prop}[Local tensor test]\label{orbit}
Choose a reduction of \(D\) above a retained prime and put \(z_0=pb/(qc)\pm u^j\) in \(\F_\ell\). Define
\[
 C_z=\begin{pmatrix}1&-z\\ z&1\end{pmatrix},\qquad
 T_z=\operatorname{diag}(1,v,\ldots,v^{d-1})\otimes C_z .
\]
In class 23 take \(v=2\) of order \(d\). In class 1 take \(d=1,v=1\), or take \(v\) of order \(d=(\ell+1)/2\) in the norm-one group of \(\F_{\ell^2}\). The product of \(XI\) minus the successive blocks of \(T_z\) equals \(X^dI-C_z^d\). Its constant coefficient is scalar if and only if \(z=0\). At \(z=z_0\) this tests the selected intersection.
\end{prop}
\begin{proof}
The denominator is invertible since \(q\le M\) and \(|\N_{K/\Q}c|\ll A^2<U\) for large \(M\). The product identity follows from the roots of \(X^d-1\). The eigenvalues of \(C_z\) are \(1\pm iz\). In class 23 Frobenius interchanges them and the ratio belongs to the group of order \(\ell+1\). Since \(2\) is a square, \(d\mid(\ell-1)/2\), which is odd. In class 1 the ratio belongs to the group of order \(\ell-1\) whenever defined and nonzero. In both cases exponentiation by \(d\) is injective on that group. If one eigenvalue vanishes the other is nonzero. This proves the assertion.
\end{proof}
The tensor test has no factor \(1/d\) in the counting measure. Using the same exponent at both classes would lose information. At \(\ell=73\), the order of 2 is nine and \(z=(3i)^{-1}\) gives ratio two.

\subsection{Averaging the finite layers}
Use the maximum norm at the real embeddings, also for pairs. At a prime ideal \(\qq\nmid6\) of \(K\) at which 3 is a square, each local root of 3 and each \(k\ge1\) gives a layer
\begin{equation}\label{layer}
         Lb+Rc\equiv0\bmod I,\quad L=p,\quad R=\pm u^j q,
         \quad I=\qq^k,\quad d=\N I .
\end{equation}
At least one coefficient is a unit. Each layer has weight \(\log\N\qq\).

\begin{lem}\label{small}
For either sign and \(2\le Z_0\le V\), the sum over layers \(d\le Z_0\) of their weights times the absolute deviations of their probabilities from \(1/d\) is \(O(Z_0 A^{-4}\log(2M))\).
\end{lem}
\begin{proof}
Use additive characters of \(\OO_K/I\) represented by
\(\lambda\in I^{-1}/\OO_K\) via the trace pairing divided by \(\sqrt8\).
For a nonzero frequency choose shortest representatives \(X,Y\) modulo \(\OO_K\) of \(4\lambda L,4\lambda R\), using local lifts. Write \(r_0=\max(\|X\|,\|Y\|)\).
In integral coordinates six finite differences in a coordinate of greatest frequency cost \(O(A^{-6})\) after normalization. Equivalence of the fixed lattice norms gives a bound \(O(d^{-1}(1+Ar_0)^{-6})\) for the term in character orthogonality. The residue translations only contribute phases. The zero frequency gives \(1/d\).
Indeed \(\varphi\) has ten continuous derivatives on compact
support, and convolution with a fixed probability density of
compact support preserves the six derivative bounds used here.
Summation by parts is on the residue lattice itself, so the
bound already includes all frequency translates.

For \(D_0/2<d\le D_0\) choose \(0\ne\gamma\in I\) with \(\|\gamma\|\ll\sqrt{D_0}\) by the pigeonhole principle. The pair \(v=(\gamma Y,-\gamma X)\) is integral, nonzero and determines the frequency within a layer. Fix \(\gamma\) for
that layer. Division recovers \(X,Y\), hence \(4\lambda\) modulo
\(\OO_K\) from a unit coefficient. The index \(d\) is odd, so
multiplication by four is invertible on \(I^{-1}/\OO_K\). Also \(LY-RX\) is locally integral, so \(v\) solves \eqref{layer}. In particular
\begin{equation}\label{div}
              d\mid |\N_{D/\Q}(pv_1\pm u^j qv_2)|\ne0 .
\end{equation}
For \(r_0\le R_0\) there are \(O(D_0^2R_0^4)\) possible pairs, with no nonzero pair below lattice scale. Each pair accounts for \(O(\log(2M))\) total layer weight by \eqref{div} and the polynomial bound on the norm. Sum first up to \(R_0=A^{-1}\), then double \(R_0\). The decay exponent six exceeds the dimension four. The dyadic group costs \(O(D_0 A^{-4}\log(2M))\), which gives the claim.
\end{proof}

\begin{lem}\label{large}
A layer of size \(d\) has probability \(O(d^{-1}+M^2/(A^2\sqrt d))\). Consequently layers with \(d>U\) a rational prime power of exponent at least two have total expected weight \(O((U^{-1/2}+M^2/A^2)\log^3(2M))\).
\end{lem}
\begin{proof}
If the support meets the lattice of solutions, a shortest nonzero solution \(v\) has length \(r_0\ll A\). By \eqref{div}, \(r_0\gg d^{1/4}/M\). For any solution \(w\) in the support the determinant \(v_1w_2-v_2w_1\) belongs to \(I\). Different values are separated by at least \(\sqrt d\), giving \(O(1+r_0^2 A^2/d)\) possibilities. Each fibre is in a real affine plane with spacing at least \(r_0\), hence has \(O(1+A^2/r_0^2)\) points. Multiply the counts by the atom bound \(O(A^{-4})\). There are \(O(\sqrt T\log(2T))\) higher prime powers up to \(T\), with boundedly many branches each. Dyadic summation gives the second claim.
\end{proof}

\begin{prop}\label{log}
Uniformly in the labels and \(j\),
\[
 \sum_{s=1,23}\E_j[L_s(N_{j,+})-L_s(N_{j,-})]
      =\E_j\log(N_{j,+}/N_{j,-})+O(\D/M).
\]
\end{prop}
\begin{proof}
At places above two the two norms are units locally by the imposed parities. At the prime above three, write \(u^j=d_j+e_j\sqrt3\), with \(e_j=1,4\) for \(j=1,2\). The valuation of the relative norm equals
\[
 \min\{2\ord_\qq(pb\pm d_jqc),1+2\ord_\qq(qc)\}.
\]
Truncate at \(k\) with \(3^k\asymp\sqrt A\). As three is inert in \(K\), six differences bound the distance to uniform measure modulo \(3^k\) by \(O(3^{2k}(3^k/A)^6)=O(A^{-2})\). Uniform measure is invariant under negating \(c\). A valuation at least \(k\) requires both inputs to be divisible by \(3^{\lfloor k/2\rfloor}\), an event of probability \(O(A^{-1})\). The valuation is \(O(\log M)\).

At remaining nonsplit places of \(D/K\), the two valuations agree after removal of the common power of the uniformizer. Indeed the reduction of \(u^j\) is outside the base residue field. At split places the uniform terms of Lemma~\ref{small} cancel between signs. Use that lemma with \(Z_0=U\) and Lemma~\ref{large} for higher powers. Only the stated large prime divisors remain.
\end{proof}

\section{The real places and the comparison of quadratic forms}\label{sec:real}
The finite calculation leaves the average of a logarithmic ratio.
The real embeddings turn this average into a function of the difference
of two log norms. We first control the singularity when two inputs
nearly coincide, then determine the sign of the Fourier transform.

Write \(g(t)=\log|\coth(t/2)|\) and \(g_{\varphi}(t)=\E g(t+Z-Z')\) for independent variables of density \(\varphi\). The singularity of \(g\) is integrable. Convolution with the continuous compactly supported density of \(Z-Z'\) gives a continuous even function.

\begin{lem}\label{arch}
For \(t=\log(m/n)\) the expectation of the logarithm in Proposition~\ref{log} equals
\[
             2g_{\varphi}(t)+2g_{\varphi}(t+2ja)+O(A^{-1}\log(2M)).
\]
\end{lem}
\begin{proof}
At each embedding \(\sigma\) of \(K\), the two extensions to \(D\) send \(u\) to \(e^{\pm a}\). Thus the contribution is the sum of \(g\) at the two arguments \(\log(p\sigma b/(q\sigma c))\pm ja\). Under the continuous law one shift cancels and the other doubles.

To bound the discretization error, consider each conjugate linear factor divided by \(qA\). It is a linear form \(\lambda\) in the scaled coordinates on a fixed compact set, with gradient bounded above and away from zero. At every sampled lattice point,
\[
                       |\lambda|\gg (MA)^{-4}.
\]
Indeed the other three factors are \(O(MA)\) and the norm is a nonzero integer. Use fundamental cells of diameter \(O(A^{-1})\) in the four real coordinates. Cells within that distance of the zero hyperplane have total volume \(O(A^{-1})\). The discrete logarithm on them costs \(O(A^{-1}\log(2M))\) by the lower bound, and the integral costs as much by direct integration in the normal coordinate. On cells at distance comparable to \(v\gg A^{-1}\) the oscillation is \(O((Av)^{-1})\) and the total volume is \(O(v)\). Summing over dyadic \(v\) proves the bound. Variation of the smooth density and normalization cost \(O(A^{-1})\) by integrability of the logarithm.
\end{proof}

Since the ordered sum symmetrizes the kernel, define
\begin{equation}\label{star}
 K_*(t)=\sum_{j=1}^2\{2g_{\varphi}(t)+g_{\varphi}(t+2ja)+g_{\varphi}(t-2ja)\}.
\end{equation}
Omitting the diagonal subtracts \(k_*Q\), with \(k_*>0\). Lemma~\ref{arch}, Proposition~\ref{log} and \((\sum |y_m|)^2\le M Q\) prove \eqref{transfer}.

\subsection{Fourier densities}
We use \(\widehat \varphi(x)=\int \varphi(t)e^{-ixt}\dd t\) and write a kernel as \(K(t)=\int e^{ixt}v(x)\dd x\). From \(g(t)=2\sum_{n\ge1,\ n\ {\rm odd}}e^{-n|t|}/n\), convergent in \(L^1\), the density in \eqref{star} is
\begin{equation}\label{density}
 v_*(x)=4\{\cos^2(ax)+\cos^2(2ax)\}|\widehat \varphi(x)|^2
          \frac2\pi\sum_{\substack{n\ge1\\n\ {\rm odd}}}\frac1{n^2+x^2}.
\end{equation}
The sum is comparable to \((1+|x|)^{-1}\) by integral comparison. Furthermore
\[
 \widehat h(x)=\frac{e^{(1-ix)/12}-1}{(1-ix)(e^{1/12}-1)},\qquad
 |\widehat \varphi(x)|=|\widehat h(x)|^{12}\asymp(1+|x|)^{-12}.
\]
The two squared cosines sum to \(z+(2z-1)^2\ge7/16\), with \(z=\cos^2(ax)\). This proves the assertion about \(v_*\).

\begin{proof}[Proof of Theorem~\ref{A}]
For \(0<\kappa<1\) the odd power series of \(\artanh(\kappa\sech t)\) has positive coefficients in \(\sech t\). The latter has Fourier transform \(\pi\sech(\pi x/2)\), so each power is positive definite. The series converges also in \(L^1\). Its sum extends holomorphically to a strip about the real axis, since \(\kappa|\sech(t+ib)|\le\kappa/\cos b<1\) for small \(|b|\). Moving the contour a fixed distance gives an exponentially decreasing density. Both parameters of \(K_1\) lie in this range. The density is thus bounded by a multiple of \(v_*\). Integrating against \(|\sum_m y_m m^{-ix}|^2\) proves the domination.

For \(j=1\) alone, set \(\mu=\sum_m y_m\delta_{\log(m/M)}\), and let \(\tau_b\) denote translation by \(b\). The new quadratic form is comparable to
\[
 \|\mu+\tau_{2a}\mu\|_{H^{-25/2}}^2,\qquad
 \|\nu\|_{H^{-25/2}}^2=\int (1+x^2)^{-25/2}|\widehat\nu(x)|^2\dd x .
\]
In fact the multiplier from translation is \(4\cos^2(ax)\) after taking the squared modulus. Since \(2a>\log2\), a fixed smooth compactly supported function equal to one on \([-\log2,0]\) and zero on its translate recovers \(\mu\) by multiplication. This operation is bounded in the indicated norm by Young's inequality, since the Fourier transform of the cutoff times \((1+|x|)^{25/2}\) is integrable. Thus the single-unit form controls \(\|\mu\|_{H^{-25/2}}^2\), which controls \(\J_1\). The local estimates and the symmetrization apply term by term.
\end{proof}

\begin{cor}\label{vectors}
Theorem~\ref{A} holds for labels in a real Hilbert space with \(y_my_n\) replaced by \(\langle y_m,y_n\rangle\) and \(Q=\sum_m\|y_m\|^2\). In particular, given positive semidefinite matrices \(H_i\) on the labels, one may replace every \(y_my_n\) by
\[
                 y_my_n\prod_{i=1}^k H_i(m,n)
\]
and \(Q\) by \(\sum_m y_m^2\prod_i H_i(m,m)\).
\end{cor}
\begin{proof}
Sum the scalar estimates in an orthonormal basis of the finite span of the labels. The constants are independent of its dimension. For the second assertion, take Gram vectors \(h_{i,m}\) for \(H_i\) and use \(y_m\bigotimes_i h_{i,m}\) as the new label.
\end{proof}

For example \(H_i(m,n)=\cos(\phi_i(m)-\phi_i(n))\) is the Gram matrix of plane unit vectors. Inserting any number of such factors leaves the error budget in \eqref{transfer} unchanged. This operation retains relative phases. The absolute phases in \eqref{weights} require a separate argument, as the obstruction in Proposition~\ref{obstruction} illustrates.

\begin{proof}[Proof of Theorem~\ref{B}]
The density \(v_*\) in \eqref{density} satisfies \eqref{admissible} by its two-sided polynomial bound and Stirling's formula. In Theorem~\ref{A} the stated \(A,U\) give \(\D\ll M^{-3/4}\log^3(2M)\). Apply Proposition~\ref{principle} with \(R_M=S_1+S_{23}\), \(k=k_*\), \(\eta_M=0\) and \(H_M\ll\D\).
\end{proof}

\begin{cor}[The imaginary extension, cf.\ {\cite[Theorem E]{J}}]\label{Jblock}
Keep \(K,\chi\) as in Theorem~\ref{B}. In the experiment of
\cite[Theorems A and D]{J} take \(a=17\) and unit \(1+\sqrt2\).
The original statistic satisfies both conclusions of Theorem~\ref{B}.
\end{cor}
\begin{proof}
For \(K_1\) the linear term of the positive series in Section~\ref{sec:real} gives a density bounded below by \(c e^{-\pi|t|/2}\). The upper bound there is exponential. Since \(|\Gamma(it)|^2\) decays like \(2\pi e^{-\pi |t|}/|t|\) at infinity, both integrals in \eqref{admissible} converge. For the parameters \(17,1+\sqrt2\) the transfer of \cite[Theorem A]{J} gives \(\eta_M,H_M\ll M^{-1/4+\eps}\). Fix \(0<\eps<1/4\) and apply Proposition~\ref{principle}. This argument uses the density of \(K_1\) directly. The inequality \(\J_1\ll\J_*\) alone cannot transfer a lower bound in this direction.
\end{proof}

\section{Which large prime divisors can be retained?}\label{sec:sieve}
The block argument allows us to budget the error at a prescribed
exponent. We use this freedom to discard auxiliary primes at which
the fixed algebraic parameters satisfy a short multiplicative relation.
The resulting matrix will be used throughout the angular argument.

We now change the sampling scale. The limiting kernel \eqref{star} is unchanged. Fix \(1/2\le\theta<1\) and put
\begin{equation}\label{params}
 A=M^{2-\theta},\quad V=CM^{12-4\theta},\quad U=2\sqrt V,\qquad
 \alpha_{\rm rot}=-\frac{17-i(1+\sqrt2)}{17+i(1+\sqrt2)} .
\end{equation}
Here \(\alpha_{\rm rot}\) is the rotation associated to the first parameter of \(K_1\). We use it only in the auxiliary residue fields.

\begin{definition}\label{mask}
Intersect \((U,V]\) with dyadic intervals \(L<\ell\le2L\), \(L=2^k\). At primes of class \(s\) discard \(\ell\) if at some place of \(D(i)\) above it either element \(u,\alpha_{\rm rot}\) fails to be a unit, or
\[
 \bar u^h\bar\alpha_{\rm rot}^k=1,\qquad
     0<\max(|h|,|k|)\le T_s,\qquad
     T_1=L^{1/6},\quad T_{23}=L^{1/4},
\]
for integers \(h,k\). Bars here denote reduction. Denote this exceptional set by \(\mathcal X_s(L)\). Write \(P_\theta(M)\) for \(S_1+S_{23}\) with these primes removed in both signs for each \(j\).
\end{definition}

\begin{lem}\label{short}
For either class \(\sum_{\ell\in\mathcal X_s(L)}\log\ell\ll\sqrt L\).
\end{lem}
\begin{proof}
First \(u,\alpha_{\rm rot}\) are multiplicatively independent. In the chosen complex embedding \(u>1\) and \(|\alpha_{\rm rot}|=1\), so only a power of \(\alpha_{\rm rot}\) could give a relation. The absolute norm of \(17+i(1+\sqrt2)\) in \(E\) is \(292^2-8=8\cdot10657\). An odd prime ideal dividing it cannot divide its conjugate since their difference is twice a unit. Thus \(\alpha_{\rm rot}\) has a nonzero finite valuation.

For any nonzero exponent pair the numerator of \(u^h\alpha_{\rm rot}^k-1\), obtained by clearing fixed bases to the required powers, is a nonzero algebraic integer of logarithmic absolute norm \(O(|h|+|k|)\). Any prime producing the relation divides this norm, apart from a fixed finite set. Summing over all pairs in the box costs \(O(T_1^3)=O(\sqrt L)\) for class 1.

In class 23 the identity \(u=((\sqrt6+\sqrt2)/2)^2\) makes \(\bar u\) a square in \(\F_\ell^\times\). Its order divides the odd integer \((\ell-1)/2\). Frobenius sends \(\bar\alpha_{\rm rot}\) to \(\bar\alpha_{\rm rot}^{-1}\), so that its order divides \(\ell+1\). The two orders are coprime. Every relation therefore forces each factor to equal one. It suffices to sum the logarithmic norm bounds for the two individual powers with exponents from 1 to \(T_{23}\), at cost \(O(T_{23}^2)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C}]
For fixed \(j\), sign and class, Lemmas~\ref{large} and \ref{short} bound the absolute cost in one dyadic interval by
\[
 \sum_{m\ne n}|y_my_n|\sum_{\ell\in\mathcal X_s(L)}
       \log\ell\,\PP_j(\ell\mid N_{j,\pm})
 \ll M Q\sqrt L\left(\frac1L+\frac{M^2}{A^2\sqrt L}\right)
 \ll M^{2\theta-1}Q.
\]
There are at most four branches per prime and \(L\ge U/2\). Summing costs an additional logarithm. For each fixed
\(1/2\le\theta<1\), the choice \(A=M^{2-\theta}\) lies
between \(M\) and \(M^{3/2}\). The estimates of
Sections~\ref{sec:local} and~\ref{sec:real} are uniform here.
In particular the bound for a layer in Lemma~\ref{large} uses
only the diameter \(O(A)\), the atom bound \(O(A^{-4})\) and
the spacing \(r_0\gg d^{1/4}/M\). Substitution of \eqref{params}
in \eqref{transfer} gives the four exponents, before logarithms,
\[
      2\theta-1,\quad\theta-2,\quad 2\theta-1,\quad\theta-1
\]
in the stated order. This proves the error bound for arbitrary real labels.

Apply Proposition~\ref{principle} with \(v=v_*\), \(R_M=P_\theta\), \(\eta_M=0\) and \(H_M\ll M^{2\theta-1}\log^3(2M)\). This gives both implications with the same density for every choice of \(\theta\).
\end{proof}

\begin{cor}\label{smooth}
For a fixed character as above, condition \eqref{target} along an unbounded sequence of blocks is equivalent to
\[
        \sum_{\aaI}\Lambda_K(\aaI)\chi(\aaI)e^{-\N\aaI/X}
          \ll_{\chi,\eps} X^{\theta+\eps}
          \qquad(X\ge1,\ \eps>0).
\]
\end{cor}
\begin{proof}
If \(\beta\le\theta\), Mellin inversion of \(-\Gamma(s)F'(s)/F(s)\) allows a shift to any fixed real part greater than \(\theta\) and less than 1. The local partial fraction estimate used in Lemma~\ref{explicit} bounds the logarithmic derivative there by \(O_{\chi,\sigma}(\log(3+|\Im s|))\). Conversely the estimate makes the Mellin integral holomorphic in \(\Re s>\theta\) since the sum decays exponentially at zero. Every zero of \(F\) there would produce a pole, as \(\Gamma\) has no zeros. Apply Theorem~\ref{C}.
\end{proof}

\subsection{Range of the reduction}
For \(\xi\) the completion used above has factor
\(8^{s/2}\Gamma_{\R}(s+i\tau)\Gamma_{\R}(s-i\tau)\).
At the critical line, \(\theta=1/2\), the parameters simplify to
\[
       A=M^{3/2},\qquad U=2\sqrt C M^5,\qquad V=CM^{10}.
\]
Here the error in Theorem~\ref{C} is only \(O(\log^3(2M)Q)\).
For the prime labels of \eqref{weights} this is \(M^{o(1)}\).
This suffices for the growth test \eqref{target}. The error can
exceed the diagonal \(k_*Q\), so the sign test of
Theorem~\ref{B} still uses its original parameters.
One may change the sampling scale and keep the same limiting kernel.
The individual large prime factors need not be the same.
\begin{prop}[Obstruction for unrestricted labels]\label{obstruction}
For \(y_p=1\) on \(\mathcal P_M\), the retained sum satisfies \(P_\theta(M)\gg Q^2\) for each fixed \(1/2\le\theta<1\).
\end{prop}
\begin{proof}
Here \(Q=|\mathcal P_M|\asymp M/\log M\). The kernel \(K_1\) has a positive minimum on \([-\log2,\log2]\), so Theorem~\ref{A} implies \(\J_*\gg\J_1\gg Q^2\). The diagonal and the error in Theorem~\ref{C} total \(o(Q^2)\), proving the assertion.
\end{proof}

Thus the two Frobenius classes and the exclusion of short relations alone cannot yield an upper bound of order \(M^{2\theta-1+o(1)}Q\) for unrestricted labels. The unresolved issue is cancellation for the phases in \eqref{weights} among the retained intersections. Even in the example \(\xi\), the reduction of \(\alpha_{\rm rot}\) at an auxiliary prime does not determine the phase of the generator of \(\pp\) at the two real embeddings.

\newcommand{\Bang}{B^{\mathrm{ang}}_{N,M}}
\section{Recovering the first harmonic from opposite angular windows}\label{angular}
The preceding estimates work for arbitrary real labels. We now
use that flexibility to change which input primes are paired. The
goal is to keep a signed interaction between disjoint sets of prime
angles and recover the norm of a sum over all the split primes.

We specialize to \(\xi\) and show how the comparison principle isolates one angular direction. For each split prime choose either prime above it and write \(\xi(\pp)=e^{it_p}\). Conjugation replaces \(t_p\) by \(-t_p\). Set
\[
 u_p=M^{-1/2}w(p/M)\log p,\qquad y_{n,p}=2u_p\cos(nt_p),\quad n\ge0 .
\]
Thus \(y_1\) is the label in \eqref{weights}. We will construct two real vectors supported where \(t_p\) is close to \(0\) and to \(\pi\), respectively. Their sum eliminates the first harmonic. The interaction between the two supports measures the size of their difference.

\subsection{A fixed change of the sampling law}

Return to $w$, $h_0$ and $\alpha=24/25$ from Section~\ref{wchoice}. We use the same
smoothing in the arithmetic experiment so that its density belongs
to the class of Theorem~\ref{mainprime}.

Replace \(\varphi\) by \(\varphi*h_0\) in both masses of \eqref{law}. This fixed enlargement of the support only changes constants in the difference and lattice estimates, the compact set in Lemma~\ref{arch}, and the choice of \(C\) in \eqref{norms}. Both unit shifts are unchanged. The autocorrelation in \eqref{star} now multiplies the density by \(|\widehat h_0|^2\). Write
\[
 v_\circ=v_*|\widehat h_0|^2,\qquad \|z\|_\circ^2=\J_{v_\circ}(z),
 \qquad k_\circ=\int_\R v_\circ(t)\dd t .
\]
By \eqref{tilt} the reciprocal density grows subexponentially, so \eqref{admissible} holds with \(F=L_K(s,\xi)\). This step explains the use of both spectral conditions. The new density gives a much smaller tail at logarithmic heights while retaining detection on every block.

Fix \(\sigma=83/100\). Let \(R_M\) be the sum in Theorem~\ref{C} with \(\theta=\sigma\), the new sampling law and the same rule of Definition~\ref{mask}. The argument just given and the proof of Theorem~\ref{C} yield, uniformly in real labels,
\begin{equation}\label{angulartransfer}
 \big|R_M(z)+k_\circ Q(z)-\|z\|_\circ^2\big|
       \ll M^{33/50}\log^3(2M)Q(z).
\end{equation}
We use this single arithmetic experiment even when testing a boundary larger than \(\sigma\).

\subsection{Selection of powers on a block}
We use the prime angles from the full block to choose a single filter. Only the final pairing is restricted to the two windows. The choice requires no zero locations and no estimate for the first harmonic.

Put \(L=\log N\), \(P=\lceil L^{23/20}\rceil\) and \(\Delta=L^{-1/10}\). Define a set using only powers \(2,\ldots,P\) by
\[
 \mathcal E_N=\{n:2\le n\le P,\ R_M(y_n)>M^{33/50}L^6
                         \text{ for some }M\in\B_N\}.
\]
\begin{lem}\label{sparse}
One has \(|\mathcal E_N|\ll L^{391/400}(\log L)^{C_0}\) for a fixed \(C_0\). For \(2\le n\le P\) outside this set, \(\|y_n\|_\circ\ll M^{33/100}L^3\) throughout the block.
\end{lem}
\begin{proof}
The second estimate follows from \eqref{angulartransfer} and \(Q(y_n)\ll\log M\) by Chebyshev's bound. Indeed the diagonal and the transfer error together cost \(O(M^{33/50}L^4)\), uniformly in \(n\), which is \(o(M^{33/50}L^6)\). Suppose \(L_K(s,\xi^n)\) has no nontrivial zero in \(\Re s\ge\sigma,\ |\Im s|\le P\). For \(|t|\le P/2\), the contour argument of Lemma~\ref{explicit} gives
\begin{equation}\label{uniformpowers}
 \left|\sum_p y_{n,p}(p/M)^{it}\right|
 \ll 1+\big(M^{\sigma-1/2}+\sqrt M e^{-c_2P^\alpha}\big)\log(2P).
\end{equation}
Indeed the archimedean shifts are \(\pm in\tau\) and the finite conductor is one. The unit-height count at ordinate \(T\) is \(O(\log(3+n+|T|))\) by the local partial fraction estimate. The two possible trivial zeros on the imaginary axis have bounded total multiplicity. The functional equation on the left line costs \(O(\log(3+n+|T|))\). For zeros above \(P\) in absolute height, their distance in ordinate from the probe is at least half their absolute height. Apply the Mellin decay just proved. Removing the other prime powers as in \eqref{split} costs \(O(1)\) after normalization, uniformly by unitarity.

For \(|t|>P/2\), integrate the trivial square bound \(O(M)\) against \(v_\circ\). Since \(P^\alpha\ge L^{138/125}\), both tails are negligible. Equations \eqref{uniformpowers} and \eqref{angulartransfer} exclude this \(n\) from \(\mathcal E_N\) for large \(N\), simultaneously for every scale.

We use the number-field density estimate of
\cite[Theorem 2.6]{KOPSZ}. For a fixed finite character $\mu$,
degree $d=2$, and $0\le\sigma\le1$, it gives
\[
 \sum_{|m|\le V} N(\sigma,V,\mu\lambda^m)
 \ll_\mu V^{(5d/2)(1-\sigma)}(\log V)^{C_0}\qquad(V\ge2).
\]
Here $N$ counts zeros with real part at least $\sigma$ and absolute
height at most $V$. We take $\mu=1$. The exponent is $5(1-\sigma)$
also for a real quadratic field. Here a generator of the angular characters on totally positive principal ideals is given by the period \(4\log(1+\sqrt2)\) of the logarithmic ratio. Explicitly
\[
 \lambda((b))=\operatorname{sgn}(\N_{K/\Q}b)\,|b/b'|^{i\tau/2},
 \qquad \xi=\lambda^2 .
\]
The sign cancels the change under the fundamental unit. Thus \(V=2P\) covers the indices \(2n\) and heights in question. The count is over one rectangle for the entire block. The exponent of \(L\) is \((23/20)5(1-\sigma)=391/400\).
This exponent counts exceptional indices. The other two exponents
measure size. The threshold \(M^{33/50}L^6\)
controls a square, so the norm outside the exceptional set costs
\(M^{33/100}L^3\).
\end{proof}

\subsection{A lower bound equivalent to a strip}
Let \(\mathcal H_N\) be the union of \(\{2,3,P\}\), \(\mathcal E_N\) and its two translates by \(\pm1\), intersected with \([2,P]\). On the circle of length \(2\pi\) use normalized Haar measure. Define
\begin{equation}\label{filter}
 a_n=\frac{|\widehat h_0(\Delta n)|^2}{|\widehat h_0(\Delta)|^2}\,
 n^2\prod_{j\in\mathcal H_N}\left(\frac{j^2-n^2}{j^2-1}\right)^2,\qquad
 \Phi(x)=\sum_{n\in\Z}a_ne^{inx}.
\end{equation}
For each center \(b\) put
\[
 Z_p(b)=\tfrac12u_p\{\Phi(t_p-b)+\Phi(-t_p-b)\},\qquad
 z=Z(0),\quad z'=Z(\pi).
\]
The definition is independent of the choice of prime above \(p\). Denote by
\[
 \Bang=\tfrac12\{R_M(z+z')-R_M(z)-R_M(z')\}
\]
the associated symmetric bilinear pairing. The index \(N\) records the choice of filter.

\begin{thm}[Opposite windows]\label{D}
The two labels \(z,z'\) are supported at angular distance at most \(\Delta\) from \(0\) and \(\pi\), respectively. Uniformly on the block,
\begin{align}
 \|z+z'\|_\circ^2&\le M^{33/50+o(1)},\label{addition}\\
 -2\Bang&=\|z\|_\circ^2+\|z'\|_\circ^2+O(M^{33/50+o(1)}).\label{opposite}
\end{align}
For \(83/100\le\theta<1\), one has \(\beta_\xi\le\theta\) if and only if along an unbounded sequence of starting points \(N\),
\begin{equation}\label{missing}
 \Bang\ge -M^{2\theta-1+o(1)} \qquad(M\in\B_N)
\end{equation}
uniformly, where \(\beta_\xi\) denotes the zero supremum for \(\xi\).
\end{thm}

\begin{proof}
The coefficients \(|\widehat h_0(\Delta n)|^2\) come from the difference of two independent variables of density \(h_0\), scaled by \(\Delta\) and reduced modulo \(2\pi\). This density is smooth and supported at distance at most \(\Delta\) from zero. The polynomial in \(n^2\) in \eqref{filter} acts by a polynomial in \(-\partial_x^2\), which preserves the support. Moreover \(a_0=0,\ a_{\pm1}=1,\ a_n\ge0\). Thus \(\Phi(x-y)\) is positive definite even though \(\Phi\) changes sign.

Up to \(P\) the logarithm of each nonzero coefficient is bounded above by \(O((1+|\mathcal H_N|)\log(2P))=o(L)\). Above \(P\) it is at most
\[
 O((1+|\mathcal H_N|)\log(2n))-c_3(\Delta n)^\alpha .
\]
At \(P\) the last power is at least \(L^{126/125}\), and \(n^\alpha/\log(2n)\) increases thereafter. Hence \(\sum_n a_n=M^{o(1)}\) and \(\sum_{n>P}a_n\ll_A M^{-A}\) for every fixed \(A>0\). In particular \(Q(Z(b))\le M^{o(1)}\).

Let \((C_t x)_p=\cos(t_p)x_p\). The exact expansion \(Z(b)=\sum_{n\ge1}a_n\cos(nb)y_n\) and the identity \(C_t y_n=(y_{n-1}+y_{n+1})/2\) give
\begin{equation}\label{reconstruct}
 \begin{aligned}
 \|Z(b)-\cos(b)y_1\|_\circ&\le M^{33/100+o(1)},\\
 \|C_t Z(b)-\tfrac12\cos(b)(y_0+y_2)\|_\circ&\le M^{33/100+o(1)} .
 \end{aligned}
\end{equation}
Indeed every surviving \(2\le n\le P\) has \(n-1,n,n+1\) in \([2,P]\) outside \(\mathcal E_N\). Apply Lemma~\ref{sparse} and the triangle inequality. The tail costs at most \(O(\sqrt M)\) per unit coefficient. Including the neighboring indices in \(\mathcal H_N\) is needed for the second estimate.

To see the sign of the interaction, write the sum and the difference as
\[
 s=(z+z')/2,\qquad d=(z-z')/2,\qquad
 \|s\|_\circ+\|d-y_1\|_\circ\le M^{33/100+o(1)} .
\]
The bound follows from \eqref{reconstruct} at \(0,\pi\) and gives \eqref{addition}. Disjoint supports give \(Q(s)=Q(d)\), so that the two diagonal terms cancel exactly. Polarization and \eqref{angulartransfer} give
\[
 -\Bang=R_M(d)-R_M(s)
           =\|d\|_\circ^2-\|s\|_\circ^2+O(M^{33/50+o(1)}).
\]
The parallelogram identity now gives \eqref{opposite}. More directly, use
\(|\sqrt{b_+}-\sqrt a|\le\sqrt{|b-a|}\) for \(a\ge0\) and the triangle inequality to obtain
\begin{equation}\label{rootbound}
 \boxed{\ \left|\sqrt{(-\Bang)_+}-\|y_1\|_\circ\right|\le M^{33/100+o(1)}.\ }
\end{equation}
Taking the square root first avoids a cross term of unknown size involving the first harmonic. Since \(\theta-1/2\ge33/100\), \eqref{missing} implies \(\|y_1\|_\circ\le M^{\theta-1/2+o(1)}\) on the selected blocks. Proposition~\ref{blockJ} with \(v_\circ\) gives \(\beta_\xi\le\theta\). Conversely, if \(\beta_\xi\le\theta\), apply Lemma~\ref{explicit} to \(y_1\) and use \eqref{rootbound} to obtain \eqref{missing}.

\end{proof}

\subsection{Why the original weights matter}\label{perturb}
Equation \eqref{opposite} bounds \(\Bang\) from above, whereas \eqref{missing} asks for a lower bound. The distinction persists under small positive changes to the weights. Freeze the filter and replace \(u_p\) by \(u_p(1\pm M^{-4/25}\cos t_p)\). Each surviving harmonic with \(2\le n\le P\) still has the bound of Lemma~\ref{sparse} up to an absolute factor, by the neighboring indices. The tail above \(P\) is still negligible by the coefficient sum. Yet for at least one choice of sign at each scale the resulting pairing is at most \(-c_4M^{17/25}\) for some \(c_4>0\).

Indeed \(y_0+y_2\) has nonnegative entries \(4u_p\cos^2t_p\) of sum asymptotic to \(\sqrt M\int w\), by the same prime ideal theorem as in \eqref{qu}. On \(|t|\le1\) the real part of \((p/M)^{it}\) is at least \(\cos(\log2)\). Thus \eqref{reconstruct} gives \(\|C_t z\|_\circ\gg\sqrt M\). The parallelogram identity gives
\[
 \max_\pm\|z\pm M^{-4/25}C_t z\|_\circ^2
 \ge M^{-8/25}\|C_t z\|_\circ^2\gg M^{17/25}.
\]
Both lines of \eqref{reconstruct} imply \eqref{addition} for the modified labels. The proof of \eqref{opposite} therefore still applies, giving the assertion since \(17/25>33/50\).

The modification preserves the prime locations and the positivity of the underlying weights. It changes the coefficients of the logarithmic derivative. Thus an argument that uses only these locations, positivity and the stated bounds for the surviving powers would apply to both signs and cannot prove the desired lower bound.

\subsection{Local selection of the angular filter}\label{cluster}
The choice of \(w\) in Section~\ref{wchoice} gives an interval
on which it is one. This lets us use \(\mathcal C_X=\{X\}\) in
Theorem~\ref{mainscale}. We also give the argument for
\(\mathcal C_X=\{X,rX,\ldots,r^{k-1}X\}\) with
\(k=\lceil\log 2/\log r\rceil\), using the same weight.

For \(M\in\mathcal C_X\), we may use the original filter of
Theorem~\ref{D} with \(N=X\). Alternatively, in the definition of
\(\mathcal E_X\) test only \(M\in\mathcal C_X\), retaining the same
\(P,\Delta\) and threshold. Denote either pairing by \(B_{X,M}\)
and put
\[
 A_X=\max_{M\in\mathcal C_X}(-B_{X,M})_+,\qquad
 Y_X=\max_{M\in\mathcal C_X}\|y_1(M)\|_\circ .
\]
In the second version every decision about the filter is local to
\(\mathcal C_X\). The exceptional set can only shrink. Every surviving
power used in \eqref{reconstruct} still satisfies its required estimate
at each tested scale. Thus the proof of \eqref{rootbound} gives
\begin{equation}\label{localroot}
              |\sqrt{A_X}-Y_X|\le X^{d_0+o(1)} .
\end{equation}

The proof of Theorem~\ref{mainscale} takes \eqref{localroot} as its only arithmetic
input from the two windows. To prove Theorem~\ref{mainscale} we must bound
\(Y_X\) from the linear sum and recover the adjacent samples from
\(Y_X\). These are the two directions of the next two sections.

\section{From a one-sided prime sum to the angular pairing}\label{triangle}
The first inequality in Theorem~\ref{mainscale} has a sign problem.
Twice differentiating \(P_\xi\) recovers the prime coefficients, but
after integration by parts the test changes sign. A bound on the
positive part alone could miss an arbitrarily deep negative excursion.
We first show that a nonnegative average controls the missing part.

Demb\'el\'e, Dieulefait, Freitas and Pacetti \cite[Section 2]{DDFP}
use a triangular weight in their input (G), alongside a two-sided
prime estimate. Their Artin deduction uses a finite quotient, and
their Remarks 6(b), 14 and 15 explain the limitation on infinite-order
unit twists and the conditional status of the inputs.
We use the shape of their first test at frequency zero. We do not
assume (G), or apply it to \(\xi\).

\subsection{The prime powers and the real axis}
For odd \(p\), the coefficient \(b_{p^j}/\log p\) is the trace of
the \(j\)-th power of a plane rotation by \(t_p\) at split primes,
and of a reflection at inert primes. In the latter case it is
\(1+(-1)^j\) since the prime ideal has norm \(p^2\).
Also \(b_{2^j}=\log2\) for \(j\ge1\). These identities specify
the coefficients at every power. They give no prime-sum bound
for this infinite-image system.

The next step needs the real-axis result of
\cite[Proposition 2.1]{Three}. A real growing exponential could
not be killed by a positive average. Here is a check for this
particular character. In the inverse transform of the completion
put $B(x)=K_{i\tau}(x)$, $x_0=\pi/\sqrt2$ and $x=x_0 e^t$ for
$t\ge0$. By \eqref{besselexact} its sign is the sign of
$\sum_{n\ge1}\lambda(n)B(nx)$. The first six coefficients are
$1,1,0,1,0,0$. Indeed the ramified prime has value one and
$3,5$ are inert.

For $y(v)=B(e^v)$ the equation is $y''=(e^{2v}-\tau^2)y$.
The decaying positive asymptotic therefore gives $B>0$ and
$B'<0$ back to $\tau$. From $\tau$ down to $x_0$ compare
$B(\tau e^{-u})$ with $B(\tau)\cos(\omega u)$, where
$\omega^2=\tau^2-x_0^2$. Up to a first zero the difference
has nonnegative forcing under $\partial_u^2+\omega^2$ and
positive initial derivative. Since
$x_0>2.221$ and $\tau<3.565$ give $\omega\log(\tau/x_0)<1.34$, the sine kernel is positive and
$B(x)>B(\tau)/5$ throughout this interval. For $x\ge6$,
$B''(x)\ge0.8^2B(x)$ gives $B'(x)\le-0.8B(x)$ by integration
from infinity. For $x_0\le x\le6$, we have $B(x)\ge B(6)/5$
by the cosine bound up to $\tau$ and monotonicity thereafter.
For $n\ge7$ the numerator is at most $B(6)e^{-0.8(nx-6)}$.
For $x\ge6$, integrate from $x$ itself to obtain
$B(nx)/B(x)\le e^{-0.8(n-1)x}\le e^{4.8-0.8nx_0}$.
Thus in both ranges, using $|\lambda(n)|\le n$,
\[
 \sum_{n\ge7}|\lambda(n)| B(nx)/B(x)
 \le5e^{4.8}\sum_{n\ge7}n e^{-0.8nx_0}<0.022 .
\]
Indeed $q=e^{-0.8x_0}<0.17$ and the series is
$q^7(7-6q)/(1-q)^2$. Both $2x,4x>\tau$, so $k(t)>0$ for $t\ge0$. In particular
$k(0)>0$, so $k(-t)=\epsilon_f k(t)$ forces $\epsilon_f=1$.
The bilateral transform has no real zero. For \(t\ge1\) we have the absolutely
convergent expansion
\begin{equation}\label{triangleexp}
     P_\xi(t)=-\sum_\lambda m_\lambda
                          \frac{e^{\lambda t}}{\lambda^2}+O_\xi(1+t).
\end{equation}
This is \eqref{fulltriangle} with $m_0=0$. We have already
seen how a positive average over a moving range removes all
nonreal offsets. For a fixed range it suffices here to remove the
offsets with real part greater than $d_0$. Their lower density
allows us to use a compactly supported probability measure.
\begin{lem}\label{masslemma}
There is a finite constant \(C_\xi\ge 1\) such that
\begin{equation}\label{localmass}
  \int_{-1}^1 |P_\xi(T+x)|\dd x\le 2L_+(T)+O_\xi(X^{d_0}).
\end{equation}
\end{lem}
\begin{proof}
We need a positive measure whose average kills every term growing
faster than \(e^{d_0t}\). Compare the compact averages in
\cite[Lemma 1]{BP} for summable reciprocal ordinates. Here
we keep an interval on which the resulting weight equals one. For each distinct offset \(\lambda=b+i\gamma\)
with \(b>d_0\) and \(\gamma>0\) put
\[
    l_\lambda=\pi/\gamma,\qquad
    \mu_\lambda=
        \frac{\delta_0+e^{-b l_\lambda}\delta_{l_\lambda}}
             {1+e^{-b l_\lambda}},
\]
where \(\delta_x\) denotes a point mass. Its exponential moment
vanishes at both \(\lambda\) and \(\bar\lambda\).
By the height bound \(O(V^{17/20}(\log V)^{C_0})\) through height \(V\ge2\) from \cite[Theorem 2.6]{KOPSZ},
\(\sum l_\lambda<\infty\) by partial summation. Put
\(C_\xi=1+\sum l_\lambda\).
The law \(\mu\) of the sum of independent variables of laws
\(\mu_\lambda\) is supported in \([0,C_\xi-1]\). It has all
the indicated zero moments, by conditioning on the corresponding
summand. The empty convolution is \(\delta_0\).

Define \(g=\mathbf 1_{[-C_\xi,1]}*\mu\).
Then \(0\le g\le1\), the support is in \([-C_\xi,C_\xi]\),
and \(g=1\) on \([-1,1]\). Integrating \eqref{triangleexp} gives
\[
       \left|\int_\R g(s)P_\xi(T+s)\dd s\right|\ll_\xi X^{d_0}.
\]
The terms with \(\Re\lambda\le d_0\) cost \(O_\xi(X^{d_0}\sum m_\lambda/|\lambda|^2)\),
and \(1+T\ll X^{d_0}\). Now integrate
\(|P_\xi|=2(P_\xi)_+-P_\xi\) against \(g\). Its support and its
value one on \([-1,1]\) give \eqref{localmass}.
\end{proof}

\subsection{Control of every frequency}
Fix \(M\in\mathcal C_X\), put \(a_M=\log(M/X)\) and let
\[
     f_t(x)=e^{(1/2+it)x}w(e^x),\qquad
     V_M(t)=\sum_p y_{1,p}(M)(p/M)^{it}.
\]
The distributional identity
\(P_\xi''=\sum b_n n^{-1/2}\delta_{\log n}\) gives
\begin{equation}\label{derivative}
 \int_\R P_\xi(T+x) f_t''(x-a_M)\dd x
       =M^{-1/2}\sum_{n\ge2} b_n w(n/M)(n/M)^{it}.
\end{equation}
Indeed \(n^{-1/2}e^{(\log n-\log M)/2}=M^{-1/2}\).
The right side is \(V_M(t)+O(1)\) uniformly in \(t\) by
\eqref{split}. On the left, \(0\le a_M<\log 2\), so the
translated support lies inside \([-1,1]\), and
\(\|f_t''\|_\infty\ll_w (1+|t|)^2\).
By Lemma~\ref{masslemma},
\[
        |V_M(t)|\ll (1+|t|)^2(L_+(T)+X^{d_0}).
\]
This polynomial loss in frequency is harmless.
The fourth moment of \(v_\circ\) is finite by \eqref{tilt}.
Consequently
\begin{equation}\label{yu}
 Y_X\ll L_+(T)+X^{d_0}.
\end{equation}
Together with \eqref{localroot} this proves \eqref{firstarrow}.
The bound is uniform in the higher harmonics used to select the filter,
since they have already been accounted for in \eqref{localroot}.

The length in Lemma~\ref{masslemma} depends on unknown zeros. One
may use \(\log\log(T+3)\) instead of \(C_\xi\) in the positive-mass
test. This eventually enlarges the interval, and the upper estimate
from \eqref{triangleexp} below changes by only \(X^{o(1)}\).

\subsection{Removing the earlier prime powers}\label{sec:hinge}
There is a local expression for the positive mass itself. Put \(C=C_\xi\),
\(a_n=b_n/\sqrt n\), \(x_n=\log(n/X)\). Take independent \(V,V'\)
of law \(\mu\) from Lemma~\ref{masslemma} and an independent uniform
\(Z\) on \([-1/2,1/2]\). Write
\[
 U=V-V'+Z,\qquad k(x)=\E(U-x)_+-(-x)_+,\qquad c_U=\E U^2/2.
\]
The added uniform variable keeps \(c_U>0\) even for an empty convolution.
For \(0<h\le1\) define the following quantities, with \(h\) independent
of the mesh in Section~\ref{bridge}:
\[
 S_h(s)=\frac1h\sum_{\substack{p\ {\rm split}\\ |x_p-s|\le h/2}}a_p,
 \qquad D_h=\int_{-2C}^{2C}(-S_h(s))_+\dd s .
\]
\begin{prop}\label{hinge}
Let \(f\) range over measurable functions supported on \([-C,C]\)
with \(0\le f\le1\), and put \(W_f=k*f\). Then
\begin{align}
 L_+(T)&=\sup_f\left(-\sum_{p\ {\rm split}} a_p W_f(x_p)\right)
                +O_\xi(X^{d_0}),\label{dualhinge}\\
 \sqrt{A_X}&\ll D_h+X^{d_0+o(1)}+\sqrt X\,h^2 .\label{directhinge}
\end{align}
The constants are uniform in \(h\).
\end{prop}
\begin{proof}
We have \(\E U=0\), \(|U|\le C-1/2\) and \(\E e^{\lambda U}=0\)
whenever \(\Re\lambda>d_0\), by conditioning on the corresponding
summand of \(V\). Thus \eqref{triangleexp} gives
\(P_U(t):=\E P_\xi(t+U)\ll X^{d_0}\) for \(t=T+O_\xi(1)\).
Termwise subtraction in the original finite sum gives exactly
\[
 P_\xi(T+s)=P_U(T+s)-\sum_n a_n k(x_n-s).
\]
Indeed symmetry gives \(k(x)=\tfrac12\E(|U|-|x|)_+\).
In particular \(k\ge0\), its integral is \(c_U\), and it vanishes
outside \([-C,C]\). Centering removes the affine contribution of
every earlier term. On any fixed bounded range of \(x_n\), the
absolute sum of the omitted coefficients is \(O_\xi(1)\) when we
keep only split primes to the first power. For squares this follows
from Chebyshev's bound, and higher powers cost
\(O_\xi(X^{-1/6}\log^2 X)\), with ramification handled separately.
Integrate against \(f\) and take the supremum. The indicator of
\(P_\xi(T+s)>0\) on the interval attains the original supremum.
All errors are uniform before optimization, proving \eqref{dualhinge}.

We have \(0\le W_f\le c_U\) with support in \([-2C,2C]\).
Distributionally \(W_f''=\mathcal L(U)*f-f\), of absolute value at
most one. Hence the continuous representative has Lipschitz derivative
and its centered average of width \(h\) differs from it by at most
\(h^2/24\). Chebyshev's bound on the enlarged support gives
\[
 -\sum_p a_p W_f(x_p)=-\int W_f(s)S_h(s)\dd s+O(\sqrt X\,h^2)
                    \le c_U D_h+O(\sqrt X\,h^2),
\]
where the sum is over split primes. Now apply \eqref{yu} and
\eqref{localroot} to obtain \eqref{directhinge}.
\end{proof}
At \(h=X^{-17/200}\) the last error in \eqref{directhinge}
is \(X^{d_0}\), the resolution of the angular comparison.
For \(h=\exp(-\sqrt T)\) it has exponent \(1/2+o(1)\).
The latter width requires a different argument.

\section{From the angular pairing to adjacent samples}\label{bridge}
The first inequality of Theorem~\ref{mainscale} used an upper bound on the
Fourier density at large frequencies. We now need a lower bound.
Our test has to fit inside the observed interval of norms and still
separate the zeros that can contribute above \(X^{d_0}\). The device
is to translate a fixed smooth test by a succession of small steps.
The number of steps is governed by zero density. Their total length
tends to zero.

We will prove
\begin{equation}\label{valuecomp}
 \max_{|s|\le (J+1)h}|U_0(T+s)|
    \le \exp(O(T^{89/100}))(Y_X+X^{d_0}).
\end{equation}
\subsection{A test confined to the measured scales}
For the general cluster choose a closed interval \(I\) of positive
length inside \((-\log r,0)\). On \(I\) the partition of unity reduces to
\[
                 \sum_{M\in\mathcal C_X} w(Xe^x/M)=1.
\]
Indeed the preceding scale is already below \(Xe^x\), and the first
omitted larger scale is at least \(2X\). In the one-scale case take
\(I\) inside the constant part instead. In either case we use only
\(I\subset(-\log 2,0)\).

Choose a smooth density \(f_0\) supported strictly inside \(I\), with
bilateral transform \(G(z)=\int f_0(x)e^{zx}\dd x\), such that
\begin{equation}\label{testdecay}
 e^{-C(1+|y|)^{49/50}}\le |G(x+iy)|
        \le C e^{-c(1+|y|)^{49/50}}\qquad(-1/2\le x\le2).
\end{equation}
Use the independent variables of \eqref{tilt} with lengths
\(b_j=c'j^{-50/49}\), translating the sum into \(I\) and taking
\(c'\) small. Each factor is
\((e^{1+b_j z}-1)/((e-1)(1+b_jz))\).
Relative to its positive real value at \(x\), its modulus is at
least \((1+(b_j y/(1+b_jx))^2)^{-1/2}\).
The product of the real values stays bounded above and below.
The logarithmic sum and the count of factors with \(b_j|y|\)
in a fixed large interval, as in \eqref{tilt}, now give both bounds.

For a real \(u\) small enough to keep the translated support inside \(I\), put
\[
       S(u)=X^{-1/2}\sum_{n\ge2} b_n f_0(\log(n/X)-u).
\]
First,
\begin{equation}\label{locals}
                   |S(u)|\ll 1+Y_X.
\end{equation}
The nonsplit terms and higher powers cost \(O(1)\) as in \eqref{split}.
For the split primes insert the finite partition above. At scale \(M\)
the resulting label is \(y_1(M)\) multiplied by \(\sqrt{M/X}\) and
tested against a translate of \(f_0\) in the logarithmic coordinate.
Fourier inversion and Cauchy--Schwarz cost at most a constant times
\[
 \left(\int_\R |\widehat f_0(t)|^2/v_\circ(t)\dd t\right)^{1/2}<\infty
\]
by the lower bound of Theorem~\ref{A}, \eqref{tilt} and \(49/50>24/25\).

Second, let \(R=T^{26/25}\) and let \(\mathcal Z\) consist of the
distinct \(\rho\) with \(\Re\rho>83/100\), \(|\Im\rho|\le R\).
By the degree-two density estimate used in Lemma~\ref{sparse},
\begin{equation}\label{nodecount}
 n_0=\#\mathcal Z\ll R^{17/20}(\log R)^{C_0}
                \ll T^{221/250}(\log T)^{C_0}.
\end{equation}
In particular \(n_0/R=o(1)\). Mellin inversion gives, uniformly for
\(0\le u\le n_0/R\),
\begin{equation}\label{localexp}
 S(u)=-\sum_{\rho\in\mathcal Z}m_{\rho-1/2}X^{\rho-1/2}
                              G(\rho)e^{u\rho}+O(X^{d_0}).
\end{equation}
Indeed the contour of Lemma~\ref{explicit} now carries the multiplier
\(X^{z-1/2}G(z)e^{uz}\). In the shift to \(\Re z=-1/2\) the trivial
zeros cost \(O(X^{-1/2})\), and the two real Gamma derivatives and
the reflected Euler series on the new line cost \(O(X^{-1})\).
The unit-height count and \eqref{testdecay} bound the zeros on the
left of the cutoff by \(O(X^{d_0})\). Above height \(R\) we have
\(O(X^{1/2}e^{-c'R^{49/50}})\), negligible since
\(R^{49/50}=T^{637/625}\). The constants do not depend on the
locations of the selected zeros.

\subsection{Interpolation without a separation hypothesis}
To recover \(U_0(T+s)\) from \eqref{localexp}, prescribe the values
\[
       F_s(z)=\frac{D_0(z-1/2)e^{s(z-1/2)}}{G(z)}
\]
at the selected zeros. On the rectangle
\(\Omega=[3/4,5/4]+i[-R-1,R+1]\) the function is holomorphic and
\(\sup_\Omega |F_s|\ll e^{|s|}\). In fact the double exponential
in \(D_0\) dominates the reciprocal loss in \eqref{testdecay}.

The map \(z\mapsto e^{z/R}\) is injective on this rectangle for
large \(R\). Its image has boundary \(\Gamma_R\) of bounded length,
and each node \(x_\rho=e^{\rho/R}\) lies at distance at least \(c/R\)
from that boundary. This follows by scaling the rectangle by \(1/R\)
and using the positive lower bound for \(|(e^w-1)/w|\) on the compact
set of possible differences, with the removable value at zero.
Let \(P(x)=\prod_{\rho\in\mathcal Z}(x-x_\rho)\).
Orient the boundary positively. The polynomial
\begin{equation}\label{contourpoly}
 Q_s(x)=\frac1{2\pi i}\int_{\Gamma_R} F_s(R\log\zeta)
        \frac{P(\zeta)-P(x)}{(\zeta-x)P(\zeta)}\dd\zeta
            =\sum_{k<n_0}q_k x^k
\end{equation}
uses the inverse branch on this image. At every node the integrand
reduces to the Cauchy kernel times the prescribed function.
The numerator divided by \(\zeta-x\) has coefficient sum in absolute
value at most \(C^{n_0}\), by telescoping the two products. Also
\(|P(\zeta)|\ge(c/R)^{n_0}\) on the contour. Thus
\[
     \sum |q_k|\ll e^{|s|}(CR)^{n_0}
                   \le \exp(O(T^{89/100}))
        \qquad (|s|\le(J+1)h).
\]
This estimate involves no inverse distances between zeros. For an
empty set of nodes take \(Q_s=0\).

Multiplying \eqref{localexp} at \(u=k/R\) by \(-q_k\) and summing
reproduces exactly the selected terms of \(U_0(T+s)\). The other
terms of \(U_0\) cost \(O(X^{d_0}e^{|s|})\) by the same unit-height
count and double exponential decay. All the translated tests stay
inside \(I\). Equation \eqref{locals} proves \eqref{valuecomp}.
The elementary inequality \((a^2-bc)_+\le 2\max(|a|,|b|,|c|)^2\)
and \eqref{localroot} prove \eqref{triplecomp}.

\subsection{The common growth exponent}\label{growthdirect}
\noindent\textit{Proof of Theorem~\ref{mainscale}.}
We first prove the angular rate without adjacent samples.
The middle estimate in \eqref{qu}, applied with
$v=v_\circ$ to each $M\in\mathcal C_X$, gives
$Y_X\ll X^{\beta_\xi-1/2}$ since $M\asymp X$. The reverse bound in the exponent
is needed only above $d_0$.
Fix any \(\rho_0\) with \(\Re\rho_0>83/100\). For large \(X\) it is
among the nodes. Use
\[
       \prod_{\rho\in\mathcal Z\setminus\{\rho_0\}}
           \frac{x-x_\rho}{x_{\rho_0}-x_\rho}
\]
in place of \(Q_s\). The fixed zero has positive distance from the
remaining distinct zeros by discreteness. Its polynomial therefore
costs at most \((C_{\rho_0} R)^{n_0}=X^{o(1)}\).
By \eqref{locals} and \eqref{localexp},
\[
 m_{\rho_0-1/2}|G(\rho_0)|X^{\Re\rho_0-1/2}
                    \le X^{o(1)}(Y_X+X^{d_0}).
\]
The left coefficient is nonzero. Take the supremum over fixed
zeros and use \eqref{localroot} to prove \eqref{tworates} for
$\sqrt{A_X}$. No zero positions enter the observed pairing.
For $L_+(T)$ the lower rate follows from \eqref{yu} and the upper
rate from \eqref{triangleexp}, which gives
$L_+(T)\ll_\xi 1+T+X^{\beta_\xi-1/2}$.
Only the rate for $\sqrt{\mathcal T(X)}$ uses
\cite[Theorem B]{Three}. This completes the proof.
\hfill\(\square\)

In particular the middle row of the table in Section~\ref{onescale}
takes the following form on an unbounded sequence of \(X=r^l\).
\begin{equation}\label{few}
        B_{X,M}\ge-X^{2\theta-1+o(1)}
                      \qquad (M\in\mathcal C_X).
\end{equation}
This applies for every fixed \(83/100\le\theta<1\).
While Theorem~\ref{C} gives a block criterion down to the critical
line, the recovery error in \eqref{localroot} limits the present local
criterion to \(\theta\ge83/100\).

\addtocontents{toc}{\protect\readpart{III. Restricting the prime pairs}}
\section{Where the remaining cancellation must occur}\label{near}
For a weight with a constant interval, \eqref{few} asks about a single
matrix at scale \(X\). Can we locate the part of that matrix which
might make the pairing too negative? We first show that any one
sufficiently short interval of logarithmic norm ratios can be deleted.
Write \(R_M(y)=\sum_{p,q}A_{pq}y_p y_q\) with
\(A\) real symmetric. Hence \(B_{X,M}=\sum A_{pq}z_p z'_q\).
For an interval \(I'\) let \(B_{X,M}[I']\) restrict this last sum to
\(\log(p/q)\in I'\). The order of the two arguments is fixed.

We will use the following entrywise form of the arithmetic comparison.
For distinct $p,q$, including the two choices of angular filter,
\begin{equation}\label{entv3}
 A_{pq}=K_\circ(\log(p/q))+O(M^{-17/50}\log^3(2M)).
\end{equation}
Indeed Proposition~\ref{log} and Lemma~\ref{arch} are pointwise in
the two prime indices. In the proof of Theorem~\ref{C}, before
summing over indices, the exceptional primes on each dyadic piece
cost $O(L^{-1/2}+M^2/A^2)$ for a fixed pair. With
$A=M^{2-83/100}$ and $L\ge U/2$ this is $O(M^{-17/50})$.
The same estimates hold for the enlarged sampling law in
Section~\ref{angular}. Symmetrizing gives \eqref{entv3}.
An operator norm estimate alone would not give this precision.

\paragraph{The half-plane input.}
Here and in the rest of the paper we mark the uses of the
following bound by (H). For the indicated integers $n$ and
primitive Dirichlet characters $\chi$ of odd conductor, assume
\[
 0<\Re\rho<1,\quad L_K(\rho,\xi^n(\chi\circ\N))=0
 \quad\Longrightarrow\quad \Re\rho\le B_{\rm sh}=0.8475127441296088 .
 \tag{H}
\]
The bound is at every height, with no change in the boundary as
the conductor or $n$ varies. We assume the conclusion stated in
\cite[Theorem 1.1(1)]{Liu} for unitary characters of $K$. The inputs
listed in \cite[\S1.2]{Liu} include the finite-order theorem,
cubic and sextic transformation formulas, a quadratic large sieve,
and the generator, reciprocity and moment estimates specified there.
We use the stated conclusion without reproducing those arguments.
At $n=0$ the finite-order theorem \cite[Corollary 1.2]{FiniteERH}
already suffices. A pole of the trivial character is retained.
With (H) the angular test still has content for
$83/100\le\theta<B_{\rm sh}$.

\begin{prop}[Short intervals in the arithmetic pairing]\label{Fnew}
Uniformly in the centre of \(I'\), either filter of Section~\ref{cluster}
satisfies
\begin{equation}\label{distance}
        |B_{X,M}[I']|\le M^{33/50+o(1)}
         \qquad (|I'|\le 2M^{-17/50}).
\end{equation}
With \cite[Theorem A]{L} and (H) for the untwisted powers
$1\le n\le P$, the same holds for \(|I'|\le2M^{-2/25}\).
Under the same additional inputs, for $1/8\le a\le2/5$ we have
\begin{equation}\label{sameinterval}
 |B_{X,M}[I']|\le M^{2/3-a/6+o(1)}
              \qquad(|I'|\le2M^{-a}).
\end{equation}
Thus one may omit the interval of \eqref{distance} in \eqref{few}.
\end{prop}

\begin{proof}
Set $\delta=M^{-a}$ with $0<a\le2/5$. There are $O(1+M\delta)$
entries per row, even for shorter intervals. By \eqref{entv3},
$|A_{pq}|\ll1$ off the diagonal. The filter \eqref{filter}
gives $|z_p|+|z'_p|\le M^{-1/2+o(1)}$. Counting alone therefore
gives $M^{1-a+o(1)}$, which proves \eqref{distance} at $a=17/50$.
For the longer intervals the kernel must be estimated more
carefully. The cost of the arithmetic remainder is
\begin{equation}\label{localdebit}
             O(M^{33/50-a+o(1)}).
\end{equation}
The diagonal is absent by disjoint support. For the kernel term,
smooth the interval by convolution with a smooth probability density
of radius $M^{-2}$. At most $O(1)$ entries per row change at either
edge, costing $M^{o(1)}$. The absolute Fourier transform is at most
$C_D\min(\delta,|t|^{-1})(1+M^{-2}|t|)^{-D}$ for any fixed $D$.

For a label \(b\) write
\(V_b(t)=\sum_p b_p(p/M)^{it}\). We give the mean squares used to
bound the smoothed kernel. In expanding either window it suffices to
keep \(1\le n\le P\) in \eqref{filter}. The sum of absolute coefficients
is \(M^{o(1)}\), and the remainder is smaller than every negative
power of \(M\), even after trivial summation. For these harmonics the
Mellin shift in Lemma~\ref{explicit}, with the shifts \(\pm in\tau\),
gives for any fixed \(D>2\)
\[
 |V_{y_n}(t)|\ll_D 1+M^{-1}\log(3+n+|t|)
    +\sum_{\rho_n} M^{\Re\rho_n-1/2}
                   (1+|t+\Im\rho_n|)^{-D}.
\]
Here zeros of \(L_K(s,\xi^n)\) are counted with multiplicity. The
constant term pays for all omitted prime powers and the two trivial
zeros. There is no pole since \(n\ne0\).

Take \(1\le Y\le M^3\). For a group
\(\sigma\le\Re\rho_n\le\sigma'\) its contribution to the integrated
square over \([-Y,Y]\) is at most
\begin{equation}\label{group}
 M^{2\sigma'-1+o(1)}Y^{\kappa+o(1)}
\end{equation}
if the count through height \(V\ge1\) is
\(\ll M^{o(1)}V^\kappa\) up to logarithms.
Indeed weighted Cauchy--Schwarz costs the local count
\(O(\log(3+n+|t|))\). Each remaining weight integrates to \(O(1)\)
up to height \(2Y\) and \(O_D(Y|\Im\rho_n|^{-D})\) above it.
Dyadic summation proves \eqref{group}. When a counting result needs height at least \(P\), replace a
height \(V\) by \(\max(V,2P)\) at a cost of only logarithms
since \(P=(\log M)^{O(1)}\).
The estimate passes to \(z,z'\) by the triangle inequality in
\(L^2\), using a fixed finite partition in real part.

Inserting the density of \(K\) translates the two Fourier sums by
a common real frequency \(u\). On \(|t|\le Y\), use the bound with
\(Y+|u|\) in place of \(Y\) and integrate against \(v_\circ(u)\).
All polynomial moments are finite by \eqref{tilt}, and the region
\(|u|>M^2\) is negligible by the trivial bound. Equivalently one can
truncate both \(|u|\) and \(|t|\) at \(2M^2\) and \(M^3/2\),
respectively, with arbitrarily small power errors by taking \(D\)
large. Thus Cauchy--Schwarz between the two labels and dyadic
summation in \(t\) replace \(Y^\kappa\) in \eqref{group} by
\(\delta^{1-\kappa}M^{o(1)}\), for \(0\le\kappa\le1\). Indeed, for dyadic \(Y\ge1\),
\[
 \sum_Y \min(\delta,Y^{-1})(1+Y/M^2)^{-D}Y^\kappa
       \ll \delta^{1-\kappa}\log(2M)
\]
by splitting at \(\delta^{-1}\) and \(M^2\). The range \(|t|\le1\)
costs \(O(\delta)\) times the unit mean square.
Different groups in a product are controlled by the largest of the
resulting squared bounds.

For \(\Re\rho_n\le4/5\) take the elementary exponent \(\kappa=1\).
Above \(4/5\) divide into intervals of width at most \(\varepsilon\).
By \cite[Theorem 2.6]{KOPSZ} take \(\kappa=5(1-\sigma)\).
The exponent for each group is at most
\[
          2\sigma-1-a(5\sigma-4)+2\varepsilon+o(1).
\]
For \(a=17/50\) the maximum on \([4/5,1]\) occurs at \(1\)
and equals \(33/50\) before the losses. Let \(\varepsilon\)
tend to zero after taking the upper limit in \(M\).

For the longer intervals write $B=B_{\rm sh}$ in (H).
Thus $\Re\rho_n\le B$ for every $1\le n\le P$ at every height. These are unitary Hecke
characters. Use $\kappa=1$ up to $19/23$.
From $19/23$ to $5/6$ use $\kappa=2/3$ by the first estimate
of \cite[Theorem A]{L}. Its second term costs only logarithms
since the height exponent is nonpositive. Starting at $5/6$ the
second estimate of that theorem gives $\kappa=6/11$. Indeed, for
$V'=\max(V,2P)$, the term $(PV')^{3/10}$ is
$\ll V^{6/11}M^{o(1)}$ since $P$ is polylogarithmic.
For $a=2/25$ the three exponents are at most
\[
       \frac{15}{23},\qquad \frac23-\frac2{75},\qquad
       2B-1-\frac{2}{25}\frac5{11}<0.659 .
\]
The transfer error \eqref{localdebit} is smaller.
To see \eqref{sameinterval}, for each real-part group use the
smaller of the available counting exponents $\kappa$.
At $a=1/8$ the groups up to $4/5$ cost exponent $3/5$.
From $4/5$ to $19/23$ the linear bound from \cite{KOPSZ} is
largest at $19/23$. The three upper bounds starting at $4/5$ are
\[
 \frac{15}{23}-\frac{3}{8\cdot23},\qquad
 \frac23-\frac1{24},\qquad
 2B-1-\frac5{88}.
\]
All are strictly below $31/48=2/3-1/48$.
At $a=2/5$ the bound from \cite{KOPSZ} is $3/5$ throughout.
For each fixed group the exponent $2\sigma-1-a(1-\kappa)$ is
affine in $a$. Interpolate the two endpoints with the same minimum
$\kappa$ and then let the group width tend to zero. The error
\eqref{localdebit} fits throughout.
This proves \eqref{distance} and its conditional extension.
Since \(33/50\le 2\theta-1\), adding or removing this contribution
leaves \eqref{few} equivalent at the stated precision.
\end{proof}

For instance, centring the deleted interval at zero reduces the
middle row of the table in Section~\ref{onescale} to
\[
  \sum_{\substack{p,q\in\mathcal P_X\\
         X^{-17/50}<|\log(p/q)|<\log 2}}
          A_{pq}z_p z'_q\ \ge -X^{2\theta-1+o(1)}
\]
on some unbounded sequence of \(X=r^l\). These are the original
arithmetic entries. Summing the absolute estimates over many
small intervals costs more than the saving. On the full interval
the low frequencies lose the factor \(\delta^{1-\kappa}\).
Even with the stated half-plane input the resulting bound
is \(X^{2B-1+o(1)}\).
\subsection{The arithmetic left in the middle range}
The remaining sum involves the norm and the angle of the same prime. Their dependence can be written explicitly.
Since \(\Z[\sqrt2]\) is norm Euclidean and \(1+\sqrt2\) has norm \(-1\), a split prime has a totally positive generator \(a_0+b_0\sqrt2\). Conjugating and multiplying by powers of the totally positive unit \((1+\sqrt2)^2\) gives a representative with
\[
 p=a_0^2-2b_0^2,\qquad 0<2b_0<a_0,\qquad
 t_p=2\tau\artanh(\sqrt2\,b_0/a_0)\pmod{2\pi}.
\]
Indeed the unit changes the logarithm of the ratio by \(4\log(1+\sqrt2)\), and conjugation changes its sign. The displayed angle increases from zero to \(2\pi\) as the slope runs from zero to \(1/2\). Thus the first window uses slopes within \(O(\Delta)\) of either endpoint, the second slopes within \(O(\Delta)\) of \(1-1/\sqrt2\). Can one use the simultaneous norm equation and the exact logarithmic weights to compare the two sets of prime pairs? Section~\ref{perturb} shows why estimates stable under the indicated change of weights fall short.

\section{A shrinking interval and the pairs it retains}\label{sec:short}
We now work with the first angular harmonic alone. The two angular
filters and the divisibility weights will reappear in the comparison
at the end of the section. Keep the notation of Section~\ref{sec:hinge}
and set
\[
 \omega=T^{-13/100},\qquad E_h=\int_{-\omega}^{\omega} S_h(s)^2\dd s .
\]
The interval of integration shrinks for \(E_h\) only. The signed
deficit \(D_h\) uses its original fixed interval.

\begin{thm}[Shrinking interval]\label{shortgrowth}
Suppose \(0<h=h_X\le1\) and \(\log(1/h)=o(T)\).
For each \(V_X=D_h,\sqrt{E_h}\) one has
\begin{equation}\label{shortlimit}
 \lim_{l\to\infty}\frac{\log(X^{d_0}+V_X)}{T}
              =\max(d_0,\beta_\xi-1/2).
\end{equation}
In particular \(X^{2d_0}+E_h=(X^{2d_0}+A_X)X^{o(1)}\)
at the same scales.
\end{thm}

\begin{proof}
\smallskip\noindent\textit{Upper bounds at sharp endpoints.}
Put \(b_*=\beta_\xi-1/2\ge0\). Uniformly for \(t=T+O_\xi(1)\),
both one-sided derivatives of \(P_\xi\) are \(O(X^{b_*}(1+T)^2)\).
This follows from \eqref{fulltriangle}. In fact $S_h(s)=Q_h(T+s)$
for the dihedral form at large $T$. Its all-powers version
$S_h^*(s)$ is the difference of a right and a left derivative
at $T+s\pm h/2$, divided by $h$. By \eqref{powerdyad} the removed
powers cost $O(1/h)$ pointwise and $O(1)$ in $L^1$ over a fixed
interval. Both upper bounds follow, since $\log(1/h)=o(T)$.
\smallskip\noindent\textit{Recovering a signed average.}
Let \(g_1(s)=\E{\bf1}_{[-C,C]}(s-U)\). It is supported in
\([-2C,2C]\), takes values in \([0,1]\) and equals one on
\([-1/2,1/2]\). Integrating the derivative difference just used gives
\[
 h\int g_1(s) S_h^*(s)\dd s
 =\left[P_U(T+s+h/2)-P_U(T+s-h/2)\right]_{s=-C}^{C}
 \ll X^{d_0}.
\]
Consequently \(\int_{-1/2}^{1/2}|S_h|\le2D_h+O(1+X^{d_0}/h)\),
by \(|v|=2(-v)_++v\). This step restores the sign information lost
on taking a square.

Choose a smooth probability density \(\phi\) supported in
\([-1/4,1/4]\) by rescaling and translating the construction in
\eqref{testdecay}. Its transform \(\Phi(z)=\int\phi(x)e^{zx}\dd x\)
satisfies \(|\Phi(z)|\ll\exp(-c|\Im z|^{49/50})\) for
\(|\Re z|\le1/2\). Set \(\phi_\omega(x)=\omega^{-1}\phi(x/\omega)\).
For \(0\le u\le\omega/2\) the test is inside \([-\omega,\omega]\).
Write \(M(u)=\int\phi_\omega(s-u)S_h^*(s)\dd s\).
The preceding bound and Cauchy--Schwarz give separately
\begin{equation}\label{twotests}
 |M(u)|
 \ll \min\left\{\frac{1+D_h+X^{d_0}/h}{\omega},
                  \frac{\sqrt{E_h}}{\sqrt\omega}+\frac1\omega\right\}.
\end{equation}

\smallskip\noindent\textit{Isolating a fixed zero.}
Take \(R=T^{29/25}\), and let \(\mathcal Z_1\) consist of the distinct
offsets with \(\Re\lambda>d_0,\ |\Im\lambda|\le R\). Put
\(H_h(z)=\sinh(hz/2)/(hz/2)\), with the removable value one.
Testing the second distributional derivative of \eqref{triangleexp}
against the convolution of the translated density and the normalized
box gives, uniformly over these translates,
\begin{equation}\label{movingexp}
 M(u)=-\sum_{\lambda\in\mathcal Z_1}
 m_\lambda X^\lambda \Phi(\omega\lambda)H_h(\lambda)e^{u\lambda}
                    +O(X^{d_0+o(1)}).
\end{equation}
The sign follows by cancelling the two derivatives against
\(\lambda^{-2}\). The affine term vanishes. Moving the derivatives
onto the density costs \(O(\omega^{-2})\) in \(L^1\), so the remaining
contour and trivial zeros cost \(O(\omega^{-2}X^{-1/2})\).
Throughout the zero strip \(|H_h|\le e^{1/4}\). The unit-height count
and transform decay bound the low real parts by \(X^{d_0}\) times
a power of \(T\). The high tail is negligible since
\((\omega R)^{49/50}=T^{5047/5000}\).

By the density estimate in \eqref{nodecount} the number \(n\) of
nodes is at most \(T^{493/500+o(1)}\). Thus \(n/R=o(\omega)\)
and \(n\log R=o(T)\). Fix any \(\lambda_0\) with
\(\Re\lambda_0>d_0\). For all large \(X\) it occurs among the nodes.
With \(z_\lambda=e^{\lambda/R}\) use the coefficients of
\[
 \prod_{\lambda\in\mathcal Z_1\setminus\{\lambda_0\}}
       \frac{z-z_\lambda}{z_{\lambda_0}-z_\lambda}
\]
to combine \(M(j/R)\), \(0\le j<n\). All translates are allowed.
Each denominator is \(\gg_{\lambda_0}1/R\) by discreteness and
\(|\Im(\lambda-\lambda_0)|/R\le2\), as in Section~\ref{bridge}.
The coefficient norm is at most \((C_{\lambda_0}R)^n=X^{o(1)}\).
Also \(\Phi(\omega\lambda_0)\to1\) and
\(\inf_{0\le h\le1}|H_h(\lambda_0)|>0\) by compactness and
\(\Re\lambda_0>0\). Equations \eqref{twotests} and \eqref{movingexp}
give \(X^{\Re\lambda_0}\le X^{o(1)}(X^{d_0}+V_X)\) for either
observation. Take the lower limit first and then the supremum over
fixed zeros. If there are none beyond the cutoff the floor suffices.
This proves \eqref{shortlimit}. Subtract twice \eqref{tworates}
for \(\sqrt{A_X}\) from twice \eqref{shortlimit} for \(\sqrt{E_h}\),
using \(u^2+v^2\le(u+v)^2\le2(u^2+v^2)\) for \(u,v\ge0\).
This proves the last assertion.
\end{proof}

\subsection{A relative saving on a moving interval}
From now on let \(h=e^{-\sqrt T}\), and put \(I_p=[x_p-h/2,x_p+h/2]\).
Expanding before taking absolute values gives the ordered sum
\begin{equation}\label{boxpairs}
 E_h=\sum_{p,q\ {\rm split}} a_pa_q\,\mathcal W(p,q),\qquad
 \mathcal W(p,q)=h^{-2}\big|[-\omega,\omega]\cap I_p\cap I_q\big|.
\end{equation}
The bars denote length. Both endpoints matter near the boundary.
The support requires \(|x_p|,|x_q|\le\omega+h/2\) and
\(|\log(p/q)|<h\) for a nonzero contribution. In particular
\(p,q=X(1+O(\omega))\). Both conjugate terms occur, since
\[
 a_pa_q=\frac{2\log p\log q}{\sqrt{pq}}
         \{\cos(t_p-t_q)+\cos(t_p+t_q)\}.
\]
For an interval \(J'\) let \(E_h[J']\) denote the signed subsum with
\(\log(p/q)\in J'\).

\begin{thm}[Relative deletion]\label{reldel}
Fix \(83/100\le\theta<1\) and \(0<a\le2/5\).
Write \(Q=X^{2\theta-1}\), \(\delta=X^{-a}\) and \(\nu=a(5\theta-4)\).
Uniformly over intervals of length at most \(2\delta\),
\begin{equation}\label{relbound}
                  |E_h[J']|\le X^{-\nu+o(1)}(Q+E_h).
\end{equation}
No bound \(\beta_\xi\le\theta\) is required. The saving is
relative to the full square plus $Q$. Counting pairs directly
gives $X^{1-a+o(1)}$ since $h^{-1}=X^{o(1)}$. The absolute
exponent in the proof improves on that count by
$(2-5a)(1-B_*)$, where $B_*=\max(\beta_\xi,\theta)$.
\end{thm}
\begin{proof}
Put \(B_*=\max(\beta_\xi,\theta)\). Fix a smooth real cutoff
\(\chi\) supported in \([-3,3]\) and equal to one on \([-2,2]\).
Write \(F_0(y)=\sum_{p\ {\rm split}}a_p\chi(x_p)e^{-iyx_p}\).
Partition \([4/5,B_*]\) into finitely many intervals of length at
most \(\epsilon\), counting endpoints once. For \(1\le Y\le X^6\),
\begin{equation}\label{sharpms}
 \int_{-Y}^Y |F_0(y)|^2\dd y\ll_\epsilon X^\epsilon
 \left(X^{3/5}Y+\sum_{[\sigma,\sigma']}X^{2\sigma'-1}Y^{5(1-\sigma)}\right).
\end{equation}
Indeed \eqref{group} applies with \(n=1\) and the smooth weight
\(e^{-x/2}\chi(x)\) in logarithmic coordinates. To check the extended
height range, add the other prime powers at cost \(O(1)\) pointwise.
In the contour shift the multiplier at a zero is
\(X^\lambda\int\chi(x)e^{(\lambda-iy)x}\dd x\).
It decays to arbitrary order in \(y-\Im\lambda\) after removing
\(X^\lambda\). The trivial zeros and reflected line together cost
\(O(X^{-1/2}\log(3+|y|))\). The local count in Cauchy--Schwarz thus
costs only logarithms up to \(X^6\). Integrating the remaining weights
as in \eqref{group} and applying \cite[Theorem 2.6]{KOPSZ} gives
\eqref{sharpms}, with the unit-height count alone up to \(4/5\).

For each \(s\in[-\omega,\omega]\), smooth the two equal box indicators
and the ratio indicator by convolution with a smooth even probability
density of radius \(\eta=X^{-3}\). Insert \(\chi\), which is one on
the enlarged boxes. At each box edge there are \(O(1)\) possible primes,
with \(O(X)\) choices for the other. At each ratio edge there are
\(O(1)\) choices of \(q\) for each \(p\), since adjacent logarithms
are separated by \(\gg1/X\) on this support. Each pair costs at most
\(O(X^{-1}\log^2 X)\) before integration in \(\dd s/h^2\). The total
edge error is \(X^{o(1)}\), even for intervals shorter than \(\eta\).

Let \(F_{s,h}\) be the sum defining \(F_0\) with the smoothed box inserted.
For \(L=h,2\delta\) put
\[
 k_L(y)=\min(L,|y|^{-1})(1+\eta|y|)^{-N}
\]
with the limiting value at zero and a fixed large \(N\).
These majorize the absolute Fourier transforms up to constants, and
\(\|k_L\|_1\ll_N\log X\). The same real box on both primes gives
\(|F_{s,h}(y)|^2\) in the inversion of the ratio indicator. The absolute
value of the smoothed sum at each \(s\) is consequently bounded by
\[
 \ll\int k_{2\delta}(y)|F_{s,h}(y)|^2\dd y
 \ll(\log X)\int(k_{2\delta}*k_h)(y)|F_0(y)|^2\dd y ,
\]
by weighted Cauchy--Schwarz in the box transform. This avoids assuming
\eqref{sharpms} on translated frequency intervals. For
\(|y|\le\delta^{-1}\) use \(\|k_{2\delta}\|_\infty\le2\delta\).
Otherwise split the convolution at \(|v|\ge|y|/2\) or
\(|y-v|\ge|y|/2\). In both cases the bound is
\[
 (k_{2\delta}*k_h)(y)\ll_N(\log X)
      \min(\delta,|y|^{-1})(1+\eta|y|)^{-N}.
\]
Above \(X^6\) use the trivial bound \(|F_0|\ll\sqrt X\).
Below it, summing \eqref{sharpms} over dyadic \(Y\) costs
\(\ll\delta^{1-\kappa}\log X\) for a factor \(Y^\kappa\),
\(0\le\kappa\le1\), by splitting at \(\delta^{-1}\).
The integral in \(\dd s/h^2\) costs \(X^{o(1)}\).
Thus the first group gives exponent \(3/5\), and the other exponents
are bounded by
\[
  2\sigma-1-a(5\sigma-4)+O(\epsilon)+o(1).
\]
This affine function starts at \(3/5\) and has slope \(2-5a\ge0\).
Taking the upper limit and then letting \(\epsilon\) decrease to zero
gives \(|E_h[J']|\le X^{2B_*-1-a(5B_*-4)+o(1)}\).
Only now use Theorem~\ref{shortgrowth} for the full square. It gives
\(Q+E_h=X^{2B_*-1+o(1)}\). Since \(B_*\ge\theta\), division proves
\eqref{relbound}.
\end{proof}

\subsection{Return to the quartic norms}
Write \(\mathcal R_X(a)\) for \eqref{boxpairs} restricted to
\(\delta<|\log(p/q)|<h\). We impose no sign condition on this remainder.
\begin{cor}\label{return}
With the parameters of Theorem~\ref{reldel},
\begin{align}
 \left|\frac{Q+\mathcal R_X(a)}{Q+E_h}-1\right|
     &\le X^{-\nu+o(1)},\label{absorb}\\
 Q+(\mathcal R_X(a))_+
     &=(Q+A_X)X^{o(1)}.\label{returnA}
\end{align}
Thus \(\mathcal R_X(a)\le X^{2\theta-1+o(1)}\) along some unbounded
sequence is equivalent to \eqref{few} along such a sequence and to
\(\beta_\xi\le\theta\).
\end{cor}
\begin{proof}
Subtract \(E_h[J_0]\), \(J_0=[-\delta,\delta]\) from the full square and apply
\eqref{relbound}. Since \(E_h\ge0\), replacing the remainder by its
positive part only decreases the absolute difference. Theorem~\ref{shortgrowth}
still applies with the larger floor \(Q\), since \(Q\ge X^{2d_0}\).
More explicitly, the path back to the original signed entries is
\[
 Q+E_h=(Q+L_+(T)^2)X^{o(1)}
      =(Q+Y_X^2)X^{o(1)}=(Q+A_X)X^{o(1)}.
\]
The first equality uses \eqref{shortlimit} and \eqref{tworates}.
For the second, \eqref{yu} gives one direction. The fixed-zero
argument after \eqref{valuecomp} bounds \(Y_X+X^{d_0}\) below at
the common exponent, and \eqref{triangleexp} bounds \(L_+\) above.
The last equality follows by squaring \eqref{localroot} in both
directions. In particular the original maximum over \(M\in\mathcal C_X\)
is retained. This proves \eqref{returnA} and the claim by \eqref{few}.
\end{proof}

The relative gain \(a(5\theta-4)\) is positive throughout
this range. If \(\beta_\xi>\theta\), then
\(Q=o(E_h)\) and \(\mathcal R_X(a)\sim E_h\) at every sufficiently
large scale. The power saving applies to the deleted part of
\eqref{boxpairs}. The transfer to the full arithmetic statistic in
\eqref{returnA} compares growth up to subpower factors. The proof of \eqref{sameinterval} gives a separate
saving for the actual arithmetic entries when $1/8\le a\le2/5$
under its additional hypotheses.
Adding bounds over all \(X^{a+o(1)}\) intervals would exhaust the
saving. The joint cancellation of the two cosine terms across the
remaining differences is open.

\section{A global comparison on the same sections}\label{common}
The angular labels and the auxiliary contacts in the preceding
sections play different roles. We first realize both on a common
pair of projective sections. We then add one finite contact and
compare the resulting sparse sum with the original signed degree.
The averaging in this comparison concerns only the extra contact.

\subsection{Finite contact and real curvature}
Take distinct split primes $p,q$ and totally positive generators
$\pi_p,\pi_q$ of norms $p,q$. Let $*$ change the sign of $\sqrt2$
and fix $\sqrt3$. At the embedding with both radicals positive set
$v_p=\log(\pi_p/\sqrt p)$, so $t_p=2\tau v_p$, and similarly for $q$.
Put $B_-=\pi_q$, $B_+=\pi_q^*$. With $u=2+\sqrt3$, $j=1,2$ and totally positive
$b,c$ from \eqref{law}, form two columns over $\OO_D$,
\begin{equation}\label{colsv3}
 x_\epsilon=\binom{\pi_p}{B_\epsilon},\qquad
 y_{\epsilon,s}=\binom{-s u^j c B_\epsilon^*}{b\pi_p^*},\qquad
 z_s=\det(x_\epsilon,y_{\epsilon,s})=bp+s u^j cq .
\end{equation}
The orientation $\epsilon$ and the divisor sign $s$ vary independently.
Both determinants are nonzero since $u^j\notin K$.

At a finite place $\mathfrak P$ take the contact order $g_{\mathfrak P,\epsilon,s}$
of the projective sections, namely the largest $k\ge0$ for which they
coincide modulo $\mathfrak P^k$ after removing the local contents.
For $d\ge3$ use the four coordinates
\[
 \iota_d([X:Y])=[X^d:X^{d-1}Y:XY^{d-1}:Y^d].
\]
At the chosen real place put
\begin{align*}
 H_d(w;t)&=d^{-1}\log\|\iota_d(e^{-t/2}w_0,e^{t/2}w_1)\|_2,\\
 G_{\epsilon,s}(t)&=H_d(x_\epsilon;t)+H_d(y_{\epsilon,s};t)-\log|z_s|.
\end{align*}
Use the displayed homogeneous coordinates in the norm. The metric
on the diagonal divisor uses the $d$th root of the pullback norm
on $\mathcal O(d)$. Rescaling a column rescales the determinant
and leaves $G$ unchanged. The finite analogue, with $t=0$, the
sup norm and $|a|_{\mathfrak P}=(\N\mathfrak P)^{-\ord_{\mathfrak P}a}$,
is $g_{\mathfrak P,\epsilon,s}\log\N\mathfrak P$.

Set $t_0=\tfrac12\log(u^jc/b)$ at the chosen embedding and write
\[
 m(z)=\frac{\pi z/2}{\sinh(\pi z/2)},\quad m(0)=1,\qquad
 M_d(z)=\frac{m(z)+(d-1)m(z/(d-1))}{d}.
\]
With either sign $s$ define
\begin{equation}\label{recoverv3}
 C_\epsilon(z)=\frac1{2M_d(z)}\int_\R
 e^{iz(t-t_0)}G_{\epsilon,s}''(t)\dd t,\qquad
 R_\epsilon(z)=2C_\epsilon(z/2)^2-C_\epsilon(z).
\end{equation}

\begin{thm}[Two local measurements]\label{secthm}
The embedding $\iota_d$ preserves all contact orders. For every
rational prime $\ell$ and either orientation,
\begin{equation}\label{localv3}
 \sum_{\mathfrak P\mid\ell} f_{\mathfrak P}
 (g_{\mathfrak P,\epsilon,+}-g_{\mathfrak P,\epsilon,-})
   =\ord_\ell\frac{|\N_{D/\Q}z_+|}{|\N_{D/\Q}z_-|}.
\end{equation}
At the real place $R_\pm(z)=\exp(iz(v_p\pm v_q))$. In particular
\begin{equation}\label{jointv3}
 R_-(\tau(k-l))R_+(\tau(k+l))=e^{i(kt_p+lt_q)}\qquad(k,l\in\Z).
\end{equation}
If $d\ge1+2\tau P$, all inverse multipliers used in \eqref{jointv3}
are bounded by an absolute constant for $|k|,|l|\le P$.
\end{thm}

\begin{proof}
The first column is primitive by coprimality. The order of contact
equals $\ord_{\mathfrak P}z_s$ minus
$\min(\ord_{\mathfrak P}(cB_\epsilon^*),\ord_{\mathfrak P}(b\pi_p^*))$,
independent of $s$ in the subtracted term. This gives \eqref{localv3}.
The graph of the $(d-1)$st power map followed by the Segre embedding
is a closed immersion over $\Z$. Thus $\iota_d$ preserves and reflects
equality modulo every power of $\mathfrak P$, also on the axes.

For $r_w=\log|w_0/w_1|$ the Segre norm factors, giving
\[
 H_d''(w;t)=K_d(t-r_w),\qquad
 K_d(x)=\frac{\sech^2 x+(d-1)^2\sech^2((d-1)x)}{2d}.
\]
The Fourier transform is $M_d$ by the beta integral after the
substitution $y=e^{2x}$. For $|z|\le d-1$ it is at least
$(1-1/d)m(1)$. With $r=r_{x_\epsilon}$ and $r'=r_{y_{\epsilon,s}}$,
\[
  C_\epsilon(z)=\tfrac12(e^{iz(r-t_0)}+e^{iz(r'-t_0)}),\qquad
  (r+r')/2-t_0=v_p\pm v_q .
\]
The last equality uses both norms. For any two complex numbers
$\alpha,\beta$, twice the square of their mean minus the mean
of their squares is $\alpha\beta$. Apply this to the two phases at
$z/2$. The formula remains valid at zeros of $C_\epsilon(z)$.
\end{proof}

\paragraph{Cost and order of operations.}
For a diagonal monomial metric of degree $d$ including both extremes,
$H=(2d)^{-1}\log\sum_i c_i e^{s_i t}$ with $c_i>0$ and
$-d\le s_i\le d$. Its second and third derivatives are the variance
and third central moment of $s_i$ divided by $2d$. Hence
$|H'''|\le2dH''$ and $\int H''=1$. Integration by parts bounds
the curvature multiplier by $\min(1,2d/|z|)$. Thus $d\gg P$ is
necessary for uniformly bounded \emph{linear} inversion throughout
the band in this class. Nonlinear recovery can use fixed $d$.
Indeed $\tfrac12\int(t-t_0)G_{\epsilon,s}''(t)\dd t=v_p\pm v_q$
by evenness. An error $\delta$ in this moment costs $O(P\delta)$
in the phases through frequency $O(P)$.

For the labels of Section~\ref{angular}, their ordered product equals
\[
 z_p z'_q=u_pu_q\sum_{k,l\in\Z}a_k a_l(-1)^l
                   R_-(\tau(k-l)) R_+(\tau(k+l)).
\]
Keep the two readings together before averaging, then apply the
original symmetric polarization. The product is invariant under
changes of totally positive generators and the even filters remove
orientation choices. By the tail bound after \eqref{filter}, cutting
at $P$ costs less than any fixed negative power after summation,
since each entry costs $O(\log M)$. For a fixed filter, errors
$\delta\le1$ in the normalized moments in \eqref{recoverv3} cost
$\delta M^{1+o(1)}$ in total by $|u_pu_q|\le M^{-1+o(1)}$.
The two terms in \eqref{boxpairs} for $p\ne q$ use
$\Re(R_-(2\tau)+R_+(2\tau))$ with the factor $2\log p\log q/\sqrt{pq}$.
Keep the diagonal there separately.

At all real places $G_{\epsilon,+}-G_{\epsilon,-}$ is constant in
$t$. Its sum over the real places cancels the full finite signed
sum by the product formula. Taking curvature of this difference
would erase the angles. The next comparison retains the real
weights while restricting the finite sum.

\subsection{One additional contact}\label{thinsect}
Write $M$ for the scale of measurement. Fix the labels of either
choice in Section~\ref{cluster} before selecting a modulus. With
the symmetrized matrix of Section~\ref{near} put
\[
 B(J)=\sum_{\log(p/q)\in J} A_{pq}z_p z'_q,\qquad
 B_{\ell,a}(J)=(\ell-1)\!\!\sum_{\substack{\log(p/q)\in J\\p\equiv aq\bmod\ell}}
                       A_{pq}z_p z'_q .
\]
Thus $B(J)=B_{X,M}[J]$ with the original ordering. Here $\ell$ is a new test prime, distinct
from the large divisors counted by $A_{pq}$. The extra condition
is contact of $x_\epsilon$ with $[aB_\epsilon^*:\pi_p^*]$ above
$\ell$, because the determinant is $p-aq$ and both points are
primitive there. Equivalently this is the determinant in
\eqref{colsv3} with $j=0$, $b=1$, $s=-1$ and $c=a$.
Use $1\le a<\ell$, so $p-aq\ne0$ by distinct primality.
This test is separate from the two values of $j$ in the sampling law.

Take $\ell$ uniformly among primes in $[H,2H]$ and then $a$
uniformly in $\F_\ell^\times$. Assume $M^\delta\le H\le M^{4/3}$
for some fixed $\delta>0$, and $2H<M/2$ or $H>M$.
We write $\E_{\ell,a}$ for this expectation. Define
\[
 D_{\ell,a}=\sup_{J}|B_{\ell,a}(J)-B(J)|,\qquad
 U_H=H+M/H,\qquad W_H=H+M^2/H .
\]
The supremum includes the full interval and arbitrary endpoints.
For each fixed $J$, $\E_a B_{\ell,a}(J)=B(J)$ even for fixed
$\ell$. This fact alone gives no bound for the typical error.

\begin{thm}[Sparse comparison of signed degrees]\label{thin}
Uniformly over the stated range,
\begin{align}
 \E_{\ell,a}D_{\ell,a}
 &\ll M^{o(1)}\left(\min(U_H,\sqrt{W_H})
      +\min(M^{33/50},M^{4/25}\sqrt{U_H})\right),\label{thinL}\\
 (\E_{\ell,a}D_{\ell,a}^2)^{1/2}
 &\ll M^{o(1)}\left(\sqrt{W_H}+M^{4/25}\sqrt{U_H}\right).\label{thinR}
\end{align}
In particular at $H=M^{1/2}$ the mean error is $M^{1/2+o(1)}$
or less. At $H=M^{21/25}$ the root mean square error is at most
$M^{29/50+o(1)}$. Once the label bounds below hold, this comparison requires no
further zero density or zero-free input.
\end{thm}

\begin{proof}
Only the bounds $|z_p|,|z'_p|\le M^{-1/2+o(1)}$ and disjoint
support are needed for the labels. Off the diagonal, \eqref{entv3} gives
\[
 A_{pq}=K_\circ(\log(p/q))+E_{pq},\qquad
 |E_{pq}|\le M^{-17/50+o(1)} .
\]
Set $E_{pp}=0$. We use the classical multiplicative large sieve (see also \cite[Ch.~7]{IK}) in the form
\begin{equation}\label{charv3}
 \sum_{\ell}\sum_{\chi\bmod\ell,\ \chi\ne1}
       \left|\sum_{n\le N}c_n\chi(n)\right|^2
 \ll (N+H^2)\sum_{n\le N}|c_n|^2.
\end{equation}
Indeed the unitary additive Fourier transforms of the nonprincipal
characters normalized in $\ell^2$ form an orthonormal system away
from frequency zero. Bessel reduces the assertion, up to the
factor $\ell/(\ell-1)$, to the additive sieve at fractions separated
by at least $(2H)^{-2}$. For completeness, on disjoint intervals
of length $(2H)^{-2}$ centred there, bound the squared modulus
of the trigonometric polynomial at the centre by its mean plus
the integral of the absolute derivative of its squared modulus.
Summing and applying Cauchy--Schwarz and Parseval gives the stated bound.

We may first omit $J$ and prove the estimates uniformly after
the replacements $z_p\mapsto z_p p^{it}$, $z'_q\mapsto z'_q q^{-it}$.
Indeed distinct ratios have log spacing $\gg M^{-2}$ by cross
multiplication. Move the two endpoints into gaps, keeping exactly
the prescribed labels, and restrict the interval to $[-2,2]$.
Convolution with a smooth probability density supported in
$[-M^{-4},M^{-4}]$ leaves all its values on the ratios unchanged.
The transforms have a common majorant
$C\min(1,|t|^{-1})(1+M^{-4}|t|)^{-2}$ of integral $O(\log M)$.
Fourier inversion takes the supremum inside this majorant and
Minkowski gives the claim in either mean.

For the kernel term integrate against $v_\circ$ and absorb its
real frequency into $t$. Orthogonality removes the principal
character exactly. The discrepancy at each frequency is
\[
 \sum_{\chi\ne1}\bar\chi(a)
  \left(\sum_p z_p p^{it}\chi(p)\right)
  \left(\sum_q z'_q q^{-it}\bar\chi(q)\right).
\]
Cauchy--Schwarz and \eqref{charv3} give mean absolute value
$\ll M^{o(1)}U_H$, even with a maximum over $a$, since there
are $H^{1+o(1)}$ test primes. Alternatively take the mean square
in $a$. By character orthogonality the resulting sum of products
of squares is bounded by Cauchy--Schwarz using fourth moments
over $\ell,\chi$. Square each polynomial before applying
\eqref{charv3} through $M^2$. The squared coefficient mass is
$\le M^{o(1)}$ by unique factorization, since a product of two
primes has at most two orders. This gives the root mean square
bound $M^{o(1)}\sqrt{W_H}$. The finite integral of $v_\circ$
preserves both bounds.

For the arithmetic remainder put
$c_{pq}=E_{pq}z_pz'_q(p/q)^{it}$. Absolute summation in expectation
costs at most $2\sum|c_{pq}|\le M^{33/50+o(1)}$.
To go below this error, retain the signs and take the mean square
in $a$ first. Before division by the number of primes this gives
\[
 \sum_{\ell}\sum_{\chi\ne1}
 \left|\sum_{p,q}c_{pq}\chi(p)\bar\chi(q)\right|^2
 \le M\sum_q\sum_\ell\sum_{\chi\ne1}
               \left|\sum_p c_{pq}\chi(p)\right|^2
 \ll M(M+H^2)\sum_{p,q}|c_{pq}|^2.
\]
The last mass is $\le M^{-17/25+o(1)}$. Taking the square root
after averaging gives $M^{4/25+o(1)}\sqrt{U_H}$.
For example, at $H=\sqrt M$ this part of the error has root mean
square at most $M^{41/100+o(1)}$, below the $M^{33/50}$ scale of
the entrywise bound summed absolutely. No factorization of $E$ is
used. Combining the bounds proves the theorem.
\end{proof}

\subsection{How many pairs suffice?}
Use the one-scale choice $M=X$ with a constant interval in $w$,
and omit $J$ for the full sum. For each $X=r^l$ choose the additional
contact with the above law. Independence across scales is unnecessary.

\begin{cor}\label{thincor}
At $H=X^{33/25}$, almost surely the sampled measurement uses
at most $X^{17/25+o(1)}$ ordered pairs and
\begin{equation}\label{thinroot}
 \left|\sqrt{(-B_{\ell,a})_+}-Y_X\right|\le X^{33/100+o(1)}
\end{equation}
for all sufficiently large scales. In particular the common limit
\eqref{tworates} includes $\sqrt{(-B_{\ell,a})_+}$.
More generally take $H=X^\kappa$ with $33/25\le\kappa\le4/3$
fixed. Almost surely along $X=r^l$ the count is at most
$X^{2-\kappa+o(1)}$ and
\[
 \lim_{X\to\infty}
 \frac{\log(X^{\kappa/4}+\sqrt{(-B_{\ell,a})_+})}{\log X}
       =\max(\kappa/4,\beta_\xi-1/2).
\]
Thus for the general choice the analogue of the middle row of the
table in Section~\ref{onescale} applies for $\theta\ge1/2+\kappa/4$.
The comparisons and limits hold also for the deterministic
median of the measurements.
The counts concern pairs in one sample after selection of the filter.
They do not price the evaluation of each $A_{pq}$.
\end{cor}
\begin{proof}
Since $W_H\asymp H$ here and $33/50\le\kappa/2$,
\eqref{thinL} bounds the mean error by $X^{\kappa/2+o(1)}$. The expected number of pairs
is $O(X^2/H)$ since each pair selects one unit class. Markov's
inequality with a further factor $X^\eps$ has summable probabilities
on $X=r^l$. Apply the first Borel--Cantelli lemma for a sequence
of $\eps$ decreasing to zero. Any median differs from the full
sum by at most twice the mean error, without a pair-count assertion.
Now use $|\sqrt{b_+}-\sqrt{c_+}|\le\sqrt{|b-c|}$,
\eqref{localroot} and Theorem~\ref{mainscale}. The error between
the square roots is at most $X^{\kappa/4+o(1)}$. Adding
$X^{\kappa/4}$ to both makes their ratio $X^{o(1)}$.
For $\kappa=33/25$ this is the original exponent $d_0$.
\end{proof}

\paragraph{Uniformity in the class.}
There is a different conclusion when $H=\sqrt M$. For all but
a proportion $o(1)$ of the test primes, simultaneously for every
unit class and interval of length at most $2M^{-a_0}$,
$0\le a_0\le2/5$, we have
\begin{equation}\label{uniformclass}
 |B_{\ell,a}(J)-B(J)|
 \le M^{o(1)}(M^{1/2}+M^{33/50-a_0}).
\end{equation}
Indeed the kernel bound with a maximum over classes holds in
mean over $\ell$, including the supremum over intervals. Apply
Markov with a factor tending slowly to infinity. For each $q$
there are $O(1+M^{1-a_0}/\ell)$ admissible $p$ in the prescribed
class. The pointwise remainder bound then gives
$O(M^{-17/50+o(1)}(\ell+M^{1-a_0}))$ after normalization, and
the unrestricted remainder has the same bound. In particular
\eqref{thinroot} holds for the median over test primes even if
one prescribes an arbitrary unit class for each prime at this height.

\begin{cor}[Deletion on the same sections]\label{samecut}
Under the two additional inputs of Proposition~\ref{Fnew}, for
$1/8\le a_0\le2/5$ and $|J|\le2M^{-a_0}$,
\[
 |B(J)|\le M^{2/3-a_0/6+o(1)} .
\]
For $H=\sqrt M$ this holds also for $|B_{\ell,a}(J)|$ simultaneously
in all classes and intervals for a proportion $1-o(1)$ of test primes.
This estimate holds even if the full signed sum vanishes.
\end{cor}
\begin{proof}
Use the refined estimate \eqref{sameinterval} in Section~\ref{near} and
\eqref{uniformclass}. Both exponents on the right of
\eqref{uniformclass} are at most $2/3-a_0/6$.
\end{proof}

The comparison estimates a difference from a signed mean. Large-sieve
orthogonality removes its principal character. That character in
the uncentred measurement still contains $B(J)$ itself.
Appendix~\ref{joint} studies part of this mean using a second
divisibility condition.

\addtocontents{toc}{\protect\readpart{IV. Returning to the marked lattices}}\section{The critical line and the remaining sign problem}\label{directions}

We return to the two determinants at 17. Giving them weights
$49$ and $1$ keeps information that equal weights lose. The
question left by the calculation is how large the resulting
signed sum can be.

\begin{cor}[Intersection tests for the critical line]\label{critical}
For either form in Theorem~\ref{mainprime}, all its nontrivial
zeros lie on the critical line if and only if
\begin{equation}\label{critbound}
     \|B_2(M,\cdot)\|_v\ll_f\sqrt M\qquad(M=r^h\to\infty).
\end{equation}
Equivalently one can impose the weaker bound $M^{1/2+o(1)}$
uniformly on $\B_N$ along a sequence $N\to\infty$.
An equivalent condition uses no height variable. With $A_2$
as in Section~\ref{onesignintro}, it is enough that
\[
 \int_{T-\log T}^{T+\log T} A_2(t)_-\dd t\le e^{o(T)}
 \qquad\text{along a sequence }T\to\infty .
\]
Equivalently, along one such sequence it suffices to have
$A_2(T+j\Delta)\ge-e^{o(T)}$ at every sample in
\eqref{samplelimit}, uniformly in $j$.

For $\xi$ these tests are equivalent to the following sign for
all sufficiently large $M=r^h$,
\[
 S_1(y)+S_{23}(y)\le0,\qquad A=M^2,\quad U=M^{25/4},
\]
with the original law \eqref{law} and labels \eqref{weights}.
The required bounds for the full signed sums remain open.
\end{cor}
\begin{proof}
Section~\ref{sec:analytic} gives $\|B_2(M,\cdot)\|_v\ll M^{\beta_f}$ at each scale. Conversely even the
weaker bound forces $\beta_f=1/2$ by \eqref{rankthreegrowth}
and the functional equation. The scalar assertion follows from
Theorem~\ref{mainnegative}. For the samples use
Corollary~\ref{signsamples}, since both their number and
$\Delta^{-1}$ are $e^{o(T)}$. If all zeros of $L_K(s,\xi)$ in the strip lie on the line,
the energy $\J_*(y)$ is bounded by \eqref{qu}. In \eqref{transfer}
the diagonal $k_* Q(y)\asymp\log M$ then dominates both this
energy and the $o(1)$ error. In fact
$S_1+S_{23}=-(k_*+o(1))Q(y)$. Conversely, by Theorem~\ref{B}
even $(S_1+S_{23})_+\le M^{o(1)}$ throughout whole blocks along
one sequence suffices.
\end{proof}

The tests involve two different intersections. Equation~\eqref{projrank}
expresses $B_2$ as a signed sum of entries on the projective line.
The last test uses the difference of the two quartic norms.
The same prime sum $S$ connects them, through its growth on
blocks. Neither argument gives an entrywise comparison. The
opposite angular windows of Theorem~\ref{mainscale} allow a
single scale at the cost of an error $X^{33/100+o(1)}$ in a
square root. This error prevents that argument from giving a
test at the critical line.

\paragraph{Why selecting the signs cannot work.}
Here is a constraint on any proposed proof of \eqref{critbound}.
For the dihedral form take the nonnegative $w$ from
Section~\ref{wchoice} and restrict the outer primes in $B_2$ to
$\mathcal S=\{M/2<p<M:\lambda(p)>0\}$. Only $m=1$ occurs.
The prime ideal theorem applied to $\xi$ and $\xi^2$ gives
\[
 \sum_p w(p/M)\lambda(p)\log p=o(M),\qquad
 \sum_p w(p/M)\lambda(p)^2\log p\sim M\int_0^\infty w(t)\dd t .
\]
Since $w\ge0$ and $|\lambda(p)|\le2$, the sum of the positive
terms in the first expression is $\gg M$. For $|u|\le1$ the
real part of $(p/M)^{-iu}$ is at least $\cos(\log2)$. The
restricted sum $B_2^{\mathcal S}$ therefore satisfies
\[
 \|B_2^{\mathcal S}(M,\cdot)\|_v
  \ \ge\ M\cos(\log 2)\left(\int_{-1}^1 v(u)\dd u\right)^{1/2}
         \left(\tfrac14\int_0^\infty w(t)\dd t-o(1)\right).
\]
The same selection gives exactly this sum from $S$ and even from
$B_0$, for which the unrestricted square-root bound is proved.
Every residue class
still has the signature of Proposition~\ref{sigproj} on its
distinct directions. A proof using only that signature and
valid for arbitrary prime selections would contradict this example.

\paragraph{Why the positive average is insufficient.}
Consider a hypothetical nonreal offset $\lambda=b+i\gamma$ with
$b>0$. The function $a(t)=e^{bt}\cos(\gamma t)$ would satisfy
$\int\mathcal K(u)a(T+u)\dd u=0$ identically. Yet a single period
within $[T-\log T,T+\log T]$ gives
$\int_{T-\log T}^{T+\log T} a(t)_-\dd t\gg_\lambda e^{bT}$.
The order in which one adds the intersections, takes the negative
part and averages over scales is therefore essential.

The arithmetic problem is to bound the full signed expression
in \eqref{projrank}. For $\xi$ this includes the interaction of
the two conjugate ideals over each split prime and the variation
between different primes. For a level-one form it requires the
values of $f$ on the marked quotients in \eqref{projhecke}.

\section{Changing the prime marks on the same lattices}\label{newmarks}

We might want to remove information already explained by congruences,
or to predict a sum at large primes from Hecke data at smaller indices.
Both operations change the weights at the primes. We give a rule for
putting the new weights on the original lattices and a single error
estimate for the tests in Part I.

\subsection{An exact change of marks}

On the grid $X=r^k$ write
\[
 \mathcal I_X=(X/2,X],\qquad a_X(p)=w(p/X)\lambda(p)\log p .
\]
Let $b_X$ be any real vector on the primes of $\mathcal I_X$,
extended by zero. Set
\begin{equation}\label{assemble}
 \lambda^\sharp(p)\log p=\sum_X b_X(p),\qquad
 \Delta_X=\sup_{I\subset\mathcal I_X}
        \left|\sum_{p\in I}(a_X(p)-b_X(p))\right|
\end{equation}
where $I$ runs over intervals. There are boundedly many terms
at a given prime. Taking $b_X=a_X$ recovers $\lambda(p)$ by the
partition of unity. A superscript $\sharp$ on a test changes
only its outer prime coefficient. In particular the two tests
in \eqref{cofactor} still use the original $\lambda(m)$.

\begin{prop}[One mark for both weights]\label{parentmark}
For a lattice $A$ of index $pm$ occurring at $p\in\mathcal P$ put
\[
 A^{(p)}=\{x\in\Z^2:px\in A\},\qquad
 g^\sharp_{A,p}=\frac{\sqrt p}{p+1}\lambda^\sharp(p)g_{A^{(p)}} .
\]
Using this mark at each intersection in \eqref{projcofactor}
and \eqref{projrank} gives $f(z)B_0^\sharp$ and $f(z)B_2^\sharp$,
respectively. Restricting to $M/2<p\le M$ gives $f(z)S^\sharp$.
\end{prop}
\begin{proof}
Here $p\nmid m$. The kernel of multiplication by $p$ on
$\Z^2/A$ has order $p$, so $A^{(p)}$ has index $m$. For a fixed
parent $B$ of that index, the children are precisely the inverse
images of the $p+1$ lines of $B/pB$. Indeed $pB\subset A$, and
$px\in B$ implies $x\in B$. Consequently
\[
 \frac1{\sqrt{pm}}\sum_{\det A=pm}g^\sharp_{A,p}
 =\frac{\lambda^\sharp(p)}{\sqrt m}\sum_{\det B=m}g_B
 =f(z)\lambda^\sharp(p)\lambda(m).
\]
At this prime the geometric weights are $1$ and $m^2$ on
\emph{every} child. This proves both assertions, including $m=1$.
\end{proof}

This works even when $\lambda(p)=0$. The intersection entries
are unchanged. Each child receives a weight from its parent.
The difference $g_A-g^\sharp_{A,p}$ is a difference of weights,
with no implied pointwise bound or new Hecke action.

\begin{prop}[Precision of the tests]\label{precision}
Suppose $\Delta_X\ll X^{s+o(1)}$ on all large grid scales for
some $0\le s\le1$. For $G=S,B_0,B_2$ and every large real $M$,
\begin{equation}\label{linearprecision}
 |G(M,u)-G^\sharp(M,u)|\ll (1+|u|) M^{s+o(1)} .
\end{equation}
In particular \eqref{projcut} survives unchanged for $s<1/2$.
For $G=S,B_2$ the limit
\begin{equation}\label{normprecision}
 \lim_{N\to\infty}\frac{\log\left(1+N^{2s-1}+
      \max_{M\in\B_N}\|G^\sharp(M,\cdot)\|_v^2/M\right)}{\log N}
 =2\max(\beta_f,s)-1
\end{equation}
holds. For $A=A_1,A_2,Q_h$ the corresponding limit is
\begin{equation}\label{signprecision}
 \lim_{T\to\infty}\frac1T\log\left(1+e^{(s-1/2)T}
       +\int_{T-\log T}^{T+\log T} A^\sharp(t)_-\dd t\right)
 =\max(\beta_f,s)-\tfrac12 .
\end{equation}
The same change applies to the sampled tests of
Corollary~\ref{signsamples} and to the positive part under the
hypothesis of Theorem~\ref{mainnegative}.
\end{prop}
\begin{proof}
For each $m$ intersect the interval $p>M/Y_0$ with a grid
interval in \eqref{assemble}. The supremum and total variation
of $w_u(mp/M)$ there are $O(1+|u|)$. Partial summation costs this
factor times $\Delta_X$. There are $O(1+\log Y_0)$ possible $X$,
all $M^{1+o(1)}$, and $\sum_{m<Y_0}m^2|\lambda(m)|=M^{o(1)}$.
This proves \eqref{linearprecision}, including the prime sum by
itself. The density $v$ has a finite second moment. Apply the
triangle inequality in both directions to the maximum of the
normalized norms. The discrepancy is at most $N^{s-1/2+o(1)}$.
After including $1+N^{s-1/2}$ the two maxima agree up to a
factor $N^{o(1)}$, which gives \eqref{normprecision} by
Theorem~\ref{mainprime}.

For $Q_h$ use the actual interval with its two endpoints and
partial summation against $p^{-1/2}$. Uniformly for the centres
in question the cost is $h^{-1}e^{(s-1/2+o(1))T}$. The factor
$h^{-1}$, the length of integration and the number of samples
are all $e^{o(T)}$. Taking either part is $1$-Lipschitz. Use
Theorem~\ref{mainnegative} and the same two inequalities.
\end{proof}

\subsection{How much can periodic data explain?}\label{periodic}
\begin{thm}[Removing periodic components]\label{removeperiods}
Fix $a,b\ge0$ with $a+b<1/2$ and $C>0$. On each shell take
a conjugation-stable list $\mathcal C$ of at most $X^a$ distinct
nonprincipal Dirichlet characters modulo a common odd $q\le X^C$.
For an integer $1\le J\le X^b$, divide $\mathcal I_X$ into the cells
\[
 I_d=\{x\in\mathcal I_X:d/J<u(x)\le(d+1)/J\},\qquad
 u(x)=\log(2x/X)/\log 2,\qquad 0\le d<J .
\]
On the primes in $I_d$ let $P_d$ be orthogonal projection onto the
span of the same list $\mathcal C$ with mass $\log p$ at $p$.
Put $g(p)=w(p/X)\lambda(p)$ and $b_X(p)=(g-P_dg)(p)\log p$
there. Assume ERH for Dirichlet characters, including the principal
case, as in \cite[Corollary 1.2]{FiniteERH}. For either form,
\begin{equation}\label{periodloss}
 \Delta_X\ll X^{1/2+(a+b)/2+o(1)} .
\end{equation}
For the dihedral form, assuming also (H) of Section~\ref{near}
at $n=1$ for the inducing twists, we have
\begin{equation}\label{angularloss}
 \Delta_X\ll X^{B_{\rm sh}-1/2+a+b+o(1)} .
\end{equation}
\end{thm}

\begin{proof}
Conjugation preserves the list, so the projection is real on real
data. For each $\chi\in\mathcal C$ use one of two rows, the
second only for $\xi$ under (H),
\[
 (t_p,B)=(\chi(p)\log p,1/2)
 \quad\text{or}\quad
 (t_p,B)=(g(p)\overline{\chi(p)}\log p,B_{\rm sh}).
\]
The first row is independent of $f$. For any interval $I\subset\mathcal I_X$,
\begin{equation}\label{periodcells}
 \sum_{d<J}\left|\sum_{p\in I_d\cap I}t_p\right|^2
 \ll X^{2B+o(1)} .
\end{equation}

Write $e(y)=\exp(2\pi i y)$. For $|\ell|\le X^4$,
\[
 T_\ell=\sum_{p\in I} t_p e(\ell u(p))\ll X^{B+o(1)} .
\]
Indeed use the primitive Dirichlet function in the first row and
the Hecke function of $\xi(\overline{\chi^*}\circ\N)$ in the second,
where $\chi^*$ induces $\chi$. Both are pole-free. At a split prime
the second row retains both prime ideals. Prime powers, including
inert norms, and the primes over $2q$ cost $O(X^{1/2}\log^2 X)$
in passing from the logarithmic derivative to the displayed sum.

For details, convolve the unmodulated interval weight (including $w$
in the second row) in the log coordinate with a smooth unit-mass
bump of radius $X^{-2}$. Only $O(1)$ primes lie within this distance
of the endpoints, and elsewhere the weight changes by $O(X^{-2})$.
Bounded variation followed by the decay of the bump gives a Mellin
bound on the strip of Lemma~\ref{explicit} of
\[
 \ll_A (1+|t|)^{-1}(1+|t|/X^2)^{-A}
\]
in the scaled variable $p/X$, before modulation. Modulation translates
the height by $2\pi\ell/\log 2$. Move the contour as in that lemma.
The conductors are polynomial in $X$, so the zero count per unit
interval at height $T$ is $O_C(\log(X+|T|))$. Summing the translated
bound costs only logarithms, both for the residues and on the new
line by the functional equation. The stated zero bounds give the
claim for $T_\ell$.

Now smooth the indicator of $(0,1/J]$ on $\R/\Z$ at radius $X^{-2}$
and translate it by $d/J$. The Fourier coefficients $k_\ell$ before translation
satisfy
\[
 |k_\ell|\ll_A\min\{J^{-1},(1+|\ell|)^{-1}\}
            (1+|\ell|/X^2)^{-A},\qquad
 \sum_{\ell\equiv r\bmod J}|k_\ell|\ll (\log X)/J .
\]
The tail beyond $X^4$ is negligible by the trivial bound for $T_\ell$.
Discrete Parseval gives the sum of squares for the smoothed cells as
\[
 J\sum_{r\bmod J}\left|\sum_{\ell\equiv r\bmod J}
                   k_\ell T_\ell\right|^2\ll X^{2B+o(1)} .
\]
The squared norm of the endpoint errors is $O(J\log^2 X)$, proving
\eqref{periodcells}.

Write $P_dg=\sum_{\chi}c_{d\chi}\chi$ with Gram matrix $G_d$.
Its diagonal is $|I_d|+O(X^{1/2+o(1)})$ by the prime number theorem
under the finite-order input. The off-diagonal entries are
$O(X^{1/2+o(1)})$ by the first row at $\ell=0$ for the nonprincipal
quotients. Since $X^{a+1/2+o(1)}=o(X/J)$, the least eigenvalue
is $\gg X/J$. Thus Rankin--Selberg gives
\[
 \sum_d\|c_d\|_2^2\ll (J/X)\sum_{p\in\mathcal I_X}|g(p)|^2\log p
 \ll J X^{o(1)} .
\]
Pairing $c$ with the first row of \eqref{periodcells} over $d,\chi$
by Cauchy--Schwarz proves \eqref{periodloss}. For the second estimate,
$G_dc_d$ consists of the second-row sums on $I_d$. Hence
$\|c\|_2\ll (J/X)X^{B_{\rm sh}+a/2+o(1)}$ by \eqref{periodcells}
on the whole shell. Pair again with the first row, of norm
$\ll X^{1/2+a/2+o(1)}$, to obtain \eqref{angularloss}.
\end{proof}

For $\xi$ under both assumptions, $a+b<1-B_{\rm sh}$ preserves
even \eqref{projcut}. Excluding the principal character matters.
Projecting onto constants would remove the whole sum on each cell
away from $p\mid q$.

\section{Recovery from smaller Hecke indices}\label{recovery}

Suppose we know the primes in $\mathcal I_X=(X/2,X]$ but
lack their Hecke eigenvalues. We give two ways to assign new
weights to these same positions. The first works simultaneously
for unequal windows at any separation. The second uses a much
smaller space at one prescribed length. Neither requires Dirichlet
ERH or hypothesis (H).

Extend vectors by zero to $\Z$ and use counting measure. For
integers $1\le H,L\le X$ and $r\in\Z$ put
\begin{align*}
 W_H z(x)&=H^{-1}\sum_{l=1}^H z(x+l),\\
 D_{H,L;r}(z)&=\sum_x W_H z(x)\overline{W_L z(x+r)}
     -\frac{\#\{1\le l\le H,\ 1\le k\le L:l=r+k\}}{HL}\|z\|_2^2 .
\end{align*}
The subtraction removes exactly the equal primes. Write
$H_0=\lfloor X^{3/4}\rfloor$, $W=W_{H_0}$ and
\[
 D(z)=D_{H_0,H_0;0}(z)=
 \sum_{p\ne q}z(p)\overline{z(q)}\frac{(H_0-|p-q|)_+}{H_0^2}.
\]
For $a=a_X$ this retains both prime conditions, $\lambda(pq)$
and the signs between shifts. Write $\Delta_X(b)$ for the
discrepancy in \eqref{assemble}, namely
$\sup_{I\subset\mathcal I_X}|\sum_{p\in I}(a(p)-b(p))|$ over intervals.

\begin{mainthm}[Two recoveries on the prime positions]\label{smallrecovery}
For either form, use only the prime positions, scale, fixed
cutoffs, central character and $\lambda(n)$ at odd $n\le\sqrt X$.
Both outputs below are real, supported on the primes in
$\mathcal I_X$, and have norm $\ll X^{1/2+o(1)}$.

\smallskip\noindent
\emph{All lengths.} One vector $b$ in a fixed space of dimension
at most $2\lfloor X^{3/8}\rfloor+1$ satisfies, uniformly in $H,L,r$,
\begin{align}
 \|W_H(a-b)\|_2&\ll X^{1/4+o(1)}(X/H)^{2/3},\label{allwindow}\\
 |D_{H,L;r}(a)-D_{H,L;r}(b)|
 &\ll X^{3/4+o(1)}(X/\max(H,L))^{2/3},\label{allcross}\\
 \Delta_X(b)&\ll X^{13/16+o(1)} .\label{allinterval}
\end{align}
The space depends only on the prime positions and $X$.

\smallskip\noindent
\emph{Few directions.} Fix $0<\kappa\le1/100$. A second vector
$b_{\rm sp}$ satisfies
\begin{align}
 \|W(a-b_{\rm sp})\|_2&\ll X^{1/2-\kappa+o(1)},\qquad
 \Delta_X(b_{\rm sp})\ll X^{1-\kappa+o(1)},\label{recoverwindow}\\
 |D(a)-D(b_{\rm sp})|&\ll X^{1-2\kappa+o(1)} .\label{recoverenergy}
\end{align}
From a fixed list of $O(X^{1/4+\kappa})$ vectors depending only on
the prime positions, scale and cutoffs, the construction selects
at most $X^{2\kappa/3+o(1)}$ and returns a linear combination of
them. If $\beta_f<1-4\kappa/3$, the selection is empty and
$b_{\rm sp}=0$ for all sufficiently large $X$.
\end{mainthm}

At $H=L=H_0$ the first two exponents are $5/12$ and $11/12$.
The gain over the trivial bound in \eqref{allcross} requires only
the \emph{longer} window to exceed $X^{5/8}$ by a fixed power.
The second construction trades accuracy for sparsity. Neither
gives a power saving in $\|a-b\|_2$ itself.

Both start with the logarithmic frequencies
\[
 Z_j(z)=\sum_{n\in\mathcal I_X}z(n)(n/X)^{\pi i j},\qquad
 Z_j=Z_j(a)=S(X,-\pi j)\quad(j\in\Z).
\]

\subsection{Computing the frequencies on composite indices}

Write $L=L_o$ here and $\mu_o$ for the coefficients of $1/L$.
At odd primes $\mu_o(p)=-\lambda(p)$, $\mu_o(p^2)=\omega(p)$
and higher powers vanish. Let
$R_D(s)=\sum_d\mu_o(d)\rho(d/D)d^{-s}$ for a smooth real $\rho$
equal to one on $[0,1]$ and zero on $[2,\infty)$.

We will use two estimates. First, for every $\eps>0$,
\begin{equation}\label{recoverweyl}
 |L(1/2+it)|+|L'(1/2+it)|\ll_{f,\eps}(2+|t|)^{1/3+\eps}.
\end{equation}
For fixed Hecke--Maass cusp forms with nebentypus on $\Gamma_0(q)$,
\cite[Theorem 1.3]{Aggarwal} gives this bound for $F$. Use
$(q,\omega)=(1,1),(8,\chi_8)$ and conjugation for $t<0$.
For $F'$ apply Cauchy at radius $1/\log(3+|t|)$, interpolating
on the right and using the functional equation on the left.
Removing the Euler factor at 2 costs a fixed polynomial in $2^{-s}$.

Second, coefficients $c_n$ formed by a bounded number of
convolutions of $\mu_o$ and the odd coefficients of $F$, with
bounded cutoffs and logarithmic weights, satisfy
\begin{equation}\label{recoverRS}
 \sum_{n\le D}|c_n|^2\ll D X^{o(1)}
 \qquad(1\le D\le X^2).
\end{equation}
Indeed the odd coefficients have this bound by Rankin--Selberg.
For $\mu_o$ write $n=ab^2$ with $a,b$ coprime and squarefree on
its support. Then $|\mu_o(n)|=|\lambda(a)|$ and one sums over
$b$ using $\sum b^{-2}<\infty$. For convolutions apply Cauchy
over ordered factorizations, of which there are $X^{o(1)}$ for
each $n$, then sum the squared factors successively by partial
summation. The same proof permits restrictions on the factorizations.

For the first identity use the sharp polynomial
$R(s)=\sum_{d\le\sqrt X}\mu_o(d)d^{-s}$. We have
\begin{equation}\label{inverse2}
 -L'/L\ \doteq\ 2R(-L')-R^2 L(-L'),
\end{equation}
where equality holds on coefficients through $X$. Indeed $1-LR$
starts strictly beyond $\sqrt X$ and the difference contains
$(1-LR)^2$. Keep the following part of the last term, over
positive odd indices,
\begin{equation}\label{recoverU}
 c(n)=-w(n/X)\!\!
 \sum_{\substack{d_1d_2uv=n,\ d_i\le\sqrt X\\ d_1d_2>\sqrt X}}
 \mu_o(d_1)\mu_o(d_2)\lambda(u)\lambda(v)\log v,\qquad U_j=Z_j(c).
\end{equation}
Here $uv<\sqrt X$ and both $d_i>1$. Both forms have real
coefficients, by self-adjointness in level one and conjugate
pairing of ideals in level eight. Thus $c$ is real, supported on
composites, uses only the permitted coefficients and satisfies
$\|c\|_2+\|a\|_2\ll X^{1/2+o(1)}$ by \eqref{recoverRS}.

\begin{lem}\label{recoverdiff}
For $1\le Y\le\sqrt X$,
\begin{equation}\label{logbudget}
 X^{-1}\sum_{|j|\le Y}|Z_j-U_j|^2\ll X^{1/2+o(1)}Y^{4/3}.
\end{equation}
\end{lem}
\begin{proof}
Proper prime powers contribute $O(\sqrt X)$ to each reading by
Lemma~\ref{explicit}. For a polynomial $P(s)=\sum_{d\le D}c_d d^{-s}$
as in \eqref{recoverRS}, uniformly in $t\in\R$,
\[
 \sum_{|j|\le Y}|P(1/2+i(t-\pi j))|^2
       \ll (Y+D)X^{o(1)} .
\]
To see this, majorize each sample by the integral of the square
and the square of the derivative on a unit interval around it.
The intervals are disjoint. Enlarge their union to its convex
hull before expanding the squares. In this integral the diagonal costs $O(Y)$ times the squared coefficient
norm at $1/2$. Off the diagonal the row sums of
$1/|\log(d/d')|$ are $O(D\log(2D))$. Partial summation in
\eqref{recoverRS} absorbs the derivative and logarithms.

For the discarded part of the double product in \eqref{inverse2}
restrict $R^2$ to products $d_1d_2\le D=\sqrt X$ to obtain $P$. Mellin inversion of $w$
gives the integral of
\[
 X^{s_j}\widehat w(1/2+it)P(s_j)L(s_j)(-L'(s_j)),\qquad
 s_j=1/2+i(t-\pi j),
\]
against $\dd t/(2\pi)$. Shifting to this line crosses no pole.
Use Minkowski in $\ell^2_j$ and the preceding mean value estimate
at each common $t$. By \eqref{recoverweyl}, the cost in the
square root of the left side of \eqref{logbudget} is at most
\[
 \ll (Y+\sqrt X)^{1/2} X^{o(1)}
 \int_{\R}|\widehat w(1/2+it)|(2+Y+|t|)^{2/3+2\eps}\dd t .
\]
Rapid decay gives $\ll X^{1/4+o(1)}Y^{2/3}$ on letting $\eps$
decrease. For $2R(-L')$ the exponent of $Y$ is only $1/3$.
The prime powers cost $\ll\sqrt Y$ in this norm.
\end{proof}

\subsection{One vector for all lengths and displacements}

\begin{proof}[Proof of the first part of Theorem~\ref{smallrecovery}]
Set $J=\lfloor X^{3/8}\rfloor$. Minimize over real vectors on
the prime positions the quadratic function
\begin{equation}\label{commonfit}
 \|z\|_2^2+X^{-1/2}\sum_{|j|\le J}
            (1+|j|)^{-4/3}|Z_j(z)-U_j|^2 .
\end{equation}
The identity term makes the normal matrix positive definite.
The unique minimizer $b$ lies in the real span of the constant
and the sine and cosine rows at $1\le j\le J$, since removing
any orthogonal component leaves the readings unchanged. This is
one fixed linear map of the real and imaginary parts of $U$.
The unknown $a$ serves only as a competitor. Summing
\eqref{logbudget} on dyadic ranges gives objective
$\ll X^{1+o(1)}$ at $a$. Consequently $\|b\|_2\ll X^{1/2+o(1)}$
and, for $d=a-b$,
\begin{equation}\label{fitdiff}
 X^{-1}\sum_{|j|\le Y}|Z_j(d)|^2\ll X^{1/2+o(1)}Y^{4/3}
 \qquad(Y\ge1).
\end{equation}
For $Y\le J$ use the two objective values and
$(1+|j|)^{-4/3}\ge(1+Y)^{-4/3}$. For $Y>J$ expand the square directly.
Since $|\log(m/n)|\le\log2$ in the shell, the geometric sum
over $j$ for $m\ne n$ is $O(X/|m-n|)$. The absolute row sums
including the diagonal are $O(Y+X\log X)$. Thus the left side
is $\ll (Y+X\log X)\|d\|_2^2/X\ll (Y+X)X^{o(1)}$, as required.

Write $e(t)=\exp(2\pi i t)$ and $\mathcal F z(y)=\sum_n z(n)e(ny/X)$.
On the period $[-X/2,X/2]$ take measure $\dd y/X$. We claim
\begin{equation}\label{addbudget}
 \|{\bf1}_{|y|\le Y}\mathcal F d\|_2
 \ll X^{o(1)}\min(X^{1/2},X^{1/4}Y^{2/3})\qquad(1\le Y\le X/2).
\end{equation}
Parseval gives the first bound. For integers $m$ we integrate
$e(my/X)$ over the continuous period, so only $m=0$ survives
and displacements never wrap around. Choose a real smooth $\psi$
supported in $(-1,1)$ equal to one on $[-\log 2,0]$. Expansion
with period two gives, for every shell vector $z$,
\[
 \mathcal F z(y)=\sum_{j\in\Z} Z_j(z)K_j^0(y),\qquad
 K_j^0(y)=\tfrac12\int_{-1}^1\psi(v)e(ye^v)e^{-\pi i jv}\dd v .
\]
For finite scalars $\gamma_j$, Plancherel in $e^v$ on the whole
real frequency axis and orthogonality in $v$ give
$\|\sum\gamma_j K_j^0\|_2^2\ll X^{-1}\sum|\gamma_j|^2$,
since the Jacobian is bounded on the support. This proves the
second bound for $|j|\le CY$ by \eqref{fitdiff}, with $C$ a
sufficiently large constant. For $|y|\le Y$ and $|j|>CY$,
integration by parts gives $K_j^0(y)\ll_A |j|^{-A}$. On
$B<|j|\le2B$ with $B\ge CY$, Cauchy--Schwarz and \eqref{fitdiff}
therefore bound the tail pointwise by
$O_A(X^{3/4+o(1)}B^{7/6-A})$. Multiply by $(2Y/X)^{1/2}$ and
sum with $A=3$. This also covers bounded $Y$.

The multiplier $h_H(y)=H^{-1}\sum_{l=1}^H e(-ly/X)$ satisfies
$|h_H(y)|\le\min(1,X/(2H|y|))$ on the period. Apply
\eqref{addbudget} up to $X/H$ and on successive doubled ranges.
The outer bounds decrease geometrically by $2^{-1/3}$, proving
\eqref{allwindow}. For the mixed product first expand the difference
with one error factor in each term. The phase of the displacement
has modulus one. With $B=\max(H,L)$, place the multiplier of the
longer window on the error factor in \emph{both} terms and bound
the other multiplier by one. The resulting bound is
\[
 \|W_B d\|_2(\|a\|_2+\|b\|_2).
\]
The removed diagonal costs at most $(\|a\|_2^2+\|b\|_2^2)/B$,
which fits \eqref{allcross} since $X/B\le X^{3/4}(X/B)^{2/3}$.

Finally pair $\mathcal F d$ with the transform of the indicator
of an interval in $\mathcal I_X$. On $Y<|y|\le2Y$ the latter
has norm $\ll(X/Y)^{1/2}$ by the geometric sum, also valid on
$|y|\le1$ with $Y=1$. Each piece therefore costs at most
\[
 X^{o(1)}\min(XY^{-1/2},X^{3/4}Y^{1/6}).
\]
The maximum occurs at $Y=X^{3/8}$. Summing proves \eqref{allinterval}.
\end{proof}

\begin{prop}[Dimension for arbitrary inputs]\label{universaldim}
For every real prime vector $z$ of norm at most $\sqrt X$, ask
for one approximant satisfying \eqref{allwindow} in place of
$a,b$, with uniform error. The least dimension of a fixed space
supplying these approximants has exponent $3/8$.
\end{prop}
\begin{proof}
For the upper bound replace $U_j$ in \eqref{commonfit} by the
actual $Z_j(z)$. The objective at $z$ is at most $X$, so the
proof from \eqref{fitdiff} onwards applies. Here the readings
are given. Their recovery from smaller indices is specific to
the Hecke problem.

For the lower bound fix $0<\eta<3/8$ and take
$H=\lfloor X^{5/8+\eta}\rfloor$.
Partition the shell into consecutive blocks of $H$ integers,
discarding the last incomplete block. By the prime number
theorem, $\gg X/(H\log X)$ blocks contain $\gg H/\log X$ primes,
since blocks with fewer than $cH/\log X$ primes together contain
at most $cX/\log X$ primes for small fixed $c$, and every
block has at most $H$ primes. Keep one parity of block
indices with at least half as many such blocks. Their normalized
prime indicators are orthonormal. Their averages have disjoint
supports of length at most $2H$ and unchanged sums, so each
average has norm $\gg(\log X)^{-1/2}$. If the proposed space
has smaller dimension than the number retained, a combination
of the indicators of norm $\sqrt X$ has average orthogonal to
the averaged space. Its distance after averaging is at least
$\gg\sqrt{X/\log X}$, contradicting the required
$X^{1/2-2\eta/3+o(1)}$. Let $\eta$ decrease.
\end{proof}

This lower bound concerns arbitrary marks. It gives no lower
bound for the two Hecke inputs. Their arithmetic allows a much
smaller selection at the prescribed length.

\subsection{How many frequencies are needed?}

For the sparse construction fix $H=H_0$, $Y=(X/H)X^\kappa$ and
$\mathcal J_X=\Z\cap[-CY,CY]$ with the constant in the proof of
\eqref{addbudget}. In particular $Y\ll X^{13/50}$. On this set
\eqref{logbudget} gives
\begin{equation}\label{recover71}
 X^{-1}\sum_{j\in\mathcal J_X}|Z_j-U_j|^2
     \ll X^{127/150+o(1)}
\end{equation}
since $1/2+(4/3)(13/50)=127/150$.

\begin{lem}\label{fewlarge}
Among $j\in\mathcal J_X$, the number with $|Z_j|\ge X^{1-x}$
is at most
\[
 X^{o(1)}
 \begin{cases}
  X^{x/2},&0\le x\le 1/50,\\
  X^x,&1/50<x\le 9/50 .
 \end{cases}
\]
The estimates hold uniformly in the indicated ranges.
\end{lem}
\begin{proof}
Use a shorter reciprocal $R=R_{X^{1/4}}$. This time the identity
through $X$ is
\[
 -L'/L\ \doteq\ \sum_{k=1}^4(-1)^{k-1}\binom4k
                   R^k L^{k-1}(-L').
\]
The difference contains $(1-LR)^4$. Proper prime powers are again
negligible. Apply a smooth dyadic partition to each factor.
Keep only boxes whose product support meets $(X/2,X)$.
Then separate $w$ by Mellin inversion on the imaginary axis. For arbitrarily small fixed $\eta>0$ truncate the
transform at $X^\eta$ using its rapid decay and \eqref{recoverRS}.
Each large value gives one of $O(\log^8 X)$ boxes and a common
$t_j$ within $X^\eta$ of $\pi j$ at which the product of the
absolute values of its factors is at least $X^{1-x-o(1)}$.
Indeed the transform has bounded $L^1$ norm.

Write the lengths as $X^{s_i}$ and the absolute values as
$X^{s_i-d_i}$, allowing factors $X^{o(1)}$ so we may take
$d_i\ge0$ by \eqref{recoverRS}. Then
$\sum s_i=1+o(1)$ and $\sum d_i\le x+o(1)$. A reciprocal factor
has $s_i\le1/4+o(1)$. For an ordinary or differentiated factor
of length $V$, Mellin inversion of its smooth dyadic weight
and \eqref{recoverweyl} bound it by
$V^{1/2}X^{13/150+o(1)}$, since $|t_j|\ll X^{1/4+\kappa}+X^\eta\ll X^{13/50}$.
Thus $s_i\le13/75+2d_i+o(1)$ for such a factor.

For $x\le 1/50$ every length exponent is at most $1/4+o(1)$.
Form four groups of exponent at least $0.141$ each. At each of
the first three steps take one factor above the threshold if
available, and otherwise accumulate smaller factors until reaching
it. Each step costs at most $0.282$, leaving enough for the last
group. For $x\le9/50$ every exponent is at most $8/15+o(1)$.
The same procedure gives two groups each of exponent at least
$0.30$. With $k_0=4$ or $2$ groups, at least one group has defect at most
$x/k_0+o(1)$.

Fix the box and the choice of that group. Its product is a single
polynomial $\sum c_n n^{it_j}$ of length $V$, supported on
$[cV,C'V]$ for fixed $0<c<C'$. Its modulus is at least
$V X^{-x/k_0-o(1)}$ and $\sum|c_n|^2\ll V X^{o(1)}$. Separate
the integers $j$ by residue classes modulo $\lceil 10X^{2\eta}\rceil$.
Within one class, test the coefficient vector against the rows
$(g(n/V)n^{-it_j})_n$ with a fixed smooth annular cutoff equal
to one on the support. The Gram diagonal is $O(V)$. For a
difference $\Delta=|t_j-t_{j'}|$ off the diagonal we have
$X^{2\eta}\ll\Delta\ll X^{13/50}$.

For $\Delta\le c_0V$ with $c_0$ sufficiently small, Poisson
summation gives $O_A(V X^{-A\eta})$ for every $A$. In the zero
mode integrate by parts against $\Delta\log u$ on the fixed
support in $u=n/V$. In mode $m\ne0$ the derivative has size
$\gg |m|V$ and the resulting bounds are summable. This covers
the two-group case. Otherwise $V<\Delta/c_0$, so the second derivative test
\cite[Ch.~8]{IK} with second derivative of size $\Delta/V^2$
gives
\[
 O(\sqrt\Delta+V/\sqrt\Delta)=O(X^{0.13}).
\]
For four groups $0.141-0.13>2(1/50)/4$. In both cases the
maximum off-diagonal entry $E$ is smaller than $V X^{-2x/k_0}$
by a fixed power. If there are $J'$ rows, the Gram row sums give
\[
 J' V^2 X^{-2x/k_0-o(1)}\ll V X^{o(1)}(V+J'E).
\]
Absorb the last term, sum over the choices and let $\eta$ tend
to zero. This proves the count.
\end{proof}

Select the symmetric set
\begin{equation}\label{chosen}
 \mathcal R_X=\{j\in\mathcal J_X: |U_j|>X^{1-4\kappa/3}\}.
\end{equation}
This uses no $Z_j$. By \eqref{recover71} the pointwise error is
$\ll X^{277/300+o(1)}$, smaller by a power than the threshold.
For the constant multiplier $1$ in Lemma~\ref{explicit},
\eqref{logs} costs only $\log(3+|t|)$ and \eqref{split} is uniform
in $u$. Thus $|Z_j|\ll X^{\beta_f+o(1)}$ for $|j|\le CY\ll X^{13/50}$, proving
the empty-selection assertion. Lemma~\ref{fewlarge} gives
\begin{equation}\label{chosenbounds}
 |\mathcal R_X|\ll X^{2\kappa/3+o(1)},\qquad
 \sum_{j\notin\mathcal R_X,\ j\in\mathcal J_X}|Z_j|^2
           \ll X^{2-2\kappa+o(1)}.
\end{equation}
Indeed each unselected value is at most twice the threshold.
Group the values by dyadic size $X^{1-x}$. Up to $x=1/50$
the exponent in the sum of squares is at most
$2-3x/2+o(1)$ with $x\ge4\kappa/3-o(1)$. From $1/50$ to
$9/50$ it is at most $2-x+o(1)$. Smaller values together cost
$O(X^{13/50+2(1-9/50)})$. One can split bins at the endpoints.

\subsection{Returning the result to prime positions}

\begin{proof}[Proof of the sparse part of Theorem~\ref{smallrecovery}]
For this proof abbreviate $b_{\rm sp}$ to $b$. On $[-Y,Y]$
with measure $\dd y/X$ put $Tz=h_H\mathcal F z$,
$K_j=h_H K_j^0$ and $K\gamma=\sum_{j\in\mathcal J_X}\gamma_j K_j$.
The geometric sum bound outside this interval gives
\begin{equation}\label{centralT}
 0\le\|Wz\|_2^2-\|Tz\|_2^2\ll X^{-2\kappa}\|z\|_2^2 .
\end{equation}
Since $Y\ge X^{1/4}$, the same integration by parts as in
\eqref{addbudget}, with $|Z_j|\ll X^{1+o(1)}$, and the same
Plancherel estimate give, for any fixed $A>0$,
\begin{equation}\label{recoverK}
 \|Ta-KZ\|_2\ll_A X^{-A},\qquad
 \|K\gamma\|_2^2\ll X^{-1}\sum_{j\in\mathcal J_X}|\gamma_j|^2 .
\end{equation}
Keeping only the selected terms may give a function outside the
range of $T$, with large inner product against the omitted terms.
We handle both problems in one space.

Set $\tau=X^{-\kappa}$ and map the prime coordinate space into
the orthogonal sum of $L^2([-Y,Y],\dd y/X)$ and that same
coordinate space by
\[
 Gc=(Tc,\tau c).
\]
Let $Q$ be orthogonal projection onto the range of $G$. Define
the fixed list of vectors $v_j$ by $Gv_j=Q(K_j,0)$, which determines
them uniquely. Let $P$ be orthogonal projection onto the span of
$Gv_j$ for $j\in\mathcal R_X$, with $P=0$ for the empty set.
Define the output and an auxiliary vector by
\begin{equation}\label{graphout}
 Gb=P(KU,0),\qquad Gb_0=PGa .
\end{equation}
Only $b_0$ requires the original large-prime data. In the first
formula the sum $KU$ uses \emph{all} frequencies before projection.
The involution $(F(y),c)\mapsto(\overline{F(-y)},\bar c)$
interchanges the generating vectors at $j$ and $-j$ and
preserves the range of $G$. Since $U_{-j}=\overline{U_j}$,
$b$ is real. Equivalently one can take real and imaginary parts
for each pair in the list.

Write $E_X=X^{1/2-\kappa}$. By Rankin--Selberg,
$\|a\|_2\ll X^{1/2+o(1)}$. Equations \eqref{recoverK} and
\eqref{chosenbounds} show that
$(\sum_{j\in\mathcal R_X} Z_j K_j,0)$ is within $E_X X^{o(1)}$
of $Ga$. Projecting this approximation by $Q$ brings it into
the range of $P$ without increasing the distance. Hence
\begin{equation}\label{grapherr}
 \|(1-P)Ga\|_2+\|G(b-b_0)\|_2\ll E_X X^{o(1)} .
\end{equation}
For the second term use contraction in \eqref{graphout} and
\[
 \|Ta-KU\|_2\ll X^{127/300+o(1)}
\]
from \eqref{recoverK} and \eqref{recover71}. Reading the second
coordinates in \eqref{grapherr} gives
$\|b_0\|_2+\|b\|_2\ll X^{1/2+o(1)}$ since $E_X/\tau=\sqrt X$.
The first coordinates and \eqref{centralT} prove the window bound.

For the additive energy estimate use the exact identity
\begin{equation}\label{graphmix}
 \begin{split}
 \|Ga\|_2^2-\|Gb\|_2^2={}&\|(1-P)Ga\|_2^2-\|G(b-b_0)\|_2^2\\
 &+2\Re\langle Tb_0,Ta-KU\rangle
     +2\tau^2\Re\langle b_0,a\rangle .
 \end{split}
\end{equation}
Indeed $Gb_0$ is in the range of $P$, so $P$ drops out of the
mixed product with $G(b_0-b)$. Since $\|Tb_0\|_2\le\|Ga\|_2
\le\|Wa\|_2+\tau\|a\|_2\ll X^{1/2+o(1)}$, the first mixed term
costs $\ll X^{1/2+127/300+o(1)}$ and $1/2+127/300<1-2\kappa$.
The second costs $\ll\tau^2 X^{1+o(1)}$. The same bound pays
for removing the second coordinate from both squared norms and
restoring the rest of the period by \eqref{centralT}. The two
diagonals cost $O(X^{1+o(1)}/H)$. This proves the assertion for
$D$, with all mixed terms included.

Finally, for every interval $I\subset\mathcal I_X$ and $c=a-b$,
\[
 \left|\sum_{p\in I}c(p)\right|
 \le (X+1)^{1/2}\|Wc\|_2+(2H)^{1/2}\|c\|_2 .
\]
Indeed the average of translates of the indicator differs from
that indicator only within $H$ positions of its ends. The second
term costs $X^{7/8+o(1)}$. This proves the assertion for $\Delta_X$
and finishes the proof.
\end{proof}

\begin{cor}[Recovery of the intersection tests]\label{smalltests}
Theorem~\ref{smallrecovery} gives marks as in
Proposition~\ref{parentmark} satisfying \eqref{normprecision} and
\eqref{signprecision} with $s=13/16$ for the common vector or
$s=1-\kappa$ for the sparse vector. At scale $M$ the tests
$S^\sharp,B_0^\sharp,B_2^\sharp$ require Hecke coefficients
only through $\sqrt{2M}$, in addition to the prime positions and
fixed data. Only $\beta_f>s$ can be distinguished from the error.
\end{cor}
\begin{proof}
Use Proposition~\ref{precision}. Each prime $p\le M$ can occur
only for $X<2p$ and the cofactors are smaller than $Y_0$.
\end{proof}

\begin{cor}[Recovery with prescribed vanishing sums]\label{jointrecovery}
Assume Dirichlet ERH as in Theorem~\ref{removeperiods}.
For the sparse part of Theorem~\ref{smallrecovery} prescribe a
list $\mathcal C$ and cells $I_d$ as in Theorem~\ref{removeperiods},
with $|\mathcal C|J\le X^{1/2-4\kappa}$.
The recovered vector can be required to satisfy, exactly,
\[
 \sum_{p\in I_d}\widetilde b(p)\overline{\chi(p)}=0
 \qquad (0\le d<J,\ \chi\in\mathcal C)
\]
with the same bounds \eqref{recoverwindow}--\eqref{recoverenergy}
and the same number of selected vectors. The fixed list of vectors
now depends also on the prescribed cells and characters.
\end{cor}
\begin{proof}
Write $H=H_0$ and $b=b_{\rm sp}$. On each cell put $r_0(p)=(P_d(b/\log))(p)\log p$, where $b/\log$
has entries $b(p)/\log p$. Take $\widetilde b=b-r_0$. This linear
operation applies to the selected vectors themselves. Orthogonality
gives the vanishing sums and $\|r_0\|_2\ll\|b\|_2$, since $\log p$
is comparable to $\log X$. The first-row proof of \eqref{periodloss}
used only the squared norm of its input. Keeping the actual sizes
gives
\[
 \sup_{I\subset\mathcal I_X}\left|\sum_{p\in I}r_0(p)\right|
 \ll X^{1/2+o(1)}\sqrt{J|\mathcal C|}\le X^{3/4-2\kappa+o(1)}.
\]
There are $O(X)$ translates of the window meeting the shell. Divide
by $H$ on each to get $\|Wr_0\|_2\ll X^{1/2-2\kappa+o(1)}$.
Even its product with $\|Wb\|_2$ fits the error in
\eqref{recoverenergy}. The diagonal costs $O(X^{1+o(1)}/H)$ as
before. This also preserves the precision of Corollary~\ref{smalltests}.
\end{proof}

\subsection{What two CM points add}\label{cmstep}
Take a real level-one eigenfunction of either parity. To recover
the prime marks themselves, choose two CM points in
$\Q(\sqrt{-7})$ with distinct values of $f$. Their conductors
$F_+\mid F_-$ are supported on split primes and $F_-/F_+$ has
at least two distinct prime divisors. Such pairs exist by
\cite[Lemma~2.1]{CM}. Call an index good if it is coprime to
$14F_+F_-$. The table used below is the signed binary norm sum
of \cite[(2.5)]{CM}, with both points conjugated together.

\begin{cor}[CM recovery at level one]\label{cmrecovery}
Given the prime positions, CM points and cutoffs, good Hecke
coefficients through $\sqrt X$ and the table through $X^{157/40}$,
one can construct real marks $b_X^{\rm CM}$ on the same primes with
\[
 \begin{aligned}
 \|a_X-b_X^{\rm CM}\|_2 &\ll X^{-1/16+o(1)},\\
 \|a_X-b_X^{\rm CM}\|_1+
 \sup_{H,L,r}|D_{H,L;r}(a_X)-D_{H,L;r}(b_X^{\rm CM})|
 &\ll X^{7/16+o(1)} .
 \end{aligned}
\]
In \eqref{assemble} these marks preserve \eqref{projcut} and
the growth exponents of the norm and sign tests, retaining the
original cofactor coefficients and hypotheses. There is no
dimension claim for this construction.
\end{cor}
\begin{proof}
Use the quartic rule of \cite[Theorems~A and B]{CM}, normalized
by its nonzero reading at one. The rule reads $B(q)/\sqrt q$ from
the raw signed sum $B(q)$. For good outputs through $V\le R^2$
it uses two input lengths $R,\lfloor R^{5/8}\rfloor$ and good table
indices at most $VR^{2+2(5/8)}=VR^{13/4}$. Indeed the contracted
indices $mn/d^2$ stay good, including at $n=1$. If the largest
root mean square error over prefixes is $\eta\le R^{-1/4}$
(extend the errors by zero at excluded indices), the new error is
$\ll R^{o(1)}(R^{-5/8}+\eta^2)$.
Start with exact data at $R_0=\lfloor\sqrt X\rfloor$ and extend
first to $R_1=\lfloor X^{9/10}\rfloor$, then to $\lfloor X\rfloor$.
The first error is $\ll X^{-5/16+o(1)}=o(R_1^{-1/4})$. The second is $\ll X^{o(1)}(X^{-9/16}+X^{-5/8})$.
The table lengths are at most $X^{101/40}$ and $X^{157/40}$.

All primes in $\mathcal I_X$ are now good. Multiply the final
output there by $w(p/X)\log p$. The prefix estimate gives the
$\ell^2$ bound, hence the $\ell^1$ bound by Cauchy--Schwarz.
Both vectors have norm $\ll X^{1/2+o(1)}$ in $\ell^2$.
The averages are contractions and the diagonal coefficient is at
most one, giving the displayed difference by bilinearity.

Use Proposition~\ref{parentmark} with the original odd cofactor
coefficients for both $1$ and $m^2$, including $\lambda(m)$ at
excluded indices $m<Y_0$. The $\ell^1$ estimate
applied in the proof of Proposition~\ref{precision} gives
$\sup_{u\in\R}|G(M,u)-G^\sharp(M,u)|\ll M^{7/16+o(1)}$
for $G=S,B_0,B_2$, since $|t^{-iu}|=1$ and the cofactors cost
$M^{o(1)}$. Apply \eqref{normprecision} and \eqref{signprecision}
with $s=7/16<1/2$.
\end{proof}

\section{The remaining arithmetic question}\label{remaining}

The CM table recovers prime marks to high precision. What bounds
their signed sum? Consider first the vectors of
Theorem~\ref{smallrecovery}. Take $\tau=5/12$ for the common
vector and $\tau=1/2-\kappa$ for the sparse one. On whole blocks
$\B_N$ along a sequence $N\to\infty$ we have the implication
\[
 D(b)\le X^{2\tau+o(1)}
 \quad\Longrightarrow\quad \|Wa_X\|_2\ll X^{\tau+o(1)}
 \quad\Longrightarrow\quad \beta_f\le\tfrac12+\tau .
\]
Restore the diagonal $\|b\|_2^2/H_0\ll X^{1/4+o(1)}$ and use
\eqref{allwindow} or \eqref{recoverwindow} before squaring.
The $X^{11/12+o(1)}$ error in \eqref{allcross} alone is too large
for the common vector. An interval sum of $a_X$ now costs
$X^{1/2+\tau+o(1)}$ plus $O(\sqrt{H_0}\|a_X\|_2)$ at the endpoints.
Since $7/8<1/2+\tau$, partial summation against $(p/X)^{-iu}$
on each such scale gives $\|S(X,\cdot)\|_v\ll X^{1/2+\tau+o(1)}$.
Apply Theorem~\ref{mainprime}.

For the sparse vector the premise is equivalent to the same
bound for $D(a_X)$ by \eqref{recoverenergy}. For the CM marks
Corollary~\ref{cmrecovery} gives that equivalence at either exponent.
The premise remains open at level one. At $\kappa=1/100$ the sparse
vector uses at most $X^{1/150+o(1)}$ selected directions and the
target is $\beta_f\le99/100$. The converse at this boundary is
unknown. The sparse selection vanishes eventually if $\beta_f<74/75$. For $\xi$, (H) of Section~\ref{near} at $n=1$
with the trivial twist gives $\beta_\xi\le B_{\rm sh}<74/75$.
Periodic removal by \eqref{periodloss}
under Dirichlet ERH preserves the critical-line test for
$J+|\mathcal C|=X^{o(1)}$ but uses the original prime eigenvalues.

\subsection{What changes if we insert a phase?}

There is a useful control experiment for the preceding question.
It keeps both prime restrictions and allows a separate sign for
every displacement. For $p\ne q$ write $\bar p$ for the inverse
of $p$ modulo $q$. For $h\ne0$ put
\[
 C_k(h;z)=\sum_{\substack{p,q\in\mathcal I_X\ {\rm prime}\\p-q=h}}
           z(p)\overline{z(q)}\,e(k\bar p/q).
\]
At $k=0$ the triangular average of these correlations is $D(z)$.

\begin{prop}[A comparison at nonzero frequency]\label{twistcontrol}
Assume the linear forms estimate of \cite[Theorem~1.1]{Pouly}.
Let $\rho=1/448$ and $1\le |k|\le (X/2)^{2-5\rho/2}$ with $k$
an integer. For any prime vector with $\|z\|_2^2\ll X^{1+o(1)}$,
\[
 \sum_{h\ne0}|C_k(h;z)|\ll X^{2-\rho/2+o(1)}.
\]
For $|z(p)|\ll X^{o(1)}$ the saving is $\rho$ in place of
$\rho/2$. The first estimate applies to both recovered vectors
and to $a$. The second applies to the dihedral $a$ since
$|\lambda(p)|\le2$ by the two conjugate values.
\end{prop}
\begin{proof}
Choose one unit scalar for each $h$ to make the corresponding
correlation real and nonnegative. With $Y=X/2$ use the three
linear forms $p,q,p-q$ in the cited estimate. The first two
weights include the prime indicators. Coprimality removes the
diagonal. This proves the bounded case after rescaling.

For the general case divide the magnitudes into dyadic levels
with upper endpoints $A,B$, including a bottom level $[0,1]$.
There are $O(\log^2 X)$ pairs of levels. For $AB\le T$ the
linear forms estimate costs $\ll TX^{2-\rho}$ per pair with
the same displacement scalars. On the remaining pairs of levels, $AB>T$, we have
$|z(p)z(q)|\le AB\le (AB)^2/T$. The sum of squared upper
endpoints over the primes is $\ll X+\|z\|_2^2$. Thus these pairs
together cost $\ll X^{2+o(1)}/T$. Take $T=X^{\rho/2}$.
\end{proof}

Two losses prevent this argument from proving the desired bound.
The estimate excludes $k=0$. Even for nonzero $k$, inserting
the triangle by its maximum $1/H_0$ leaves an
exponent $5/4-\rho/2$ in the general case. This exceeds the
trivial exponent one. The improvement for unrestricted shifts
does not settle the short average.

\subsection{Joint Hecke measurements and the degree of a window}\label{jointmetric}

In Section~\ref{newmarks} we averaged over $p+1$ children of
one lattice. What happens if we make all the choices on one
cover, then restrict the resulting functions to overlapping
intervals? We can bound the degree of every integral sublattice
and count the directions where the norm increases. These two
answers describe different features of the signed test.

\paragraph{Compatibility before restriction.}
Over a point $(E,P)$ of the marked curve in Section~\ref{projsec},
choose independently and uniformly a line $L_p\subset E[p]$ for
each member of a finite set $S$ of odd primes. Use hyperbolic
probability measure on the base and normalize $f$ to norm one.
For $A\subset S$ let $f_A$ be its value on the quotient by
$\bigoplus_{p\in A}L_p$ with the induced mark. Give the free
lattice on labels $e_A$ the Gram metric of these functions.
Only the labels are required to be integral.

For disjoint prime sets, union identifies the tensor product of
the lattices isometrically with the lattice of the union. Indeed,
putting $r_p=\sqrt p\,\lambda(p)/(p+1)$ gives
\begin{equation}\label{jointgram}
 \langle f_A,f_B\rangle=\prod_{p\in A\triangle B}r_p .
\end{equation}
First quotient by the lines for $A\cap B$. The distribution of
the base is unchanged since both projections for each prime have
degree $p+1$ and preserve hyperbolic area locally. The diamond
operator on reversing the isogeny preserves the measure.
The remaining torsion groups map isomorphically, so their lines
stay independent and uniform. By \eqref{projhecke} averaging
one more quotient multiplies $f$ by $r_p$. Conditional independence
now gives \eqref{jointgram}. In particular a shared line contributes
one, whereas two independent choices would give $r_p^2$.
The local two by two Gram matrices are positive definite since
$|r_p|<1$ by the local bounds in Section~\ref{weightssec}.
The inclusion omitting a prime has adjoint over the reals
$e_A\mapsto e_A$, $e_{A\cup\{p\}}\mapsto r_p e_A$ for $p\notin A$.
These normalized traces commute in distinct slots.

\paragraph{One interval variable.}
Take $S$ to be the primes in $\mathcal I_X$. Fix an integer
$k\ge1$ and retain one label $A_m$ for each product $m$ of $k$
distinct members. Write $M=X^k$, $r_m=\prod_{p\mid m}r_p$,
$U=X^{\alpha+o(1)}$ with $0<\alpha<1$, and $l=U/M$.
Take either $s_m=m/M$ or $s_m=\log(m/M)$. Use the functions
\[
 f_{A_m}\otimes l^{-1/2}{\bf1}_{[s_m,s_m+l]} .
\]
The Gram matrix $K$ satisfies
\begin{equation}\label{jointtent}
 H=K-I=D_r(\Omega-I)D_r,\quad
 D_r=\operatorname{diag}(r_m),\quad
 \Omega_{mn}=(1-|s_m-s_n|/l)_+ .
\end{equation}
Indeed distinct overlapping products have $|m-n|\le U<X/2$,
so cannot share a prime. The diagonal retains the common
quotient in \eqref{jointgram}.

\begin{thm}[Degree and expanding directions]\label{jointdegree}
Let $\mathcal L$ be this integral lattice with metric $K$.
For a sublattice $\Lambda$ with basis matrix $B$ put
$\deg_K\Lambda=-\frac12\log\det(B^\top KB)$. For either form and
all sufficiently large $X$,
\begin{equation}\label{maxdegree}
 \max_{\Lambda\subseteq\mathcal L}\deg_K\Lambda
 =\deg_K\mathcal L=X^{\alpha-k+o(1)} .
\end{equation}
Every sublattice other than one spanned by a subset of the
coordinate basis has degree at most $-\frac12\log 2+o(1)$.
For each fixed $0\le b<\alpha$, counting multiplicities,
\begin{equation}\label{countdegree}
 \#\{\lambda_i(H)>X^b/M\}=X^{k-(\alpha+b)/2+o(1)} .
\end{equation}
At $b=0$ the same exponent counts all strictly positive eigenvalues.
\end{thm}
\begin{proof}
The prime second moment and the fourth moment used in
Section~\ref{weightssec} give
\[
 \sum_m r_m^2\ll_k(\log X)^{-k},\qquad
 \sum_m r_m^4\le M^{-1}X^{o(1)} .
\]
There are $X^{1-o(1)}$ primes in the shell with $|\lambda(p)|\ge c$
for some fixed $c>0$. The other primes contribute at most
$c^2\sum_{p\in\mathcal I_X}\log p$ to the weighted second moment.
Take $c$ small and apply Cauchy--Schwarz and the fourth moment.
Thus $MX^{-o(1)}$ products are good, meaning $|r_m|\gg_k M^{-1/2}$
with a fixed implied constant.

There are $O(U)$ entries per row of $\Omega$ on its support.
Using $2r_m^2r_n^2\le r_m^4+r_n^4$ gives
$\operatorname{tr}H^2\ll U\sum_m r_m^4\le (U/M)X^{o(1)}$.
Conversely partition the $s$-range into $O_k(M/U)$ intervals
of length $l/2$. Cauchy--Schwarz gives at least $MU X^{-o(1)}$
ordered pairs of different good products in the same interval,
even after subtracting the diagonal. Each contributes
$\gg_k M^{-2}$ to the trace. Since $\operatorname{tr}H=0$ and
$\|H\|_{\rm op}=o(1)$, the full degree is
$(1/4+o(1))\operatorname{tr}H^2$.

For an arbitrary basis put $Q=B(B^\top B)^{-1/2}$. The two positive
matrices in $H=D_r\Omega D_r-D_r^2$ each have trace $\sum_m r_m^2$,
so $|\operatorname{tr}(Q^\top HQ)|\le\sum_m r_m^2$. The sum of squares
of the compressed eigenvalues is at most $\operatorname{tr}H^2$.
Consequently
\[
 \deg_K\Lambda=-\tfrac12\log\det(B^\top B)
       -\tfrac12\operatorname{tr}(Q^\top HQ)+O(\operatorname{tr}H^2).
\]
By Cauchy--Binet the first determinant is a positive integer,
equal to one only if a single maximal minor is $\pm1$ and all
others vanish. This gives exactly the lattices spanned by subsets
of the coordinate basis. On these, adjoining a coordinate
multiplies the determinant by a squared distance at most one.
This proves \eqref{maxdegree} and the uniform gap.

For \eqref{countdegree}, project the normalized interval indicators
onto constants on a mesh of width $h=\sqrt{UX^b}/M$. This splits
$D_r\Omega D_r$ into a positive matrix of rank $O_k(1/h)$ and a
positive remainder of trace at most $2(h/l)\sum_m r_m^2$, since
only two boundary cells contribute to each error. Min--max and
the trace bound give $O_k(M/\sqrt{UX^b})$ eigenvalues above
$X^b/M$. Also $D_r$ injects a positive subspace of $H$ into
one of $\Omega-I$. The same mesh argument for $\Omega$ with
threshold one, at most $M$ columns and $h=\sqrt U/M$, gives
$O_k(M/\sqrt U)$ positive directions.

For the reverse bound fix $0<\epsilon<(\alpha-b)/2$ and set
$V=\sqrt{UX^b}X^\epsilon$. Divide the $s$-axis into intervals
of length $l/4$. Keep one residue class of their indices modulo
six containing at least a sixth of the good products. Distinct
retained intervals have no interaction. Subdivide each into
equal parts of length comparable to $V/M$. Each part contains
$O(V)$ products by spacing. There are $O_k(M/V)$ parts, so
$(M/V)X^{-o(1)}$ of them each contain at least $4t$ good
products for some common integer $t=V X^{-o(1)}$. Indeed discard
parts with less than half the mean count.

In each such part choose $v$ with $x=D_r v$ equal to $1$ on
the first $t$ good positions, $-1$ on the last $t$, and zero
elsewhere, taking $v=0$ off these positions. Then
$\|v\|^2\ll tM$. On an interval of length $l/4$ the zero sum
and the linear part of the tent give
\[
 x^\top\Omega x=\frac2l\int_\R
       \left|\sum_{s_m\le y}x_m\right|^2\dd y\gg t^3/U .
\]
For the equality expand the square between successive positions.
For the inequality use the gap of length $\gg t/M$ between the
two groups. Subtracting $2t$ leaves a Rayleigh quotient for $H$
$\gg t^2/(UM)>X^b/M$ for large $X$. Between disjoint parts of
the same retained interval the kernel is affine in the difference,
so the mixed terms vanish by the two zero sums. The bound holds
on the entire span. Apply min--max and let $\epsilon$ decrease.
\end{proof}

\paragraph{The prescribed direction.}
For $k=1$, $s_p=p/X$ and $U=H_0$ put
$v_p=(p+1)w(p/X)\log p/\sqrt p$. Then
\[
 v^\top Hv=H_0D(a),\qquad \|v\|^2=X^{2+o(1)} .
\]
Thus a bound $X^{-5/12+o(1)}$ for its Rayleigh quotient would
give $D(a)\le X^{5/6+o(1)}$. At this threshold $b=7/12$
and \eqref{countdegree} gives $X^{1/3+o(1)}$ directions above
it. The degree bound alone cannot choose the direction.
Changing the signs of the $r_p$ conjugates the matrix by an
integral diagonal isometry and leaves the degree and spectrum
unchanged. With $|r_p|$ the very same $v$ has quotient
$X^{-1/4+o(1)}$. For the lower bound repeat the good-pair
count on a fixed subinterval where $w$ is bounded below.
The upper bound follows from the row sum of $\Omega$ and
$\|a\|^2\ll X^{1+o(1)}$. This sign experiment need not
correspond to an automorphic form.

\begin{cor}[One fit for all longer windows]\label{longfit}
Fix $5/8\le\alpha<1$ and $H_*=\lfloor X^\alpha\rfloor$.
Using the data of Theorem~\ref{smallrecovery}, a single vector
in a fixed space of dimension at most $X^{7/12-\alpha/3+o(1)}$
satisfies \eqref{allwindow} for all $H\ge H_*$ and
\eqref{allcross} whenever $\max(H,L)\ge H_*$. Its interval
discrepancy is at most $X^{17/24+\alpha/6+o(1)}$. The dimension
exponent is optimal for arbitrary inputs as in
Proposition~\ref{universaldim}.
\end{cor}
\begin{proof}
Average the all-length vector $b$ on the prime positions in
each consecutive cell of $V=\lfloor X^{5/12+\alpha/3}\rfloor$
integers, giving $c$. Ignore empty cells. The residual $d=b-c$
has zero sum in each cell. Only the two boundary cells matter
in $W_Hd$. Each row uses at most $2V$ entries and each column
occurs in at most $2V$ such rows. Thus
$\|W_Hd\|_2\le(2V/H)\|d\|_2$, which fits \eqref{allwindow}
when $H\ge H_*$. The multiplier argument for \eqref{allcross}
again puts the longer average on the error. An interval costs
at most $\sqrt{2V}\|d\|_2$ in addition to \eqref{allinterval}.
This proves the stated bounds.

For the lower bound take $\alpha>5/8$. In the eigenvalue
count use $k=1$, $U=H_*$, $s_p=p/X$ and replace all $r_p$
by $1/\sqrt X$. The count proof applies by the prime number
theorem. Now $\Omega=H_*W_{H_*}^*W_{H_*}$ on prime positions.
Take $b'=5/6-\alpha/3+\epsilon<\alpha$ in \eqref{countdegree}.
If the proposed output space has dimension below this count,
there is an input of norm $\sqrt X$ in the counted subspace
whose average is orthogonal to all averaged outputs. Its squared
error is at least $X^{1+b'}/H_*$, exceeding the permitted
$X^{1/2+o(1)}(X/H_*)^{4/3}$. Let $\epsilon$ decrease to zero.
The endpoint follows by applying the result at every larger
$\alpha$.
\end{proof}

At $H_*=H_0$ the dimension exponent is $1/3$, and the discrepancy
exponent is $5/6$. The window error is still $X^{5/12+o(1)}$.
Thus the implication at the start of this section works with $c$
as well. The dimension here concerns a space fixed by the prime
positions. The eigenvectors of the Hecke metric can depend on
the missing coefficients.

\subsection{What the auxiliary restrictions establish}

Under (H), Appendices~\ref{joint} and~\ref{arcsec} control large
common divisors and selected arcs. The arc bound cannot be summed
over the circle. Appendices~\ref{directed}--\ref{longexc} quantify
the costs of changing maps, mixing pairs and imposing joint cuts.
Corollary~\ref{signedpeak} detects negative degree above the angular
resolution. Appendix~\ref{appsign} distinguishes prescribed signs
from a variable selection. Proposition~\ref{manyclasses} also uses
\cite[Corollary 1.2]{FiniteERH} alongside (H).

\subsection{Arithmetic meaning and scope}\label{shtuka}

For the quotients in \eqref{jointgram} we have no Frobenius
descent as in J.~Liu's function-field criterion
\cite[Theorem 8.4]{Jihao}, which also requires permutations,
convolution, coalescence and a nonzero trace. OpenAI's transposition
\cite[Theorem 10.2]{EC} requires ranks and local degrees on one
system. Here integral minors give \eqref{maxdegree} but leave
the prescribed direction open.

The contact prime is $p$ in \eqref{projrank} and an auxiliary
$\ell$ in Section~\ref{common}. For cyclotomic $\Psi_n$,
M\"obius inversion gives $\log\Psi_n(1)=\Lambda(n)$ for $n>1$
\cite{Framed,LB3}. Hence a place $\mathfrak P$ over $\ell$
contributes $f_{\mathfrak P}\sum_{j=1}^{\ord_{\mathfrak P}z}
\log\Psi_{\ell^j}(1)$ to $\log|\N_{D/\Q}z|$ for integral $z\ne0$,
where $f_{\mathfrak P}$ is the residue degree.

The table in Corollary~\ref{cmrecovery} uses the raw binary sum
$B(q)$ before division by $\sqrt q$. With $J=2\varphi((F_+F_-)^2)$,
$12J B(q)$ is the log ratio of two indices on $\Z[\zeta_7]$.
Diaconu's negative restriction \cite[Proposition~10.3.1, (10.2)]{DetLine}
supplies the local factors. Split ideal counts clear the denominators.
Already at $q=3$ neither image lattice need contain the other
\cite[Corollary~6.3 and Proposition~6.4]{CM}.

Le Blanc constructs a lattice chain \cite[Theorem 10.4]{LB1},
logarithmic weights \cite[Theorem 46.1]{LB2} and an integral
return map with prescribed annihilator \cite[Theorem 20.1]{LB4}.
The trace formula and growth criterion are separate steps
\cite[Theorems 10.2 and 19.3]{LB}. For $\xi$ one still needs the
signed return $2(\log p)\cos(jt_p)$ at split powers $p^j$
\cite[Appendix B]{Three}. In \eqref{projrank} the value of $f$
at the quotient remains an archimedean input.

OpenAI's recovery of Artin zeros from translated lengths
\cite[\S2 and the corollary on recovery from translates]{SACone}
uses the Artin critical-line theorem in the spectral energy.
For abelian varieties $1-p^{-z}F$ accounts for a deleted Euler
factor \cite{SACfour}. The regular algebraicity required by
\cite[Theorem 9.17]{Polarizable} excludes both forms here.
We use \cite{Polarizable,EC,BB} only for comparison.
The four main theorems require none of their zero assertions,
Dirichlet ERH or (H). Constants may depend on the form.
Complex traces, norm twists and cancellation under induction need
separate treatment.

\smallskip
\noindent\emph{Acknowledgement.} AI assistance was used extensively
in the derivations, checks and writing of this article.

\clearpage
\appendix
\addtocontents{toc}{\protect\readpart{Appendices. Further restrictions and their limits}}
\section{Common divisors of the gap and the cofactor}\label{joint}

Fix the class $p\equiv q\bmod\ell$. In each ordered summand of
the matrix, let $R$ be a retained prime of $N_{j,s}$, $s=\pm1$.
Write $m_s=N_{j,s}/R$ and
\[
 g_s=(|p-q|,m_s)=(|p-q|,N_{j,s})
     =(|p-q|,|\N_{D/\Q}(b+s u^j c)|).
\]
Indeed $R>M$, and $q$ is a unit modulo the gap. Write $B[g]$
and $B_{\ell,1}[g]$ for the full interval sums with the restriction
$g_s=g$ applied to each signed logarithm \emph{before} averaging
and symmetrizing. The labels are fixed as in Section~\ref{thinsect}. In particular
$B(\R)=\sum_g B[g]$, with the same identity after the extra contact.
No mean is subtracted.

\begin{thm}[Large common divisors]\label{jointthm}
Assume (H) of Section~\ref{near} for $1\le n\le P$ and odd
conductors at most $M^{17/50}$. For $H=\sqrt M$ and $1\le Y\le M$,
\begin{equation}\label{tailg}
 \sum_{g\ge Y}\left(|B[g]|+\E_\ell |B_{\ell,1}[g]|\right)
 \ll M^{o(1)}\left(M^{33/50}+\frac{M^{2B_{\rm sh}-1}}Y\right).
\end{equation}
In particular $g_s\ge M^{1/28}$ costs at most $M^{33/50+o(1)}$
both in the original sum and for a proportion $1-o(1)$ of the
test primes at each fixed scale and cutoff. The exceptional set
may depend on $Y$. For every test prime the part with $\ell\mid m_s$
alone costs at most $M^{1/2+o(1)}$, even in absolute values
and without the half-plane input.
\end{thm}

The point of the first estimate is to reach well below the size
of the prescribed modulus. It includes repeated factors and
allows different signs of the final sums at different $g$.
We give the local and analytic arguments separately.

\subsection{A uniform comparison with a prescribed divisor}
For positive odd $h\mid p-q$ let $A_{pq}(h)$ impose $h\mid N_{j,s}$ in
the corresponding sign. Write $\rho(h)$ for the probability that
a uniform element of $\OO_D/h\OO_D$ has norm zero modulo $h$.
We claim
\begin{equation}\label{divlocal}
 \rho(h)\ll h^{-1+o(1)},\qquad
 A_{pq}(h)=\rho(h)K_\circ(\log(p/q))+O(M^{-17/50+o(1)}).
\end{equation}
No even divisor occurs in this experiment. In \eqref{law},
$b\equiv2$ and $c\equiv1$ modulo four. Thus $pb+s u^j qc$
is a unit above two. The introductory example in Section~\ref{model}
does not use this sampling law. For odd $h$ the map
$(b,c)\mapsto pb+s u^j qc$ is invertible in integral coordinates
modulo $h$ because the order generated by the two radicals has index
a power of two and the $\sqrt3$ coefficients are $1,4$. At
$r^k\Vert h$, the norm condition on valuations $a_P$ above $r$
is $\sum_{P\mid r} f_P a_P\ge k$, with $f_P$ the residue degrees.
Taking first differences in each coordinate on $[0,k]$ expands
its indicator in conditions $P^{e_P}\mid (pb+s u^j qc)$ for all
$P$, $0\le e_P\le k$. Coefficients are bounded by $16$ and any
nonzero term has $\sum f_P e_P\ge k$. Thus each ideal condition
has index at least $h$ and the sum of absolute coefficients over
all primes together is $h^{o(1)}$ up to a constant.

Each residue pair modulo $h$ has mass $\ll h^{-4}$ since $h\le M<A$.
This proves the last assertion of the theorem by taking $h=\ell$,
using $O(M/\ell)$ choices of $p$ per $q$ and at most one $R$ per
norm. It also proves \eqref{divlocal} trivially for $h>M^{17/50}$.
For smaller $h$, the archimedean cell argument of Lemma~\ref{arch}
applied to each log norm separately has mesh $O(h/A)$ on each
residue pair. Summing gives error $O(\rho(h)(h/A)\log(2M))$.
The two continuous integrals have the same multiplier $\rho(h)$.

At primes dividing $3h$ the expected valuation terms cancel up to
the allowed error. Indeed for a split layer of size $d\le M^{2/5}$
above $r\mid h$, impose both conditions modulo $h r^k$ where
$d=(\N\qq)^k$. This modulus is at most $M^{37/50}$. Uniform
residues exchange signs by $c\mapsto-c$, and the total variation
error is $O(M^{37/50}/A)$ by cells. For $M^{2/5}<d\le U$ at these
primes, drop the restriction and use Lemma~\ref{small}: the sum of
the uniform terms is $O(M^{-2/5+o(1)})$, by geometric summation.
At three truncate the relative norm valuation at $k$ with
$3^k\asymp M^{2/5}$, using modulus $h3^k$. The tail requires both
inputs to be divisible by $3^{\lfloor k/2\rfloor}$, as in
Proposition~\ref{log}.
At nonsplit places of $D/K$ away from six, even equal valuations
need not cancel after different sign restrictions.
For a prime $\qq$ of $K$ inert in $D$, the layer of order $k$
requires $\qq^k\mid pb,qc$ simultaneously, since $1,u^j$ are
a local integral basis. Put $d_K=|\OO_K/\qq^k|$, so that
$|\OO_D/\qq^k\OO_D|=d_K^2$. For $d_K\le M^{2/5}$ compare
modulo $h r^k$, $r$ below $\qq$.
The total variation error per layer is in fact
$O((M^{37/50}/A)^6)$. The enlarged density has six integrable
derivatives by \eqref{law}. For modulus $m=hr^k$ the Fourier
coefficient at a nonzero shortest frequency $a/m$ is
$O((m/(A\|a\|))^6)$ by Lemma~\ref{small}. Inverting and summing
over residue classes cancels the normalization $m^{-4}$.
It remains to sum the inverse sixth powers of nonzero integral frequency
vectors in dimension four. This pays for all $O(M^{2/5}\log M)$
layers. For larger $d_K$ away from $pq$, each input costs
$O(1/d_K)$ by spacing $\sqrt{d_K}$ and the norm bound $O(A^2)$
on nonzero inputs. By independence the joint probability is
$O(d_K^{-2})$. Summing over base prime powers costs
$O(M^{-2/5+o(1)})$. Above $pq$ at least the other input must be
divisible by the place, at cost $O(M^{-1}\log^2 M)$ in total.

It remains to justify Lemma~\ref{small} for the simultaneous
conditions at split layers $I$ prime to $6h$. Fix an ideal
condition $\mathfrak c$ in the expansion at $h$. Set
$T=\mathfrak c\cap\OO_K$. At a split place with exponents
$e\ge f$ in $\mathfrak c$ the exponent of $T$ is $e$.
Let $J$ have exponent $e-f$ there, zero at inert places and
$e\bmod2$ at the ramified place with exponent $e$ above three.
At an inert place with exponent $e$, $T$ has exponent $e$,
and at three it has exponent $\lceil e/2\rceil$.
Consequently
\[
 J\mid T,\quad \N\mathfrak c=(\N T)^2/\N J,\qquad
 [\OO_K^2:\text{joint solution lattice}]=d(\N T)^2/\N J.
\]
The last identity uses the coordinate isomorphism at $h$ and
the primitive layer at $I$.

Take a nonzero pair of dual frequencies $(X_1,X_2)$ modulo
$\OO_K^2$ as in Lemma~\ref{small}, including the factor four.
Clear denominators with a fixed $0\ne\gamma\in IT$ of size
$O(\sqrt{d\N T})$. Then $v=\gamma(X_2,-X_1)$ is integral
and solves the $I$ layer. At the split place above, the dual
is a sum of multiples of the two rows $(p,s u^j q)$ evaluated
on the two branches, with denominator exponents $e,f$.
Locally write these rows as $R_1,R_2$ and take a uniformizer
$\pi$. Multiplication by $\gamma$ sends
$\pi^{-e}\OO_{K,\qq}R_1+\pi^{-f}\OO_{K,\qq}R_2$
into $\OO_{K,\qq}R_1+\pi^{e-f}\OO_{K,\qq}R_2$, since
$\ord_\qq\gamma\ge e$. The quarter turn defining $v$ therefore
gives $R_1v=0\bmod\pi^{e-f}$. At three, for $e=2a+1$, the condition forces $b,c$
divisible by $3^a$ and one extra linear congruence modulo three
on their quotients, with $u^j$ reduced to its constant term.
This gives the same row assertion modulo three. Hence
\[
 \N J\mid |\N_{D/\Q}(v_1+s u^j v_2)|,\qquad
 d\mid |\N_{D/\Q}(pv_1+s u^j qv_2)|.
\]
Here taking a relative norm preserves divisibility by each
prescribed base prime power. The first divisibility uses $p\equiv q\bmod h$ and $J\mid h\OO_K$.
It applies also to differences of the vectors in the dyadic count,
since the branch choices at $h$ are fixed. The first norm is nonzero
on every nonzero vector. The spacing is therefore $\gg(\N J)^{1/4}$,
including from zero.

For $D_1/2<d\le D_1$, frequencies of size at most $w_1$ give
vectors in a box of radius $O(\sqrt{D_1\N T}\,w_1)$. Packing gives
$O((D_1\N T)^2w_1^4/\N J)$ possible nonzero vectors. For fixed $v$ the second divisibility charges at most
$O(\log M)$ since above any rational prime $r$ there are boundedly many
branches and the sum of the layer weights on each is at most
$\ord_r|\N_{D/\Q}(pv_1+s u^j qv_2)|\log r$. The vector determines
the frequency within a layer. Dividing by the joint index cancels
the entire extra factor. The same dyadic sum as before costs
$O(D_1 A^{-4}\log M)$. The zero frequency is independent of
the sign. Summing through $U$ gives $M^{-17/50+o(1)}$ including
all ideal conditions. Higher powers above $U$ and the exceptional
primes of Definition~\ref{mask} are bounded absolutely without
the restriction, as in \eqref{entv3}. This proves \eqref{divlocal}.

\subsection{The conductor average}
Here is the analytic estimate used after the local comparison.
For $b=z,z'$ write $V_b(\chi,t)=\sum_p b_p\chi(p)(p/M)^{it}$.
For odd primitive conductors $d\asymp F\le M^{17/50}$, including
the trivial character, and $|t|\le(\log M)^3$, we need
\begin{equation}\label{twistjoint}
 \sum_{d\asymp F}\ \sideset{}{^*}\sum_{\chi\bmod d}
 |V_b(\chi,t)|^2\ll M^{2B_{\rm sh}-1+o(1)}F .
\end{equation}
For $F\ge M^{1/3}$ the multiplicative large sieve suffices since
$M+F^2\ll M^{2B_{\rm sh}-1}F$. We use the primitive version of
\eqref{charv3}: the same proof works for all moduli since a
primitive character has additive transform supported on reduced
fractions. Indeed at a nonunit frequency its stabilizer contains
a unit on which the character is nontrivial, by primitivity.

For smaller $F$ we give a zero detection argument using the
classical sieve and Mellin inversion (cf.\ \cite[Chs.~5, 7]{IK}).
By \eqref{filter} and the truncation used in Section~\ref{near},
it suffices to take a single $1\le n\le P$. Use
\[
 L_\chi(s)=L_K(s,\xi^n(\chi\circ\N)).
\]
It is entire since the two real frequencies differ. Its finite
conductor is $d\OO_K$ since at odd primes the norm maps units and each
successive principal unit group onto the corresponding rational
group by unramifiedness (on successive quotients use the residue
norm and trace). The coefficients are $a_m\chi(m)$, where $a_m$
is independent of $\chi$ and bounded by the divisor function.
The same bound holds for the inverse coefficients $b_m$ before
twisting, by the degree-two Euler factors.

Let $Z(\sigma)$ count the zeros in this family with real part at
least $\sigma$ through height $(\log M)^4$, including multiplicity.
For $2/3\le\sigma\le B_{\rm sh}$ we claim
\begin{equation}\label{detjoint}
 Z(\sigma)\ll M^{o(1)}
       (F^{6(1-\sigma)}+F^{2-3(\sigma-1/2)}).
\end{equation}
Each character contributes at most a power of $\log M$ by the
unit-height count $O(\log(3+d+n+|\gamma|))$ at ordinate $\gamma$
from the local partial fraction estimate \cite[Ch.~5]{IK}. For $F\ge2$ put $L_0=F^2$,
$W=F^3$ and $P_\chi(s)=\sum_{m\le L_0} b_m\chi(m)m^{-s}$.
At a zero $\rho=\beta+i\gamma$ Mellin inversion gives
\[
 e^{-1/W}+\sum_{m>L_0} c_m\chi(m)m^{-\rho}e^{-m/W}
 =\frac1{2\pi i}\int_{\Re w=1/2-\beta}
       (L_\chi P_\chi)(\rho+w)\Gamma(w) W^w\dd w ,
\]
where $c_m=\sum_{uv=m,\,v\le L_0}a_u b_v$. The residue at zero
vanishes. Thus either the sum or the integral has modulus $\gg1$.

In the first case truncate at $W(\log M)^2$ and use dyadic
intervals $m\asymp N$. The second moment of the supremum on
$\sigma\le\beta\le B_{\rm sh}$, $|\gamma|\le(\log M)^4$ costs
$M^{o(1)}(F^2+N)N^{1-2\sigma}$ by the primitive sieve since
$|c_m|\le m^{o(1)}$. To take the supremum, integrate the first
derivatives and the mixed derivative from a corner of the rectangle.
Cauchy--Schwarz costs only logarithms, including the factors
$\log m$ in the differentiated coefficients. Since $N\gg F^2$
this gives the first term in \eqref{detjoint}.

In the second case truncate the integral at $|\Im w|\le(\log M)^2$
by Stirling and polynomial growth. At each common height
$|v|\le 2(\log M)^4$ both $P_\chi$ and $L_\chi$ on $1/2+iv$
have second moment $\ll F^2 M^{o(1)}$. For the latter, smooth
its Dirichlet series by $e^{-m/F^2}$ and shift the Mellin line to
$\Re w=-3/4$. The functional equation at real part $-1/4$
costs $O(F^{3/2}(1+n+|v+\Im w|)^C)$, cancelled in $F$ by
$(F^2)^{-3/4}$. Thus the difference is at most polylogarithmic. The only crossed pole of the integrand
is that of $\Gamma(w)$ at zero.
Apply the sieve to the series through $F^2(\log M)^2$.
In the detection integral change variable to $v=\gamma+\Im w$,
bound the gamma factor uniformly and apply Cauchy--Schwarz over
characters. This gives $M^{o(1)}W^{1/2-\sigma}F^2$, proving
\eqref{detjoint}. Bounded conductors follow from the local count.

Now apply the explicit formula as in \eqref{uniformpowers}.
At a split input prime the twist multiplies both angular branches by
$\chi(p)$. There is no constant harmonic because $a_0=0$ in
\eqref{filter}. The omitted prime powers cost $M^{o(1)}$ per character and the
height tail is negligible by \eqref{tilt}. Below $2/3$ the trivial count costs
$M^{1/3+o(1)}F^2\le M^{2/3+o(1)}F$.
For real parts above $2/3$ group in widths $1/\log M$.
Each group costs at most $M^{2\sigma-1+o(1)}Z(\sigma)$ by the
local count. Both products with the two powers of $F$ in
\eqref{detjoint} are nondecreasing in $\sigma$ since $F\le M^{1/3}$.
Both exponents of $F$ at $\sigma=B_{\rm sh}$ are less than one,
since $6(1-B_{\rm sh})<1$ and $2-3(B_{\rm sh}-1/2)<1$.
A stronger half-plane can always be weakened to (H) here.
This proves
\eqref{twistjoint}.

\subsection{Summing the uncentred terms}
\begin{proof}[Proof of Theorem~\ref{jointthm}]
M\"obius inversion writes the restriction $g_s=g$ as
$\sum_{g\mid h\mid g_s}\mu(h/g)$. Summing absolute values over
$g\ge Y$ thus costs at most the divisor function of $h$ for
each $h\ge Y$. In \eqref{divlocal} the total error per pair
is still $M^{-17/50+o(1)}$ since $h\mid p-q$. The same bound
absorbs the main terms for $h>M^{17/50}$. In either measurement
the error after the labels and normalization costs $M^{33/50+o(1)}$.

For each remaining $h$ expand $p\equiv q\bmod h$ by character
orthogonality and integrate the kernel against $v_\circ$.
The coefficient per character is bounded by
$M^{o(1)}\rho(h)/\varphi(h)\ll M^{o(1)}/h^2$.
In the sparse sum we also expand $p\equiv q\bmod\ell$,
with coefficient one per character. For every fixed character
modulo $h$, nonprincipal characters modulo $\ell$ cost
$M^{1/2+o(1)}$ in mean by \eqref{charv3}, applied over $\ell$
alone to the twisted labels, as in Theorem~\ref{thin}.
Summation over $h$ and its characters costs only $M^{o(1)}$ more.

The principal character modulo $\ell$ gives exactly the
unrestricted calculation. Truncate the kernel integral at
$(\log M)^3$ by \eqref{tilt}. For $h\asymp D_2$ and inducing
conductor $d\asymp F$, each primitive character occurs at most
$O(D_2/F)$ times, since $d\mid h$ and the input primes exceed $h$.
Cauchy--Schwarz and \eqref{twistjoint} give cost
\[
 M^{o(1)}D_2^{-2}(D_2/F) M^{2B_{\rm sh}-1} F .
\]
Sum dyadically for $F\ll D_2$ and $D_2\gg Y$ to obtain
\eqref{tailg}. Markov's inequality gives the assertion for
typical primes since $2B_{\rm sh}-1-1/28<33/50$.
This last comparison needs $B_{\rm sh}<(1+33/50+1/28)/2$.
\end{proof}

At $Y=1$ the exponent is still $2B_{\rm sh}-1$. In particular, the
term $h=1$ in the formula for $g_s=1$ has coefficient one
and contains the full kernel. The estimate removes the large
common divisors without giving the needed lower bound for the
remaining signed sum.

\section{The coprime sum in generator coordinates}\label{arcsec}

Can one restrict the coprime sum to a neighbourhood of the
opposite angles and estimate the rest separately? We compute the
signed mass in a short arc for two choices of coordinate.
Under (H) in the range of Theorem~\ref{arc}, both exhibit a
large positive central contribution. Its complement already
violates the desired lower bound on its own.

Use normalized circle measure $\dd x/(2\pi)$ and write $|I|$
for arc length in radians. For independently chosen conjugates
of the two prime generators put
\begin{equation}\label{arccoord}
 x_\lambda=t_p-t_q+\lambda\log(p/q)-\pi\pmod{2\pi},
 \qquad \lambda=0,\tau .
\end{equation}
Here $t_p$ takes the sign of the chosen orientation. At $\lambda=0$
this reads the difference of the two angles. At $\lambda=\tau$
it is $2\tau\log(\pi_p/\pi_q)-\pi$ for the chosen totally positive
generators, since $\pi_p\pi_p^*=p$. Both expressions are invariant
under the allowed units. The two signs of $t_q$ retain both
readings of \eqref{localv3}.

In $B[1]$ insert $\mathbf1_I(x_\lambda)$ on each pair before
averaging the auxiliary variables. Average over the four choices
of conjugates, keeping the order of the labels fixed. Denote the
result by $C_\lambda(I)$ and its prescribed-class version from
$B_{\ell,1}[1]$ by $C_{\lambda,\ell}(I)$. The coprimality test
is still made on each sign separately.

Define the positive constant and the real profile
\begin{align*}
 c_*&=\tfrac14\prod_{r>2,\ r\ {\rm prime}}
         (1-\rho(r)/(r-1)),\\
 D(v)&=\int_\R v_\circ(t)
          \left|\int_{1/2}^1 w(y)y^{i(t+v)}\dd y\right|^2\dd t,\qquad
 F_\lambda(x)=c_*\sum_{n\in\Z}a_n^2 D(n\lambda)e^{inx}.
\end{align*}
The product converges by \eqref{divlocal}. Every $D(v)$ is positive
by the strictly positive density and the nonzero weight. The
coefficients $a_n$ depend on the chosen scale. In particular,
$F_\lambda$ has mean zero and first Fourier coefficient
$c_*D(\lambda)>0$, independent of the filter choices.

\begin{thm}[Signed mass in a generator arc]\label{arc}
Assume (H) of Section~\ref{near} for $|n|\le4M^{19/50}$,
including zero, and odd conductors at most $M^{17/50}$.
The exceptional test primes may depend on $M$ and $\lambda$.
Let $\delta=M^{-1/4}$, $H=\sqrt M$, and
$L_\lambda(I)=M\int_I F_\lambda(x)\dd x/(2\pi)$. For either coordinate,
\begin{equation}\label{arclaw}
 \sup_{|I|\le\delta}|C_\lambda(I)-L_\lambda(I)|
 +\E_\ell\sup_{|I|\le\delta}
 |C_{\lambda,\ell}(I)-L_\lambda(I)|\ll M^{127/200+o(1)} .
\end{equation}
For $I_0=[-\delta/2,\delta/2]$, in the original sum and for a
proportion $1-o(1)$ of test primes, the central mass is positive
of size $M^{3/4+o(1)}$ and the complementary mass is negative
of the same size.
\end{thm}

\subsection{A mean square along a moving height}
The key estimate involves an angular power and an ordinate moving
together. Let $\chi$ be primitive of odd conductor $d\le M^{3/25}$,
let $|k|\le P$, $|v|\le(\log M)^3$ and $1\le T\le M^{19/50}$.
For $m\ne0$ write
\[
 S_m(\chi,t)=\sum_p u_p\chi(p)\cos(mt_p)(p/M)^{it}.
\]
With $B_{\rm sh}$ as in Theorem~\ref{jointthm}, we claim
\begin{equation}\label{movingpower}
 \sum_{\substack{|n|\le T\\n+k\ne0}}
 |S_{n+k}(\chi,v+n\lambda)|^2
 \ll M^{o(1)}\left(T M^{1/2}
   +M^{2B_{\rm sh}-1}(T^2 d)^{2(1-B_{\rm sh})}\right).
\end{equation}

\paragraph{Spacing with the norm included.}
For integral ideals $\aaI=(\alpha)$ of norm $m\asymp L$, balance
the absolute values of the two embeddings by a unit, so both are
$\asymp\sqrt L$. For either sign the points
\[
 \arg\xi(\aaI)\ \pm\lambda\log m \pmod{2\pi}
\]
are separated by $\gg1/L$ after equal points are identified.
For $\lambda=0$ compare the absolute ratios of the embeddings.
Only boundedly many powers of $1+\sqrt2$ are needed to align the
two logarithms modulo the period. After this unit change, the
difference of the cross products, allowing for absolute values,
is either an integer multiple of $2\sqrt2$ or an integer.
If the absolute ratios coincide after this unit change,
the quotient has equal or opposite conjugates. Thus the
generators lie on the same rational line or on lines differing
by a factor of $\sqrt2$. For $\lambda=\tau$ the points are $2\tau\log|\alpha|$
or $-2\tau\log|\alpha^*|$. After the bounded unit change a nonzero
difference of generators up to sign is $\gg L^{-1/2}$ at the
chosen embedding by its integral norm. Coincidence here forces
the same ideal.

For coefficients $|b_\aaI|\le M^{o(1)}L^{-1/2}$, the squared
mass after grouping is $M^{o(1)}$ for polynomial $L$. Indeed
in a fixed lattice box of radius $O(\sqrt L)$, primitive integral
directions of length $\asymp R$ number $O(R^2)$ and have
$O(\sqrt L/R)$ multiples each. Sum the squared group bounds
dyadically, allowing the bounded number of unit and line choices.
The additive sieve used in \eqref{charv3} (or its transpose) gives
\begin{equation}\label{raysieve}
 \sum_{|n|\le T}\left|\sum_{\N\aaI\asymp L}
 b_\aaI\,\xi(\aaI)^n(\N\aaI)^{\pm in\lambda}\right|^2
 \ll (T+L)M^{o(1)} .
\end{equation}
The same bound holds with the angular sign reversed. In particular
the split prime angles in either coordinate have bounded
multiplicity, since distinct rational primes cannot be related
by a rational square or twice a rational square.

\paragraph{Detection.}
Write $L_n$ for the function of $\xi^{n+k}(\chi\circ\N)$,
omitting $n=-k$. Count zeros with $\beta\ge\sigma$ and
$|\gamma+v+n\lambda|\le(\log M)^4$ over $|n|\le T$.
For $3/4\le\sigma\le B_{\rm sh}$ we show their number is
\begin{equation}\label{movecount}
 \ll M^{o(1)} Y^{2(1-\sigma)},\qquad Y=T^2d .
\end{equation}
First, uniformly for $|u|\le 3(\log M)^4$,
\[
 \sum_{|n|\le T,\ n\ne-k}|L_n(1/2+i(u-n\lambda))|^2
 \ll Td M^{o(1)} .
\]
Here are details of the length used in this step. Write
$s_n=1/2+i(u-n\lambda)$, $Q=Td$ and
$L_n(s)=X_n(s)L_n^\vee(1-s)$ for the functional equation.
Integrate $L_n(s_n+w)Q^w e^{w^2}/w$ with factor $1/(2\pi i)$
on $\Re w=1$, shift to $-1$ and change $w$ to $-w$ in the
shifted integral. Thus the value is the sum of the initial
integral and the one with $L_n(s_n+w)Q^w$ replaced by
$X_n(s_n-w)L_n^\vee(1-s_n+w)Q^{-w}$.
Stirling gives, for fixed $a=\Re w>0$,
\[
 |X_n(s_n-w)|\ll_a
 \{d(2+|n+k|+|u-n\lambda|+|\Im w|)\}^{2a}.
\]
The quotient has no poles in this half-plane. Expand the two
series on the initial lines and split into dyadic intervals
of ideal norm $L$. For $L\le Q$ move each finite sum to
$a=\varepsilon$, and otherwise take $a=2$. By \eqref{raysieve}
the $\ell^2$ norm over $n$ of either integral on this piece
is $\ll_{\varepsilon} M^{o(1)}(T+L)^{1/2}(Q/L)^a$.
Indeed the gamma quotient is a multiplier outside the ideal
sum and the remaining shift in the coefficients is common.
The Gaussian absorbs the vertical growth. The estimate for
arbitrarily large $L$ uses $(LM)^\varepsilon$ in place of
$M^{o(1)}$, which still gives a summable tail. Summing and
letting $\varepsilon$ decrease proves the assertion.

Use the detector of \eqref{detjoint} with the inverse series
through $T$ and smoothing length $Y$. Coefficients on ideals
are bounded by divisor functions, with all dependence on $n$
in the character. For the polynomial alternative, on $L\gg T$
through $Y(\log M)^2$, \eqref{raysieve} costs
$(T+L)L^{1-2\sigma}M^{o(1)}\ll Y^{2(1-\sigma)}M^{o(1)}$.
Take the supremum over the real part and the translated ordinate
$\gamma+n\lambda$ by the same two derivatives as in
\eqref{detjoint}. For each $n$ the number of zeros in the translated window
is polylogarithmic by the unit-height count, including multiplicity.
Thus taking the supremum before summing over $n$ suffices.
For the integral alternative, the inverse polynomial has second
moment $\ll TM^{o(1)}$ by \eqref{raysieve}. Translate the integration
variable by $n\lambda$ before Cauchy--Schwarz. The cost is
\[
 M^{o(1)}Y^{1/2-\sigma}(Td)^{1/2}T^{1/2}
 =M^{o(1)}Y^{1-\sigma}.
\]
This proves \eqref{movecount}. Apply the explicit formula as
in \eqref{twistjoint}. Real parts below $3/4$ cost the first
term of \eqref{movingpower}. Above this point group in widths
$1/\log M$ and use \eqref{movecount}. The product
$M^{2\sigma-1}Y^{2(1-\sigma)}$ increases with $\sigma$ since
$Y\le M^{22/25}$. This proves \eqref{movingpower}.

\subsection{Proof of Theorem~\ref{arc}}
Set $\eta=M^{-37/100}$ and smooth the arc indicator by a
nonnegative even smooth probability bump of radius $\eta$.
Use Fourier coefficients with the convention $e^{-inx}$ in
the integral. The smoothed coefficients have a common majorant
\[
 C_A\min(\delta,(1+|n|)^{-1})(1+\eta|n|)^{-A}
\]
with sum $O(\log M)$ and negligible tail beyond $M^{19/50}$
on taking $A$ sufficiently large. By the prime spacing above,
an unrestricted arc of length $b$ costs $O(M^{o(1)}(1+Mb))$
in absolute values with any weights bounded by $M^{-1+o(1)}$
per pair. This also holds in mean for the supremum over such
arcs in the prescribed class, with an additional $M^{1/2+o(1)}$
for $b=\delta$ or $O(\eta)$. Indeed, majorize the count by
smoothing a slightly larger arc and use the constant positive
pair weight $1/M$. At each frequency the two endpoints separate.
The principal character gives the unrestricted estimate, and
\eqref{charv3} over $\ell$ alone bounds the others as in
Theorem~\ref{thin}. This works also for translated boundary
arcs and either choice of endpoint conventions. Smoothing thus
costs $M^{63/100+o(1)}$, including for the integral of the profile.

By \eqref{divlocal} and inversion the coprime entry for $p\ne q$
is
\[
 K_\circ(\log(p/q))\prod_{r\mid p-q,\ r>2}(1-\rho(r))
       +O(M^{-17/50+o(1)}).
\]
The preceding counts pay for the entrywise error on the enlarged
arc. Expand the product as in Theorem~\ref{jointthm}, retaining
$h\le M^{3/25}$. The omitted terms cost at most
$M^{1-1/4-3/25+o(1)}$ by the divisor bound per pair. We can now
include $p=q$ in the truncated expression because $z_p z'_p=0$.

Expand the remaining congruences in characters modulo $h$,
with coefficient $\mu(h)\rho(h)/\varphi(h)$. The sum of absolute
coefficients over $h$ and all its characters is $M^{o(1)}$.
Integrate the kernel against $v_\circ(v)$, restricting to
$|v|\le(\log M)^3$ by \eqref{tilt}. In the prescribed class the
nonprincipal characters modulo $\ell$ cost $M^{1/2+o(1)}$ in
mean, by \eqref{charv3} with each angular frequency, $v$ and
the character modulo $h$ fixed. The common Fourier majorant
allows the supremum before taking this mean. It remains to
compute the unrestricted expression.

Replace each character modulo $h$ by its primitive inducer $\chi$.
At arc frequency $n$ the two endpoint sums, apart from an
overall $(-1)^n$, are
\[
 \sum_k a_k S_{n+k}(\chi,v+n\lambda),\qquad
 \overline{\sum_l (-1)^l a_l S_{n+l}(\chi,v+n\lambda)} .
\]
This follows by averaging the two conjugates at each endpoint
and using $a_{-k}=a_k$. Truncate at $|k|,|l|\le P$ by
Section~\ref{angular}. If both indices $n+k,n+l$ are nonzero,
apply Cauchy--Schwarz in $n$ and \eqref{movingpower}. On
$|n|\asymp T=M^b$ (including zero in the first piece) the
second term has exponent at most
\[
 2B_{\rm sh}-1+2(1-B_{\rm sh})(2b+3/25)-\max(1/4,b).
\]
At the maximum $b=1/4$ this is $0.76B_{\rm sh}-0.01<0.635$. The
first term costs at most $M^{1/2+o(1)}$. The last dyadic piece
can be capped at $M^{19/50}$. All filter losses are $M^{o(1)}$.

For a zero index use $S_0$ with cosine one. For $|t|\le
2(\log M)^3$, the same contour shift, retaining the pole,
gives
\[
 S_0(\chi,t)=\mathbf1_{d=1}\frac{\sqrt M}{2}
       \int_{1/2}^1 w(y)y^{it}\dd y+O(M^{B_{\rm sh}-1/2+o(1)}).
\]
Indeed the two degree-one prime ideals give the factor two in
the Hecke sum. An odd conductor $d>1$ remains ramified after
the norm pullback, so only $d=1$ gives a pole. Other prime
powers cost $M^{o(1)}$. The corresponding nonzero harmonics
at these heights have only the error term. Thus terms with
at least one zero index, necessarily $|n|\le P$, cost at most
$M^{B_{\rm sh}-1/4+o(1)}$ apart from the product of the two poles.

For the latter $k=l=-n$ and the two signs cancel. The integral
in $v$ gives $D(n\lambda)$ and the principal characters give
$\tfrac14\sum_h\mu(h)\rho(h)/\varphi(h)$ over odd $h$ up to the
cutoff. Extending to $c_*$ costs $M^{1-1/4-3/25+o(1)}$ by
\eqref{divlocal}. Undo the smoothing and restore the negligible
filter tail to obtain \eqref{arclaw}.

On $I_0$ every cosine through $P$ is at least $1/2$ for large
$M$, while $a_1=1$. Hence $L_\lambda(I_0)\gg M^{3/4}$ and
$L_\lambda(I_0)\le M^{3/4+o(1)}$. By Theorem~\ref{jointthm}
at $Y=1$ the whole coprime sum costs at most
$M^{2B_{\rm sh}-1+o(1)}$ in either measurement in mean. Since
$2B_{\rm sh}-1<3/4$, subtraction and Markov prove the sign assertions.
\hfill$\square$

\begin{cor}[Uncentred cancellation on equally spaced arcs]\label{comb}
Assume (H) as in Theorem~\ref{arc}. Put $m=P+1$.
For any centre $b$ take the union
\[
 E_b=\bigcup_{j=0}^{m-1}(b+2\pi j/m+I_0).
\]
Then
\[
 \sup_b|C_\lambda(E_b)|+
 \E_\ell\sup_b|C_{\lambda,\ell}(E_b)|
 \ll M^{127/200+o(1)}.
\]
At $b=0$ the central arc alone has size $M^{3/4+o(1)}$.
The other $m-1$ arcs together have the opposite sign and
cancel it to the displayed precision, also for typical test primes.
\end{cor}
\begin{proof}
The arcs are disjoint for large $M$. Sum \eqref{arclaw} at
their actual centres. A Fourier term in the profile survives only
if $m\mid n$. The zero coefficient vanishes, and $|n|\ge m$
costs less than any negative power by the tail of \eqref{filter}.
The $m$ errors cost a subpower factor. No centring of the
arithmetic sum or choice of signs is needed.
\end{proof}

\begin{cor}[Loss on separating the arcs]\label{arcloss}
Assume (H) as in Theorem~\ref{arc}.
Partition the circle into $\lceil 2\pi/\delta\rceil$ equal
half-open arcs. In either coordinate and for both measurements
(for a proportion $1-o(1)$ of test primes in the sparse case),
the sum of the positive parts and the sum of the negative parts
of the arc masses are each at least a constant times $M$.
\end{cor}
\begin{proof}
The sum of the absolute errors in \eqref{arclaw} over the
partition is at most $M^{177/200+o(1)}$ in mean. Multiply each
arc mass by the cosine of its centre and sum. Replacing this
step function by the cosine in the main term costs
$O(M^{1+o(1)}\delta)$ since $\|F_\lambda\|_\infty\le M^{o(1)}$.
Thus the result is $c_*D(\lambda)M+o(M)$ for typical primes
and for the unrestricted measurement. This bounds the sum of
absolute values from below. The signed total is $o(M)$ by
Theorem~\ref{jointthm}, giving both assertions.
\end{proof}

The lower bound of order $M$ comes from the first angular
frequency. Its integral against the constant function is zero.
The equally spaced arcs occupy only $M^{-1/4+o(1)}$ of the circle.
Summing the individual errors over a full partition costs more
than the estimate in Theorem~\ref{jointthm}.
A lower bound for the complete uncentred coprime sum remains open.

\section{Directed comparison on the conjugate sections}\label{directed}

A comparison by integral maps would be useful if its cost could
be bounded before estimating the signed sum. We test this on the
actual retained contacts. We use the distinction between a quotient
and an embedded lattice in \cite[Vol.~II, Chs.~3--5]{VR} and the
minimization over equivariant maps in \cite[Vol.~II, Ch.~6]{VR}.
The comparison of sections in \cite[Theorem~10.2, (10.44)]{EC}
uses a common object in both directions. We use a common metric
and test restrictions to subspaces. We do not assume a section
rank formula for our lattices.

\subsection{The two lattices}
Work with $B[1]$, optionally with the extra class of $B_{\ell,1}[1]$.
Use both orders of the prime pair, with coefficient
$w_{pq}=(z_p z'_q+z_q z'_p)/2$ in each order. Choose totally positive
generators of size $\asymp\sqrt p$ in both embeddings, using powers
of $(1+\sqrt2)^2$. Average over the four conjugate choices as in
Appendix~\ref{arcsec}. For each retained term let $x,y$ denote the
ratios of the entries in the two columns of \eqref{colsv3},
\[
 x=\pi_p/B_\epsilon,\qquad
 y=-s u^j c B_\epsilon^*/(b\pi_p^*),\qquad j=1,2 .
\]
Give the term colour $\operatorname{sgn}(s w_{pq})$ and omit zero
weights. The retained $R>U$ divides a norm at most $V<R^2$.
Consequently a unique prime $\mathfrak P$ of $D$ of norm $R$
occurs, with order one. All entries are units there since
$|\N_{K/\Q}(b)|,|\N_{K/\Q}(c)|\ll A^2<R$.
Thus $x=y\bmod\mathfrak P$.

Use one centre for each oriented ordered input, and a separate
leaf for each incident term, allowing integer multiplicities.
One may also split a centre into copies and distribute its leaves
among them. The coordinates are indexed by the centres and leaves.
A leaf $e$ has centre $i(e)$ and prime $\mathfrak P_e$.
In the same ambient free $\OO_D$-lattice put
\[
 L_\pm=\{v:v_e\equiv v_{i(e)}\bmod\mathfrak P_e
                    \text{ for every leaf of colour }\pm\}.
\]
Only the indicated leaves are constrained. For each colour let
$S_\pm$ sum $\log R$ over leaves, $H_\pm$ over distinct
$(i(e),\mathfrak P_e)$, and $G_\pm$ over distinct
$(i(e),\mathfrak P_e,y_e^2)$. The ambient log indices are
$S_\pm$ by independent choice of the leaf coordinates.
Conjugating one input generator only permutes the oriented
copies, preserving the determinant in \eqref{colsv3}. Pull back a comparison with this relabelling, including its
metric and marks, before testing a map.

Equip the ambient vector space at each real embedding $\sigma$ of $D$
with the same Euclidean metric for both lattices. For a generically
invertible $D$-linear map $F:L_-\to L_+$ set
\[
 h^+(F)=\sum_\sigma\sum_i \log^+ s_i(F_\sigma),\qquad
 \log [L_+:FL_-]=S_- - S_+ + \log|\N_{D/\Q}\det F|,
\]
where $s_i$ are singular values and $\log^+ r=\max(0,\log r)$.
We use sums over places without division by the field degree.
In particular $h^+$ pays for expansion on exterior powers.
It need not equal the signed log determinant.

\begin{prop}[The directed minimum]\label{colon}
Require $F$ to commute with the diagonal operator having entries
$x_i^2$ and $y_e^2$ on the respective coordinates. Then
\[
 \min_F\log [L_+:FL_-]=H_++G_-,\qquad
 \min_{F':L_+\to L_-}\log [L_-:F'L_+]=H_-+G_+
\]
under the same requirement. If no triple counted by $G_\pm$
is repeated within its colour, then for orthogonal coordinate axes
the minimum of $h^+(F)$ is $S_++H_+$, and in reverse it is
$S_-+H_-$. Such a realization is always possible by splitting
centres.
\end{prop}

\begin{proof}
One may use the order of integral tuples constant on equal
eigenvalues and satisfying all the contact congruences. It acts
on both lattices and spans the algebra generated by the operator
because it contains the tuples constant on the same classes multiplied
by the product of all contact primes. The commutant allows
arbitrary mixing within each eigenvalue. Centre and leaf blocks
are separate since $u^{2j}\notin K$. Here $u=2+\sqrt3$
and the extra test with $j=0$ supplies no leaf.

At a given $\mathfrak P$, all incident leaves with the same
generic $y^2$ have the same colour. Indeed the corresponding
$x$ agree up to sign modulo $\mathfrak P$. The numerator of
$x_1\pm x_2$ after cross multiplication has absolute $K$-norm
$O(M^2)<R$, so it vanishes. Positivity rules out $x_1=-x_2$,
and taking norms recovers the reduced fraction $p/q$. The
incident $y$ must also agree, since opposite values cannot both
reduce to the same unit at an odd prime. Both $b,c$ are totally
positive by \eqref{law}, and $2+\sqrt3$ and $2-\sqrt3$ are positive.
Thus the real sign of $y$ is exactly $-s$.

Localize at $\mathfrak P$. The projection of $L_-$ to the centre
space is full. Its projection to a single leaf block identifies
the active negative entries at each centre modulo $\mathfrak P$,
with no further constraint. Thus a group of $a$ such entries
costs $a-1$ in projected length. In a block with an active
positive leaf the projection is full. Testing vectors supported
there forces the corresponding positive row of the map to vanish
modulo $\mathfrak P$. For an incident centre, prescribe an arbitrary integral
vector of centre coordinates and lift it to $L_-$ by copying
each required centre coordinate to its negative leaves. Every
positive output leaf just tested vanishes modulo $\mathfrak P$,
so the corresponding output centre vanishes as well. Varying
the prescribed vector forces the full row at that centre to
vanish modulo $\mathfrak P$.
On the remaining leaf blocks, determinants can have poles of
order at most the projected length, since their outputs are
integral. Summing these bounds gives
\[
 \log|\N_{D/\Q}\det F|\ \ge\ S_++H_+-(S_--G_-).
\]

For simultaneous attainment we use ordinary principal ideals.
The biquadratic discriminant is $8\cdot12\cdot24$, giving
Minkowski bound $9/2$. The prime over two is unique since
$\sqrt{2+\sqrt3}-1$ has Eisenstein polynomial at two obtained by
shifting $X^4-4X^2+1$ by one. It generates that prime.
There is no prime of norm three since three is inert in $K$.
This proves class number one. In each repeated negative group
keep one row and replace each other row by its difference from
the first divided by a generator of the group prime. This is
integral on $L_-$ and each leaf is used at just one prime.
Multiply every positive leaf row by a generator of its prime,
and every centre row by a generator of the product of its
distinct positive primes. This map realizes equality.

In the absence of repetitions the map just constructed is
diagonal. Other commuting maps may still mix equal eigenvalues,
but the determinant bound applies to all of them. Balance each nonunit
multiplier by units so that its four log absolute values differ
from their mean by $O(1)$. The log vectors of $1+\sqrt2$,
$2+\sqrt3$ and $5+2\sqrt6$ span the sum-zero hyperplane,
by the three different quadratic sign patterns. Every nontrivial
product has norm $>U$, so all four absolute values are at least
one for large $M$. No positivity of the multiplier is required.
The determinant bound now gives the exact minimum of $h^+$.
Interchanging colours proves the reverse statements.
\end{proof}

\subsection{Preserving only the first angular reading}
For the actual sum use a denominator $D_0=\lceil M^{12}\rceil$.
Round down $D_0$ times the absolute coefficient of each term
before its logarithm, including the sampling probability, orientation
average and, when present, the factor $\ell-1$. There are
$O(M^2 A^4)$ terms before rounding. Thus $(S_+-S_-)/D_0$ differs
from the coprime measurement by $O(M^{-4})$, even if we sum
absolute rounding errors. The following comparison does not
use the half-plane input of Theorem~\ref{arc}.

\begin{prop}[Cost of preserving the angle]\label{angcost}
Give the centre and all its leaves the same real mark
$\cos x_\lambda$ from \eqref{arccoord}, for either fixed
$\lambda=0,\tau$. Require only that the real matrix of the map
at the chosen embedding commute with the diagonal matrix of these
marks. With arbitrary
common metrics, in both directions,
\[
                 h^+(F)/D_0\ \ge\ M(\log M)^{2/5-o(1)} .
\]
Here $M\in\mathcal C_X$. This holds for the full coprime measurement and for a proportion
$1-o(1)$ of the prescribed-class test primes at $H=\sqrt M$.
\end{prop}

\begin{proof}
First, equality of two marks forces equality of the unordered
prime pairs. At $\lambda=0$ put $\alpha=\pi_p/B_\epsilon$.
Equality implies the two ratios $\alpha/\alpha^*$ agree up
to inversion and a factor $(1+\sqrt2)^{2k}$. The support of
the fractional ideal of each ratio lies over exactly $p,q$
since the primes are distinct and split. At $\lambda=\tau$ the
same argument compares $\alpha$ itself up to inversion and a
unit $(1+\sqrt2)^k$. Hence $F$ preserves each unordered pair
space over $D$, since vanishing entries at one embedding vanish
over the field. No separation between auxiliary samples is needed.

For each unordered pair $a$ let $D_a$ be its contribution to
$S_+-S_-$. Restrict $F$ to the invariant sum $W$ of the spaces
with $D_a>0$. The lattices intersect this space in the corresponding
direct sums. The log index formula on $W$ gives
\begin{equation}\label{angularwedge}
 h^+(F)\ \ge\ \sum_\sigma\log|\det(F_\sigma|W_\sigma)|
             \ \ge\ \sum_a (D_a)_+ .
\end{equation}
Indeed the exterior power of order $\dim W$ acts by this determinant
on a line with the same metric at both ends. Its operator norm is
at most the product of all singular values exceeding one.
In reverse use $D_a<0$. This is a degree comparison on saturated
subspaces. Applying the index formula only to the whole space
would leave the signed sum itself.

We verify that both bounds are large after the auxiliary averaging.
For $Z=z,z'$ we have
\begin{equation}\label{bothsigns}
                 \sum_p (Z_p)_+\gg\sqrt M\,\Delta^{-2},\qquad
             \sum_p (-Z_p)_+\gg\sqrt M\,\Delta^{-2}.
\end{equation}
To see this, each error vector $b$ in \eqref{reconstruct} has
$\sum b_p=o(\sqrt M)$. The derivative of
$\sum b_p(p/M)^{it}$ is $O(M^{1/2+o(1)})$ by the label bounds.
Average on $|t|\le M^{-1/10}$ and use Cauchy--Schwarz with
$v_\circ$ bounded below there. The value at zero costs
$O(M^{33/100+1/20+o(1)}+M^{2/5+o(1)})$.
The fixed-character prime ideal theorem for $1,\xi,\xi^2$ now
gives $\sum Z_p=o(\sqrt M)$ and
\[
 \left|\sum_p Z_p\cos t_p\right|
   =\left(\tfrac12\int_{1/2}^1 w(y)\dd y+o(1)\right)\sqrt M .
\]
On the support of $Z=Z(b)$, $b=0,\pi$, the cosine differs
from $\cos b$ by at most $\Delta^2/2$. Subtract $\cos b\sum_p Z_p$
inside the absolute value. This forces $\sum_p|Z_p|\gg
\sqrt M\,\Delta^{-2}$ and proves \eqref{bothsigns} since the
signed sum is $o(\sqrt M)$.

By \eqref{divlocal} and inversion, the signed entry after the
coprime restriction and symmetrization is
\[
 K_\circ(\log(p/q))\prod_{r\mid p-q,\ r>2}(1-\rho(r))
      +O(M^{-17/50+o(1)})\ \ge\ (\log M)^{-o(1)} .
\]
The strict positivity here is pointwise. In \eqref{star}
the function $g(t)=\log|\coth(t/2)|$ is positive away from zero
and locally integrable there. Averaging its translates in
Lemma~\ref{arch} with the enlarged density gives a continuous
positive function, hence a positive minimum on the compact
ratio range. Each local factor is
positive by the unit residue and $\rho(r)\ll1/r$ by counting
the at most four primes above $r$. For $r\le Y=\log M$, the
sum of $1/r$ is at most $e\log\zeta(1+1/\log Y)=O(\log\log Y)$.
For larger prime divisors of the gap it is $O(1)$ by their number.
This gives the stated lower bound. The two orders together
therefore give $D_a/D_0$ equal up to rounding to this positive
entry times $z_p z'_q+z_q z'_p$, with at most one nonzero product.
In the sparse case include the normalized congruence. Apply
\eqref{bothsigns} to match either sign of $z$ with either sign
of $z'$. Each unsigned product sum is $\gg M\Delta^{-4}$. In the sparse
case its discrepancy costs $M^{1/2+o(1)}$ in mean by
\eqref{charv3} applied to the two nonnegative parts. Markov
suffices for all four tests at once. Since $\Delta^{-4}\asymp
(\log M)^{2/5}$ on $\mathcal C_X$, each of $\sum_a(\pm D_a)_+/D_0$
is at least $M(\log M)^{2/5-o(1)}$. This proves the assertion.
\end{proof}

\paragraph{How much mixing would be necessary?}
Keep one centre per oriented ordered input and use the standard
orthogonal metric. Now impose no commutation. Let $J_+$ be the coordinate
inclusion from the positive leaves, and let $\partial_+$ take
the differences $v_e-v_{i(e)}$ for these leaves. If $r=\operatorname{rank}
(\partial_+FJ_+)$ and $d_i$ is the number of positive leaves at
centre $i$, then
\begin{equation}\label{mixingrank}
 r\log U\le h^+(F)+2\sum_i\log(1+d_i).
\end{equation}
Indeed the input columns lie in $L_-$ and each output row of
the difference matrix belongs to its prime ideal. Any nonzero
$r$-minor has absolute norm at least $U^r$ by row divisibility,
including repeated primes. At each embedding its absolute value
is bounded by the product of the exterior norms. The nonunit
singular values of $\partial_+$ are $\sqrt{1+d_i}$ for $d_i>0$
by its row Gram matrix. The four embeddings give the stated factor
two. There are $O(M^2)$ centres and polynomially many leaves,
so the correction is $O(M^2\log M)$. By \eqref{angularwedge}
and its mass calculation there are at least $D_0 M^{1-o(1)}/\log V$
positive leaves, independently of the map. At cost
$h^+(F)/D_0\le M^{2/3+o(1)}$, the projected rank fraction must
therefore be at most $M^{-1/3+o(1)}$. The reverse test exchanges
the colours.

These inequalities concern the cost of a specified class of
comparisons. They give no lower bound on the absolute signed
measurement. In particular a transpose between different section
spaces need not act by a pointwise intertwiner of the marks.

\section{Mixing different prime pairs}\label{matching}

We allow every integral comparison of full rank, with no angular or slope
constraint. Can many small matrix entries save a power over a
matching of individual ideals? We prove a uniform bound on that
saving. The rank may be arbitrarily large compared with the
norms. The four real places must use the \emph{same} matching.

\subsection{Comparison of two sums of lines}

Work over $D$ with the standard orthogonal axes. Let the source
and target be direct sums of $n$ nonzero integral ideals
$(\beta_j)$ and $(\alpha_i)$, respectively, with
\[
 b_j=\log|\N_{D/\Q}\beta_j|,\qquad
 a_i=\log|\N_{D/\Q}\alpha_i|,\qquad
 0\le a_i,b_j\le L,\quad L\ge1 .
\]
Put $T=\sum_i a_i-\sum_j b_j$. For an integral comparison $F$
of full generic rank define
\[
 B=2h^+(F)-T
   =\sum_{v,k}|\log s_k(F_v)|+\log[\text{target}:F(\text{source})].
\]
Here $v$ runs over the four embeddings. To price a single isomorphism
and its inverse define
\[
 c_{ij}=\min_{u\in\OO_D^\times}\sum_v
        \big|\log|v(u\alpha_i/\beta_j)|\big|,
 \qquad W=\min_\pi\sum_j c_{\pi(j),j}.
\]
Thus $|a_i-b_j|\le c_{ij}\le |a_i-b_j|+O_D(1)$ by the unit
lattice used in Proposition~\ref{colon}. The minima exist by
discreteness. The bounded error per line cannot be discarded.

\begin{thm}[Matching with a common permutation]\label{matchthm}
For every such $F$ there is a permutation $\pi$ such that, writing
$U_v$ for the orthogonal polar factor of $F_v$,
\begin{equation}\label{sharedperm}
 \sum_j c_{\pi(j),j}\ll_D L^2 B,\qquad
 \sum_{v,j}(1-|U_v(\pi(j),j)|^2)\ll_D LB .
\end{equation}
In particular, if $h_{\to},h_{\gets}$ are the two infima of
positive expansion over unrestricted comparisons, then
\begin{equation}\label{matchboth}
 (h_{\to}+h_{\gets})\ \le\ W\ \ll_D\
 L^2(h_{\to}+h_{\gets}).
\end{equation}
The bound $h_{\to}+h_{\gets}\le W$ uses one isomorphism and its inverse.
\end{thm}

Indeed, lift a minimizing permutation by the indicated units.
The two positive expansions are $(W+T)/2$ and $(W-T)/2$.
For the other inequality apply \eqref{sharedperm} in each direction
and add, so the signed terms cancel. We prove \eqref{sharedperm}
in three steps.

\paragraph{Minor distributions with common support.}
Write $F=\operatorname{diag}(\alpha_i) A
\operatorname{diag}(\beta_j)^{-1}$ with $A$ integral. For a
column set $J$, put $Y_v=F_v[:,J]$ and
\[
 p_v(I)=\frac{\det F_v[I,J]^2}{\det(Y_v^tY_v)},\qquad |I|=|J|.
\]
By Cauchy--Binet these are probabilities, with common support
across embeddings. Their inclusion probabilities $r_{vi}$ are
the diagonal of the orthogonal projection $P_v$ onto the columns
of $Y_v$. Indeed, after orthonormalizing, scale row $i$ by
$\sqrt t$ and compare coefficients of $t$ in the Gram determinant.
Also $p_v(I)=\det P_v[I,I]\le\prod_{i\in I}r_{vi}$
by Hadamard's inequality. These are projection determinantal
measures \cite{KT}. On their support, the product formula for the
minor and the exterior norm bound give
\begin{equation}\label{minprob}
 a(I)-b(J)+\tfrac12\sum_v\log(1/p_v(I))\le h^+(F),
\end{equation}
where letters on sets denote sums. In fact the integral minor of
$A$ has absolute norm at least one, and each column volume is
at most $\exp h^+(F_v)$, using just that place.

Put $w_{vij}=|U_v(i,j)|^2$ and $r'_{vi}=\sum_{j\in J}w_{vij}$.
Uniformly in $J$,
\[
 \sum_i|r_{vi}-r'_{vi}|\le 2\sum_k|\log s_k(F_v)|.
\]
To see this, move the orthogonal image of the coordinate subspace
by $\exp(tH)$ for $0\le t\le1$, where
$H=\log((F_vF_v^t)^{1/2})$. Its projection satisfies
$P'=(1-P)HP+PH(1-P)$ by differentiation of the projection
formula. The trace norm of this derivative is at most twice
that of $H$, and bounds the sum of absolute diagonal entries.

Fix one embedding $v_0$. Average \eqref{minprob} over
$I\sim p_{v_0}$, then include each column independently in $J$
with probability $1/2$. The expected first difference is
$T/2+O(LB)$ since $w_{v_0}$ is doubly stochastic. For each $v$,
Hadamard's bound and $-\log x\ge1-x$ give
\[
 \E_J\sum_i r_{v_0i}(1-r_{vi})\ll LB.
\]
Replacing both marginals by their primed versions costs $O(B)$.
Expanding the Bernoulli expectation therefore gives
\[
 \tfrac14\sum_{ij}w_{v_0ij}(1-w_{vij})\ll LB.
\]
Use $v=v_0$ first. All but $O(LB)$ columns have an entry of
$w_{v_0}$ greater than $1/2$, since otherwise the column contributes
at least $1/2$ to the sum before the factor $1/4$. These entries
are in distinct rows. Complete them to a permutation arbitrarily.
The same estimate for each $v$ proves the second bound of
\eqref{sharedperm}.

\paragraph{Matching log norms.}
For \emph{each fixed} $J$, average \eqref{minprob} over
$I\sim p_{v_0}$ and discard the nonnegative logarithms. The
$\ell^1$ distance from $r_{v_0}$ to $\mathbf1_{\pi J}$ is
$O(LB)$ by the two projection estimates above. Thus
$a(\pi J)-b(J)\le h^+(F)+O(L^2B)$. This argument works even
when the minor at $(\pi J,J)$ vanishes. Taking the positive
differences and using their signed total $T$ gives
\begin{equation}\label{matchlogs}
 \sum_j |a_{\pi(j)}-b_j|\ll L^2 B .
\end{equation}

\paragraph{Recovering the unit factors.}
Relabel rows so $\pi$ is the identity. The indices with
$|a_i-b_i|>1/4$ cost $O_D(L^2 B)$ in all by \eqref{matchlogs}
and the unit bound. Group the rest by $\lfloor b_i\rfloor$.
In one group any $|a_i-b_j|$ is at most two.

At each place $F_v-U_v$ is a matrix of rank $O(B)$ plus one
of trace norm $O(B)$. Indeed, remove singular directions with
$s>e$ and use $|s-1|\ll|\log s|$ on the rest.
Also $U_v$ differs from a diagonal sign matrix by squared
Frobenius norm $O(LB)$ by the second bound of \eqref{sharedperm}.
Consequently on any disjoint row and column sets at most $O(LB)$
singular values exceed $e^{-3}$. Here and below a rank $k$
perturbation changes each singular-value counting function by
at most $k$, by restriction to the kernel of the perturbation in
the min--max principle.

In this group choose disjoint sets $I,J$ of largest equal size
$r$ with $\det A[I,J]\ne0$, allowing $r=0$. At each embedding
the sum of positive log singular values of $F_v[I,J]$ is bounded
by that of $F_v$. Hence
\[
 -2r\le \log|\N_{D/\Q}\det F[I,J]|
      \le h^+(F)-12r+O(LB).
\]
It follows that $r\ll LB$, since $|T|\le B$ and $h^+(F)\le B$.
The integer $\delta=\det A[I,J]$ satisfies
$\log|\N_{D/\Q}\delta|\le h^+(F)+2r$.

On the remaining indices $K'$ of the group the matrix
\[
 A[K',K']-A[K',J]A[I,J]^{-1}A[I,K']
\]
is diagonal, say with entries $d_i$. Any nonzero off-diagonal
entry would enlarge the disjoint minor. For every subset $S$
of $K'$, the bordered determinant $\delta\prod_{i\in S}d_i$
is integral. At each prime choose just the negative valuations.
Thus the product of all denominator ideals divides $(\delta)$,
and only $O(LB)$ entries are nonintegral. For the empty pivot
take $\delta=1$ and zero correction.

At $v$, the diagonal matrix with entries $v(d_i\alpha_i/\beta_i)$
differs from $F_v[K',K']$ by rank at most $r$. The compression
$U_v[K',K']$ has singular values at most one, with sum of deficits
at most $\sum_{i\in K'}(1-|U_v(i,i)|)\ll LB$ by testing against
diagonal signs. We conclude that
\[
 \sum_{i\in K'}\min\{1,\big||v(d_i\alpha_i/\beta_i)|-1\big|\}
       \ll LB .
\]
Indeed a trace norm perturbation costs at most its trace norm
by the singular-value inequality of Mirsky \cite{Mirsky}.
A rank $k$ change costs at most $2k$ by integrating the counting
functions on $[0,1]$ and $[1,2]$.

Discard another $O(LB)$ indices so each deviation is below $1/20$
at all places and $d_i$ is integral. Now $d_i\ne0$ and
$|\N_{D/\Q}d_i|\le e^{1/4}(21/20)^4<2$, so it is a unit.
Taking logs costs at most twice the deviations. Each discarded
index in the group, including the pivot rows and columns, costs
$O_D(1)$ by balancing. Summing $O_D(LB)$ over the $O(L)$ groups
proves the first bound in \eqref{sharedperm} and finishes the proof.

\subsection{Ranks and the first angular reading}

For row and column sets $I,J$ write $n_{1/2}$ for the number of
singular values of the indicated submatrix strictly above $1/2$.
The same permutation gives, simultaneously for every $I,J,v$,
\begin{equation}\label{thresholdrank}
 n_{1/2}(F_v[I,J])=|I\cap\pi J|+O_D(LB).
\end{equation}
Indeed the difference from a signed permutation is a rank $O(B)$
term plus squared Frobenius norm $O(LB)$ as in the proof. Removing
the singular directions of the latter above $1/4$ changes rank
by $O(LB)$, and the remaining operator norm is at most $1/4$.
This also proves a lower bound for ordinary rank. Within any
one of the retained groups in the proof, ordinary rank itself
satisfies the same formula. After relabelling, remove the rows
in $I\cap J$ and apply the disjoint minor bound for the upper
estimate. We make no assertion of a global upper estimate for
ordinary rank from small singular values.

Apply this to Appendix~\ref{directed}, keeping a single centre per
oriented input. Change coordinates by subtracting each centre
from its leaves. This shear and its inverse each cost
$O(M^2\log M)$ in positive expansion. At a centre with $d$ leaves
each is a rank-one change of the identity of operator norm at
most $1+\sqrt d$, with at most one singular value above one.
The change commutes with the marks. In these coordinates give a
negative leaf source weight $b_j=\log R_j$, a positive leaf target
weight $a_i=\log R_i$, and every other slot weight zero on that
side. The respective ideals are the leaf primes and the unit ideal.
Thus $T=S_+-S_-$ and $L=\log V$. All polar factors below are
taken \emph{after} this change with orthogonal axes.

The graph of the minimizing isomorphism is a common integral
section in the direct sum, projecting isomorphically to either
lattice. Exchanging factors gives its inverse graph. On coordinate
cuts its projected map has exact rank $|I\cap\pi J|$ and the
reverse has rank $|J\cap\pi^{-1} I|$. For example the forward
test in \eqref{mixingrank} counts the positive input leaves sent
to positive output leaves. Each costs at least $\log U$ in $W$,
and the reverse assertion uses negative leaves. This supplies
a simultaneous construction with total expansion at most
$W+O(M^2\log M)$ in the original coordinates. Conversely, given
two comparisons of total expansion $H$ in the original coordinates,
\begin{equation}\label{twocost}
 W\ll (\log V)^2(H+M^2\log M).
\end{equation}
This follows by subadditivity of positive expansion under
composition (use the maximum exterior norm) and
\eqref{matchboth}. The construction pairs whole ideal lines.
It does not identify the two section capacities of
\cite[(10.44)--(10.45)]{EC}.

\begin{cor}[Compulsory angular displacement]\label{drift}
Let $m_i=\cos x_\lambda$ on each centre and its leaves, for
either $\lambda=0,\tau$. For the original opposite windows
with all $g_s$ included put $\kappa=1/4$. Under the hypotheses
of Theorem~\ref{arc} one may also use the coprime measurement
or a proportion $1-o(1)$ of its prescribed-class tests, with
$\kappa=c_*$. For forward and reverse maps of total cost
$H/D_0=o(M/(\log M)^2)$, the forward orthogonal polar
factor at \emph{each} place satisfies
\begin{equation}\label{polardrift}
 \frac1{D_0}\sum_{i,j} b_j |U_v(i,j)|^2(m_i-m_j)
       = \kappa D(\lambda) M+o(M).
\end{equation}
For the reverse map use the target weights $a$ as source weights
and negate the main term. The same conclusions hold for the
permutation in \eqref{sharedperm} of each map, and for a minimizing
matching and its inverse.
\end{cor}

\begin{proof}
We first compute the marked degree in each case. Interchanging the
two inputs negates the angle modulo $2\pi$, preserving its
cosine. The rounding estimate still holds without the coprimality cut.

In the original sum the orientation average is $-\cos t_p\cos t_q\cos(\lambda\log(p/q))$. Apply
\eqref{entv3} at total cost $M^{33/50+o(1)}$.
Write $Y_b(v)=\sum_p b_p(p/M)^{iv}$ and $d=(y_0+y_2)/2$.
The resulting expression for $\sum_i(a_i-b_i)m_i/D_0$ is
\[
 -\Re\int_\R v_\circ(v)Y_{C_t z}(v+\lambda)
       \overline{Y_{C_t z'}(v+\lambda)}\dd v
       +O(M^{33/50+o(1)}),
\]
where $C_t$ denotes the fixed prime-angle multiplier of
\eqref{reconstruct}. Fixed translations preserve the weighted
norm up to constants. Indeed $v_*$ has two-sided polynomial
bounds of the same order, and the derivative of the log modulus
of the $j$-th characteristic factor of $\widehat h_0$ is
$O(\ell_j)$ by its formula
$(e^{1-i\ell_j t}-1)/((e-1)(1-i\ell_j t))$. These bounds sum.
Thus by \eqref{reconstruct} we can replace the labels by
$d,-d$ at cost $M^{83/100+o(1)}$ by Cauchy--Schwarz.
The fixed-character prime ideal theorem for $1,\xi^2$ gives
$Y_d(t)/\sqrt M\to\tfrac12\int w(y)y^{it}\dd y$ for each
fixed $t$, uniformly bounded in absolute value by Chebyshev's
estimate. Dominated convergence gives $M D(\lambda)/4+o(M)$.

For the coprime tests integrate \eqref{arclaw} against the cosine.
Every initial interval is a union of $O(M^{1/4})$ allowed arcs,
so partial summation costs $O(M^{177/200+o(1)})$, in mean
in the prescribed class. Markov's inequality gives $o(M)$ for the
asserted proportion, for both coordinates. The first coefficient of $F_\lambda$ now gives the other case of
\[
 \frac{1}{D_0}\sum_i(a_i-b_i)m_i=\kappa D(\lambda) M+o(M).
\]
For each transformed map $B\le 2(H+O(M^2\log M))$ by the
opposite index inequality. By \eqref{matchlogs} replacing
$\sum_i a_i m_i$ by $\sum_j b_j m_{\pi(j)}$ costs $O(L^2B)$.
Spreading the latter by the squared polar entries costs at most
$2L\sum_j(1-|U_v(\pi(j),j)|^2)$, also $O(L^2B)$.
Both are $o(D_0M)$. A minimizing matching costs at most $W$
in the first replacement by \eqref{twocost}. This proves all
claims.
\end{proof}

In particular the aggregate drift cannot be $o(M)$ in normalized
units. Even the commutator of $U_v$ with the diagonal mark
matrix has rank at least $D_0 M^{1-o(1)}$. Indeed the left
side of \eqref{polardrift} times $D_0$ is the trace of this
commutator times $\operatorname{diag}(b)U_v^t$, and the product
has operator norm at most $2\log V$. The same observation applies
to the reverse comparison. Thus a small projected rank in
\eqref{mixingrank} would coexist with a large rank for angular
displacement. This last rank is that of a commutator involving a
polar factor. Small entries alone would say little about the rank.

In the original windows this gives the unconditional alternative
\[
 \frac{H}{D_0}\gg\frac{M}{(\log M)^2}
 \quad\text{or}\quad
 \min_v\operatorname{rank}[\operatorname{diag}(m),U_v]
       \gg \frac{D_0 M}{\log M}.
\]
Indeed the two replacement errors are $O(L^2(H+M^2\log M))$,
so a sufficiently small constant in the cost bound retains
at least half the main term for large $M$.

Theorem~\ref{matchthm} is independent of any half-plane
hypothesis. It bounds the possible gain from general mixing in
the two-way problem with the specified metrics. We have no
estimate of $W/D_0$ at the required scale. The positive first
coefficient above measures the transport of the mark, while
the signed degree needed for the strip uses the constant
coefficient. Neither the displacement nor the two-way comparison
bounds that coefficient at $M^{2/3+o(1)}$.

\section{Rectangular sections and repeated prime divisors}\label{rectangles}

Instead of mapping one full lattice to another, take polynomials
of two independently varying degrees. The two projections use
different numbers of coefficients. The model for transposition
and passage to large width is \cite[(10.44)--(10.45)]{EC}.
We prove the rank formulas here by reduction at finite places.
The arithmetic question is how early the width limit can be
taken. For the largest prime divisors we can take it at the
first step with an error of order $M^{33/50+o(1)}$.

\subsection{Two independent sets of residues}

Take $A=M^{117/100}$ as in Section~\ref{angular}. Fix $j,s$,
put $e=s u^j$, and work in one order of the two disjoint label
supports. Write $P_1,P_2$ for the sets of possible primes
$p,q$, respectively. The other order is handled separately.
At a retained prime $\mathfrak P$ of $D$ with norm $R$ form
the lists in its residue field
\[
         x=p/q,\quad (p,q)\in P_1\times P_2,
         \qquad y=-e c/b,\quad (b,c)\text{ as in }\eqref{law}
\]
using the enlarged law. The denominators are units since
$R>U$. Different ordered prime pairs give distinct $x$ by
cross multiplication since $R>M^2$. Combine repeated $y$ by
adding their probabilities. Equality of residues is exactly the
contact $\mathfrak P\mid z$, where $z=pb+e qc$.
As in Appendix~\ref{directed}, $R^2>V$ ensures a single place
and multiplicity one for a hit of this size.

Here are the weights used to obtain unsigned cuts of these
lists. On the first side take the positive and negative parts
of the pair coefficient separately. This coefficient includes
the factor $1/2$ for the order, the labels, and, if imposed,
$(\ell-1)\mathbf1_{p\equiv q\bmod\ell}$ at $\ell\asymp\sqrt M$.
On the second side take the probability masses. For the coprime
test sum over odd $h\le M$ with coefficient $\mu(h)$, imposing
\[
       h\mid p-q\quad\hbox{on the first side},\qquad
       h\mid\N_{D/\Q}(b+e c)\quad\hbox{on the second}
\]
before combining residues. This implements Appendix~\ref{joint}.
For the original measurement use only $h=1$.
Take strict upper level sets $X,Y'$ of the two nonnegative
weights at independent thresholds in $[0,\infty)$.
Neither list needs information about hits of the other.

\paragraph{Two widths.}
Let $\mathbb F$ be the residue field and let $f_X,g_{Y'}$ be the monic
root polynomials of these sets. On the space of polynomials
of degrees $<w,<v$ in $T_1,T_2$ over $\mathbb F$, let the section be
the kernel of reduction modulo
\[
       (f_X(T_1),g_{Y'}(T_2),T_1-T_2).
\]
For positive integer widths write $H(w,v)$ for its dimension
and $d(w,v)=wv-H(w,v)$ for the rank lost. Then
\begin{equation}\label{rectlaw}
 H_{X,Y'}(w,v)=H_{Y',X}(v,w),\qquad
 d(w,v)=\min(w+v-1,t),\qquad t=\deg\gcd(f_X,g_{Y'}).
\end{equation}
Indeed evaluation on the diagonal reduces the quotient to
$\mathbb F[T]/(\gcd(f_X,g_{Y'}))$. The monomials restrict to all powers
from zero to $w+v-2$. Equivalently, taking the $w$ coefficient
rows first gives the sum of $T^i \mathbb F[T]_{<v}$ for $0\le i<w$
in this quotient. Taking the $v$ columns first gives the same
space. The formula includes empty lists and gives
\[
 \lim_{v\to\infty}\{vw-H_{X,Y'}(w,v)\}
 = |X\cap Y'|
 =\lim_{w\to\infty}\{wv-H_{Y',X}(v,w)\}.
\]

At fixed thresholds these are reductions of a single integral
section. In $\OO_D^{wv}$ impose all the indicated kernels at
the distinct retained places. By the Chinese remainder theorem
the log index is $\sum_{\mathfrak P}d(w,v)\log R$. Interchanging
the two variables transposes the section over $\OO_D$.
Integrate the log index over both thresholds. Restore the signs
of the pair coefficients, the divisor sign $s$ and, when used,
the coefficients $\mu(h)$. Sum over the orders and $j$.
Denote this signed degree by $B_k^{\rm rect}$, using
$k=w+v-1$ for the width parameter. Denote the corresponding
original measurement by $B_\infty^{\rm rect}$. Integrating
$\mathbf1_{x\in X\cap Y'}$ gives the product of the two
weights at $x$, so the width limit recovers $B_\infty^{\rm rect}$
exactly. It stabilizes by $k=|P_1||P_2|$ even without any
estimate. The same statements hold on any subset of the retained
places. The construction uses no real metric containing the
signed degree.

\subsection{How soon does the degree stabilize?}

For $1\le Y\le M^{2-\varepsilon}$ with fixed $\varepsilon>0$ let $(>V/Y)$ restrict to
$R>V/Y$ among the retained divisors. In the next result a
repetition means that the same \emph{rational} prime $R$ hits
a different \emph{unordered} prime pair from the two supports.
The second hit may use either order, either sign, either $j$ and
any place above $R$. Multiple samples on one pair alone do not
count as a repetition.

\begin{thm}[Width bound for the largest prime divisors]\label{widththm}
Uniformly in $k\ge1$,
\begin{equation}\label{widthsaving}
 \left| (B_\infty^{\rm rect}-B_k^{\rm rect})(>V/Y)\right|
 \ll_\varepsilon M^{o(1)}
 \left(1+\frac{\sqrt Y+M^3Y^2/A^4}{k}\right).
\end{equation}
The bound holds for the original and coprime measurements, also
with the prescribed class for every test prime
$\ell\asymp\sqrt M$. At $Y=A$ (taking $\varepsilon<83/100$) the first width costs at most
$M^{33/50+o(1)}$ in error. The same bound holds for the total
absolute weight of contacts in this range that have a repetition.
No half-plane estimate is used.
\end{thm}

\begin{proof}
Fix the first pair $p,q$. Ignore samples for which $pq$ is
not coprime to $|\N_{D/\Q}z|$. Their probability is $O(1/M)$.
Indeed reduction at $p$ forces $c$ into a prime of $K$ above
$p$ and at $q$ forces the analogous condition on $b$. The
atom bound and $A>M$ give the estimate by counting modulo each
rational prime. We charge such a sample just once, irrespective
of the number of other pairs.

For each remaining sample let $n$ be the number of other
unordered pairs admitting a hit of the same $R$ in the indicated
range. Set $n=0$ without a hit.
We will prove, with the expectation restricted to the remaining
samples,
\begin{equation}\label{neighbour}
 \E n\ll M^{o(1)}
 \left(\frac{\sqrt Y}{M}+\frac{Y^2 M^2}{A^4}\right).
\end{equation}

\paragraph{Fixing the quotient.}
Write $(z)=\mathfrak P(\gamma)$, where $\gamma$ is one fixed
balanced generator per cofactor ideal and
$m=|\N_{D/\Q}\gamma|\le Y$. For any second hit apply a
Galois automorphism of $D$ taking its place to $\mathfrak P$.
If the order is reversed, divide the resulting expression by
the unit multiplying the second term and exchange the terms.
Thus the second element is $z'=p'b'+e'q'c'$ with $p'\in P_1$,
$q'\in P_2$ and $e'\in\{\pm u,\pm u^{-1},\pm u^2,\pm u^{-2}\}$.
The new $b',c'$ are integral in $K$ of size $O(A)$, with no
congruences required. There are only boundedly many choices
of transformation. We have
\[
       z'=\beta z/\gamma,\qquad
       \beta\in\OO_D,\quad 1\le|\N_{D/\Q}\beta|\le Y .
\]
Indeed $z/\gamma$ generates $\mathfrak P$. At each embedding
$|z|\gg R/(MA)^3\gg MA/Y$ since the other three absolute
values are $O(MA)$. Thus $|\beta|$ is polynomially bounded by
balancing $\gamma$, and bounded below by an inverse power by
integrality. There are at most $Y M^{o(1)}$ choices for $\beta$.
Indeed the number of ideals of norm $a$ is at most the
fourfold divisor function by the Euler factors, and a given
ideal contributes only a power of $\log M$ by the unit lattice.
Likewise $\sum_\gamma 1\le Y M^{o(1)}$ and
$\sum_\gamma m^{-1}\le M^{o(1)}$.

\paragraph{Divisibility at the new endpoints.}
Fix $e',\gamma,\beta,p',q'$. Call an endpoint new if it differs
from the corresponding original prime. By disjointness it then
differs from both. On $(b,c)\in\OO_K^2$ impose $\gamma\mid z$
and, for each new endpoint $r$, divisibility by $r$ of the
corresponding coefficient of $\beta z/\gamma$ in the basis
$(1,e')$. These are local conditions at the odd primes involved.
The resulting $\OO_K$-lattice in $\OO_K^2$ has index
\begin{equation}\label{newindex}
                  m\prod_{r\ {\rm new}} r^2 .
\end{equation}
In fact $m$ is odd by the parity restrictions and prime to $pq$
by the initial removal. Each basis $(1,e)$ or $(1,e')$ spans the full
integer ring locally away from two. At primes supporting
$(\gamma)$ the map $(b,c)\mapsto z$ is thus an isomorphism
onto the local ring before imposing divisibility.
At any new $r$, even if $r\mid m$, the quotient $z/\gamma$
after that condition still ranges over the whole local ring.
For each prime of $K$ above $r$, reduction of $\beta$ is a
nonzero vector in the two-dimensional residue algebra, since
otherwise $r^2\mid\N_{D/\Q}\beta$ and $r^2>Y$. Both coefficient
functionals after multiplication by this vector are nonzero.
Indeed for $\beta=a+d e'$ their rows are $(a,-d)$ and
$(d,a+d\operatorname{Tr}_{D/K}e')$ since $\N_{D/K}e'=1$.
Each split $r$ therefore contributes $r^2$, proving
\eqref{newindex}.

For this fixed choice the number of actual first samples is
\begin{equation}\label{primitiveline}
       \ll M^{o(1)}\left(1+\frac{A^4}{m\prod_{r\ {\rm new}}r^2}\right).
\end{equation}
We impose the parity and box restrictions only on actual samples,
not on the ambient module. If two actual samples are independent
over $K$, they and their
$\sqrt2$ multiples give four real-linearly independent lattice
vectors of size $O(A)$. The lattice has covering radius $O(A)$
by their parallelepiped. Its Voronoi cells at these points have disjoint interiors
and fit in a box of volume $O(A^4)$, giving
the volume term. Otherwise all samples lie on a single $K$-line.
The intersection of that line with the lattice is generated
over $\OO_K$ by one vector since $K$ has class number one.
For a nonempty line, at its generator $z/\gamma$ is integral
and nonzero. Multiplying
the vector by $a\in\OO_K$ multiplies its absolute norm in $D$
by $|\N_{K/\Q}a|^2$. For an actual sample the resulting norm
is the rational prime $R$. Thus $a$ is a unit. There are only
$O(\log M)$ possibilities, since a nonzero integral coordinate
of the sample has both absolute values between $c/A$ and $CA$,
and the logs of the absolute values of units are discretely
spaced up to sign. This use of the prime quotient avoids a
factor of order $A^2$ on a line.

\paragraph{A shared endpoint.}
If $q'=q$, then $z$ reduces modulo $q$ to the base unit $pb$,
while $z'$ reduces to a base element. Thus $\beta/\gamma$
lies in the base residue ring. If $p'=p$, reduce $z/e$ and
$z'/e'$ modulo $p$ instead. In either case $\beta$ is a base
multiple of a fixed invertible element modulo the shared prime,
respectively $\gamma$ or $\gamma e'/e$. The initial removal
guarantees invertibility.

For fixed $\gamma$ and the shared prime $r_0$, this leaves
only $\sqrt Y M^{o(1)}$ choices of $\beta$. To see this, divide
the four archimedean absolute values into dyadic boxes with
upper sides $B_v$, so $\prod B_v\le16Y$. Two elements in a
box are base multiples of the same element modulo $r_0$. Their alternating
product $\beta_1\bar\beta_2-\bar\beta_1\beta_2$, with the bar
over $K$, lies in $r_0\OO_D$. If nonzero it has absolute norm
at least $r_0^4$, but its norm is $O((\prod B_v)^2)=O(Y^2)$.
Since $Y\le M^{2-\varepsilon}$ it vanishes for large $M$.
Thus in this box all candidates lie on a single
$K$-line. Divide each real coordinate by its upper side. The
points now lie in a bounded part of a real plane and distinct
points have distance $\gg Y^{-1/4}$ since the unscaled
difference has absolute norm at least one. Planar packing proves
the claim on summing the logarithmically many boxes.

\paragraph{Summation and recovery.}
With two new endpoints, sum \eqref{primitiveline} over
$O(M^2)$ pairs and the indicated generators, then multiply by
the atom bound $O(A^{-4})$. The result is
$M^{o(1)}(Y/M^2+Y^2M^2/A^4)$. With one new endpoint it is
$M^{o(1)}(\sqrt Y/M+Y^{3/2}M/A^4)$ by the shared endpoint
estimate. This proves \eqref{neighbour}. Counting several
witnesses for a partner can only increase the upper bound.

At a threshold cut with $t$ hits the missing degree in units
of $\log R$ is $(t-k)_+$. Each of those $t$ pairs has at least
$t-1$ partners, so one may charge each hit at most
$\min(1,n/k)$, using the full lists for $n$. At $k=1$ the same charge
also pays for every hit with any partner, including one
outside the cut. Upon integrating the
thresholds, charge each discarded sample its full weight.
Each sample enters $M^{o(1)}$ divisor tests by the divisor
bound for $|p-q|$ and costs at most $\log V$ before the label
and probability weights. The sum of the absolute pair
coefficients is $M^{1+o(1)}$ or smaller, also in the prescribed
class by counting $O(1+M/\ell)$ choices per $q$. The discarded
samples therefore cost $M^{o(1)}$, and \eqref{neighbour} proves
\eqref{widthsaving}. Finally $\sqrt A=M^{117/200}$ and
$M^3A^2/A^4=M^{33/50}$.
\end{proof}

\paragraph{The part that survives at width one.}
Write $B_\infty^{\rm rect}(I)$ for the measurement restricted
to $R\in I$. For example the proof gives
\[
 \left| B_\infty^{\rm rect}
       - B_\infty^{\rm rect}((U,V/A])
       - B_1^{\rm rect}(>V/A)\right|
       \ll M^{33/50+o(1)} .
\]
More generally for $Y=M^a$, $117/100\le a<2$, we may use
$k=\lceil M^{2a-117/50}\rceil$ on $R>V/Y$ at the same price.
This uses both widths through their sum. At the first width,
the local loss is just the indicator that the two root
polynomials have a common root. The estimate bounds the
discarded contacts even before cancellation between signs.
It supplies no cancellation among the surviving indicators
or in the interval below them. In particular, the rectangular
rank identity is a finite-place analogue of transposition.
It does not give the real capacity bound needed for the strip.

\subsection{Common subspaces and successive minima}\label{misssec}

At a single common root the loss of one dimension persists at
every width. We now restrict the diagonal polynomials to the same
subspace at all places. The comparison of one integral object at
many primes is motivated by the Liouville estimate of Alp\"oge and
collaborators as presented in \cite[Theorem 5.8]{Eto}. Here the
object is an exterior product of sections. We use elementary
determinant divisibility (compare \cite{HeathBrown}) and the
product formula. We need no tensor degeneration hypothesis.

Allow the entire retained range $R>U=2\sqrt V$, including
the places exclusive to one pair above $V/A$. Each hit has
residue field $\F_R$ since $R^2>V$. Keep the actual labels of
Theorem~\ref{D} and the enlarged law of Section~\ref{angular}.
Write
$L=1$ for the original test and $L=\ell-1$ for the prescribed
class. Put $N=M^2/L$. In each order there are $O(N)$ possible
rows $x=p/q$, each with absolute coefficient at most
$L M^{-1+o(1)}$. Use $k=w+v-1\le M^2$. Every integral
polynomial of degree $<k$ lifts to a rectangular polynomial,
by lifting each monomial separately.

Let $S\subseteq D[T]_{<k}$ have dimension $r$, $1\le r\le\min(k,N)$.
Use its saturated lattice $S_0=S\cap\OO_D^k$. Write $h(S)$ for
the sum over the four embeddings of the logarithms of the Euclidean
norms of the wedge of an integral basis of $S_0$. This is independent
of the basis and nonnegative by the product formula. Such a basis
exists by the class number calculation in Appendix~\ref{directed}.
Thus $-h(S)/r$ is the slope with unnormalized archimedean
degree. A contact is \emph{missed} if
\[
              f(p/q)=0\bmod\mathfrak P\qquad(f\in S_0).
\]
Otherwise evaluation is onto the residue field. Count losses
row by row, with one $S$ throughout the cuts. At exclusive
places this gives exactly the difference of the two log indices
after threshold integration. At a shared place we count only
zero evaluations, without assuming independence of the other
evaluations on $S_0$.

\begin{prop}[Loss on a common subspace]\label{missbound}
Set $H=k+h(S)/r$. For the original and coprime measurements,
with or without the prescribed class, the sum of absolute weights
of all missed contacts, including $\log R$, is
\begin{equation}\label{missineq}
 \ll M^{o(1)}
 \left(\frac{L(k-r)}{M}
       +\frac{M\sqrt H}{A^2}+\frac{MH}{U}\right).
\end{equation}
The last term can be omitted above $V/A$. In this upper range
the bound applies in particular to the change in the signed
degree on exclusive places upon restricting to $S_0$.
In particular the missed weight is at most $M^{33/50+o(1)}$ if
$L(k-r)\le M^{83/50}$ and $H\le M^4$.
\end{prop}

\begin{proof}
Fix the order, $j$ and $s$. For each row let $d_x$ be the sum of
$\log R$ over its distinct missed places, regardless of the number of
samples at each place. Sort by decreasing $d_x$. Greedily select independent
evaluations on $S$ over $D$ until reaching rank $r$ or exhausting
the list. At most $k-r$ rows are skipped before stopping. Indeed,
on any $m\le k$ distinct points the evaluation rank on $S$ is at
least $m-(k-r)$ by interpolation, and $k$ points suffice. Charge
those skipped rows in full to the first term of \eqref{missineq}.
Complete any deficient list to rank $r$ with evaluations at distinct
integers in $[1,k+1]$, assigning them zero weight.

For a selected point $x=p/q$ use the integral row
$(q^{k-1},pq^{k-2},\ldots,p^{k-1})$, interpreted as $(1)$ for
$k=1$. Pair the wedge of the $r$ rows with the basis wedge of $S_0$.
The resulting nonzero integer of $D$ is divisible by every missed
place on these rows. If a place occurs on several selected rows, factor its
uniformizer from each of those rows locally. Taking
norms and bounding each row at every embedding gives
\[
 \sum_{\rm selected} d_x\le h(S)+O(rk\log M).
\]
After reaching rank $r$ every later $d_x$ is at most the
smallest selected value, hence at most their average. Thus off the skipped rows the sum of $d_x$ is
$O(NH\log M)$.

Fix a remaining row and a missed place. The condition
$pb+e qc=0\bmod\mathfrak P$ has index $R$ on $\OO_K^2$,
since even the rational multiples of $p$ fill the residue field.
If the samples span $K^2$, the four-vector argument of
\eqref{primitiveline} bounds their number by $O(A^4/R)$.
Together such places cost $O(d_x/U)$ on this row before its label, by the
atom bound. This case cannot occur above $V/A$, since
$\mathfrak P$ divides the nonzero cross product $bc'-b'c$ of
two independent samples and its absolute $K$-norm is $O(A^4)$.

Otherwise the samples lie on one $K$-line $[b:c]$. A line
gives at most one such place on the row since
all its samples have the same ratio modulo each candidate place
and $R^2>V$. Thus on this row the places in the nonspanning
case and their lines are in bijection. In particular the sum
of the squared log weights over those lines is at most
$(\log V)d_x$.

Let $n_\nu$ count the pairs $(b,c)$ on line $\nu$. Then
$\sum_\nu n_\nu^2\ll A^4\log(2A)$. To see this, choose a coprime
integral representative $(b_0,c_0)$ over $K$ and balance the
two embedding maxima $\max(|\sigma b_0|,|\sigma c_0|)$ by a unit.
If their larger value is in $[B,2B)$, both are comparable to $B$,
where $1\ll B\ll A$. There are $O(B^4)$ representatives and
$O((A/B)^2)$ integral multipliers per representative. Sum over
dyadic $B$. Dropping the congruences only increases this count.

By Cauchy--Schwarz and the atom bound $O(A^{-4})$ the lines
cost $M^{o(1)}A^{-2}\sqrt{d_x}$ before the label. A second Cauchy--Schwarz over the rows proves
\eqref{missineq}, since $LN/M=M$. The original atom weights,
both orders and both signs are allowed. For the coprime test
one can apply the indicator before taking absolute values, or
pay at most the divisor count of $|p-q|$ for the expanded sum.
\end{proof}

\begin{cor}[Minima of a sign class]\label{minclass}
For any collection of retained contacts let $\Lambda$ be the
integral polynomials of degree $<k$ vanishing at the indicated
rows modulo their respective places.
Let $\lambda_i$ be the least maximum Euclidean coefficient norm
over the embeddings admitting $i$ vectors of $\Lambda$ independent
over $D$. With $1\le r\le\min(k,N)$ as above,
the absolute weight of the collection obeys \eqref{missineq} with
$H=k+4r^{-1}\sum_{i\le r}\log\lambda_i$.
For either sign of the complete weighted terms, take all contacts
of that sign in the coprime measurement on the scales
$\mathcal C_X$ of Section~\ref{cluster}.
If $L(k-r)\le M^{83/50}$, then
\[
           \frac1r\sum_{i\le r}\log\lambda_i
                \ge M^{217/50-o(1)} .
\]
This holds without the extra class and for a proportion $1-o(1)$
of the test primes with the extra class.
\end{cor}

\begin{proof}
Take vectors realizing the first $r$ minima simultaneously.
Saturation may remove congruences, so use their actual wedge
in the determinant argument. Hadamard gives the stated $H$.
By the proof of Proposition~\ref{angcost} following
\eqref{bothsigns}, each sign has absolute mass at least
$M^{1-o(1)}$ even after grouping by unordered pair and then
taking the corresponding part. Undoing that grouping can only
increase the mass. Now $U\asymp M^{217/50}$ and $A^4=M^{117/25}$.
For any fixed $\delta>0$, $H\le M^{217/50-\delta}$ would make
all three terms in \eqref{missineq} smaller by a fixed power
than $M$. Since $k=O(M^2)$, this proves the claim.
\end{proof}

For $k=2$, one section $a+dT$ of log norm $\le M^4$ covers
at most $M^{33/50+o(1)}$ in weight via $qa+pd=0\bmod\mathfrak P$.
The lower bound uses the whole range. It need not hold on exclusive
places alone. On the auxiliary lattice $(b,c)\mapsto(b,-c)$
exchanges the two congruences isometrically but changes the sampling
cone and the class modulo four. The minima do not supply the signed
comparison in \eqref{missing}.

\section{Joint rank loss and long excursions}\label{longexc}

We first bound the loss of rank from simultaneous evaluations,
including dependencies among nonzero rows. We then show what this
comparison would have to rule out if the first harmonic exceeds
the resolution of Theorem~\ref{mainscale}. The resulting
obstruction concerns the actual first harmonic on a shrinking interval
of norms. Neither part assumes a fixed strip estimate.

\subsection{A single minor for all the cuts}

Use the two threshold integrations of Appendix~\ref{rectangles}.
In one order take the list of all candidate rows $x=p/q$ before
the cuts, imposing the extra class first if present. Take the
diagonal width $k$ equal to the number of rows. An empty list costs
nothing. Thus $k\ll M^2/L$ with $L=1$ or $\ell-1$ as in
Section~\ref{misssec}. Cross multiplication gives distinct reductions of the rows
at every retained place, since $M^2<R$ and $p/q$ is reduced. For a cut with active row set $I$ at $\mathfrak P$,
replace the full rank $|I|$ by the rank of simultaneous evaluation
on $S_0$ modulo $\mathfrak P$. This is the local log index divided
by $\log R$. The Chinese remainder theorem realizes these
restrictions on a single integral lattice for each cut.

\begin{thm}[Joint loss at interpolation width]\label{jointloss}
Take one subspace $S$ of dimension $1\le r\le k$ through all
cuts in that order. Put $H=k+h(S)/r$. Integrate the rank losses
times $\log R$, using absolute coefficients in combining the
cuts. Their sum on $R>U$ is
\begin{equation}\label{jointlossbound}
 \ll M^{o(1)}\left(\frac{L(k-r)}M+
       \frac{M\sqrt H}{A^2}+\frac{MH}{U}\right).
\end{equation}
The last term may be dropped on $R>V/A$. This holds also for
the coprime test and for any real labels of disjoint support
bounded by $M^{-1/2+o(1)}$ as in Section~\ref{thinsect}.
In particular $H\le M^4$ and $L(k-r)\le M^{83/50}$ give
$M^{33/50+o(1)}$ for the change in signed degree. The estimate
includes shared places at which no individual row vanishes.
\end{thm}

\begin{proof}
Choose $r$ rows $J$ giving independent evaluations on $S$
over $D$, possible by interpolation. Pay in full for the $k-r$
others. Let $D_J$ be the determinant of the integral evaluations
on a basis of $S_0$ as in Proposition~\ref{missbound}. Then
$\log|\N_{D/\Q}D_J|\ll rH\log M$.

At each place remove a set $E_{\mathfrak P}$ of rows from $J$
leaving a basis of the reduced row space. This choice precedes
both thresholds. Smith form gives
\[
 |E_{\mathfrak P}|\le\ord_{\mathfrak P}D_J,\qquad
 |I|-\operatorname{rank}_{\mathfrak P}(I|S_0)
 \le |I\setminus J|+|I\cap E_{\mathfrak P}|.
\]
The second inequality holds since every subset of the retained
basis is independent. For $x\in J$ put
$d_x=\sum_{\mathfrak P:x\in E_{\mathfrak P}}\log R$ over retained
places. Then $\sum_{x\in J}d_x\ll rH\log M$.
For fixed $j\in\{1,2\}$, sign and order, the threshold integral
at a row is its absolute coefficient times the sum of probabilities
of the matching samples. The local basis was chosen for the full
list $J$, so the same inequality holds pointwise for every cut.
The line and volume estimates of Proposition~\ref{missbound}
apply to any list of places on a row. Integrating both thresholds
therefore charges the deleted rows at most
\[
 LM^{-1+o(1)}\left(A^{-2}\sqrt{r\sum_{x\in J}d_x}
                 +U^{-1}\sum_{x\in J}d_x\right).
\]
Here $\sum (\log R)^2\le(\log V)d_x$ on the deleted
places of one row. Use $Lr\ll M^2$. Each sample in the expanded coprime test occurs
at most the divisor count of $|p-q|$ times. Sum over the orders,
signs and unit powers.
\end{proof}

The width qualification matters. A basis of $r$ rows discards
only $k-r$ candidates because the list has size $k$. We do not
claim this estimate for arbitrary shorter widths.

There is also a restriction on cancellation by reflection.
At a fixed $j$, place and row above $V/A$, even two
\emph{different} samples cannot realize opposite signs.
Otherwise $\mathfrak P$ divides $bc'+b'c$, totally positive
with absolute $K$-norm $O(A^4)<R$. Thus the isometry at the
end of Section~\ref{misssec} supplies no partner there.

\subsection{Excursions above the resolution of the pairing}

Bhattacharjee and Bhattacharya \cite[Appendix M, W18, W20 and W23]{BB}
study long violations, derivative jumps and prime test points for
a compact hyperbolic kernel. We use the piecewise linear
$P_\xi$ of Section~\ref{triangle}. In particular the sign of the
test and the boundary terms below refer to this function.

Write $b_*=\beta_\xi-1/2$, $T=\log X$, $Q_0=X^{d_0}$, $d_0=33/100$ and
$F(t)=P_\xi(t)-Q_0$. Let $J$ run through the components of
$\{F>0\}$ in $[T-C_\xi,T+C_\xi]$. For every fixed $a>0$,
\begin{equation}\label{shortexcess}
 \sum_{|J|\le X^{-a}}\int_J F(t)\dd t
 \ll X^{-a+o(1)}(Q_0+L_+(T)).
\end{equation}
Indeed each short component has a zero at one end, including
one cut by the boundary. By the one-sided derivative estimate
in Theorem~\ref{shortgrowth} its integral is
$O(X^{b_*}(1+T)^2|J|^2)$. Sum the lengths and use
\eqref{tworates}, which gives $Q_0+L_+(T)=X^{\max(d_0,b_*)+o(1)}$. Subtracting the threshold
is essential. For $J$ with endpoints $v,w$ the exact identity is
\[
 2\int_J F=(w-v)(F(v)+F(w))-
 \sum_{v<\log n<w}\frac{b_n}{\sqrt n}
       (\log n-v)(w-\log n).
\]
This follows by testing $F''$ against the displayed quadratic.
Every prime power is included. A positive jump of the slope
enters with a negative sign.

If $b_*>d_0$, \eqref{tworates} gives
$\int F_+=X^{b_*+o(1)}$ on the fixed window. Thus for each
fixed $a>0$ the longer components carry all but a power-saving
fraction of this excess. The same conclusion holds if $C_\xi$
is increased to $3C_\xi+3$, by the pointwise upper bound
\eqref{triangleexp}. We use this enlargement below to allow
translations to both sides.

\subsection{A radial test inside the two angular windows}

Fix a nonnegative smooth probability density $\phi$ supported in
$[-1,1]$ with transform decay as in \eqref{testdecay}, using the
construction there. Put $\eta=T^{-1/100}$,
$\phi_\eta(v)=\eta^{-1}\phi(v/\eta)$ and
\[
 G(t)=\int P_\xi(t+v)\phi_\eta(v)\dd v .
\]
Take $w$ with a constant interval as in Section~\ref{cluster}.
For $|u-T|\le 2C_\xi+1$ choose $M\asymp X$ so that $w(e^t/M)=1$
throughout $[u-\eta,u+\eta]$. One can use a fixed finite set of
multipliers $M/X$ by covering the bounded range of $u-T$ with
translates of a smaller plateau. Apply the filter construction
at $M$ itself. Its estimates at one scale do not require $M$
to be on the original grid. Indeed \eqref{angulartransfer} is
pointwise in $M$ and the proof of Lemma~\ref{sparse} applies with
the exceptional set formed at that real scale alone. Put
\[
 f_p=\sqrt{M/p}\,\phi_\eta(\log p-u),\qquad
 Z_p=f_p z_p,\quad Z'_p=f_p z'_p.
\]

\begin{cor}[A simultaneous local obstruction]\label{signedpeak}
If $b_*>d_0$, at every sufficiently large scale $X$ of Theorem~\ref{mainscale} there are
$u,M$ as above such that, with the filter rebuilt at $M\asymp X$
and the radial weights just defined,
\begin{align}
 G(u),\ -G''(u)&\ge X^{b_*-o(1)},\label{curvpeak}\\
 -\sum_p Z_p,\quad \sum_p Z'_p&\ge X^{b_*-o(1)},\label{twosigns}\\
 \sum_{p,q} A_{pq} Z_p Z'_q&\le -X^{2b_*-o(1)}.\label{localnegative}
\end{align}
Inside a long component of the enlarged window there is an
interval of logarithmic length $X^{-o(1)}$ in the support of
the same radial test on which $P_\xi(t)\ge X^{b_*-o(1)}$.
Each of the two angular windows contains there $X^{1-o(1)}$
split primes of each sign of its filtered label, with absolute
label at least $X^{-1/2-o(1)}$. The cosine itself is positive
in the first window and negative in the second.

The bound \eqref{localnegative} survives the prescribed class for a proportion
$1-o(1)$ of the test primes $\ell\asymp\sqrt M$ with its usual
normalization. This statement is for $\ell\asymp\sqrt M$. For
sampling at $H=M^\kappa$, an error of size $M^{\kappa/2+o(1)}$
would instead require $b_*>\kappa/4$ to retain the sign. With or
without the prescribed class it survives the restrictions in
Theorem~\ref{jointloss} with $k+h(S)/r\le M^4$ and
$L(k-r)\le M^{83/50}$. The pairing here uses the chosen $M$
and need not be $B_{X,X}$.
The bound concerns the whole retained range and the full radial
test. We make no assertion of the same bias after keeping only
the high points of $P_\xi$, only coprime terms or only the largest
exclusive places.
\end{cor}

\begin{proof}
\emph{A positive value with negative curvature.}
First $\max_{0\le s\le1}|G(T+s)|\ge X^{b_*-o(1)}$.
For clarity, convolve \eqref{triangleexp} and keep the distinct
offsets $\lambda$ with real part $>d_0$ and $|\Im\lambda|\le
R=T^{26/25}$. The rest cost $X^{d_0+o(1)}$ since
$(\eta R)^{49/50}=T^{1.0094}$. Each remaining coefficient of
$X^\lambda e^{s\lambda}$ is
$-m_\lambda\lambda^{-2}\int \phi(v)e^{\eta\lambda v}\dd v$,
nonvanishing in the limit for any fixed node. By \eqref{nodecount}
there are $n\le T^{221/250+o(1)}$ nodes. Isolate any fixed one
by complex Lagrange interpolation at $e^{\lambda/R}$ using $s=j/R$,
$0\le j<n$. As in Section~\ref{bridge} the cost is $(C_\lambda R)^n
=X^{o(1)}$. Let the fixed real part approach $b_*$.

For either direction of translation there is a probability on
$[0,C_\xi-1]$ whose average of $G(t\pm v)$ is $O(X^{d_0})$
for $t=T+O_\xi(1)$. Use the law in Lemma~\ref{masslemma} for
the plus sign and its reflection about the midpoint of the
supporting interval for the minus sign. If the large absolute
value is negative, average against the function $g$ of that
lemma translated to this point. It equals one within distance
one, and the negative value persists at half size for length
$X^{-o(1)}$ by the derivative bound. Since the signed integral
is $O(X^{d_0})$, a positive value of size $X^{b_*-o(1)}$ follows.

On either side of this positive value $H_0\ge X^{b_*-o(1)}$ the two probability
averages give points below $H_0/2$ within bounded distance.
Take the intervening component above $H_0/2$. Comparison with
the chord plus a parabola gives $\sup(-G'')\gg_\xi H_0$ there.
Indeed, on an interval of length $l$ the excess over a constant chord
is at most $l^2\sup(-G'')/8$. This gives \eqref{curvpeak}.
The defining average for $G(u)$ gives a point with
$P_\xi(t)\phi_\eta(t-u)\ge X^{b_*-o(1)}$. Since $P_\xi$ and
its slopes are $O(X^{b_*}(1+T)^2)$ and the density and its first
derivative are polylogarithmically bounded, on an interval of
length $X^{-o(1)}$ both $P_\xi\ge X^{b_*-o(1)}$ and
$\phi_\eta(t-u)\ge X^{-o(1)}$ hold. Indeed the product
stays above half its value for length $X^{-o(1)}$ by the
product rule. Divide by the separate supremum bounds.

\emph{Transferring a shrinking mask.}
For any coefficients $c_p$ on this scale we have
\begin{equation}\label{mulmask}
 \|fc\|_\circ+\left|\sum_p f_p c_p\right|
           \le X^{o(1)}\|c\|_\circ .
\end{equation}
Indeed $v_\circ(t)/v_\circ(t+y)\le\exp(C(1+|y|)^\alpha)$,
$\alpha=24/25$. For $v_*$ this follows from \eqref{density}.
For the tilted factors of $\widehat h_0$ the ratio in absolute
value is at most $1+C\ell_j|y|$ for each numerator and each
reciprocal denominator, since $|e^{1+ix}-1|\ge e-1$.
Sum the logarithms by splitting at $j=(1+|y|)^\alpha$ and
using Stirling's bound on the initial segment. In $x=\log(p/M)$
the multiplier is $e^{-x/2}\phi_\eta(x+\log M-u)$, with Fourier
transform bounded by $C\exp(-c(\eta|y|)^{49/50})$ by
\eqref{testdecay}. Its weighted $L^1$ and $L^2$ norms with
weight $\exp(C(1+|y|)^\alpha)$ cost at most
$\exp(O(\eta^{-1176/25}))=X^{o(1)}$ by maximizing the difference
of the two powers, retaining half the decay.
Fourier inversion and the triangle inequality for translated
exponential sums give the norm estimate. For the scalar estimate
apply Cauchy--Schwarz in the inversion integral with reciprocal
weight $1/v_\circ$, using \eqref{tilt}.

Now $G''(u)=\sum_p f_p y_{1,p}+O(X^{o(1)})$ by the distributional
identity in Section~\ref{triangle}. The omitted higher powers,
inert and ramified terms cost $O(1)$ before multiplying by the
supremum of the density, as in Proposition~\ref{hinge}.
Apply \eqref{mulmask} to the errors in \eqref{reconstruct} to
obtain \eqref{twosigns}. Write $d=(Z-Z')/2$, $s=(Z+Z')/2$.
Then $\|s\|_\circ\le X^{d_0+o(1)}$ and
$\|d\|_\circ\ge X^{b_*-o(1)}$. For the latter, test $d$ against a fixed smooth function equal to one
on $[-\log 2,0]$ in the variable $x$. Convolving the indicator
of a larger interval with a small fixed copy of $\phi$ gives
such a test with finite reciprocal-weight Fourier norm.
Consequently $|\sum d_p|\ll\|d\|_\circ$. Since $Q(s)=Q(d)$,
\eqref{angulartransfer} gives
\[
 \sum A_{pq}Z_p Z'_q
       =\|s\|_\circ^2-\|d\|_\circ^2+O(X^{33/50+o(1)}).
\]
Only the small sum $s$ is bounded from above here. The
difference $d$ enters with its full norm and a minus sign.
For the prescribed class, expand by multiplicative characters.
On the main kernel in \eqref{entv3}, \eqref{charv3} and
Cauchy--Schwarz under the spectral integral cost $M^{1/2+o(1)}$
in mean over $\ell$. The entrywise error on either sum costs
$M^{33/50+o(1)}$ since there are $O(M^2/L)$ rows. The labels
were fixed before choosing $\ell$. Apply Markov's inequality,
then Theorem~\ref{jointloss}.

\emph{Prime points on the raw excursion.}
We give details of the required uniformity. On a log interval of
length $\delta=X^{-o(1)}\le1$ at $T+O(1)$ and in any angular arc
of length $T^{-4}$ there are $X^{1-o(1)}$ split primes with a
choice of ideal in the arc. To see this, use nonnegative smooth
minorants obtained by translation and scaling of fixed bumps,
of heights one and positive integrals. Count ideals with weight
$\Lambda_K$. The angular Fourier coefficients are
$O_j(T^{-4}(1+|n|T^{-4})^{-j})$. Truncating at $T^{10}$ costs
$o(X\delta T^{-4})$ by taking $j$ large and using
$O(X\delta\log X)$ for the total weight in the interval.

In the explicit formula for each retained $\xi^n$ the radial
transform at $\rho$ is
$O_j(\delta X^{\Re\rho}(1+\delta|\Im\rho|)^{-j})$.
This follows by integration by parts in log coordinates.
As in \eqref{localexp}, the trivial zeros and shifted contour
cost $X^{o(1)}$ per mode, since derivatives of the bump cost
only powers of $\delta^{-1}$ and the shifts are $O(T^{10})$.
The pole at $n=0$ gives $\gg X\delta T^{-4}$. All the low
zeros carry the same upper factor $\delta T^{-4}$ from the
two transforms, so an $o(X)$ bound on the remaining sum suffices.
Above height $V_0=X^{1/10}$ the unit-height count and this
decay give a negligible error. Below it,
\[
 \sum_{|n|\le T^{10}}\ \sum_{|\Im\rho_n|\le V_0}
                 X^{\Re\rho_n-1}=o(1)
\]
for the nontrivial zeros of $L_K(s,\xi^n)$. Indeed
\cite[Theorems 2.5 and 2.6]{KOPSZ} with indices $2n$ as in Lemma~\ref{sparse} give a gap
$\gg T^{-2/3}(\log T)^{-1/3}$ at one and a total count to the
right of $1-v$ of $O(V_0^{5v}T^{O(1)})$. A possible fixed
exceptional zero at index zero is harmless. Group in steps
$1/T$ to obtain the assertion. Higher powers and nonsplit
ideals cost $O(\sqrt X\log^2 X)$. Passing to rational primes
costs at most $O(\log X)$ per prime.

Finally $\Phi$ has mean zero and first coefficient one.
Both signs have integral at least $1/2$ in absolute mass with
normalized measure. Its truncation to $|n|\le P$ has uniform
tail $O_A(M^{-A})$ by Section~\ref{angular}. If its supremum
norm is $D$, Bernstein's inequality bounds its derivative by
$PD$, so its larger sign has mass $\gg D/P$ and the other
has equal mass. Thus each sign has an interval of length
$\gg P^{-2}$ on which the absolute value is $\gg D/P$.
These intervals persist for the full function inside its support.
Since $P\asymp T^{23/20}$ each contains an arc of length $T^{-4}$.
Use the prime count on the raw subinterval found above, for
$\Phi(t_p)$ and $\Phi(t_p-\pi)$, recalling that $w=1$ there.
\end{proof}

\paragraph{Testing the global comparison.}
Here is the test against Corollary~\ref{minclass}.
The interval of large unsmoothed values alone gives at least $X^{1-o(1)}$ in
absolute mass for \emph{each} sign class of the coprime
measurement. Pair the two windows with either product sign
and use the positive entry bound following \eqref{bothsigns}.
Each product has magnitude at least $X^{-1-o(1)}$ there.
The same holds for typical prescribed classes by \eqref{charv3}
on the four nonnegative parts. Hence the lower bound of
Corollary~\ref{minclass} already holds for each such collection
confined to that interval, with $M\asymp X$.
This is consistent with \eqref{localnegative}. In fact, to
raise that negative degree to $-X^{2d_0+o(1)}$ by restriction
at interpolation width with $L(k-r)\le M^{83/50}$,
\eqref{jointlossbound} would require
\[
             H\ge X^{167/50+2b_*-o(1)}
\]
in at least one order. Indeed the linear term in $H$ requires
this exponent and the square-root term requires
$67/25+4b_*$, which is larger because $2b_*>33/50$. No construction of a restriction
with the required signed lower bound is supplied. The comparison
rules out explaining the bias by a small rank loss alone.

\section{What can a choice of residue signs recover?}\label{appsign}

Corollary~\ref{signedpeak} identifies a window on which a zero
would force a large negative degree. We now hold that window fixed.
We first prescribe residue classes without using the signs of
the measured entries. We then ask what it costs to reverse one
quadratic sign, either on each pair or only after summation.
The second task allows more freedom.

\subsection{Quadratic residues at the two primes over an endpoint}

There is a comparison across different input primes that works
even with cuts depending on one endpoint. It detects the part of
the degree that varies with two quadratic symbols. We give the
bound and identify what it misses.

Keep the two supports separate, writing $p$ for the first and $q$
for the second in \emph{both} orders of the experiment. Fix the
choices in \eqref{colsv3}, set $\qq=(\pi_q)$, and put
\[
 E(p,q)=\left(\left(\frac{\pi_p}{\qq}\right),
                   \left(\frac{\pi_p}{\qq^*}\right)\right)
          \in\{\pm1\}^2 .
\]
The symbols are read on the original sections. At either prime
over $q$, reduce the determinant divided by $b\pi_p^*$ in
\eqref{colsv3}. Its residue is $\pi_p$ whenever $b$ is a unit
there. In the reversed determinant $qb+s u^jpc$ the denominator
is $s u^jc\pi_p^*$. In either case take the quadratic symbol in
the base residue field, even if the reduction was made in an
extension. Define $E$ by the displayed formula also at nonunits.
Omitting those samples would cost $M^{o(1)}$ in absolute weight
by counting the two ideals above $q$ in the sampling box.
We retain them.

Use the common radial mask of Corollary~\ref{signedpeak}, without
a prescribed congruence. The comparison also holds for arbitrary
real labels of size $M^{-1/2+o(1)}$ on disjoint supports of
split primes in $(M/2,M]$. In each signed hit let $g=g_s$ as in
Appendix~\ref{joint}. Fix any ordering of the second support.
For each $p,g$ take a function $w_{p,g}$ on that list, constant
of modulus at most one on each of at most $J$ disjoint intervals
and zero elsewhere. Take real constants. Let $B(w)$ include this
factor before averaging, and let $B_e(w)$ also require $E(p,q)=e$.
The order of the list is common to all the functions. For example,
one may order by prime size or by angle.

\begin{prop}[Comparison of the four residue classes]\label{quadraticcuts}
Uniformly for these choices and $e\in\{\pm1\}^2$,
\begin{equation}\label{classdiff}
 \left| B_e(w)-\tfrac14 B(w)\right|
 \ll M^{o(1)}\left(M^{33/50}+\sqrt{JM}\right).
\end{equation}
This holds also for the restricted degrees of
Theorem~\ref{jointloss} with $H\le M^4$ and $k-r\le M^{83/50}$,
using the full row list before cutting. In particular the error
is $M^{33/50+o(1)}$ for $J\le M^{8/25}$. No fixed strip is required
for the comparison.
\end{prop}

\begin{proof}
For any of $E_1,E_2,E_1E_2$, write $D_{pq}$ for the resulting
sign matrix. Its $\ell^2$ operator norm is $O(M^{1/2+o(1)})$.
For $E_1,E_2$ use the quadratic large sieve of Goldmakher and
Louvel \cite[Definition 1 and Theorem 1.1]{GL}, transposing the
matrix. Here are the family details. Every odd squarefree ideal
$\aaI$ of $K$ has a totally positive generator $\alpha$ since
$K$ has class number one and a unit of norm $-1$. Two such
generators differ by a square unit. Use the primitive quadratic
character of $K(\sqrt\alpha)/K$, trivial for the unit ideal.
Its infinite type is trivial. On odd ideals coprime to $\aaI$
its values are the quadratic residue symbols of $\alpha$.
Take the auxiliary ideal $(2)$ and the class map to dyadic
square classes of the generator. The map is multiplicative and
has finite image. Hilbert reciprocity for two coprime inputs
gives the reciprocity factor at the dyadic place alone, since
both generators are totally positive. For equal classes the
product generator is locally square there. At each odd prime
of the product ideal its valuation is one, giving tame conductor
exponent one, and elsewhere at odd primes the character is
unramified. This gives the required product conductor on ideals
away from two. The sieve applies to both choices of the output
prime over $q$. Finally $E_1E_2=(p/q)$ by conjugation, so the
rational quadratic large sieve \cite[(1.1)]{GL} applies.

Expand the class indicator into its four characters. For a
nonconstant character, expand the weight by
\[
 w_{p,g}(q)=\sum_{h\mid g}\sum_{d\mid h}\mu(h/d)w_{p,d}(q).
\]
The signed entry formula \eqref{divlocal} applies separately at each
$h\mid p-q$ in this expansion, after combining the two divisor signs. The error costs $M^{33/50+o(1)}$
in total, since there are $M^{o(1)}$ divisor pairs per entry
and $|Z_p Z'_q|\le M^{-1+o(1)}$.

For the main term at $h$ form the matrix
\[
 T_{pq}=D_{pq}\mathbf1_{h\mid p-q} K_\circ(\log(p/q)).
\]
The congruence is an average of diagonal unitary twists on the
two sides. The kernel is an integral of such twists against a
positive measure of fixed mass. Thus $\|T\|\ll M^{1/2+o(1)}$.
For fixed $d\mid h$, decompose the intervals of $w_{p,d}$ into
dyadic blocks of the ordered list, padded to a power of two.
At a single level each $p$ uses at most $2J$ blocks, with
coefficients of modulus at most one. By Cauchy--Schwarz the
absolute pairing at this level is bounded by
\[
 \sqrt{2J}\,\|Z\|_2
 \left(\sum_{I}\|T(\mathbf1_I Z')\|_2^2\right)^{1/2}
 \le \sqrt{2J}\,\|Z\|_2\|T\|\|Z'\|_2 ,
\]
where $I$ runs over all blocks at the level. Sum the logarithmically
many levels and use $\sum_{h\le M,\ h\ {\rm odd}}\rho(h)
\sum_{d\mid h}1\le M^{o(1)}$ by \eqref{divlocal}.

For a restriction, implement each $h,d$ by putting its signed
interval coefficient and any residue test on the first list of
Appendix~\ref{rectangles}, and the norm condition at $h$ on the
second. Use the same subspace for all cuts in each order.
The deleted bases in Theorem~\ref{jointloss} precede these choices.
Each row occurs at most $\sum_{h\mid p-q}\sum_{d\mid h}1=M^{o(1)}$
times, so the integrated absolute loss bound still applies to
each of the two degrees. This argument does not require restricted
rank to be additive over a partition.
\end{proof}

For $w=1$, if $b_*>d_0$, all four restricted degrees on the
\emph{same} window of Corollary~\ref{signedpeak} are therefore
$\le -X^{2b_*-o(1)}$. More generally one may select a single
class depending on $p,g$, by applying \eqref{classdiff} four
times with constant row masks. The same negative bound persists.
The three nonconstant characters have no control over the common
quarter. In particular this comparison supplies no lower bound
of order $-X^{2d_0+o(1)}$ for the unpartitioned degree.

\paragraph{Precision needed in the angular labels.}
There is a stability test for this limitation. It concerns
perturbed labels only. Fix an integer $m\ge1$ and
$0<\delta<1/40$. On the same radial test put $x_p=\log(p/M)$
and $B=X^{d_0+\delta}$. There are changes $C,C'$ to be added
to $Z,Z'$ with the following properties.
\begin{itemize}
\item Each change is at most $X^{-17/100+\delta+o(1)}$ times
the absolute value of its label. All signs and supports persist.
\item On each side the moments against $1,x,\ldots,x^{m-1}$
are unchanged. Also $\|C+C'\|_\circ=o(X^{33/100})$.
\item The resulting restricted degree is at most
$-X^{2d_0+2\delta-o(1)}$, simultaneously in all four classes
under the limits of Proposition~\ref{quadraticcuts}, with $w=1$.
\end{itemize}
This construction does not preserve the exact first-harmonic
recovery of each vector.

To prove this, take $2m+1$ separated closed intervals of positive
length inside $\{\phi>0\}$ in the coordinate
$y=(\log p-u)/\eta$. Divide each into cells of length
$\asymp X^{-1/40}$ in $x$. In every cell each side has absolute
label mass at least $X^{1/2-1/40-o(1)}$. Indeed the prime count
in the proof of Corollary~\ref{signedpeak} works with log length
$l\asymp X^{-1/40}$ and gives $\gg XlT^{-4}/\log X$ primes in
each of the indicated arcs. For detail, the angular truncation
still uses $O(Xl\log X)$ total weight. In the explicit formula
the low zeros carry the same common factor $l$, and
$lV_0\gg X^{3/40}$ kills the high tail by integration by parts.
Shifting to $\Re s=-1/2$ gives an integral of size
$O(X^{-1/2}\log X)$ per mode by integrating
$l(1+l|t|)^{-3}$ against the logarithmic derivative on that
line by the functional equation. Trivial zero terms on the
imaginary axis cost $O(l)$ per mode. Prime powers and nonsplit
ideals still cost $O(\sqrt X\log^2 X)$ in total.

In each interval $i$ make two probability vectors $P_i,P'_i$
on the respective supports by giving its cells equal masses
and distributing each mass proportionally to absolute labels.
Coupling within cells gives
$\|P_i-P'_i\|_\circ\ll X^{-1/40}$ by
$|e^{itx}-e^{itx'}|\le |t||x-x'|$ and the finite second moment
of $v_\circ$. Choose real $a_i$ with $\max|a_i|=1$ annihilating
the first $m$ moments separately on both sides, possible with
$2m+1$ unknowns. Put
\[
 C=B\sum_i a_i P_i,\qquad C'=-B\sum_i a_i P'_i .
\]
The mass bounds give the claimed relative error, and
$d_0+\delta-1/40<d_0$ gives the bound on the sum.

For the difference use the matrix of moments of orders $0$
through $2m$ in $y$ of the columns $(P_i+P'_i)/2$. Its determinant
is an average of Vandermonde determinants of a single sign
bounded away from zero by separation. Its inverse is bounded,
so some such moment of $(C-C')/2$ has size $\gg B$.
The polynomial $y^j$ on the support can be tested at cost
$O_m(\eta^{-j})$ in the dual norm. Indeed take a fixed smooth
cutoff equal to one on the log range as in the proof of
\eqref{twosigns}, multiplied by the polynomial in $x$.
The cutoff has derivative bounds $O(C^{n+1}(n!)^{50/49})$
by Fourier inversion of its decay. Multiplication by a fixed
polynomial preserves these bounds with a larger constant,
giving the same decay exponent by integration by parts.
Thus $\|(C-C')/2\|_\circ\ge B X^{-o(1)}$.
Choose the common sign of the changes so that the norm of
the new half-difference is at least this large, by the
parallelogram identity. The new half-sum still has norm at most
$X^{33/100+o(1)}$. Polarization, Theorem~\ref{jointloss} and
\eqref{classdiff} give the assertion, since their estimates use
only disjoint support and the label size after this step.

Conversely, relative errors at most $X^{-17/100+o(1)}$ change
each vector in kernel norm by at most $X^{d_0+o(1)}$ by its
absolute mass. Hence a bound of this order for the true
half-difference would persist at that precision. The example
explains why retaining the signs, a small half-sum and any
fixed list of initial radial moments leaves the essential
angular estimate open.

\subsection{Prescribing the two generators independently}\label{endpoints}

Can a negative degree in \eqref{localnegative} be concentrated
on a few residues of either generator? We answer this for many
simultaneous local conditions. We use the finite-order theorem
\cite[Corollary 1.2]{FiniteERH} and the half-plane input of
Theorem~\ref{jointthm}, including the untwisted powers.

Keep $Z,Z'$ of Corollary~\ref{signedpeak} on their common radial
test. For a squarefree odd integer $m\le M^{4/25}$ put
\[
 G_m=(\OO_K/m\OO_K)^\times/\operatorname{im}\OO_{K,+}^{\times}.
\]
The class $[\pp]$ of a totally positive generator is well
defined in $G_m$. The norm sends it to $p\bmod m$ and maps onto
$(\Z/m\Z)^\times$ by the local norm maps. Both choices below are allowed for the group $G$ of order $g$.
\begin{itemize}
\item any quotient of $G_m$ with $g\le M^{3/50}$,
\item any quotient of $(\Z/m\Z)^\times$.
\end{itemize}
Use brackets also for the image in $G$. For $c\in G$ set
\[
 Z_p^c=\frac g2 Z_p
       \big(\mathbf1_{[\pp]=c}+\mathbf1_{[\bar\pp]=c}\big).
\]
Use a second choice of modulus, group and class $d$ for $Z'$,
with group order $g'$. The moduli may have common factors.
Let $\mathcal D(c,d)$ be the signed degree with these labels
and the original two orders, signs, unit powers and sampling
law on $R>U$. Write $\mathcal D_0=\sum A_{pq}Z_p Z'_q$.
Thus $\mathcal D(c,d)=\sum A_{pq}Z_p^c(Z'_q)^d$.
We may also require $E(p,q)=e(p,g_s)$ at each signed hit for
an arbitrary function $e$ with values in $\{\pm1\}^2$, retaining
the endpoint convention of Proposition~\ref{quadraticcuts}.
Denote this extra selection by a subscript $e$.

\begin{lem}[Finite twists with a varying common power]\label{uniformtwist}
Assume \cite[Corollary 1.2]{FiniteERH}. For $M\ge3$, uniformly for
$\sigma_0=751/1000$, $1\le |n|\le P$ and $D_0\ge1$, the number
of primitive finite-order characters $\theta$ of conductor norm
at most $D_0$ such that $L_K(s,\xi^n\theta)$ has a zero with
$\Re s\ge\sigma_0$, $|\Im s|\le(\log M)^4$ is
\begin{equation}\label{fewtwists}
 \ll_\eps \big(D_0(\log M)^8\big)^{1-\sigma_0+\eps}.
\end{equation}
The count is for each $n$ separately and counts a character
only once at its conductor.
\end{lem}
\begin{proof}
We explain uniformity in $n$ since \cite[Lemma 4.3]{Liu}
is stated for a fixed character.

Choose one such zero $\beta+i\gamma$ per twist and group by
\[
 \N\mathfrak f_\theta(3+|\gamma+n\tau|)(3+|\gamma-n\tau|)
         \asymp C .
\]
The finite conductor is unchanged. On the negative lines in
the Mellin shift of that lemma, normalize the functional equation
ratio by $C^{1/2-\beta-z}$. Stirling's bound is polynomial
in $1+|\Im z|$ uniformly, since at either real place translating
the ordinate changes the corresponding factor by at most this
multiple in either direction. There are only four sign types.
Thus the transformed weight and its fixed logarithmic derivatives
are $O_\lambda(y^{-\lambda})$ at zero and $O_A(y^{-A})$ at
infinity with uniform constants.

For clarity, take $0<10a<\sigma_0-3/4$ and $\lambda=a/100$.
Write $\rho=\beta+i\gamma$, $\psi=\xi^n\theta$, and
$q_{\aaI}=\N\aaI$. Let $V$ be smooth, one on $[0,1]$ and
zero on $[2,\infty)$. Use $Y=C^{1/2}$ and $W=C^{1/10}$ in
\[
 S=\sum_{\aaI}\psi(\aaI)q_{\aaI}^{-\rho}V(q_{\aaI}/Y),\qquad
 I=\sum_{\aaI}\mu(\aaI)\psi(\aaI)q_{\aaI}^{-\rho}V(q_{\aaI}/W).
\]
Here $\mu$ is the ideal M\"obius function and the coefficients
vanish at ideals not coprime to the conductor. In $IS$ insert
$V(2q_{\aaI}q_{\mathfrak b}/W)$. On its support both original
cutoffs equal one, so this part is exactly one by inversion.
Use one smooth dyadic partition for the two sums, their product
and the dual sum below. On two dyads expand the remaining product
cutoff in the logarithm of the scaled product. With a fixed smooth
extension and a common period the coefficients decay faster than
any power of the Fourier index $h$, uniformly in the dyads.
The mode on each side has modulus one.

Suppose every factor of length $C^\lambda\le D\le C^{1/2+2a}$
has modulus below $(1+|h|)^2D^{\sigma_0-a}$ after removing
$D^{-\beta}$ on the direct side, or the real scale and weight
bounds on the dual side. Include the dyads of $I$ itself at
$h=0$. A direct factor of this length then costs at most
$(1+|h|)^2 D^{-a}$ with its scale restored. In the remainder
the product of lengths is $\gg C^{1/10}$. If one factor is
shorter than $C^\lambda$, its trivial bound costs at most
$C^\lambda$, giving exponent $\lambda-a(1/10-\lambda)<0$
for the pair. Summing the modes and dyads gives $IS=1+o(1)$.
Also $I\ll C^\lambda\log C$, since its longer dyads at $h=0$
each cost at most one.

On the other hand $\psi$ is not a norm power, since $n\ne0$
and $\theta$ has finite order. Thus $L_K(s,\psi)$ is entire,
and its zero at $\rho$ cancels the pole of $\widehat V$ at zero
in the Mellin shift for $S$. The functional equation
gives
\[
 S=C^{1/2-\beta}\sum_{\aaI}\bar\psi(\aaI)
 q_{\aaI}^{\rho-1}\widetilde V_\rho(q_{\aaI}/Y).
\]
Here $\widetilde V_\rho(y)$ is the integral on $\Re z=-2$
of $\widehat V(z)y^z$ times the normalized ratio above against
$\dd z/(2\pi i)$. Moving the line to $-\lambda$ or arbitrarily
far left gives the asserted derivative bounds.
For $y=D/C^{1/2}$ the transformed dyads with
$D\ge C^\lambda$ cost
$O(C^{-a/2}y^{\beta+\sigma_0-1-a-\lambda}(1+y)^{-3})$
each by the normalized weight bound, including $y>1$.
Beyond $C^{1/2+2a}$ use arbitrary decay instead.
Shorter dyads cost $O(C^{1/2-\sigma_0+2\lambda})$ each.
Multiplying by the inverse sum of size $O(C^\lambda\log C)$
gives $o(1)$, a contradiction.

Group large factors by type and conjugate the transformed
sum. Put $\mu$ and the common frequency $h$ in the coefficient
vector, outside the Gram matrix. The row for zero $j$ contains
$(q_{\aaI}/D)^{-\beta_j}$ or $(q_{\aaI}/D)^{\beta_j-1}$ and,
on the dual side, its normalized transformed weight. These have
uniformly bounded fixed derivatives on the scaled annulus. In the row
inner products $\xi^n$ cancels exactly. Distinct twists have
nonprincipal finite quotient of conductor norm $\ll C^2$ and
$|\gamma|\ll C$.
For the off-diagonal entry, Mellin inversion of the product of
the two smooth row weights gives a finite-order $L$-function at
$s+i(\gamma_j-\gamma_k)$ with primes dividing either conductor
omitted. The quotient is nonprincipal. As in \cite[Lemma 4.3]{Liu},
shift to $\Re s=1/2+\nu'$ for a small fixed $\nu'>0$.
For clarity, \cite[Corollary 1.2]{FiniteERH} gives the zero
locations for the primitive finite quotient. To obtain the subpower bound, take the branch of the
logarithm given by the Euler series at $2+it$. On the disc centred at $2+it$ of radius
$3/2-\nu'/4$ the primitive function has a holomorphic logarithm.
Its real part is $O_{\nu'}(\log Q_t)$ from above by the polynomial
strip bound, with $Q_t$ the analytic conductor at height $t$.
Borel--Carath\'eodory gives the same absolute bound at radius
$3/2-\nu'/2$. At radius $1/2$ the Euler series bounds the
logarithm by a constant. Three circles at the intermediate
radius $3/2-\nu'$ now bound it by
$O_{\nu'}((\log(3+Q_t))^{1-c_{\nu'}})$ for some $c_{\nu'}>0$.
The conductor grows at most polynomially in $C(1+|\Im s|)$
and the omitted factors cost $C^{o(1)}$. Rapid Mellin decay and sufficiently small
$\nu'>0$ give $O_\nu(D^{1/2}C^\nu)$ for every $\nu>0$.
The diagonal entries and the squared coefficient norm are
$O(D)$. The maximal absolute row sum of the Gram matrix thus
gives, for the number $J$ assigned to one factor,
\[
 J(1+|h|)^4D^{2\sigma_0-2a}
       \ll D^2+JD^{3/2}C^\nu .
\]
Choose $\nu<\lambda(2\sigma_0-2a-3/2)$ and absorb. Sum over
$h$, the dyads and the finitely many types of factor. This
gives $C^{1-\sigma_0+O(a)}$ up to logarithms, proving
\eqref{fewtwists} by taking $a$ sufficiently small and summing
geometrically up to $C\ll D_0((\log M)^4+\tau P)^2
\ll D_0(\log M)^8$. Bounded $C$ allows only bounded $n$,
heights and conductors.

\end{proof}

\begin{prop}[Independent local conditions]\label{manyclasses}
Assume (H) as in Theorem~\ref{jointthm} and the finite-order
input of Lemma~\ref{uniformtwist}. Fix $(\log M)^{300}\le F\le M^{4/25}$
and draw $\lfloor F^{1/100}\rfloor$ primes uniformly without
replacement from $[F,2F]$. With probability $1-o(1)$ we have
the following bounds simultaneously for every allowed choice
and every subset product $m\le M^{4/25}$, including $m=1$.
\begin{align}
 \|Z^c-Z\|_\circ+\left|\sum_p(Z_p^c-Z_p)\right|
    &\ll M^{311/1000+o(1)},\label{eachgenerator}\\
 |\mathcal D(c,d)-\mathcal D_0|
  +|\mathcal D_e(c,d)-\tfrac14\mathcal D_0|
    &\ll M^{33/50+o(1)}.\label{bothgenerators}
\end{align}
The first estimate holds also for the other endpoint.
In \eqref{bothgenerators} either selected degree may be restricted
as in Theorem~\ref{jointloss}. Use the list of $k$ rows in that
order after imposing $c,d$ and before the symbol and divisor
cuts, with $k+h(S)/r\le M^4$ and $gg'(k-r)\le M^{83/50}$.
The choices can be made after seeing the primes and the test.
\end{prop}

For example, at $F=(\log M)^{300}$ we can prescribe a growing
number of local conditions. If $b_*>d_0$, the two opposite
biases and the negative degree persist on the same window
for every one of these choices. The second estimate controls
a variation of the degree. It leaves its common value open.

\begin{proof}
Let the support of a conductor consist of its distinct underlying
rational primes. A nonprincipal character of $G_m$ has nonempty
support since the narrow class number is one. For support of
size $j$ inside $[F,2F]$, the conductor norm is at most
$(2F)^{2j}$, since it divides $m\OO_K$. By \eqref{fewtwists},
summing also over $n$, the number of possible bad supports
is $\ll(\log M)^4(2F)^{0.502j}$. A specified support occurs
in the draw with probability at most
$(C_1 F^{-99/100}\log F)^j$. Summing over $j\ge1$ gives $o(1)$.

Expand the class by its characters. On either endpoint the
principal term is the original vector. Each nonprincipal
term uses the multiplier
$(\theta(\pp)+\theta(\bar\pp))/2$, up to a constant of modulus
one. In the scalar sum or spectral polynomial, \eqref{filter}
then gives prime sums for $\xi^n\theta$, $1\le |n|\le P$,
with coefficients of total modulus $M^{o(1)}$. Indeed the two
centres are $0,\pi$ and the filter is even at both. The
constant harmonic vanishes. For $|t|\le(\log M)^3$ the explicit
formula bounds each normalized sum by
\begin{equation}\label{twistcost}
 M^{o(1)}\left(1+\sum_{|\gamma|\le(\log M)^4}
                         M^{\beta-1/2}\right).
\end{equation}
The zeros here are those of the individual twist. There is no
pole since $n\ne0$. Imprimitive factors do not meet the prime
support. Higher powers and nonsplit primes cost $M^{o(1)}$.
The height tail follows from \eqref{tilt} and the decay of
the mask in the proof of \eqref{mulmask}, or directly from
the plateau of $w$ and $\widehat\phi(\eta t)$. The remaining
spectral tail is negligible by \eqref{tilt}. These constants
are uniform in the centre $u$. The zero count per character
is polylogarithmic. With the high zeros excluded, the first
group option now costs at most $g M^{251/1000+o(1)}$.

For norm classes we need a better sum over characters. At
primitive rational conductors $d\asymp D_1\le M^{4/25}$ let
$N(\sigma)$ count the zeros of the twists by $\chi\circ\N$
up to the same height, for a fixed $n$. For $5/8\le\sigma\le3/4$
the argument of \eqref{detjoint} gives
\[
 N(\sigma)\ll M^{o(1)}
   \big(D_1^{(16/3)(1-\sigma)}
             +D_1^{2-(8/3)(\sigma-1/2)}\big).
\]
In fact keep the inverse length $D_1^2$ and take the exponential
cutoff at $D_1^{8/3}$. Above the inverse length the direct
second moment on length $D$ costs $D^{2-2\sigma}M^{o(1)}$.
The integral costs $D_1^2(D_1^{8/3})^{1/2-\sigma}M^{o(1)}$,
with the gamma factor bounded away from its pole throughout.
The first exponent dominates through $3/4$.

For each $d>1$ sum the parentheses of \eqref{twistcost}
over the primitive characters of conductor $d$ and the stated
$n$, counting only zeros below $\sigma_0$ in real part.
Call the result $T_d$. Then
\[
 \frac1{D_1}\sum_{d\asymp D_1}T_d
 \ll M^{o(1)}
 \left(M^{1/8}D_1+M^{251/1000}D_1^{1/3}\right)
 \ll M^{305/1000+o(1)} .
\]
Indeed use the trivial count up to $5/8$, then sum in steps
$1/\log M$. The product
$M^{\sigma-1/2}D_1^{(16/3)(1-\sigma)-1}$ increases up to $3/4$.
Use the count there for the remaining interval.

At most $D_1 M^{-6/1000+o(1)}$ conductors on this scale have
$T_d>M^{311/1000}$. For any squarefree $d$ supported on the
sampling range, the probability that $d$ divides the product
of the draw is at most $d^{-0.985}$, by the support estimate
above and $d\le(2F)^j$. Thus the probability of selecting
even one such exceptional divisor is at most
\[
 M^{-6/1000+o(1)}\sum_{D_1\ {\rm dyadic}\le M^{4/25}}
              D_1^{0.015}=o(1).
\]
Every character modulo $m$ has a unique primitive inducing
character with conductor dividing $m$, and $m$ has $M^{o(1)}$
divisors. This proves \eqref{eachgenerator} also for norm
classes, simultaneously for all the allowed quotients.

It remains to check the cost on the original arithmetic rows.
A class of index $g$ uses $O(M/g)$ input primes.
Indeed choose a balanced totally positive generator in a
box of side $O(\sqrt M)$ by a unit. A class lifts to at most
$m^2/g$ residues, each with $O(M/m^2)$ points in the box.
The prime may occur in either orientation. Hence
$\|Z^c\|_2\ll g^{1/2}M^{o(1)}$ and similarly for the second
endpoint. Write $L=gg'$. There are $O(M^2/L)$ rows of
coefficient at most $L M^{-1+o(1)}$ in modulus. Consequently
the entrywise error in \eqref{entv3} still costs
$M^{33/50+o(1)}$. On the spectral kernel use
$\|Z\|_\circ+\|Z'\|_\circ\ll M^{B_{\rm sh}-1/2+o(1)}$ by
\eqref{twistcost} at the trivial character. Cauchy--Schwarz
with the even density $v_\circ$ and \eqref{eachgenerator}
bounds the three errors by
\[
 M^{o(1)}\big(M^{311/1000+B_{\rm sh}-1/2}+M^{622/1000}\big)
       \ll M^{33/50}.
\]

For the extra symbols expand the selector as in
Proposition~\ref{quadraticcuts}, with constant masks for
each $p,g_s$. After divisor inversion these are bounded
diagonal multipliers on the first list. Each distinct row
occurs only $M^{o(1)}$ times. The nonconstant terms
cost $M^{1/2+o(1)}\sqrt L\le M^{33/50+o(1)}$. The two
threshold integrals in Theorem~\ref{jointloss} use only
$Lk\ll M^2$ and the row coefficient bound just verified.
Choose the independent rows and deleted bases before the
cuts. The same proof gives \eqref{jointlossbound} with this
$L$, which proves \eqref{bothgenerators} also for restrictions.
\end{proof}

An uncentred consequence is useful for distinguishing the
scope of this estimate. Replace one class multiplier by the
real or imaginary part of
$(\theta(\pp)+\theta(\bar\pp))/2$ for any nonprincipal
character of an allowed group. Keep the other class. The full
signed degree, with or without $e$, is then $O(M^{33/50+o(1)})$
in absolute value. Indeed \eqref{twistcost} gives kernel norm
$O(M^{251/1000+o(1)})$ on the twisted side. Repeat the last
two paragraphs with index one on that side, including for
restrictions with that parameter. This argument uses actual
prime angles. At the principal character the high-zero exclusion
does not apply, and the missing lower bound on $\mathcal D_0$
does not follow by averaging these estimates.

\subsection{A common residue of the two generators}\label{generatorcontact}

For this test we retain the actual generators. Reduce both positive
generators and their conjugates to the box
$|\sigma_i x|\le (1+\sqrt2)\sqrt M$ by choosing one of each
conjugate pair with
$|\log(x/\sqrt p)|\le\log(1+\sqrt2)$ and taking its conjugate.
A totally positive unit is a square. Its choice matters for equality
of residues and is fixed before sampling.

Let $\mathfrak l$ run uniformly over the degree-one primes
of $K$ with $H<\ell=\N\mathfrak l\le 2H$,
$M^\delta\le H\le M^{1-\delta}$ for fixed $0<\delta<1/2$.
Write $L=\ell-1$ and $\chi$ for the quadratic character
of $\mathbb F_\ell^\times$. At each $\mathfrak l$ allow a
permutation $\nu$ of the nonzero residues satisfying
$\chi(\nu c)=\pm\chi(c)$ with one common sign. For example
$\nu c=ac$ requires the ratio of the two generators to be $1/a$
at $\mathfrak l$. This is a contact with $[1:a]$ on the
first section of \eqref{colsv3}, allowing conjugation.

In each original row average over the four choices
$x\in\{\pi_p,\pi_p^*\}$, $y\in\{\pi_q,\pi_q^*\}$.
Multiply its coefficient in $\mathcal D_0$ by the average of
\[
 L\,\mathbf1_{y=\nu(x)\bmod\mathfrak l}\chi(x).
\]
Call this degree $\mathcal T_{\mathfrak l,\nu}$ and its analogue
without $\chi$ $\mathcal C_{\mathfrak l,\nu}$. This multiplier
depends only on the labelled pair. It multiplies both orders
equally, outside the averages in \eqref{entv3} over signs, units
and samples. In each order form the union of matching rows
before any further masks. Apply Theorem~\ref{jointloss} on
this list with $k+h(S)/r\le M^4$ and $L(k-r)\le M^{83/50}$.

\begin{prop}[A signed contact at a split prime]\label{signedcontact}
For any disjoint real labels bounded by $M^{-1/2+o(1)}$,
fixed before the draw, put
$D=\|Z\|_\circ+\|Z'\|_\circ$ and $U_H=H+M/H$. Then
\begin{align}
 \mathbb E_{\mathfrak l}\sup_{\nu,S}
 |\mathcal T_{\mathfrak l,\nu}|
 &\ll M^{o(1)}\big(M^{33/50}+U_H+D\sqrt{1+M/H}\big),
                                             \label{truecontact}\\
 \mathbb E_{\mathfrak l}\sup_{\nu,S}
 |\mathcal C_{\mathfrak l,\nu}-\mathcal D_0|
 &\ll M^{o(1)}\big(M^{33/50}+U_H\big).         \label{plaincontact}
\end{align}
In particular $H=M^{2/3}$ gives $M^{2/3+o(1)}$ in both
bounds without a fixed strip. With the original labels of
Corollary~\ref{signedpeak} and the inputs of
Proposition~\ref{manyclasses}, both bounds are $M^{33/50+o(1)}$
throughout $M^{1/2}\le H\le M^{33/50}$.
\end{prop}

\begin{proof}
For the kernel in \eqref{entv3}, at a real frequency $t$ put
$a_p=Z_p(p/M)^{it}$. Let $A=\sum_p a_p$ and
\[
 A_c=\frac L2\sum_p a_p
       \sum_{x=\pi_p,\pi_p^*}\mathbf1_{x=c\bmod\mathfrak l},
 \qquad E_c=A_c-A .
\]
Use $B,B_c,F_c$ for the other label with the same modulation.
All reductions are units, so the errors have mean zero over $c$.
We claim, uniformly in $t$,
\begin{align}
 \mathbb E_{\mathfrak l}\frac1L\sum_c |E_c|^2
     &\ll M^{o(1)} U_H,                                      \label{addmean}\\
 \mathbb E_{\mathfrak l}\left|\frac1L\sum_c\chi(c) E_c\right|^2
     &\ll M^{o(1)}(1+M/H).                                   \label{quadmean}
\end{align}
The second bound uses multiplicative information lost in the first.

For \eqref{addmean} first use all $\ell$ classes with normalization
$\ell$. This increases the variance, by expanding the squares.
Additive Parseval gives a sum of squares at the nonzero
frequencies $(h/\ell,hv/\ell)$ on the coefficient plane
$x=a+b\sqrt2$, where $\sqrt2$ reduces to $v$.
These frequencies are separated on the two-torus by $\gg 1/H$.
Indeed for different rational primes a shortest difference
$(i,j)/(\ell\ell')$ satisfies $\ell\ell'\mid j^2-2i^2\ne0$.
For the same denominator use the grid and the two distinct
roots. The additive large sieve on the box costs $O(M+H^2)$.
To see this by duality, majorize the box on $\mathbb Z^2$ by
a constant times the product of two squared sinc functions of
coordinates scaled by $R=C(\sqrt M+H)$, with
$\operatorname{sinc}(t)=\sin(\pi t)/(\pi t)$. Poisson summation
kills every difference except zero by the support of the two
triangular transforms. The zero term costs $O(R^2)$.
The coefficient norm squared is $O(M^{o(1)})$ and there are
$H^{1+o(1)}$ test primes by the prime ideal theorem.

In \eqref{quadmean} the expression inside the modulus is
$\sum_p a_p(\chi(\pi_p)+\chi(\pi_p^*))/2$.
Apply the quadratic large sieve of \cite[Theorem 1.1]{GL}
to the same family as in Proposition~\ref{quadraticcuts}.
Both input ideals are squarefree and the output ideals
are prime. This costs $M^{o(1)}(M+H)$ before averaging.

For the signed contact the kernel integrand is
$L^{-1}\sum_c\chi(c)A_c\overline{B_{\nu c}}$.
The constant term vanishes. The terms linear in the errors
use \eqref{quadmean} since the permutation preserves the
character up to sign. Apply Cauchy--Schwarz in the prime
average and in $v_\circ(t)\,dt$. The quadratic term costs
$M^{o(1)}U_H$ by \eqref{addmean}, also after taking the
supremum. Omitting $\chi$ leaves $A\bar B$ and the quadratic
term alone. In this case any permutation works.

Congruent generators are $\sqrt\ell$ apart in the sup norm
of the embeddings by the norm of their difference. Packing gives
$O(M/\ell)$ per residue. Thus $k\ll M^2/L$, with row weights
$O(LM^{-1+o(1)})$. As for \eqref{bothgenerators}, the entry and
restriction costs are each $O(M^{33/50+o(1)})$, using the two
sign classes as masks. These bounds hold for every list and
subspace individually, so the suprema cost no extra factor. Finally $D\ll M^{1/2+o(1)}$ trivially and
$D\ll M^{B_{\rm sh}-1/2+o(1)}$ for the original labels under
the stated inputs.
\end{proof}

For equality of residues the sign in \eqref{truecontact}
also has a description at the opposite endpoint. Put
$\Delta=x-y$ and let $\mathfrak b$ be the odd part of
$(\Delta)/\mathfrak l$, of norm $O(M/H)$. Write
$(\ ,\ )_2$ for the Hilbert symbol at the unique dyadic place.
Quadratic reciprocity gives
\begin{equation}\label{othercontact}
 \chi(x)=(x,\Delta)_2
        \left(\frac{-y}{(x)}\right)
        \left(\frac{x}{\mathfrak b}\right).
\end{equation}
Indeed $x$ is totally positive and $(x)$ is prime to
$(\Delta)$. In the product formula for $(x,\Delta)$ the
odd places dividing $\Delta$ give $\chi(x)(x/\mathfrak b)$,
including any further powers of $\mathfrak l$, and the
remaining odd contribution is $(-y/(x))$.

Thus \eqref{truecontact} bounds a signed correlation of two
distinct split primes with a small complementary ideal.
Selecting either value of $\chi(x)$ separately retains half
of $\mathcal D_0$ within the combined error of
\eqref{truecontact} and \eqref{plaincontact} in mean.
For restricted degrees apply the rank estimate to the selector
itself. Squaring the sign also retains the original contact.
This is why the bound for the signed sum does not give the
required lower bound for $\mathcal D_0$.

\paragraph{The price of cancelling the sign row by row.}
One may retain just one reduced generator $x_p,y_q$ at each
endpoint with weight one. The proof above is unchanged.
Consider a real matrix $C_{pq}$ fixed before the draw, with
\[
 C_{pq}=\langle u_p,v_q\rangle,\qquad
 \Gamma=\max_p\|u_p\|\max_q\|v_q\|
\]
in a real Hilbert space of arbitrary finite dimension.
The least such $\Gamma$ is the standard factorization norm
$\gamma_2(C)$, see \cite[p.~3]{MNT}. A correction chosen after
the draw could simply use the row factor $\chi(x_p)$ at equality.
We require one correction for all test ideals.

\begin{thm}[Cost of a simultaneous correction]\label{contactcost}
At $H=M^{2/3}$ the bound $M^{2/3+o(1)}$ for the signed
contact, including restrictions, becomes $\Gamma M^{2/3+o(1)}$
after multiplication by $C_{pq}$. This holds also with
the additional test $g_s=1$.

Now take $H=4\sqrt M$. Let each of two disjoint lists contain
$M^{1-o(1)}$ split primes in $(M/2,M]$, and use one fixed
orientation per prime. Allow nonnegative weights $B_{pq}$
with $n=\sum B_{pq}\ge M^{2-o(1)}$ that, up to a uniform
relative error $o(1)$, admit a vector factorization as above
with product of bounds at most $M^{o(1)}$. These weights
include $B_{pq}=1$ and, on the window of
Corollary~\ref{signedpeak}, the actual absolute weights
\[
 B_{pq}=M|Z_p Z'_q A_{pq}|
\]
where $A_{pq}$ is computed with or without $g_s=1$.
If for fixed $0<\epsilon<1$
\begin{equation}\label{rowcorrection}
 \mathbb E_{\mathfrak l} L\!
 \sum_{x_p\equiv y_q\bmod\mathfrak l}
     B_{pq}|1-\chi(x_p) C_{pq}|\le (1-\epsilon)n ,
\end{equation}
then $\Gamma\ge M^{1/2-o(1)}$. This exponent is sharp,
even allowing arbitrary values at unobserved entries.
If $|C_{pq}|\le1$ on the full matrix then $\operatorname{rank} C\ge M^{1-o(1)}$.
If these bounded entries are constant on at most $J$ disjoint
intervals per row and zero elsewhere in a common ordering of
the second list, then $J\ge M^{1-o(1)}$.
\end{thm}

\begin{proof}
For $C\ne0$ scale out $\Gamma$ so both vector bounds are one.
Use $a_pu_p$ and $b_qv_q$ in the argument above, with $b_q$
the modulated second label. Both sieve bounds sum over the
coordinates by the squared norm identity. Take inner products in
the expansion of the integrand. Its two constant vectors have
norm $O(M^{1/2+o(1)})$ at every frequency. This proves the
first bound. For the normalized entries $c=C_{pq}/\Gamma$ the entry
error does not increase. Use
$c=\int_0^1(\mathbf1_{c>t}-\mathbf1_{c<-t})\,dt$.
Each level only shrinks $I$ in the proof of Theorem~\ref{jointloss}.
The original $k,r,S$, minor and deleted rows work for every
level. Integrate that pointwise bound, then restore $\Gamma$.

For $g_s=1$, expand the indicator as
$\sum_{h\mid g_s}\mu(h)$ and use \eqref{divlocal}.
For each odd $h$ the factor $\mathbf1_{h\mid p-q}$ is an
inner product of unit coordinate vectors indexed by the residues
of $p,q$ modulo $h$. Tensor with these vectors and sum using
$\sum_{h\le M}\rho(h)\le M^{o(1)}$ by \eqref{divlocal}.
The entry errors and
rank losses cost at most an extra divisor factor per row.

\emph{The lower bound.}
Use $H=4\sqrt M$ for the rest of the proof. Set
$W_{pq}=L\mathbf1_{x_p=y_q\bmod\mathfrak l}$ and
$R_p=\sum_q C_{pq}$, $S_q=\sum_p C_{pq}$.
With the constant kernel one and unnormalized counting measure
the vector argument gives
\begin{align}
 \mathbb E\left|\sum_{p,q}(W_{pq}-1)C_{pq}\right|
    &\ll M^{3/2+o(1)}\Gamma,                                 \label{rowmass}\\
 \mathbb E\left|\sum_{p,q} W_{pq}\chi(x_p)C_{pq}\right|
    &\ll M^{o(1)}
     \left(M^{3/2}\Gamma+M^{1/4}(\|R\|_2+\|S\|_2)\right).
                                                             \label{rowbias}
\end{align}
Indeed the quadratic term costs $M\Gamma U_H$ up to $M^{o(1)}$,
by \eqref{addmean}. The two linear terms in \eqref{rowbias}
are exactly $\sum_p\chi(x_p)R_p$ and $\sum_q\chi(y_q)S_q$.
Use \eqref{addmean} by
Cauchy--Schwarz since $U_H\ll\sqrt M$. Thus the lower bound
works for any balanced signs on the nonzero residues.

We may replace $B$ by its nonnegative factored approximation
and halve $\epsilon$, by nonnegativity in \eqref{rowcorrection}.
Apply \eqref{rowmass} to $B$. The expected total weight is
$n+O(M^{3/2+o(1)})$. Put $C'_{pq}=B_{pq}C_{pq}$, with vector
bound product at most $\Gamma M^{o(1)}$ by tensoring. By
\eqref{rowcorrection} the left side of \eqref{rowbias} for
$C'$ is $\gg_\epsilon n$, and
$\mathbb E\sum W_{pq}|C'_{pq}|\ll n$.
We may assume $\Gamma\le\sqrt M$. Apply \eqref{rowmass} to $C'$
multiplied by the signs of its row sums $R'_p$ and, separately,
by the signs of its column sums $S'_q$. The vector bounds
do not increase. Thus
\[
 \|R'\|_1+\|S'\|_1\ll M^{2+o(1)},\qquad
 \|R'\|_2+\|S'\|_2\ll M^{3/2+o(1)}\sqrt{\Gamma},
\]
using the entry bound $\Gamma M^{o(1)}$ in the second step.
Substituting in \eqref{rowbias} gives
$n\ll_\epsilon M^{o(1)}(M^{3/2}\Gamma+M^{7/4}\sqrt\Gamma)$,
as required. No bound on the unobserved entries was assumed.

For sharpness, two test ideals cannot divide a given difference,
since $0<|\N(x_p-y_q)|\le(1+\sqrt2)^2M<H^2$.
Set $C_{pq}=\chi(x_p)$ at the unique match if one exists
and zero otherwise. Taking the rows themselves as $u_p$
and the coordinate vectors as $v_q$ gives $\Gamma\le\sqrt M$.

For a bounded correction of rank $r$ factor $C_{pq}=u_p^t v_q$
in dimension $r$. Choose $D$ of maximum determinant in the
convex hull of the $v_qv_q^t$. It is positive definite by
spanning. Differentiating $\log\det$ toward each vertex gives
$v_q^tD^{-1}v_q\le r$, and $u_p^tD u_p\le1$ by convexity.
Thus $\Gamma\le\sqrt r$ is possible. For the interval bound
decompose each interval into dyadic blocks in a padded list.
In coordinates indexed by the blocks put the interval coefficients
in $u_p$ and membership indicators in $v_q$. Each level uses at
most $2J$ blocks per row and one per column, giving
$\Gamma\ll\sqrt J\log(2M)$.

\emph{The weights on the shrinking window.}
On this window $K_\circ(\log(p/q))=k_\circ+o(1)$ uniformly
with $k_\circ>0$. For the coprime test the extra factor is
$\prod_{s\mid p-q,\ s>2,\ s\ {\rm prime}}(1-\rho(s))\gg M^{-o(1)}$
since $\rho(s)<1$ and $\rho(s)\ll 1/s$ as shown after
\eqref{bothsigns}. Thus the entry
errors in \eqref{entv3} and in the proof of Theorem~\ref{arc}
are relative $o(1)$ on both supports. The prime count in
Corollary~\ref{signedpeak} gives the required total mass.
The two separate factors $\sqrt M|Z_p|,\sqrt M|Z'_q|$
are $M^{o(1)}$. Expand the extra product over squarefree $h$.
The congruence factors have unit vector bounds and the
absolute coefficients sum to $M^{o(1)}$, so use a direct
sum with the square root of the absolute coefficient on
each side. This proves the assertion on $B$. With all four
orientations and even with a different matrix for each, an
average satisfying \eqref{rowcorrection} forces that inequality
for at least one orientation.
\end{proof}

The row condition \eqref{rowcorrection} is much stronger than
recovering just the signed degree. The latter has a different
threshold. A negative degree already follows for $b_*>d_0$,
whereas the cost exponent $2b_*+4\beta-2$ below can be positive
for $\beta<b_*$ only if $b_*>1/3$. In the intervening range the
sign conclusion stands without this cost bound. Denote by $\mathcal T_{\mathfrak l,\nu}(C)$
the signed contact with the additional factor $C_{pq}$.

\begin{cor}[Recovery of the signed total]\label{weakcost}
For $|C_{pq}|\le1$ fixed before the draw, with the restrictions
and labels of Proposition~\ref{signedcontact}, we have
\begin{equation}\label{smalltotal}
 \mathbb E_{\mathfrak l}\sup_{\nu,S}
 |\mathcal T_{\mathfrak l,\nu}(C)|
 \ll M^{o(1)}\left(M^{33/50}+U_H\gamma_2(C)+M/\sqrt H\right).
\end{equation}
The same holds with $g_s=1$. Suppose now that $b_*>1/3$ and
use the original labels and full degree of
Corollary~\ref{signedpeak}. Fix $1/3<\beta<\min(b_*,3/8)$ and
take $H=M^{2-4\beta}$. If the left side of \eqref{smalltotal}
is at least $|\mathcal D_0|/2$, then
\[
 \gamma_2(C)\ge M^{2b_*+4\beta-2-o(1)},\qquad
 \operatorname{rank}C\ge M^{4b_*+8\beta-4-o(1)} .
\]
\end{cor}

\begin{proof}
Keep the vector estimate for the quadratic term. Bound the
entry errors and the cost of restriction using $|C_{pq}|\le1$.
At each frequency the linear terms have the form
$\sum_p\chi(x_p)R_p(t)$ and, up to sign, $\sum_q\chi(y_q)S_q(t)$,
averaged over orientations. Here $R_p(t),S_q(t)$ are the
row and column sums of $a_p\overline{b_q}C_{pq}$ and have
modulus at most $M^{o(1)}$. By \eqref{quadmean} the mean absolute
cost is at most $M^{1/2+o(1)}\sqrt{1+M/H}$, also after integration.
For the coprime test use the same estimates with the extra
congruence factors as before. This proves \eqref{smalltotal}.
At the chosen scale $U_H\ll H$ and $M/\sqrt H=M^{2\beta}$.
Compare with \eqref{localnegative} and use
$\gamma_2(C)\le\sqrt{\operatorname{rank}C}$ for bounded entries.
\end{proof}

The corollary concerns recovery through one signed contact at
a prescribed scale. A direct lower bound for the original
degree could avoid this correction altogether.

\subsection{Changing the projection at the test prime}\label{changecut}

The matrix in Theorem~\ref{contactcost} is fixed before sampling.
What if the two lists of vectors are fixed but the comparison
between them can vary? Write
\[
 C_{\mathfrak l,pq}=\langle u_p,T_{\mathfrak l}v_q\rangle,\qquad
 \|T_{\mathfrak l}\|_{\rm op}\le1,\qquad
 \Gamma=\max_p\|u_p\|\max_q\|v_q\|.
\]
The vectors are real and fixed for all test ideals. The linear
map can be chosen after the draw. For the dimension question put
$D=\max(\dim\operatorname{span}\{u_p\},\dim\operatorname{span}\{v_q\})$.
Keep the notation $H,L,U_H$ of Section~\ref{generatorcontact}.

\begin{prop}[Cost with a variable projection]\label{movingprojection}
Use equality of residues, one fixed orientation and any of the
weights $B$ in Theorem~\ref{contactcost}. For
$M^\delta\le H\le M^{1-\delta}$ the minimum cost in
\eqref{rowcorrection} with $C_{\mathfrak l,pq}$ in place of
$C_{pq}$ satisfies
\begin{equation}\label{movingprice}
 \inf\Gamma=M^{o(1)}\min(\sqrt H,M/H).
\end{equation}
The same exponents hold if each map must be an orthogonal
projection in a common Euclidean space. If all entries of
each matrix are bounded by one, then
\begin{equation}\label{movingdim}
 D\ge M^{-o(1)}\min(H,M/H).
\end{equation}
For $H\le 4\sqrt M$ this dimension bound is sharp up to
$M^{o(1)}$. No bound on the height of the projections is imposed.

For the signed arithmetic degree of Corollary~\ref{weakcost},
with bounded entries as above,
\begin{equation}\label{movingtotal}
 \mathbb E_{\mathfrak l}\sup_{\nu,S,T_{\mathfrak l}}
 |\mathcal T_{\mathfrak l,\nu}(C_{\mathfrak l})|
 \ll M^{o(1)}\big(M^{33/50}+D U_H+M\sqrt{D/H}\big).
\end{equation}
This includes the coprime test. If $b_*>1/3$, choose
$H=M^{1-b_*}$ on the window of Corollary~\ref{signedpeak}.
Recovery of $|\mathcal D_0|/2$ in the sense of
Corollary~\ref{weakcost} then requires
$D\ge M^{3b_*-1-o(1)}$.
\end{prop}

\begin{proof}
First allow arbitrary entries. In the vector proof of
Theorem~\ref{contactcost}, insert $T_{\mathfrak l}$ between
the two vectors \emph{after} forming the class sums. A
contraction does not increase the estimates by products of
norms. Thus, with $W_{pq}$ as in \eqref{rowmass},
\[
 \mathbb E\left|\sum W_{pq}\chi(x_p)B_{pq}C_{\mathfrak l,pq}\right|
 \ll M^{o(1)}\Gamma\big(MU_H+M^2/\sqrt H\big)
\]
for the factored approximation to $B$. Indeed both endpoints
have coefficient norm at most $M^{1/2+o(1)}$ after scaling
out $\Gamma$, and the constant vectors have norm at most
$M^{1+o(1)}$. Apply \eqref{addmean} to the quadratic term
and \eqref{quadmean} to the two linear terms. Tensor the
map with the identity on the factors of $B$. As in
\eqref{rowmass}, the error in the expected unsigned mass
of $B$ is $O(M^{1+o(1)}U_H)=o(n)$. Replacing $B$ in the
error criterion first, as in Theorem~\ref{contactcost},
gives the lower bound in \eqref{movingprice}.

For the upper bound take $u_p=(\chi_{\mathfrak l}(x_p))_{\mathfrak l}$
over all test ideals, $v_q=1$, and send $1$ to the selected
coordinate vector. Here $\chi_{\mathfrak l}$ denotes the
quadratic sign at that ideal. This gives exact recovery with
$\Gamma\le H^{1/2+o(1)}$ and $D\le H^{1+o(1)}$.
Alternatively use the matrix with entries $\chi(x_p)$ on
matches and zero elsewhere. Each block for one residue is
a signed all-ones matrix. Its operator norm is $O(M/H)$
by the packing bound on both lists. Use coordinate vectors
and scale this map to a contraction, absorbing its bound in
the first list. Both constructions have bounded entries.
For a contraction $T$ from the second space to the first,
\[
 P_T=\frac12
 \begin{pmatrix}
 I+(I-TT^*)^{1/2}&T\\ T^*&I-(I-T^*T)^{1/2}
 \end{pmatrix}
\]
is an orthogonal projection by singular value decomposition.
Pair $(2u_p,0)$ with $P_T(0,v_q)$ to recover the same entries.
This costs a factor two and preserves both dimensions.

\emph{Dimension.}
Choose orthonormal bases $\phi_i$ and $\psi_j$ of the
respective column and row spaces common to the family, meaning
fixed spaces containing all the columns and rows, of dimensions
at most $D$. Write
\[
 C_{\mathfrak l,pq}=\sum_{i,j}d_{ij}(\mathfrak l)
                       \phi_i(p)\psi_j(q).
\]
Then $\|d(\mathfrak l)\|_{\rm op}\le\|d(\mathfrak l)\|_{\rm F}
=\|C_{\mathfrak l}\|_{\rm F}\le M$ by the entry bound.
Factor the model weight as $B_{pq}=\langle b_p,b'_q\rangle$
with both vector bounds at most $M^{o(1)}$. For the quadratic
error use the fixed vectors $(\phi_i(p)b_p)_i$ and
$(\psi_j(q)b'_q)_j$ and insert $d(\mathfrak l)\otimes I$
between their class errors. The sum of squared vector norms
on either side is at most $D M^{o(1)}$. Thus the cost is
$M^{1+o(1)}D U_H$ by \eqref{addmean}.

For the first linear term fix $q$. The column
$(B_{pq}C_{\mathfrak l,pq})_p$ belongs to the fixed span of
$(B_{pq}\phi_i(p))_p$ and has norm at most $M^{1/2+o(1)}$.
In an orthonormal basis of this span, \eqref{quadmean}
bounds the expected squared norm of the projection of
$(\chi(x_p))_p$ by $M^{o(1)}D(1+M/H)$. Sum over $q$ and
use the same proof for the second term. This costs
$M^{2+o(1)}\sqrt{D/H}$. Consequently
\[
 1\ll M^{o(1)}\big(D U_H/M+\sqrt{D/H}\big)
\]
for a fixed advantage, proving \eqref{movingdim}.

For \eqref{movingtotal} use the same calculation at each
frequency with the bounded weight
$M a_p\overline{b_q}$ in place of $B_{pq}$, and divide by $M$.
Here $a_p,b_q$ are the two modulated scalar labels in
Proposition~\ref{signedcontact}. The permutation changes
at most the sign of the second linear term and preserves
the quadratic norm estimate. Apply the same argument to
each congruence factor in the coprime expansion and integrate.
All these bounds hold before choosing the contraction.
Use the entry bound for the arithmetic and rank errors.
Finally $1/3<b_*\le1/2$ gives $U_H\ll H$ at the specified
scale. Both variable terms in \eqref{movingtotal} are below
$M^{2b_*}$ by a fixed power if $D\le M^{3b_*-1-\epsilon}$.
This contradicts recovery by \eqref{localnegative}.
\end{proof}

In particular at $H=4\sqrt M$ the optimal cost for predicting
the individual signs drops from $M^{1/2+o(1)}$ to
$M^{1/4+o(1)}$ when the projection can vary. The cost of
the two fixed lists still matters. A different rank-one
matrix at every place need not have a common space of
dimension one.

\paragraph{A single filtration.}
Commuting projections and nested projections behave differently.
Suppose all the matrices have entries of modulus at most one,
including at the unobserved positions.

\begin{prop}[Nested projections]\label{nestedcost}
For $M^\delta\le H\le4\sqrt M$ the optimal cost in
\eqref{rowcorrection}, with variable orthogonal projections and $|C_{j,pq}|\le1$
everywhere, has the following orders up to $M^{o(1)}$.
\[
 \begin{array}{c|cc}
 \text{allowed projections}&\text{commuting}&\text{nested}\\ \hline
 \inf\Gamma&\sqrt H&H .
 \end{array}
\]
Here nested means that their images are totally ordered by
inclusion. For every scale in Section~\ref{generatorcontact},
a fixed nested family satisfies
\begin{equation}\label{chainestimate}
 \mathbb E_{\mathfrak l}\sup_{\nu,S}
 |\mathcal T_{\mathfrak l,\nu}(C_{\mathfrak l})|
 \ll M^{o(1)}\big(M^{33/50}+\Gamma U_H+M\sqrt{\Gamma/H}\big)
\end{equation}
also with the coprime condition. Thus at $H=M^{1-b_*}$ in
Proposition~\ref{movingprojection} scalar recovery needs
$\Gamma\ge M^{3b_*-1-o(1)}$ for such a family.
\end{prop}

\begin{proof}
Write $J$ for the number of test ideals and order them by
the projection images. Put $P_0=0$. Successive differences
$P_j-P_{j-1}$ are mutually orthogonal projections. Therefore
\[
 \sum_{j=1}^J |C_{j,pq}-C_{j-1,pq}|
 \le \sum_j\|(P_j-P_{j-1})u_p\|\|(P_j-P_{j-1})v_q\|
 \le\Gamma .
\]
In the unnormalized counting argument let $R_{j,p}$ be the
row sums of $B_{pq}C_{j,pq}$ for the model weight. We have
$\max_j|R_{j,p}|\le M^{1+o(1)}$ and total variation at most
$M^{1+o(1)}\Gamma$ for each $p$.

Pad the list to a power of two by repeating the last value.
At each dyadic level let $\Delta_I R$ be the sum of the
successive differences on the block $I$. At that level
\[
 \sum_I\|\Delta_I R\|_2^2\le M^{3+o(1)}\Gamma
\]
by the maximum and variation bounds. Expand each prefix
$[1,j]$ into at most one block at each level and apply
Cauchy--Schwarz over the levels. For each block the sum of
squares over all $j$ majorizes the sum over the prefixes
using that block. Thus \eqref{quadmean} gives
\[
 \frac1J\sum_{j=1}^J
 \left|\sum_p\chi_j(x_p)R_{j,p}\right|^2
 \ll M^{3+o(1)}\Gamma(1+M/H).
\]
The same proof applies to column sums. The quadratic term
is bounded as for \eqref{movingprice}. A fixed advantage
therefore implies
$1\ll M^{o(1)}(\Gamma U_H/M+\sqrt{\Gamma/H})$.
For $H\le4\sqrt M$ this forces $\Gamma\ge H M^{-o(1)}$.
Using $M a_p\overline{b_q}$ and the congruence factors in
the same argument gives \eqref{chainestimate}. The order
of the projections need not agree with the order of the primes.

For sharpness put $s_{jp}=\chi_j(x_p)$ and $s_{0p}=0$.
Take $u_p=(s_{jp}-s_{j-1,p})_{1\le j\le J}$, let $v_q$ be
the all-ones vector and use the first $j$ coordinates for
$P_j$. This gives the exact signs with $\Gamma\le 2J$.
For commuting projections, take $J$ distinct nonconstant
Walsh characters $w_j$ on a binary vector space of size $m$
with $J<m\le2J$. Use
\[
 u_p=\frac2{\sqrt m}\sum_j s_{jp}w_j,\qquad
 v_q=\frac1{\sqrt m}\mathbf1,\qquad
 P_j=\operatorname{diag}(\mathbf1_{w_j=1}).
\]
Orthogonality gives the same exact entries at cost $2\sqrt J$.
The lower bound follows from \eqref{movingprice}.
Both constructions use only coordinate projections.
\end{proof}

These comparisons concern auxiliary matrices on fixed lists.
They do not assert a realization of the arithmetic restriction
in Theorem~\ref{jointloss} by orthogonal projections.

\paragraph{How much can these projections produce?}
The dimension and cost exponents for the scalar test are also
sharp. Here one must distinguish producing a large scalar from
estimating the original signed degree.

\begin{prop}[Sharpness for the total]\label{sharpread}
Use the angular and radial labels defined just before
Corollary~\ref{signedpeak}, on any of the indicated plateaux.
Fix $1/3\le\alpha<1/2$ and $H=M^{1-\alpha}$. Use bounded
entries, both orientations at each prime, equality of residues
and no restriction of rank. For any positive $B_{\rm test}=M^{2\alpha+o(1)}$
consider comparisons satisfying
\begin{equation}\label{manufacture}
 \mathbb E_{\mathfrak l}\mathcal T_{\mathfrak l,{\rm id}}(C_{\mathfrak l})
 \le -B_{\rm test} .
\end{equation}
The least possible common dimension is $M^{3\alpha-1+o(1)}$.
The infimum of $\Gamma$ is $M^{(3\alpha-1)/2+o(1)}$ for commuting
orthogonal projections and $M^{3\alpha-1+o(1)}$ for nested
orthogonal projections. All these orders are attainable with
rectangular selectors $\mathbf1_{p\in I_{\mathfrak l}}\mathbf1_{q\in I'}$
and a fixed second list $I'$. No hypothesis on the position of
a zero is needed.
\end{prop}

\begin{proof}
The prime count at the end of the proof of
Corollary~\ref{signedpeak} applies on a fixed subinterval of
$[-1,1]$ where $\phi$ is bounded below by a positive constant,
scaled by $\eta$ and translated by $u$. Hence the absolute
weights of Theorem~\ref{contactcost} have total $n=M^{2+o(1)}$.
The dimension and nested lower bounds follow by substituting
$H=M^{1-\alpha}$ into \eqref{movingtotal} and
\eqref{chainestimate}. For general contractions the first estimate in the proof of
Proposition~\ref{movingprojection}, applied to the modulated
labels and divided by $M$, gives
\[
 \mathbb E|\mathcal T_{\mathfrak l,{\rm id}}(C_{\mathfrak l})|
 \ll M^{o(1)}\big(M^{33/50}+
          \Gamma(U_H+M/\sqrt H)\big).
\]
Here $U_H\ll M/\sqrt H=M^{(1+\alpha)/2}$. This proves the
remaining lower bound even without commutativity.

Write $j$ for a test ideal over $\ell$ and put
$s_{jp}=(\chi_j(x_p)+\chi_j(x_p^*))/2$. When $s_{jp}\ne0$
it is the sign of both orientations. This happens exactly
when $(p/\ell)=1$, with the rational Legendre symbol.
Let $\overline W_{j,pq}$ average the unsigned $W_{pq}$
over the four choices of orientation. For
$B_{pq}=M|Z_p Z'_q A_{pq}|$ we claim
\begin{equation}\label{bothagree}
 \mathbb E_j\sum_{p,q}\overline W_{j,pq}
          B_{pq}\mathbf1_{s_{jp}\ne0}=(1/2+o(1))n.
\end{equation}
Replace $B$ by its factored approximation from
Theorem~\ref{contactcost}. With the indicator attached to
the first endpoint, replacing $\overline W$ by one costs
at most $M^{3/2+o(1)}\sqrt{U_H}$ in mean. Indeed the
centered class sums on the second side have mean squared
norm $O(M^{1+o(1)}U_H)$ by \eqref{addmean}. On the first
side even the uncentered class sums with a varying
indicator have norm at most $M^{1+o(1)}$ pointwise by packing.
Use Cauchy--Schwarz. After this replacement use
$\mathbf1_{s_{jp}\ne0}=(1+(p/\ell))/2$ and
\eqref{charv3} on the row totals, of squared norm
at most $M^{3+o(1)}$. The mean error has the same bound,
which is $o(n)$. Nonnegativity permits the relative
approximation in both directions.

Partition the $J=H^{1+o(1)}$ test ideals into $k$ groups of
sizes differing by at most one, $1\le k\le J$. Draw independent
uniform signs $e_j$ and for each group $G$ set
\[
 h_{Gp}=\operatorname{sgn}\sum_{j\in G} e_j s_{jp},
 \qquad
 C_{j,pq}=-\operatorname{sgn}(Z_p Z'_q)\,e_j h_{Gp}
 \quad (j\in G),
\]
taking $\operatorname{sgn}(0)=0$. If $s_{jp}=0$ the mean of
$e_jh_{Gp}$ is zero. Otherwise it is $s_{jp}$ times
$\mathbb E|\sum_{i=1}^r e_i|/r$, with $r$ the number of
nonzero $s_{ip}$ in this group. This follows by symmetry.
The ratio is $\gg r^{-1/2}$ by the second and fourth moments.
For $s_{jp}\ne0$ each matched orientation has sign $s_{jp}$.
For $s_{jp}=0$ only the expectation over votes vanishes,
irrespective of which orientations match.
Since $A_{pq}>0$ on the window by \eqref{entv3},
\eqref{bothagree} gives a deterministic choice with
\begin{equation}\label{votes}
 -\mathbb E_j \mathcal T_{j,{\rm id}}(C_j)
       \gg (n/M)\sqrt{k/J}.
\end{equation}
In particular no orientation was discarded.

Take $k=\lceil M^{3\alpha-1+\epsilon}\rceil$ for any sufficiently
small fixed $\epsilon>0$. Then $k\le J$ and the right side of
\eqref{votes} is at least $M^{2\alpha+\epsilon/2-o(1)}$.
We can keep the original signs of the labels on every selected
row. Indeed
\[
 C_j=\mathbf1_{C_j=1}+\mathbf1_{C_j\ge0}-\mathbf1 .
\]
The last term contributes at most
$M^{o(1)}(M^{33/50}+U_H+M/\sqrt H)\le M^{2\alpha+o(1)}$
in mean by \eqref{smalltotal}. Each of the other selectors is
a sum of at most three rectangles, by fixing the sign of $Z'_q$.
By linearity one of these six rectangular tests still gives
\eqref{manufacture} for all sufficiently large $M$.

Its first list takes at most $2k$ values, one for each group
and value of $e_j$. Assign one coordinate cut to each distinct
list by the prefix construction or the Walsh construction above,
using its membership function in place of $s_{jp}$. Include
$\mathbf1_{q\in I'}$ in the second vector. This uses $D=O(k)$
in both cases and costs $O(k)$ or $O(\sqrt k)$, respectively.
The nested order may group identical lists. Letting $\epsilon$
decrease after $M\to\infty$ proves the orders, also for
$\alpha=1/3$ where the gain $M^{\epsilon/2}$ absorbs the
subpower factors in $B_{\rm test}$.
\end{proof}

If $1/3<b_*<1/2$, on the particular window of
Corollary~\ref{signedpeak} we may take $\alpha=b_*$ and
$B_{\rm test}=|\mathcal D_0|/2$. Indeed
$|\mathcal D_0|=M^{2b_*+o(1)}$ by \eqref{localnegative},
Lemma~\ref{explicit}, \eqref{reconstruct} and \eqref{mulmask},
using the polarization in that corollary. The construction
uses the signs to select the lists. It does not estimate the
unmodified degree. Even a negative scalar on the right scale
need not come from predicting the individual signs.

\begingroup\linespread{0.94}\small
\phantomsection

\endgroup

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\newcommand{\paperlink}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/#1/paper.pdf}{#2}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\bibitem{Aggarwal} K. Aggarwal, \emph{Weyl bound for $\mathrm{GL}(2)$ in $t$-aspect via a trivial delta method}, \href{https://arxiv.org/abs/1810.10479}{arXiv:1810.10479}, Theorem 1.3.
\bibitem{BP} R. Barritz, \emph{Positive averaging and local oscillation of Dirichlet prime sums}, \hexref{2612.02483v1} (2026).
\bibitem{BM} R. Barritz, \emph{Both signs of the Mertens function on logarithmic windows}, \hexref{2612.04913v1} (2026).
\bibitem{BL} R. Barritz, \emph{Sharp windows for a one-sided Landau theorem and Beurling prime systems}, \hexref{2612.04930v1} (2026).
\bibitem{BB} D. Bhattacharjee and U. Bhattacharya, \emph{Proof of the Grand Riemann Hypothesis and the conjectures that follow}, \href{https://doi.org/10.20944/preprints202606.1350.v10}{Preprints.org 202606.1350, v10} (2026), Appendix M.
\bibitem{Chan} T. H. Chan, \emph{More precise pair correlation of zeros and primes in short intervals}, \href{https://doi.org/10.1112/S0024610703004769}{J. London Math. Soc. (2) 68 (2003), 579--598}.
\bibitem{DDFP} L. Demb\'el\'e, L. Dieulefait, N. Freitas and A. Pacetti, \emph{Remarks on Artin and Serre's conjectures}, \hexref{2612.06646v2} (2026).
\bibitem{Diaconu} A. Diaconu, \emph{Weil's pairing, arithmetic tensors, and the Riemann hypothesis for quadratic Dirichlet \(L\)-functions}, \hexref{2612.03769v1} (2026).
\bibitem{DetLine} A. Diaconu, \emph{Weil's pairing and determinant lines at split and inert primes in quadratic fields}, \hexref{2612.10210v1} (2026).
\bibitem{Eto} T. Eto, \emph{The integers we thought we knew. Arithmetic tensor geometry through the proofs of Alp\"oge and OpenAI}, \hexref{2612.04265v4} (2026).
\bibitem{FRL} C. Favre and J. Rivera-Letelier, \emph{\'Equidistribution quantitative des points de petite hauteur sur la droite projective}, \href{https://arxiv.org/abs/math/0407471}{arXiv:math/0407471}.
\bibitem{FPP} P. Fili, C. Petsche and I. Pritsker, \emph{Energy integrals and small points for the Arakelov height}, \href{https://arxiv.org/abs/1507.01900}{arXiv:1507.01900}.
\bibitem{FG} \'E. Fouvry and S. Ganguly, \emph{Strong orthogonality between the M\"obius function, additive characters, and Fourier coefficients of cusp forms}, \href{https://arxiv.org/abs/1301.5507}{arXiv:1301.5507}.
\bibitem{CM} Z. Gao, \emph{CM intersections and stable recovery of Hecke--Maass eigenvalues}, \hexref{2612.10537v1} (2026).
\bibitem{E} Z. Gao, \emph{Spectral compression, lattice chains and slope obstructions}, \hexref{2612.05500v3} (2026).
\bibitem{G} Z. Gao, \emph{Formal Frobenius sections and truncated intersection lengths over number fields}, \hexref{2612.04954v4} (2026).
\bibitem{I} Z. Gao, \emph{Short factors and the zeros of Hecke \(L\)-functions}, \hexref{2612.05488v2} (2026).
\bibitem{J} Z. Gao, \emph{A bias in the largest prime factors of two quartic norms}, \hexref{2612.06013v4} (2026).
\bibitem{L} Z. Gao, \emph{Zeros of real quadratic Hecke characters as power and height vary}, \hexref{2612.06059v3} (2026).
\bibitem{Three} Z. Gao, \emph{Negative eigenvalue growth and three-point tests for Hecke zeros}, \hexref{2612.06685v2} (2026).
\bibitem{GL} L. Goldmakher and B. Louvel, \emph{A quadratic large sieve inequality over number fields}, Math. Proc. Cambridge Philos. Soc. 154 (2013), 193--212. \href{https://arxiv.org/abs/1112.1642}{arXiv:1112.1642v2}.
\bibitem{HeathBrown} D. R. Heath-Brown, \emph{The density of rational points on curves and surfaces}, with an appendix by J.-L. Colliot-Th\'el\`ene, \href{https://annals.math.princeton.edu/2002/155-2/p06}{Ann. of Math. (2) 155 (2002), 553--598}.
\bibitem{HLR} B. Huang, J. Liu and Z. Rudnick, \emph{Gaussian primes in almost all narrow sectors}, \href{https://arxiv.org/abs/1903.04005}{arXiv:1903.04005} (2019).
\bibitem{IK} H. Iwaniec and E. Kowalski, \emph{Analytic Number Theory}, American Mathematical Society Colloquium Publications 53, Providence, RI, 2004.
\bibitem{JS} H. Jacquet and J. A. Shalika, \emph{A non-vanishing theorem for zeta functions of $\mathrm{GL}_n$}, Invent. Math. 38 (1976), 1--16. See also \href{https://publications.ias.edu/sites/default/files/ShalikaBday2002.pdf}{P. Sarnak, \emph{Nonvanishing of $L$-functions on $\Re(s)=1$}}.
\bibitem{KP} J. Kaczorowski and J. Pintz, \emph{Oscillatory properties of arithmetical functions. I}, \href{https://doi.org/10.1007/BF01949062}{Acta Math. Hungar. 48 (1986), 173--185}.
\bibitem{KS} H. H. Kim and P. Sarnak, \emph{Refined estimates towards the Ramanujan and Selberg conjectures}, Appendix 2 to H. H. Kim, \emph{Functoriality for the exterior square of $\mathrm{GL}_4$ and the symmetric fourth of $\mathrm{GL}_2$}, \href{https://doi.org/10.1090/S0894-0347-02-00410-1}{J. Amer. Math. Soc. 16 (2003), 139--183}.
\bibitem{KOPSZ} T. Khale, C. O'Kuhn, A. Panidapu, A. Sun and S. Zhang, \emph{A Bombieri--Vinogradov theorem for primes in short intervals and small sectors}, \href{https://arxiv.org/abs/2008.09677}{arXiv:2008.09677}, version 3 (2022).
\bibitem{Framed} A.-A. Le Blanc, \emph{Framed shtukas over \(\operatorname{Spec}\Z\) and the Riemann hypothesis}, \hexref{2612.03103v1} (2026).
\bibitem{LB1} A.-A. Le Blanc, \emph{Arakelov geometry and global shtukas over \(\operatorname{Spec}\Z\)}, \hexref{2612.03516v2} (2026).
\bibitem{LB2} A.-A. Le Blanc, \emph{Arithmetic differentials and global shtukas over \(\operatorname{Spec}\Z\)}, \hexref{2612.03639v2} (2026).
\bibitem{LB3} A.-A. Le Blanc, \emph{Arithmetic differentials and Weil positivity}, \hexref{2612.03712v2} (2026).
\bibitem{LB4} A.-A. Le Blanc, \emph{Absolute arithmetic geometry and the Frobenius flow}, \hexref{2612.03822v2} (2026).
\bibitem{LB} A.-A. Le Blanc, \emph{Cyclotomic divisors and a global trace formula}, \hexref{2612.04656v2} (2026).
\bibitem{Lee} S. J. Lee, \emph{Residual energy, recovery error, and cancellation in Dirichlet inversion}, \hexref{2612.06498v1} (2026).
\bibitem{Liu} B. Liu, \emph{Prime factors in sextic averages and a zero-free half-plane for unitary Hecke \(L\)-functions}, \hexref{2612.04836v3} (2026).
\bibitem{Jihao} J. Liu, \emph{Global Langlands functoriality over function fields}, \href{https://jihaoliu.org/abs/2612.0205/}{liuxiv:2612.0205v1} (2026).
\bibitem{LY} J. Liu and Y. Ye, \emph{The prime number theorem for Rankin--Selberg $L$-functions}, \href{https://www.kurims.kyoto-u.ac.jp/~kyodo/kokyuroku/contents/pdf/1511-6.pdf}{RIMS K\^oky\^uroku 1511 (2006), 45--54}.
\bibitem{MP} P. Molin and A. Page, \emph{Computing groups of Hecke characters}, \href{https://arxiv.org/abs/2210.02716}{arXiv:2210.02716}.
\bibitem{Hecke} J. Neukirch, \emph{Algebraic Number Theory}, Grundlehren der mathematischen Wissenschaften 322, Springer, Berlin, 1999, Chapter VII.
\bibitem{Euclidean} OpenAI, \emph{\paperlink{Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026}{Euclidean geometry in the asymptotic spectrum of tensors}}, preprint, 24 November 2026.
\bibitem{Adelic} OpenAI, \emph{\paperlink{Adelic-comparison-for-tensors-and-Hodge-filtrations-December-11-2026}{Adelic comparison for tensors and Hodge filtrations}}, preprint, 11 December 2026.
\bibitem{ATG} OpenAI, \emph{\paperlink{Arithmetic-tensor-geometry-December-11-2026}{Arithmetic tensor geometry}}, preprint, 11 December 2026.
\bibitem{Schoenberg} I. J. Schoenberg, \emph{Metric spaces and positive definite functions}, \href{https://pages.stat.wisc.edu/~wahba/stat860public/pdf1/schoenberg.1938.pdf}{Trans. Amer. Math. Soc. 44 (1938), 522--536}.
\bibitem{SP} J.-C. Schlage-Puchta, \emph{Oscillations of the error term in the prime number theorem}, \href{https://arxiv.org/abs/1912.00853}{Acta Math. Hungar. 156 (2018), 303--308}.
\bibitem{DLMF} NIST Digital Library of Mathematical Functions, modified Bessel functions, \href{https://dlmf.nist.gov/10.40.E2}{(10.40.2)} and \href{https://dlmf.nist.gov/10.43.E19}{(10.43.19)}.
\bibitem{KV} O. M. Katkova and A. M. Vishnyakova, \emph{A continual analogue of a theorem by M. Fekete and G. P\'olya}, \href{https://doi.org/10.1023/A:1009847605313}{Positivity 5 (2001), 1--11}.
\bibitem{KT} A. Kulesza and B. Taskar, \emph{Determinantal point processes for machine learning}, \href{https://arxiv.org/abs/1207.6083}{arXiv:1207.6083}.
\bibitem{Mirsky} L. Mirsky, \emph{Symmetric gauge functions and unitarily invariant norms}, \href{https://doi.org/10.1093/qmath/11.1.50}{Quart. J. Math. 11 (1960), 50--59}.
\bibitem{EC} OpenAI, \emph{The Riemann hypothesis for elliptic curves over $\Q$ and their symmetric powers}, \href{https://github.com/openai/math/blob/82134501e62799757b9ca899d24403885c3dd1bf/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/paper.pdf}{preprint, 19 December 2026}.
\bibitem{VR} R. van Rijn, \emph{Hecke Algebras and Arithmetic at 2}, Vol.~II, \href{https://doi.org/10.5281/zenodo.25601687}{Zenodo, 2026}.
\bibitem{Ueda} F. Ueda, \emph{Half-rank twists and the local Langlands correspondence for \(\mathrm{GL}_n\)}, \hexref{2612.06448v1} (2026).
\bibitem{Polarizable} OpenAI, \emph{The Birch and Swinnerton-Dyer conjecture for abelian varieties over number fields}, \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/The-Birch-and-Swinnerton-Dyer-conjecture-for-abelian-varieties-over-number-fields-December-25-2026/paper.pdf}{preprint, 25 December 2026}.
\bibitem{FiniteERH} OpenAI, \emph{\paperlink{The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026}{The extended Riemann hypothesis for Dedekind zeta functions}}, preprint, 11 December 2026.
\bibitem{MNT} J. Matou\v{s}ek, A. Nikolov and K. Talwar, \emph{Factorization norms and hereditary discrepancy}, \href{https://arxiv.org/abs/1408.1376}{arXiv:1408.1376}.
\bibitem{SACone} OpenAI, \emph{Synthetic arithmetic cohomology I. Construction and Riemann--Roch}, \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Synthetic-arithmetic-cohomology-I-Construction-and-Riemann-Roch-December-25-2026/paper.pdf}{preprint, 25 December 2026}.
\bibitem{SACfour} OpenAI, \emph{Synthetic arithmetic cohomology IV. $L$-functions of abelian varieties}, \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Synthetic-arithmetic-cohomology-IV-L-functions-of-abelian-varieties-December-25-2026/paper.pdf}{preprint, 25 December 2026}.
\bibitem{Pouly} B. Pouly, \emph{Kloosterman fractions with weights on linear forms and primes in a fixed residue class}, \href{https://hexagonmath.org/2612.09287v1}{Hexagon 2612.09287v1}, 27 December 2026.
\end{thebibliography}
\end{document}